\documentclass[11pt,a4paper,reqno,twoside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumerate}
\usepackage[a4paper,textwidth=160mm,textheight=250mm,centering,
  headheight=12pt,headsep=16pt,footskip=27pt,
  marginparwidth=0pt,marginparsep=0pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue]{hyperref}

\allowdisplaybreaks[4]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\mes}{mes}
\DeclareMathOperator{\rank}{rank}
\numberwithin{equation}{section}
\DeclareMicrotypeSet[expansion]{body}{encoding={T1,OT1,TS1},size={10-}}\UseMicrotypeSet[expansion]{body}
\hypersetup{pdftitle={Nonperturbative localization for quasiperiodic Schr\"odinger operators on R},
  pdfauthor={Yunfeng Shi, Li Wen and Peizhen Wang},
  pdfsubject={Anderson localization at a fixed Diophantine frequency}}
\hypersetup{bookmarksdepth=3}
\title[Nonperturbative localization on $\R$]{Nonperturbative localization for
  quasiperiodic Schr\"odinger operators on $\R$}
\author[Shi]{Yunfeng Shi}
\author[Wen]{Li Wen}
\author[Wang]{Peizhen Wang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\email[Y.~Shi]{yunfengshi@scu.edu.cn}
\email[L.~Wen]{liwen.carol98@gmail.com}
\email[P.~Wang]{pzw@scu.edu.cn}

\date{}
\begin{document}

\begin{abstract}
We study one-dimensional continuum Schr\"odinger operators with real analytic quasiperiodic potentials and a fixed Diophantine frequency vector.
In the regime of positive Lyapunov exponents,    we establish Anderson localization for  almost every phase. 
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let $\T=\R/\Z$ and equip $\T^d$ with normalized Haar measure $\dd x$.
Fix $d\ge1$, $h>0$, a real analytic potential $V:\T^{1+d}\to\R$ and a frequency vector $\omega\in\R^d$.
We assume that $\omega$ is Diophantine, i.e., for some $c>0$ and $A>d$,
\begin{equation}\label{fm:dc}
 \|k\cdot\omega\|_{\T}:=\dist(k\cdot\omega,\Z)\ge c|k|_\infty^{-A}
 \qquad(k\in\Z^d\setminus\{0\}).
\end{equation}
For $x\in\T^d$ we study the self-adjoint operator
\begin{equation}\label{intro:operator}
 H_{h,x,\omega}=-h^2\partial_t^2+V(t,x+t\omega)
 \quad\text{on }L^2(\R),\qquad \operatorname{Dom}(H_{h,x,\omega})=H^2(\R).
\end{equation}
For every $d\ge1$ the spatial variable $t$ is one-dimensional; the base flow on the sampling torus has frequency vector $(1,\omega)$ and unit translation in $t$ induces the rotation $x\mapsto x+\omega$ on $\T^d$.

For any solution $y$ of $H_{h,x,\omega}y=Ey$, we denote its Cauchy data by $Y=(y,hy')^{\mathsf T}$ and let $M_{[a,b]}(x,E)$ be the transfer matrix mapping $Y(a)$ to $Y(b)$.
Let $M_n=M_{[0,n]}$ and $u_n(x,E)=n^{-1}\log\|M_n(x,E)\|$, where $\|\cdot\|$ denotes the Euclidean operator norm.
We define
\[
 a_n(E)=\int_{\T^d}u_n(x,E)\dd x,\qquad
 L(E)=\lim_{n\to\infty}a_n(E),\qquad
 \mathcal P_+=\{E\in\R:L(E)>0\}.
\]
The cocycle identity $M_{n+m}(x,E)=M_m(x+n\omega,E)M_n(x,E)$ together with Haar invariance implies subadditivity of $n a_n(E)$, so the limit $L(E)$ exists.
Because transfers and their inverses are uniformly bounded over intervals of length at most one at each fixed energy, $L(E)$ coincides with the Lyapunov exponent per unit length in continuous time.

The goal of this paper is to extend the method and localization theorem of Shi~\cite{ShiMF} for discrete multifrequency quasiperiodic Schr\"odinger operators to the continuum model~\eqref{intro:operator}.
Specifically, we ask whether for \emph{every fixed} $\omega$ satisfying~\eqref{fm:dc}, positivity of the Lyapunov exponent implies Anderson localization for almost every phase.
In the continuum setting, the nonperturbative theorem of Binder, Kinzebulatov and Voda~\cite{BKV} excludes a measure-zero set of frequencies, which may contain a prescribed Diophantine vector $\omega$.

\subsection{Main results}\label{sec:main-results}

Our main result is as follows.

\begin{theorem}[Anderson localization]\label{thm:main}
For every fixed $d,h,V,\omega$ as above there exists a set
$X\subset\T^d$ of full Haar measure such that, for every $x\in X$,
the range of $\mathbf 1_{\mathcal P_+}(H_{h,x,\omega})$ has an
orthonormal basis of eigenfunctions. For each eigenvalue
$E\in\mathcal P_+$ and every corresponding nonzero eigenfunction $y$,
its Cauchy data $Y=(y,hy')^{\mathsf T}$ satisfy
\begin{equation}\label{intro:decay}
 \lim_{t\to+\infty}\frac{\log\|Y(t)\|}{|t|}
 =\lim_{t\to-\infty}\frac{\log\|Y(t)\|}{|t|}=-L(E).
\end{equation}
\end{theorem}

\begin{remark}
The full-measure phase set $X$ may depend on $h,V,\omega$ and applies simultaneously to all $E\in\mathcal P_+$.
Theorem~\ref{thm:main} requires neither a uniform positive lower bound for $L$ on $\mathcal P_+$ nor any condition on the minima of $V$ or the size of $h$; determining where $L(E)>0$ is a separate problem.
Formulating the decay rate~\eqref{intro:decay} in terms of the Cauchy data $Y=(y,hy')^{\mathsf T}$ accounts for the possible zeros of $y$.
\end{remark}

\subsection{Related work}\label{sec:related-work}

\paragraph{\emph{Discrete operators with one frequency.}}
Early studies by Sinai~\cite{Sinai} and Fr\"ohlich, Spencer and Wittwer~\cite{FSW} established perturbative localization for cosine-type potentials, while Eliasson~\cite{E} treated Gevrey potentials under a transversality condition.
For the almost Mathieu operator, Jitomirskaya~\cite{Jit94,J} developed a nonperturbative approach and proved localization throughout the supercritical regime for every Diophantine frequency and almost every phase; sharp arithmetic transitions for this model were subsequently obtained by Avila, You and Zhou~\cite{AYZ} and Jitomirskaya and Liu~\cite{JL}.
For general nonconstant analytic potentials, Cao, Shi and Zhang~\cite{CSZ} and Ge and Jitomirskaya~\cite{GJ2} proved localization for every Diophantine frequency and almost every phase throughout the region of positive Lyapunov exponent.

\paragraph{\emph{Discrete operators with several frequencies.}}
Chulaevsky and Sinai~\cite{CS} proved perturbative localization for a class of two-frequency potentials.
For general analytic potentials, Bourgain and Goldstein~\cite{BG} proved nonperturbative localization under positivity of the Lyapunov exponent outside a phase-dependent exceptional set of frequencies; Bourgain~\cite{B} extended the large-coupling positivity estimate of Sorets and Spencer~\cite{SS} to several frequencies with a similar frequency exclusion.
Goldstein, Schlag and Voda~\cite{GSV} further analyzed finite-volume localization and eigenvalue separation.
When the frequency vector is fixed, a new obstruction arises because a regular energy level in phase space is a hypersurface: an orbit may visit many distinct parts of the same level, so return estimates to a single point no longer suffice.
Shi~\cite{ShiMF} overcame this difficulty by using phase derivatives of local energy branches to control such returns, establishing localization on the positive Lyapunov exponent set for every fixed Diophantine vector and almost every phase.

\paragraph{\emph{Continuum operators on the line.}}
Dinaburg and Sinai~\cite{DS} constructed quasiperiodic Floquet solutions on a large set of high energies; Moser and P\"oschel~\cite{MP} extended this analysis to resonances and gap opening.
For analytic potentials with Diophantine frequencies, Eliasson~\cite{Eli92} established purely absolutely continuous spectrum at sufficiently high energies and, for sufficiently small potentials, on the entire spectrum.

Near the bottom of the spectrum, Fr\"ohlich, Spencer and Wittwer~\cite{FSW} proved perturbative localization for a sum of two cosines at large coupling.
For large analytic two-frequency potentials, You and Zhou~\cite{YZ} used semi-global reducibility to determine the power law relating the coupling constant to the energy scale of the transition from singular to purely absolutely continuous spectrum.

Binder, Kinzebulatov and Voda~\cite[Theorem~1.1]{BKV} considered the continuum operator~\eqref{intro:operator} with $h=1$.
Assuming positivity of the Lyapunov exponent on the product of a Diophantine frequency class and an energy interval, they proved localization on that interval for almost every frequency in the class and almost every phase.

\paragraph{\emph{Continuum operators in higher dimensions.}}
For operators on $L^2(\R^n)$ with $n\ge2$, localization for general quasiperiodic potentials remains open.
Karpeshina and Shterenberg~\cite{KS} constructed extended states for a class of planar potentials and showed that the absolutely continuous spectrum contains a half-line, a result extended to every dimension $n\ge2$ for quasiperiodic trigonometric polynomials and almost every choice of basic frequency vectors by Karpeshina, Parnovski and Shterenberg~\cite{KPS}.
At low energies, Shi~\cite{Shi21} proved absence of eigenvalues for a class of analytic potentials at small effective coupling for every phase outside a frequency set of arbitrarily small measure.

\subsection{Main ideas and new ingredients of the proof (Summarized by AI)}\label{sec:main-ideas}

Our proof follows Shi~\cite{ShiMF} in using phase derivatives of local energy branches to rule out distant peaks of polynomially bounded solutions.
Although integer translations recover the torus rotation $x\mapsto x+\omega$, passing to the continuum requires replacing three discrete ingredients: the spectral weight at a lattice site, the eigenvalue count obtained by adding one site and the finite Jacobi matrix.

\paragraph{\emph{From a site to a cell.}}
In~\cite{ShiMF}, eigenvalues on different intervals are coupled through their spectral weights at a common lattice site.
In the continuum, $\delta_0\notin L^2(\R)$ and a nonzero solution may vanish at the observation point.
Denoting by $P_x$ the spectral resolution of $H_{h,x,\omega}$ and by $Q_0$ multiplication by $\mathbf 1_{[0,1]}$, we disintegrate the joint measure $\dd x\,\operatorname{Tr}(Q_0P_x(\dd E)Q_0)=\nu_E(\dd x)\rho(\dd E)$ over the density of states measure $\rho$.
On compact energy windows, uniqueness and compactness yield $\int_0^1|y(t)|^2\dd t\asymp\|Y(0)\|^2$, so the cell weight controls both $y(0)$ and $hy'(0)$.

Since even a bounded interval has infinitely many Dirichlet eigenvalues, we first test for polynomial growth of a solution with unit initial Cauchy data up to distance $R$; polynomial approximations to the transfers turn this into a semialgebraic test in phase and energy.
On a compact window in $\mathcal P_+$, large transfer growth on both sides of the origin produces two cuts where both $y$ and $hy'$ are small; a smooth cutoff yields a Dirichlet quasimode.
Because only $O(R)$ Dirichlet eigenvalues per interval lie in an enlarged window, the admissible energies at each phase have stretched exponentially small total length (Lemma~\ref{jet:thin}).
Tracking the left endpoint of the component containing $E$, we use Lemma~\ref{jet:small} to upgrade closeness across scales into closeness of phase derivatives outside summable exceptional sets, defining a formal series $F_{x,E}$ with nonzero phase velocity $v_x(E)=\nabla F_{x,E}(0)$ (Theorem~\ref{jet:main}).
Weighting Dirichlet levels by their cell masses identifies the limiting velocity with $v_x(E)$; integration by parts along a nonzero velocity component removes the smoothing in the resolvent comparison of cell traces (Lemma~\ref{one:local}).

\paragraph{\emph{Counting by winding.}}
In the discrete model, adding one lattice site shifts the Dirichlet eigenvalue count by zero or one.
Because a continuum solution may have multiple zeros inside a unit interval, we track the lifted angle of its Cauchy line continuously in units of $\pi$.
For a return $p=n\omega-m$ with $|p|\le Dn^b$, $0\le b<1$, if $\int|p\cdot v_x(E)|\dd\nu_E(x)$ were too small, then Proposition~\ref{shadow:line} would control transfer growth along the entire segment $x+[0,1]p$ for most $x$.
Selecting the contracting line afresh at scale $R$ at each orbit point, its one-step image stays exponentially close to the next selected line by~\eqref{loop:lines}.
Summing the one-step angular displacements and subtracting the change of the lifted angle along the segment yields a quantity close to an integer on good paths; it is nearly invariant in $L^1$ by~\eqref{loop:near} and hence nearly constant by~\eqref{loop:fourier}.
Sturm oscillation identifies the mean winding per unit time with the integrated density of states, so the resulting integer constraint with phase correction~\eqref{loop:quant} holds on sets of summable energy measure and yields the return lower bound~\eqref{loop:bound} for $\rho$-almost every $E\in\mathcal P_+$.

\paragraph{\emph{An exact finite reduction.}}
To recover the tridiagonal structure used in~\cite{ShiMF}, we solve the eigenvalue equation on each short mesh interval $[a,b]$ with prescribed endpoint values and match the $h^2$-weighted derivatives.
This produces a holomorphic tridiagonal matrix whose inverse samples the Green kernel, with off-diagonal entry $-h^2/w(b)$ for the solution satisfying $w(a)=0$ and $w'(a)=1$.
A sufficiently fine mesh keeps $w(b)$ bounded away from zero throughout the energy window, enabling minor estimates that control a cluster of levels even when individual gaps are smaller than the continuation errors (\S\S\ref{sec:propagation} and~\ref{cur:sec:propagation}).
In the transverse case, a distant peak would force a single ordered eigenvalue to follow one of two crossing quasimode energies from the lower position to the upper one, contradicting the constancy of its index (Proposition~\ref{cur:pr:exclude}).

\paragraph{\emph{Active spaces at the same energy.}}
We define the active and flat directions by
\begin{equation}\label{main:jet}
 V_x=\operatorname{span}\{\nabla\partial^\alpha F_{x,E}(0):
                   \alpha\in\N_0^d\},\qquad W_x=V_x^\perp .
\end{equation}
Continuous time offers an additional geometric advantage: when the common flat space is the projection of a rational subspace along $(1,\omega)$, an integral change of space-time coordinates together with a rescaling of time turns it into a coordinate subspace.
Although the induced phase map need not preserve Haar measure, bounded densities on lifts and the equivalence of local traces on intervals of positive length preserve the required null sets (\S\ref{parallel:change}).

For almost every pair of independent samples from $\nu_E$ with distinct active spaces, one energy is formally flat in a direction along which the other moves to first order (Lemma~\ref{pair:lemma}).
When both spaces are lines, composing three transfers produces a peak near twice the displacement between the two samples while interpolating the two integer times forces the approximating kernels to coincide (Proposition~\ref{ia:main}).
In the higher-rank comparison we split the interval at zero: at a simple crossing with normalized eigenfunction $\varphi$ and phase velocity $\lambda_j'$, the oriented Wronskian gives $\operatorname{Res}r_\pm=\pm h\|Y_\varphi(0)\|^2/\lambda_j'$ for the half-interval boundary ratios~\eqref{pole:oriented}.
Control of the entire nearby spectral subspace ensures positive slopes on both sides, so residues in $r_+-r_-$ add even at coincident poles; a distant quasimode then forces a residue exceeding the contour bound from the symmetric transfer (Proposition~\ref{irrpole:main}).
Consequently, the active spaces agree almost surely (Theorem~\ref{ix:main}), the return bound forces the common flat space to be the projection of a rational space-time subspace; an integral change of coordinates reduces the problem to the rank-one, full-rank and intermediate-rank localization theorems, yielding Theorem~\ref{thm:main} and~\eqref{intro:decay} via Theorem~\ref{dens:loc}.

\subsection{Outline of this paper}\label{sec:organization}
Sections~\ref{part:2}--\ref{part:4} construct the local energy jets, link their phase velocities to unit-cell spectral measures and prove the return lower bound.
Sections~\ref{part:5}--\ref{part:8} establish localization for parallel velocities while Sections~\ref{part:9}--\ref{part:11} treat a nonsingular bordered Hessian.
Sections~\ref{rul:sec}--\ref{part:15} extend these arguments to active coordinate subspaces and reduce localization to almost-sure equality of active spaces at a common energy.
Sections~\ref{part:16}--\ref{rev:sec} develop the symmetric transfer, pole obstruction and two-frequency interpolation tools, which Sections~\ref{ic:sec}--\ref{part:20} combine to handle curvature, returns and the two-line case.
Section~\ref{part:21} resolves higher ranks and completes the proof of Theorem~\ref{thm:main}.

\subsection*{Some notation in the paper}
We denote Haar measure on a torus and Lebesgue measure in local coordinates by $\mes$.
For a matrix $A$, $A^{\mathsf T}$ denotes its transpose.
Unless otherwise specified, $c,C$ denote positive constants whose values may change from line to line.
We write $a\asymp b$ to mean $cb\le a\le Cb$.


\subsection{Acknowledgment of AI assistance}

The results of this paper grew out of sustained interactions between
the authors and a large language model (LLM). Our starting point was
the question of how to extend the discrete multifrequency argument
of~\cite{ShiMF} to the continuum.

As our understanding of the problem developed, we refined the questions we posed to the LLM, reconsidered
the proposed approaches and guided the search for a proof. For example, we examined how to replace the spectral weight at a lattice
site and how to recover the counting argument when a solution may have
several zeros in a single unit interval.

The LLM generated the initial draft of the manuscript and assisted us
in revising the exposition. We used the model to help organize the discussion of related work and
to explain how the proof differs from its discrete counterpart.

We have independently checked parts of the proof and have developed
a substantial understanding of the main ideas underlying the argument.
We have yet to verify all the details, and our independent review of
the full proof is still in progress.

To facilitate discussion with interested colleagues, we have decided
to post the present version of the paper on the Hexagon website first.
We welcome comments, particularly on the steps involved in passing
from the discrete model to the continuum. Such feedback would help
us identify any gaps in the argument. We then plan to prepare a more
accessible version of the paper and submit it to arXiv.

\section{Transfer estimates and phase derivatives}\label{part:2}

In this section we establish the basic transfer-matrix estimates on compact subintervals of $\mathcal P_+$ (Proposition~\ref{ldt} and Corollary~\ref{ret:sharp}) and construct the formal phase-derivative jets $F_{x,E}$ with nonvanishing velocity for polynomially bounded solutions (Theorem~\ref{jet:main}). These objects form the foundation for the spectral measure analysis in Section~\ref{part:3}.

\subsection{Uniform estimates near a positive exponent}\label{sec:transfer}

The first-order equation is
\[
 Y'=h^{-1}\begin{pmatrix}0&1\\ V(t,x+t\omega)-E&0\end{pmatrix}Y .
\]
In particular all transfers have determinant one. In a fixed
small complex phase strip and on each compact complex energy set
their norms and inverse norms are bounded by $e^{C|b-a|}$ by the
integral equation. They are holomorphic in phase and energy.
Throughout the proof constants may depend on the fixed data and
the compact windows. Each use of a positive constant $c$ or $C$
allows a change of its value unless it is fixed explicitly.

\begin{proposition}\label{ldt}
The set $\mathcal P_+$ is open. On every compact subinterval
$\mathcal I\subset\mathcal P_+$ the function $L$ is continuous,
$\inf_{\mathcal I} L>0$ and, for some $\sigma>0$ uniformly in
$E\in\mathcal I$ and large integers $n$,
\begin{align}
 \sup_x\log\|M_n(x,E)\|&\le n L(E)+C n^{1-\sigma},
    \label{jet:upper}\\
 \mes\{x:|\log\|M_n(x,E)\|-nL(E)|>C n^{1-\sigma}\}
       &\le e^{-c n^\sigma} .\label{fm:line}
\end{align}
\end{proposition}
\begin{proof}
We use Theorem~3.1, (3.2) in Proposition~3.2 and Corollary~3.12
of~\cite{BKV}, with the numbering of the preprint.
We write $\omega=\omega_0+m$ with $\omega_0\in[0,1)^d$ and $m\in\Z^d$.
Dividing by $h^2$, we take their potential and energy to be
$h^{-2}V(t,x+tm)$ and $h^{-2}E$, respectively. The new potential is
analytic and periodic. Moreover, $\omega_0$ satisfies \eqref{fm:dc} with
the same constants. If $\widetilde M_n$ denotes their transfer on
$[0,n]$, then
\[
 M_n=D_h\widetilde M_n D_h^{-1},\qquad
 D_h=\operatorname{diag}(1,h).
\]
Thus the two logarithmic norms differ by at most
$\log(\|D_h\|\|D_h^{-1}\|)$ and the limiting exponents agree.
Denote their finite scale average by $\widetilde L_n(E)$.

We first verify the local positivity required for the upper bound.
Fix $E_0$ with $L(E_0)>0$ and take $4\gamma=L(E_0)$. On a fixed
compact neighborhood of $E_0$, (3.2) of~\cite{BKV} with $\eta=0$
gives, uniformly whenever $\widetilde L_n(E)\ge\gamma$,
\[
 0\le \widetilde L_n(E)-L(E)
 \le C_\gamma n^{-1}(\log(1+n))^{1/\sigma_0},
\]
where $\sigma_0$ is the exponent of their Theorem~3.1.
Choose $n$ so large that the right hand side is less than $\gamma$.
Since $\widetilde L_n(E_0)\ge L(E_0)$ by subadditivity, continuity
of $\widetilde L_n$ gives $\widetilde L_n(E)>3\gamma$ near $E_0$.
Hence $L(E)>2\gamma$ there. Applying the estimate at all sufficiently
large scales now gives local uniform convergence to $L$. This proves
openness and continuity.

In particular $\inf_{\mathcal I}L>0$. Corollary~3.12 of~\cite{BKV}
gives \eqref{jet:upper}. Applying their Theorem~3.1 with $\eta=0$
and $\varepsilon=1$, we obtain \eqref{fm:line}, since
$n|\widetilde L_n(E)-L(E)|+O_h(1)=o(n^{1-\sigma_0})$ uniformly on
$\mathcal I$. The constants can be adjusted to absorb the prefactor
in the exceptional measure.
\end{proof}

From now on fix such a compact interval $\mathcal I$ and write
$U=\operatorname{int}\mathcal I$. The proof is local in $U$.
In particular, energies being compared with moving eigenvalues
will have a fixed interior margin when needed.

\subsubsection{Discrepancy and growth at a regular site}

We need two elementary discrepancy estimates. We set
$\alpha=1/(A+d+1)$. For integers $n,p\ge1$ with $p\ge n^A$ the
orbit $\theta+jn\omega$, $0\le j<p$, satisfies
\begin{equation}\label{fm:box}
 \sup_B\left|\frac1p\sum_{j=0}^{p-1}{\bf1}_B(\theta+jn\omega)
               -\mes(B)\right|\le C(n^A/p)^\alpha
\end{equation}
over axis-parallel boxes $B$ on $\T^d$. To see this, convolve the
$s$-enlargement and the $s$-interior of $B$ with a smooth probability
kernel supported in a ball of radius $s$. The resulting majorant
and minorant have means $\mes(B)+O_d(s)$ and Fourier coefficients
bounded by $C_J(1+s|k|)^{-J}$ for any fixed $J>A+d$. By
\eqref{fm:dc} applied to $nk$, the average of the $k$th exponential
along the orbit is bounded by $Cn^A |k|^A/p$ for $k\ne0$. Thus the
left hand side of \eqref{fm:box} is bounded by
\[
 C s+\frac{C_J n^A}p\sum_{k\ne0}\frac{|k|^A}{(1+s|k|)^J}
 \le C\left(s+\frac{n^A}{p s^{A+d}}\right).
\]
Taking $s=(n^A/p)^\alpha$ proves \eqref{fm:box}.

For semialgebraic descriptions we use the standard quantitative
cylindrical algebraic decomposition theorem in fixed dimension.
If the number of real variables including quantified variables is
bounded and the sum of the degrees in a first-order description
is at most $D$ (counting constants with cost one), the numbers
and degrees of cells and polynomials needed for decomposition and
elimination are at most $C D^C$. We refer to the sum of degrees
in such a description as complexity. We only apply these estimates
with bounded dimension, using the theorem for ordered roots and
their graphs, coordinate projections, smooth subdivisions and the
signs of cleared derivatives.

We give the required bound for level sets. Partition the unit cube
into $M^d$ equal cubes. The zero set of a nonzero real polynomial
of degree at most $D$ meets at most $C_d D^d M^{d-1}$ of their
closures. In dimension one count the roots. In higher dimensions
count cubes with a zero on a face by induction on each of the
$O_d(M)$ grid hyperplanes. There are at most $D$ identically zero
restrictions per coordinate direction. In a cube with an interior
zero and no boundary zero the polynomial has constant nonzero sign
on its connected boundary. For all such cubes simultaneously, a
sufficiently small perturbation by $\varepsilon\sum_i x_i^{D+1}$
has an extremum in the interior of each cube. Its gradient equations
have at most $D^d$ distinct real solutions. Indeed, modulo the
equations each $x_i^D$ reduces to a polynomial of smaller total
degree, so the quotient has dimension at most $D^d$. Evaluation
on any finite collection of distinct solutions is onto by polynomial
interpolation. This proves the count.

It follows that a set $\mathcal B$ on the phase torus of complexity
$D\ge2$ has boundary contained in zero sets meeting at most
$C D^C M^{d-1}$ grid cubes, including the faces of the unit cube.
Indeed take a quantifier-free description, discarding identically
zero polynomials. Away from these zero sets the signs are locally
constant. Using $\asymp p^{\eta}$ subdivisions per coordinate and
\eqref{fm:box} on each box, at step $\omega$ we obtain
\begin{equation}\label{fm:sliding}
 \left|p^{-1}\sum_{j=0}^{p-1}{\bf1}_{\mathcal B}(x+j\omega)
                  -\mes(\mathcal B)\right|
 \le C D^C p^{-\eta}+C p^{d\eta-\alpha},
        \qquad 0<\eta<\alpha/d .
\end{equation}
The upper and lower counts use the unions of grid boxes meeting
the set and contained in the set respectively. The same bounds hold
at step $-\omega$ and for any coordinate subvector, with the same
$\alpha$ after weakening the exponent if needed.

\begin{corollary}\label{ret:sharp}
Call an integer $j$ good at radius $l$ for $(x,E)$ if
\[
 \log\|M_{[j-l,j+l]}(x,E)\|\ge 2l L(E)-C_1l^{1-\sigma}.
\]
For fixed sufficiently large $C_1$ and some $C_2,\kappa_1>0$ the fraction of other sites
in any $M$ consecutive integers is at most
\[
                e^{-c l^\sigma}+C l^{C_2} M^{-\kappa_1}.
\]
It is at most $l^{-2}$ when $M\ge l^{C_0}$ for a sufficiently
large fixed $C_0$ and $l$ large. At each good site every solution
satisfies
\begin{equation}\label{goodstep}
  \max_{\pm}\|Y(j\pm l)\|\ge
        \exp\big(lL(E)-C l^{1-\sigma}\big)\|Y(j)\|.
\end{equation}
\end{corollary}
\begin{proof}
We first estimate the number of bad sites. For fixed $E$, let
$P_l$ be a real polynomial approximation to $M_{[-l,l]}$ on each
member of a fixed finite partition of $\T^d$ into boxes. Expanding
on polydisks in the strip and using the bound $e^{Cl}$ there, we
can take $\deg P_l=O(l^2)$ with error at most $e^{-l^2}$. Denote
by $\mathcal B_l$ the set defined by
\[
 \|P_l\|_{\rm F}^2\le
 \exp\big(4lL(E)-C_1 l^{1-\sigma}\big),
\]
where $\|\cdot\|_{\rm F}$ is the Frobenius norm. Since
$1\le\|M_{[-l,l]}\|\le\|M_{[-l,l]}\|_{\rm F}
\le\sqrt2\|M_{[-l,l]}\|$, the difference between
$\log\|P_l\|_{\rm F}$ and $\log\|M_{[-l,l]}\|$ is bounded uniformly
in $l$. Hence, for $C_1$ sufficiently large, $\mathcal B_l$ contains
$x+j\omega$ for every bad site $j$ and has measure at most
$e^{-c l^\sigma}$ by \eqref{fm:line} at length $2l$.
Applying \eqref{fm:sliding} with $\eta=\alpha/(d+1)$ and recalling
that the complexity of $\mathcal B_l$ is polynomial in $l$, we
obtain the desired estimate with $\kappa_1=\eta$. It suffices to
take $C_0\kappa_1>C_2+2$ for the second assertion.

To prove \eqref{goodstep}, denote by $A,B$ the transfers from the
left endpoint to the midpoint and from the midpoint to the right
endpoint, respectively. For $Y_c=AY_a$ and $Y_b=BY_c$ we claim that
\begin{equation}\label{jet:split}
 \|BA\|\,\|Y_c\|
 \le \|A\|\,\|Y_b\|+\|B\|\,\|Y_a\|.
\end{equation}
We may assume $Y_c\ne0$. Let $e_1=Y_c/\|Y_c\|$ and choose $e_2$
so that $(e_1,e_2)$ is a unitary basis. For any unit vector $z$
write $Az=\alpha_1e_1+\alpha_2e_2$. Then $|\alpha_1|\le\|A\|$ and
\[
 |\alpha_2|=\frac{|\det(Y_c,Az)|}{\|Y_c\|}
 =\frac{|\det(Y_a,z)|}{\|Y_c\|}\le\frac{\|Y_a\|}{\|Y_c\|},
\]
since $\det A=1$. Applying $B$ and taking the supremum over $z$,
we obtain \eqref{jet:split}. For a good site $j$ we thus have
\[
 e^{2lL(E)-C_1l^{1-\sigma}}\|Y(j)\|
 \le 2 e^{lL(E)+Cl^{1-\sigma}}\max_\pm\|Y(j\pm l)\|,
\]
where we used \eqref{jet:upper} on both halves. This proves
\eqref{goodstep}.
\end{proof}

\subsection{Phase derivatives of the local energy branches}
\label{jet:section}

A jet below is a family $(J_\alpha)_{\alpha\in\N_0^d}$ indexed
by multiindices of nonnegative integers. Its formal series is
$\sum_\alpha J_\alpha X^\alpha/\alpha!$. No convergence of this
series is required. A polynomially bounded solution means a nonzero
solution with $|y(t)|\le C(1+|t|)^p$ on $\R$ for some finite $C,p$.

\begin{theorem}\label{jet:main}
There is a translation-invariant full-measure set of phases
$\mathcal X$ (invariant under $x\mapsto x+\omega$) with the
following property. For each $x\in\mathcal X$ and every
$E\in\mathcal I$ admitting a polynomially bounded solution at $x$,
the construction below defines a jet with series
\[
 F_{x,E}(X)=\sum_{\alpha\in\N_0^d}J_\alpha(x,E)
                          \frac{X^\alpha}{\alpha!},
 \qquad F_{x,E}(0)=E.
\]
The coefficients are limits of the derivatives of local analytic
energy selections defined by finite-interval growth conditions.
They are independent of the solution, admissible growth bounds and
choices among the selections in the construction. For every
$k\in\Z$ the jets satisfy
\begin{equation}\label{jet:cov}
 F_{x+k\omega,E}=F_{x,E}.
\end{equation}
The phase velocity satisfies
\begin{equation}\label{jet:velocity}
                         v_x(E)=\nabla F_{x,E}(0)\ne0 .
\end{equation}
\end{theorem}

\paragraph{Proof of Theorem~\ref{jet:main}.}
We first construct finitely many analytic functions of the phase at
each scale $R$. For a given $E$ we shall compare the derivatives of
two such functions by estimating their difference at $x$. It is
important that the exceptional set of phases in this comparison be
independent of $E$. In the last step we use \eqref{fm:line} to show
that the limiting gradient cannot vanish.

\subsubsection{Growth conditions described by polynomial inequalities}

Fix integers $P\ge1$ and $p\ge0$ and impose
\begin{equation}\label{jet:growth}
 \|Y(0)\|=1,\qquad \|Y(j)\|\le P(1+|j|)^p\quad(j\in\Z).
\end{equation}
Every polynomially bounded solution admits such bounds after
normalization. In fact, integrating the differential equation over
unit intervals bounds $y'$ by a constant times the local supremum of
$|y|$. A real solution is sufficient, by taking a nonzero real or
imaginary part.

Let $R$ run through large dyadic integers. On a fixed finite
partition of the phase cube into boxes, let $T_{j,R}(x,E)$ be
real polynomial matrix approximants to the transfers from $0$ to
$j$, $|j|\le R$, of degree at most $C R^2$ and with error
at most $e^{-R^2}$ on each box times $\mathcal I$. Negative times
use the inverse transfer. These approximants exist by the same
polydisk Taylor argument used in Corollary~\ref{ret:sharp}, now including
the energy variable. The transfers are holomorphic in all these
variables with bound $e^{CR}$ on a fixed neighborhood, by the
first-order equation. One can use one fixed Taylor partition for
all scales, further subdividing the energy interval if necessary.
At common faces use either adjacent polynomial and include both
closed boxes in the construction of the feasible sets below.

Define the real symmetric matrix
\[
 B_R(x,E)=\sum_{|j|\le R}(1+|j|)^{-2p-2}
                         T_{j,R}(x,E)^{\mathsf T}T_{j,R}(x,E).
\]
In each product box take the closed set of pairs $(x,E)$ for which
the smaller eigenvalue of $B_R$ is at most $16P^2$. Let
$S_R^{P,p}$ be the union of these sets. This is a finite union of
sets defined by polynomial inequalities. The eigenvalue condition
is equivalent to
\[
 \operatorname{tr} B_R\le32P^2
 \quad\text{or}\quad
 \det(B_R-16P^2\operatorname{Id}_2)\le0 .
\]
To check that \eqref{jet:growth} implies $(x,E)\in S_R^{P,p}$,
we test the quadratic form on $Y(0)$. Its value is bounded by
$(P+e^{-R^2})^2\sum_{j\in\Z}(1+|j|)^{-2}<16P^2$.
Conversely, let $(x,E)\in S_R^{P,p}$ and let $Y(0)$ be a unit
eigenvector for the smaller eigenvalue. Each summand in the
quadratic form is at most $16P^2$. Thus
$\|T_{j,R}Y(0)\|\le4P(1+|j|)^{p+1}$ and the exact solution satisfies
\begin{equation}\label{jet:rough}
 \|Y(j)\|\le 5P(1+|j|)^{p+1}\quad (|j|\le R).
\end{equation}

\begin{lemma}\label{jet:thin}
For some $\nu\in(0,1)$ and all sufficiently large $R$, each energy
fiber of $S_R^{P,p}$ has total length at most $e^{-R^\nu}$.
\end{lemma}

\begin{proof}
Fix $x$ and let $(x,E)\in S_R^{P,p}$. We first show that $E$ is
close to an eigenvalue of a Dirichlet restriction with integer
endpoints. Let $l=\lfloor R^\zeta\rfloor$, where
$0<\zeta<\min\{1,1/C_0\}$. Since $l^{C_0}=o(R)$, by
Corollary~\ref{ret:sharp} there are good sites
$j_-\in[-3R/4,-R/2]$ and $j_+\in[R/2,3R/4]$. Applying
\eqref{goodstep} to the solution in \eqref{jet:rough}, we have
\[
 \|Y(j_\pm)\|\le 5P(1+R)^{p+1}
       \exp\big(-l\inf_{\mathcal I}L+C l^{1-\sigma}\big)
 \le e^{-c_3 l}.
\]
The bound holds up to a constant within distance one of $j_\pm$.

Denote by $H_D$ the Dirichlet restriction to $[j_-,j_+]$. Let
$\chi$ be a smooth cutoff vanishing near both endpoints and equal
to one outside the two end intervals of length one, with the first
two derivatives bounded independently of $R$. Then
\[
 \|(H_D-E)(\chi y)\|_2=h^2\|\chi'' y+2\chi'y'\|_2\le C e^{-c_3 l}.
\]
Moreover, $\|\chi y\|_2\ge\|y\|_{L^2([-1,1])}\ge c>0$ by
compactness of the phases, energies and unit Cauchy data, together
with uniqueness for the equation. Hence
$\dist(E,\operatorname{spec}H_D)\le C e^{-c_3 l}$.
There are $O(R^2)$ pairs $(j_-,j_+)$ and, by comparison with the
free Dirichlet operator, at most $O(R)$ eigenvalues for each pair
in a fixed enlargement of $\mathcal I$. Thus the length of the
fiber is bounded by $C R^3e^{-c_3 l}\le e^{-R^\nu}$ for any fixed
$0<\nu<\zeta$ and all sufficiently large $R$.
\end{proof}

\subsubsection{Selections and derivative bounds outside small phase sets}

We give details of the algebraic estimates so that the derivative
order can grow with $R$. A polynomial bound below means a bound
$C R^C$, with constants independent of the coefficients of the
polynomials used in the selection.

For each nonempty connected component of the energy fiber take its
left endpoint. Away from a finite union of phase polynomial zero
sets these selections are locally real analytic functions $f_R$.
In fact, include all bounding faces and factor the nonzero
polynomials defining the feasible set into distinct real
irreducible factors. Among the phase exceptional polynomials put
the phase-only factors, the leading coefficients and discriminants
in the energy variable of all the remaining factors and their
pairwise resultants in that variable. These polynomials are
nonzero by irreducibility, separability and removal of repeated
factors. The total number and degrees are polynomially bounded,
as follows, for example, from the determinant formula for the
resultant. On a connected open component of the complement, simple
real roots persist in their order. The signs on the roots and in
the intervening intervals are fixed. This describes the selections
by ordered roots and shows that they belong to the feasible set
throughout that component. Identically zero inequalities are
handled by their constant truth values.

We shall use the following consequence of the same description.
Let $u$ be any member of a polynomially bounded list of expressions
constructed locally from one or two such roots, including roots
from different scales $R,2R$ or different choices of growth bounds.
One of the phase arguments may be translated by a fixed vector in
the torus, using finitely many chart pieces. Allow the expressions
to be fixed polynomials in finitely many derivatives of the roots
and also take all their phase derivatives through order $R+1$.
On each open piece they are rational functions of $x$ and the
one or two roots, of polynomially bounded degrees. For example,
for a root $z$ of $Q(x,z)=0$ with $Q_z\ne0$, differentiation
along the branch is given by
\[
 \partial_{x_i}-(Q_{x_i}/Q_z)\partial_z .
\]
A derivative of order $j\ge1$ of this root has denominator
$Q_z^{2j-1}$ and a numerator of degree $O(j\deg Q)$, by induction.
A fixed product or sum has the same polynomial bounds with common
denominators. In fixed dimension there are only polynomially many
multiindices of order at most $R+1$.

\begin{lemma}\label{jet:small}
For any one of the expressions $u$ above, any threshold $T>0$,
$M\ge1$ and coordinate $i$, the phase set on which some branch
satisfies
\[
 |u|\le T,\qquad |\partial_{x_i}u|>MT
\]
has measure at most $C R^C/M$. The constants allow every derivative
order through $R$ in the preceding construction.
\end{lemma}

\begin{proof}
Let $t=x_i$ and fix the remaining coordinates. For almost every
such choice, none of the nonzero exceptional polynomials vanishes
identically in $t$. Deleting their zeros, we are left with at most
$CR^C$ intervals. On each interval there are at most $CR^C$
choices of one root or of a pair of roots. We claim that for each
choice the corresponding $u$ is constant or has at most $CR^C$
intervals of monotonicity.

In fact, suppose that $u$ is nonconstant and depends on two roots.
Clearing the nonvanishing denominator of $\partial_t u$, we see
that each critical point gives an isolated complex solution of
\[
 Q_1(t,z_1)=0,\qquad Q_2(t,z_2)=0,\qquad A(t,z_1,z_2)=0 ,
\]
where $A$ is the cleared numerator. The first two equations have
a simple local graph over $t$ and the third has an isolated zero
on that graph by analyticity. If all degrees are at most $D$,
the number of these isolated solutions is at most $(D+1)^3$.
In fact, for any finite subset perturb the three equations by
adding respectively $\varepsilon z_1^{D+1}$,
$\varepsilon z_2^{D+1}$ and $\varepsilon t^{D+1}$.
In disjoint neighborhoods of the selected solutions the first
two perturbed equations still give local holomorphic graphs.
On sufficiently small boundary circles in the $t$-plane, the
third restricted equation stays close to its original nonzero
boundary values. Rouch\'e's theorem preserves at least one zero
in each neighborhood for sufficiently small $\varepsilon\ne0$.
In the perturbed polynomial quotient each variable's power
$D+1$ reduces to a polynomial of smaller total degree. The
dimension is at most $(D+1)^3$, which bounds the number of
distinct solutions by interpolation. The case of one root uses
the identical argument in two variables.

On each interval of monotonicity $I$ we have
\[
 MT\,\mes\{t\in I:|u(t)|\le T,\ |u'(t)|>MT\}
 \le\int_{I\cap\{|u|\le T\}}|u'(t)|\dd t\le 2T .
\]
A constant branch contributes nothing. Summing over the intervals
and the choices of roots and applying Fubini's theorem, we obtain
the desired bound. Measurability follows from the description by
ordered roots.
\end{proof}

We now fix the expressions required for the proof. They are
\begin{itemize}
 \item the selected functions $f_R$,
 \item differences of selections at the same or consecutive dyadic
 scales, including comparisons at $x$ and $x+k\omega$ for a fixed
 integer $k$ and two fixed choices of the growth bounds,
 \item the entries of the gradient of the selection.
\end{itemize}
Use the initial thresholds $T_0=1+\sup_{\mathcal I}|E|$ for
the first group, $T_0=2e^{-R^\nu}$ for the second and
$T_0=e^{-R^\nu/3}$ for the last. Here and below use a common
$\nu$ as in Lemma~\ref{jet:thin}. Let $M=R^B$ and $T_j=M^j T_0$.
For $0\le j<R$ apply Lemma~\ref{jet:small} to each derivative of
order $j$ with threshold $T_j$. Since the number of applications
is polynomial in $R$, the total measure excluded at scale $R$ is
bounded by $CR^{C-B}$. We fix $B>C+1$. At a remaining phase, a
bound $T_j$ for all derivatives of order $j$ implies a bound
$MT_j=T_{j+1}$ at order $j+1$. Starting with $j=0$, we obtain
\begin{equation}\label{jet:threshold}
 |u(x)|\le T_0\quad\Longrightarrow\quad
 |\partial^\alpha u(x)|\le R^{B|\alpha|}T_0
 \qquad (|\alpha|\le R)
\end{equation}
for each expression in the list.

For the first group we need the bounds on a ball. For each
$\partial^\alpha f_R$, include the phase polynomials obtained by
taking the resultant of its root equation and the cleared
equations $\partial^\alpha f_R=\pm T_{|\alpha|}$.
Here the root equation is its irreducible factor. If the
resultant is identically zero, that factor divides the cleared
equation over the field of rational functions in the phase, so
the corresponding equality holds identically on its simple
branches. Otherwise the resultant contains every possible
threshold crossing in its zero set. The total number and degrees
remain polynomially bounded. Add the original phase exceptional
polynomials to this list. The grid count preceding
\eqref{fm:sliding} bounds the measure of the $R^{-B'}$-neighborhood
of their zero sets by $C R^{C-B'}$ by using grid cubes of side
comparable to $R^{-B'}$ and including their immediate neighbors.
Choose $B'$ so this is summable as well. Hence at every remaining
center the selected branches persist on the whole ball of radius
$R^{-B'}$ and there
\begin{equation}\label{jet:ball}
 |\partial^\alpha f_R|\le (1+\sup_{\mathcal I}|E|)R^{B|\alpha|}
 \qquad (|\alpha|\le R).
\end{equation}

For fixed integer growth bounds and a fixed $k\in\Z$, the
Borel--Cantelli lemma implies that \eqref{jet:threshold} and
\eqref{jet:ball} hold for all sufficiently large dyadic $R$ at
almost every phase. Intersecting over all pairs of growth bounds,
all $k$ and all integer translates by $\omega$, we obtain
$\mathcal X$. The initial scale and the exponents in the exceptional
set estimates may depend on the fixed choices. Since the exclusions
were made for all the branches, we need no intersection over $E$.

\subsubsection{Limits, shift covariance and polynomial identities}

Let $x\in\mathcal X$ and suppose that \eqref{jet:growth} holds
at $(x,E)$. At each sufficiently large dyadic scale $R$ choose the
left endpoint $f_R(x)$ of the component containing $E$. By
Lemma~\ref{jet:thin}, $|f_R(x)-E|\le e^{-R^\nu}$. Applying
\eqref{jet:threshold} to $f_{2R}-f_R$, we obtain
\[
 |\partial^\alpha f_{2R}(x)-\partial^\alpha f_R(x)|
 \le 2R^{B|\alpha|}e^{-R^\nu},\qquad |\alpha|\le R.
\]
The right hand side is summable in dyadic $R$ for each fixed
$\alpha$. Denote the limit of $\partial^\alpha f_R(x)$ by
$J_\alpha(x,E)$. We have, more precisely,
\begin{equation}\label{jet:tail}
 |\partial^\alpha f_R(x)-J_\alpha(x,E)|\le e^{-R^\nu/2}
 \qquad (|\alpha|\le R^{\nu/2})
\end{equation}
for all sufficiently large $R$. In fact the sum of the errors
$2S^{B|\alpha|}e^{-S^\nu}$ at dyadic $S\ge R$ has this bound
because $B R^{\nu/2}\log R=o(R^\nu)$.
In particular, $J_0=E$. For two choices of solutions, bounds or
tracking selections at the same scale, the difference in the
values at $x$ is at most $2e^{-R^\nu}$. By \eqref{jet:threshold}
the difference of each fixed derivative tends to zero.

To prove \eqref{jet:cov}, fix $k\in\Z$. The solution
$y(t+k)/\|Y(k)\|$ at $x+k\omega$ has unit initial data and satisfies
\eqref{jet:growth} with a possibly larger integer $P$, since
$1+|j+k|\le(1+|k|)(1+|j|)$. If $g_R$ tracks $E$ at $x+k\omega$,
we apply \eqref{jet:threshold} to
$g_R(\cdot+k\omega)-f_R$. Passing to the limit proves
\eqref{jet:cov} for each $k$.

If a component of $\nabla F(0)$ is zero, the corresponding first
derivative of $f_R$ is bounded by $e^{-R^\nu/2}$ at $x$ for all
large $R$ by \eqref{jet:tail}. It therefore meets the threshold in
the last group and each fixed higher derivative of that component
converges to zero by \eqref{jet:threshold}. Consequently
\begin{equation}\label{jet:closure}
      \partial_i F(0)=0 \quad\Longrightarrow\quad
      \partial_i F(X)=0\quad\text{in }\R[[X]] .
\end{equation}

\subsubsection{Excluding zero velocity}

It remains to prove \eqref{jet:velocity}. Assume to the contrary
that $\nabla F_{x,E}(0)=0$. By \eqref{jet:closure} we have
$F_{x,E}=E$ as a formal series. Let $q=\lfloor R^{\nu/2}\rfloor$.
By \eqref{jet:tail} all derivatives of $f_R$ of orders $1$ through
$q-1$ at $x$ are bounded by $e^{-R^\nu/2}$. For a real unit vector
$v$, the multinomial formula and \eqref{jet:ball} imply
\[
 \sup_{|z-x|\le R^{-B'}} |(v\cdot\nabla)^q f_R(z)|
 \le C\big(R^B\textstyle\sum_i |v_i|\big)^q
 \le C(\sqrt d R^B)^q.
\]
Taking $B''>\max\{B+2,B'+1\}$ and applying Taylor's formula along
the segment joining $x$ to $z$, we obtain
\begin{equation}\label{jet:flat}
 \sup_{|z-x|\le R^{-B''}}|f_R(z)-E|
 \le e^{-R^\nu}+e^{-R^\nu/2}\exp(\sqrt d)
      +C(\sqrt d R^{B-B''})^q
 \le e^{-R^{\nu/3}}.
\end{equation}
We now apply the large deviation estimate at the \emph{fixed}
energy $E$. For every $z$ in the ball in \eqref{jet:flat} there
is a solution at $f_R(z)$ satisfying \eqref{jet:rough}. Let
$l=\lfloor R^{\nu/4}\rfloor$ and solve the equation at $E$ with
the same unit initial data at this $z$. By variation of constants
the change in the Cauchy vector up to distance $l$ is bounded by
$C l e^{Cl}|f_R(z)-E|=o(1)$. Thus both endpoint norms are at most
$C P(1+l)^{p+1}$, which contradicts \eqref{goodstep} if $0$ is
good. Consequently the entire ball, translated by $-l\omega$,
belongs to the exceptional set in \eqref{fm:line} at length $2l$
for $C_1$ sufficiently large. This is impossible since
$e^{-c l^\sigma}=o(R^{-dB''})$. The proof of
Theorem~\ref{jet:main} is complete.

\subsubsection{Spectral carriers}

On $\mathcal I$ all spectral measures are carried by the countable
union over growth bounds of energies admitting a polynomially bounded solution.
For each fixed pair of bounds the latter set is compact, since it
is the projection of the closed integer-time constraints in the
compact product of the energy interval and the unit circle. To
verify this, write $\mathcal H=\mathbf1_{\mathcal I}(H)L^2(\R)$
at a fixed phase and $H_0=H|_{\mathcal H}$. The embedding
$\mathcal H\to H^2(\R)$ is bounded by the equation.
Let $v_t,w_t\in\mathcal H$ represent evaluation of $u(t)$ and
$hu'(t)$ on $\mathcal H$. These vectors are uniformly bounded
and norm continuous by the one-dimensional Sobolev estimates.
Testing against $u\in\mathcal H$ and using the integral form of
the equation gives
\[
 v'_t=h^{-1}w_t,\qquad
 w'_t=h^{-1}\big(V(t,x+t\omega)-H_0\big)v_t .
\]
Represent $H_0$ as multiplication by $E$ in a direct integral with
finite maximal spectral measure. For each rational $t$ the pair
$(v_t(E),w_t(E))$ is obtained from $(v_0(E),w_0(E))$ by the
transfer at $E$, since the successive approximations to the integral
equation converge uniformly on compact time and energy intervals.
We take a common set of full measure for these $t$. If both initial
vectors vanished on a set of positive measure, all $v_t$, $t\in\mathbb Q$,
would vanish there. This contradicts the density of their span,
since a continuous function vanishing at all rational points is zero.
By the uniform bounds on $v_j,w_j$ and Tonelli's theorem,
\[
 \sum_{j\in\Z}(1+|j|)^{-2}
 \big(\|v_j(E)\|^2+\|w_j(E)\|^2\big)<\infty
\]
almost everywhere. Taking a scalar component with nonzero initial
data, we obtain a solution whose Cauchy data at $j$ are bounded by
$C_E(1+|j|)$. The transfers on intervals of length at most one are
uniformly bounded. Thus a nonzero real or imaginary part, after
normalization, is the required polynomially bounded solution on $\R$.

\section{Local spectral measures and centered traces}\label{part:3}

In this section we pass from pointwise jets to the joint unit-cell spectral measure $\nu$ and its disintegration $\nu_E$ over the density of states measure $\rho$. We identify the limiting phase velocity of local Dirichlet levels with $v_x(E)$ (Proposition~\ref{pr:partner}) and establish total-variation bounds for centered cell traces, which supply the analytic input for the return estimates in Section~\ref{part:4}.

\subsection{Local spectral measures and phase velocities}\label{sec:partners}

Let $Q_k$ denote multiplication by
$\mathbf1_{[k,k+1]}$ ($k\in\Z$) and let $P_x$ be the spectral
resolution of $H_{h,x,\omega}$. In the rest of the proof $\nu$
denotes a spectral measure. We write $a_{\rm f}$ or $\nu_0$ for
the thin-fiber exponent. On $\T^d\times U$ set
\[
 \begin{gathered}
 \nu(\dd x,\dd E)=\dd x\,\mathrm{Tr}(Q_0 P_x(\dd E)Q_0),\\
 \rho(\dd E)=\int_{\T^d}\nu(\dd x,\dd E),\qquad
 \nu(\dd x,\dd E)=\nu_E(\dd x)\rho(\dd E).
 \end{gathered}
\]
The last identity is disintegration into conditional probabilities.
On every bounded spectral interval the quadratic form gives
$\|u'\|_2\le C_h\|u\|_2$ on the corresponding spectral subspace.
Point evaluation has uniformly bounded norm by the one-dimensional
Sobolev inequality. Summing squares on an orthonormal basis and
integrating over one cell gives a uniform bound on the cell trace,
also for finite Dirichlet intervals by extension by zero.
For the spectral subspace below $a$, the form bound gives
$h^2\|u'\|_2^2\le(|a|+\|V\|_\infty)\|u\|_2^2$. Hence the square
of the evaluation norm and thus the cell trace are bounded by
$C_h(1+|a|)$. The measures are measurable in phase by norm resolvent
continuity and spectral approximation. In particular
$\nu(\dd x,U)\le C_h\dd x$.

We claim that for each $x$ the cell trace dominates the spectral
type on $U$. In fact, if $A\subset U$ is Borel and the cell trace
of $P_x(A)$ is zero, then
$\|P_x(A)Q_0\|_{\rm HS}^2=0$. Hence every vector in the range of
$P_x(A)$ vanishes together with its first derivative in $(0,1)$.
In the notation of \S\ref{jet:section} we have
$P_x(A)v_t=P_x(A)w_t=0$ there. Since $P_x(A)$ commutes with $H_0$,
the projected pair satisfies the same differential equation and
therefore vanishes on $\R$. The density of the span of the $v_t$
implies $P_x(A)=0$.

By the spectral carrier property of \S\ref{jet:section},
polynomially bounded solutions exist $\nu$-almost everywhere.
Since the phase marginal is dominated by $C_h\dd x$, we may apply
Theorem~\ref{jet:main} and define
\[
 v_x=v_x(E)=\nabla F_{x,E}(0),\qquad \mathcal H_x=D^2 F_{x,E}(0)
\]
at $\nu$-almost every sample, with $v_x\ne0$.
The jets are measurable by the
ordered-root construction, taking the first applicable integer
growth bounds in a fixed enumeration.

\paragraph{Compatibility on overlapping energy intervals.}
Use the same cell trace on all of $\mathcal P_+$ and disintegrate
it once. Its restrictions to a countable cover by intervals $U$
as above give the local measures, with the same conditional
probabilities almost everywhere on overlaps. The formal jets also
agree there. Indeed, fix two windows, integer growth bounds and a
derivative order $m$. At a common sample the two tracking selections
at scale $R$ are within $2e^{-R^{a_{\rm f}}}$ of one another, taking
the smaller thin-fiber exponent. On the common charts their
differences have the same polynomial complexity bounds as in
Lemma~\ref{jet:small}. Apply that lemma successively to all pairs
through order $m$ with a sufficiently large polynomial multiplier.
Outside phase sets summable over dyadic $R$, the derivatives of
their difference are bounded by $R^{C_m}e^{-R^{a_{\rm f}}}$ at
these samples. Passing to the limit and using the phase marginal
bound proves agreement simultaneously for the countably many
choices. We may therefore use the local constructions throughout
$\mathcal P_+$.

\begin{proposition}\label{pr:partner}
For $\nu$-almost every $(x,E)$ one has
$|v_x|\le\|\nabla_x V\|_\infty$. For $\rho$-almost every $E$,
\[
                       \int_{\T^d} v_x\dd\nu_E(x)=0 .
\]
\end{proposition}

\begin{proof}
The proof is based on an approximation of the joint distribution
of the phase, energy and the first two derivatives by Dirichlet
eigenvalues. Let $\lambda_i(y)$ and $u_i(y)$ be the ordered
eigenvalues and corresponding real normalized eigenfunctions on
$[0,N]$ at phase $y$. The simplicity and real analyticity of the
eigenvalues follow from the Wronskian identity below. Denote
$m_{ik}=\|Q_k u_i\|_2^2$ and
$Z_i=(\lambda_i,\nabla\lambda_i,D^2\lambda_i)$. We first prove
\[
 \frac1N\int_{\T^d} \sum_i\sum_{k=0}^{N-1}m_{ik}(y)
        \delta_{(y+k\omega,Z_i(y))}\dd y
 \ \longrightarrow\ (x,E,v_x,\mathcal H_x)_*\nu .                       \tag{L}\label{joint:limit}
\]
The notation on the right means pushforward by
$(x,E)\mapsto(x,E,v_x,\mathcal H_x)$. We use bounded continuous tests
compactly supported in $U$ in energy. The phase marginals on
this window are bounded by $C_h\dd x$ by the cell trace estimate.

Consider first the marginal in $(x,E)$. With $x=y+k\omega$,
translation of the $k$th cell to $[0,1]$ replaces $[0,N]$ by
$[-k,N-k]$. Let both $k$ and $N-k$ tend to infinity. At a real
point below the common spectral lower bound the Dirichlet resolvent,
extended by zero, converges strongly to the whole-line resolvent.
In fact, the Dirichlet solution is the orthogonal projection in the
shifted form norm of the whole-line solution onto $H^1_0(-k,N-k)$.
The assertion follows from the density of $C^\infty_c(\R)$ in
$H^1(\R)$. Approximating a continuous compactly supported spectral
test by polynomials in the shifted inverse with zero constant term,
we obtain strong convergence for this test as well. On the normalized
cosine basis of the cell the diagonal entries of a compressed spectral
test are bounded in modulus by $C_h/(1+j^2)$ at frequency $j$.
For $j\ge1$, integration by parts against the sine primitive bounds
the norm of the projection of the $j$th basis vector onto the energy
window by $C_h/j$, by duality and the form bound. Thus the local
traces converge. Dominated convergence and the negligible proportion
of cells near the boundary give the asserted marginal convergence,
first on product tests and then by uniform approximation.

\paragraph{Approximating Dirichlet data.}
On any interval $[a,b]$ of length between one and $O(N)$ let
$w$ solve the equation with left Cauchy data $(0,1)$ and put
$D=w(b)$, $r=hw'(b)$. On fixed complex neighborhoods of any prescribed
compact real energy and phase ranges, the solution and its Cauchy
vector have norm at most $e^{C_hN}$. At a real root of $D$ the
Wronskian identity gives
\[
              h r D_E=\int_a^b w(t)^2\dd t\ge c_h>0 .
\]
The lower bound follows from compactness and uniqueness on the
first unit interval. Thus $|D_E|\ge e^{-C_hN}$ there and the bound
for $D_{EE}$ gives separation of distinct real roots by at least
$e^{-C_h'N}$. On finitely many overlapping charts approximate $D$,
$\int_a^b w^2$ and the integrals of $w^2$ over the indicated cells
by polynomials of degree $O_h(N^4)$, to error $e^{-N^4}$ including
any fixed number of derivatives on smaller charts. This is Taylor
approximation on fixed complex neighborhoods. The cell masses are
quotients of the last integrals by $\int_a^b w^2$.

On the circle of radius $e^{-2N^2}$ about a true real root, the linear
term dominates both the quadratic remainder and the polynomial error.
Rouch\'e's theorem gives a unique simple approximating root inside,
necessarily real by conjugation. Implicit differentiation bounds
the errors in the roots and masses and their derivatives up to any
fixed order by $e^{-N^2}$, since each fixed differentiation costs
at most $e^{O_h(N)}$. All simple ordered polynomial roots may be
used in the exclusions, even if some do not correspond to true
roots. Their numbers and degrees are polynomial in $N$, uniformly
in the translated intervals. A true label that enters a fixed compact
energy range stays in a fixed enlargement for all phases by min-max.
Energy charts may be chosen with this margin, since transfer entries
are entire in energy. On any regular phase arc within a chart,
the unique approximating root follows the same ordered branch by
continuity. These facts also apply to quotients for cell masses
on arcs where the polynomial denominator is nonzero.

\paragraph{Identifying the derivatives.}
Let $S\asymp\sqrt N$ be dyadic. To compare the Dirichlet
eigenvalues with the selections of \S\ref{jet:section},
we discard the cells at distance less than $2S$ from the boundary
and the pairs $(i,k)$ for which
\[
 \sum_{|j|\le S}(1+|j|)^{-2}m_{i,k+j}>P^2 m_{ik}
\]
with $P$ a fixed positive integer. For each $i$, summing $m_{ik}$
over the discarded interior cells costs at most
\[
 P^{-2}\sum_{|j|\le S}(1+|j|)^{-2}\sum_{\substack{0\le k<N\\0\le k+j<N}}m_{i,k+j}
 \le 3P^{-2},
\]
where the inner sum is over admissible cells. There are $O_h(N)$
labels on the window. Including the boundary cells by the cell
trace bound, the total loss after division by $N$ is
$O_h(S/N+P^{-2})$. By compactness and uniqueness, the $L^2$ norm
of a solution on a unit cell is comparable to the norm of its
initial Cauchy data. For a remaining pair, translation by $k$ and
normalization at zero therefore give the bound
$C_hP(1+|j|)$ for $|j|\le S$. Thus the translated solution passes
the growth tests with fixed integer bounds at all dyadic scales
up to $S$.

Let $a_{\rm f}>0$ be a common exponent in Lemma~\ref{jet:thin}.
The observed energy is within $e^{-S^{a_{\rm f}}}$ of its tracking
selection at $S$. In the variable $x=y+k\omega$ compare the
polynomial Dirichlet root to this selection by Lemma~\ref{jet:small},
first at threshold $2e^{-S^{a_{\rm f}}}$, then on first derivatives
at threshold $2N^B e^{-S^{a_{\rm f}}}$, with multiplier $N^B$.
All the descriptions and translates have total polynomial complexity
in $N$. Thus one fixed $B$ gives phase loss $o(1)$ and hence
weight loss $o(1)$. The true first and second derivatives agree with
those of the selection to within $e^{-S^{a_{\rm f}}/2}$.

At $S_0$ discard the exceptional phases for the individual
selections in \eqref{jet:threshold}. Also discard those for
successive comparisons at every dyadic scale from $S_0$ onwards.
For fixed $P$ the lost weight tends to zero as $S_0\to\infty$
by the uniform phase marginal bound. Summation gives agreement
with the derivatives of the selection at each dyadic $s\in[S_0,S]$
to $Ce^{-cs^{a_{\rm f}}}$, decreasing the exponent if necessary.
The individual bounds at $S_0$ control both derivative orders by
$C S_0^{2B}$ for some fixed $B$, giving tightness for the retained
measures. Any weak limit of these
submeasures satisfies the same inequalities at every fixed dyadic
$s\ge S_0$. Indeed the test is closed. Away from the finitely many
exceptional phase zero sets at that length, the fiber components have
continuous endpoints in fixed order and distinct closed components
have positive gaps. Under convergence to a point of the fiber, the
tracking component is eventually the continuation of the component
containing that point. The exceptional phase zero sets have zero limiting
mass by the phase marginal bound.

At a limit point we may now take a convergent subsequence of the
unit initial vectors in \eqref{jet:rough} as $s\to\infty$. On every
fixed interval the corresponding solutions converge to a solution
with the same polynomial bound. By the independence of the bounds
in Theorem~\ref{jet:main}, the limits of the derivatives are
$v_x$ and $\mathcal H_x$. Hence every limit of the retained
measures is carried by this graph. Its projection onto $(x,E)$
is dominated by $\nu$ and the missing mass on compact energy
supports is at most $C_hP^{-2}+o_{S_0\to\infty}(1)$. Letting first
$N\to\infty$ with $P,S_0$ fixed, then $S_0\to\infty$ and finally
$P\to\infty$, we obtain \eqref{joint:limit}.

It remains to deduce the two assertions from \eqref{joint:limit}. By the
Feynman--Hellmann formula,
\[
 \nabla_y\lambda_i(y)=\int_0^N \nabla_x V(t,y+t\omega)
                              |u_i(y,t)|^2\dd t .
\]
Thus $|\nabla_y\lambda_i|\le\|\nabla_x V\|_\infty$, which implies
the same bound for $v_x$ by \eqref{joint:limit}. For $\phi\in C_c^\infty(U)$ let
$\Phi(s)=-\int_s^\infty\phi(t)\dd t$. Since $\sum_k m_{ik}=1$,
testing \eqref{joint:limit} against $\phi(E)v$ on this bounded velocity range gives
\[
 \int\phi(E)v_x\dd\nu(x,E)
   =\lim_{N\to\infty}\frac1N
      \int_{\T^d}\nabla_y\sum_i\Phi(\lambda_i(y))\dd y=0 .
\]
In fact, for each $N$ the sum is finite by the min-max principle
and is periodic in $y$. Disintegrating $\nu$ with respect to $E$
and using the arbitrariness of $\phi$, we obtain
$\int v_x\dd\nu_E(x)=0$ for $\rho$-almost every $E$.
\end{proof}

\subsection{Centered traces and total variation}
\label{sec:center}

We work on compact subintervals of $U$ with an interior margin,
followed by a countable exhaustion.
For dyadic $N$ let $\lambda_i(x),u_i(x)$ denote ordered eigenvalues
and normalized modes for the centered Dirichlet interval $[-N,N]$.
We write $M_i=\|Q_0u_i\|_2^2$ for the cell masses, $v_i=\nabla\lambda_i$.
Here a subscript $i$ on a mass refers to a mode index.
For smooth $0\le c(x,s,v)\le1$ with fixed compact energy support
in $U$ put
\[
 \begin{aligned}
 \tau_N^c&=\int_{\T^d}\sum_i M_i(x)c(x,\lambda_i(x),v_i(x))
                         \delta_{\lambda_i(x)}\dd x,\\
 \tau^c(\dd E)&=\left(\int c(x,E,v_x)\dd\nu_E(x)\right)\rho(\dd E).
 \end{aligned}
\]
When $c$ does not depend on $x$ we suppress the first argument.

\begin{lemma}\label{one:local}
The restricted marginal $\rho|_U$ is absolutely continuous. For some $\gamma>0$
and $c_1,C>0$, uniformly for cutoffs satisfying
\[
    \|c\|_{C^1}\le e^{N^{\gamma/2}},\qquad
    \operatorname{supp} c\subset\{|v|\ge e^{-N^{\gamma/4}}\},
\]
one has
\begin{equation}\label{one:tv}
               \|\tau_N^c-\tau^c\|_{\rm TV}\le C e^{-c_1N^\gamma}.
\end{equation}
If instead the support condition holds with $|v_j|$ for a fixed
coordinate $j$ of $v$ in place of $|v|$, the estimate holds also
with $x_{\widehat j}$, the remaining phase coordinates, retained
as additional output. In particular the joint law of
$(E,x_{\widehat j})$ restricted to $|(v_x)_j|>0$ is absolutely
continuous with respect to product Lebesgue measure.
\end{lemma}

\begin{proof}
We first identify the weak limit for a fixed cutoff $c$. We then
compare the traces at $N$ and $2N$ in total variation. The latter
comparison has to be uniform in $c$ in the range of the lemma.

For the weak convergence we use the proof of \eqref{joint:limit} in
\S\ref{sec:partners} with the central cell in $[-N,N]$.
Both endpoints tend to infinity in absolute value. Taking
$S\asymp\sqrt N$ dyadic and $m_{ik}=\|Q_k u_i\|_2^2$, the loss
in the growth test is at most
\[
 P^{-2}\sum_{|k|\le S}(1+|k|)^{-2}\!
 \int_{\T^d}\sum_{\lambda_i\text{ in the window}}m_{ik}(x)\dd x
 \le C_h P^{-2}
\]
by the cell trace estimate. Since the phase marginal is bounded by
$C_h\dd x$, Lemma~\ref{jet:small} applies to the comparison at $S$
and \eqref{jet:threshold} to the successive comparisons down to
$S_0$. Letting $N$, $S_0$ and $P$ tend to infinity in this order
as in \eqref{joint:limit}, we obtain $\tau_N^c\rightharpoonup\tau^c$, also with
$x_{\widehat j}$ retained.

\paragraph{Comparison of smoothed central cell traces.}
Choose $0<\gamma<1$ such that $\gamma C_0<1$, where $C_0$ is a
sufficiently large fixed exponent in Corollary~\ref{ret:sharp}.
We set
\[
 \eta=e^{-N^\gamma},\qquad
 k_\eta(s)=\frac{2\eta^3}{\pi(s^2+\eta^2)^2},\qquad
 D_{M,x}(s)=\sum_i M_i(x) k_\eta(s-\lambda_i(x)),\qquad M=N,2N ,
\]
using the eigenpairs on $[-M,M]$ in the last sum. The kernel has
integral one and first absolute moment $O(\eta)$. Let $J\Subset U$
be a closed interval containing the fixed energy support of the
cutoffs in its interior. We prove
\begin{equation}\label{partner:trace}
 \sup_x\int_J |D_{N,x}-D_{2N,x}|\dd s\le C\eta,\qquad
 \sup_x\int_J D_{M,x}\dd s\le C .
\end{equation}
For either restriction $H$ at phase $x$, the density is
\[
 \frac{2}{\pi\eta}
   \big\|\eta\operatorname{Im}(H-s-i\eta)^{-1}Q_0
                   \big\|_{\mathrm{HS}}^2 ,
\]
where $\operatorname{Im}$ is the operator imaginary part and
$\mathrm{HS}$ denotes the Hilbert--Schmidt norm. Extend the resolvent
by zero outside its interval. The second estimate follows also for
the analogous whole-line quantity by the spectral theorem. The
integral of the scalar kernel over $J$ is at most one and at most
$C\eta^3(1+|\lambda|)^{-4}$ at high energies $\lambda$. Use the
linear bound on the cell trace up to $\lambda$.

We turn to the first inequality in \eqref{partner:trace}. Let
$l=\lceil B'|\log\eta|\rceil$ for a large constant $B'$ to be
fixed below. Since $\gamma C_0<1$, we have
$l^{C_0}=O_{B'}(N^{\gamma C_0})=o(N)$. Thus for any $x$ and
$s\in J$, Corollary~\ref{ret:sharp} applied to
$\lceil l^{C_0}\rceil$ consecutive sites on either side of $[0,1]$
provides a block $[q-l,q+l]$ on each side inside $[-N,N]$ with
unit margins and log transfer norm at least $2lL(s)-Cl^{1-\sigma}$.
All real subtransfers of length $m'\le 2l$ in these blocks have norm
at most $\exp(m'L(s)+e_l)$ for some $e_l=o(l)$, uniformly by
\eqref{jet:upper} and bounded transfers over unit lengths. This holds
also for noninteger endpoints by removing intervals of length at
most one at each end.

At $s\pm i\eta$ the norm of the difference from the real subtransfer
is at most
\[
 e^{m'L(s)+e_l}\left(\exp(C_h\eta m'e^{e_l})-1\right).
\]
Indeed the term of order $j$ in iterated variation of constants
uses $j+1$ real subtransfers and a simplex of volume $(m')^j/j!$.
Since $\eta=e^{-l/B'+O(1)}$ for fixed $B'$, the error on a full
block is $o(\exp(2lL(s)-Cl^{1-\sigma}))$. Both upper and lower
bounds persist with $o(l)$ errors in the exponent. Applying
\eqref{jet:split} to a homogeneous solution gives
\[
           \|Y(q)\|\le e^{-c'l}\max_\pm\|Y(q\pm l)\|
\]
for a constant $c'>0$ independent of $B'$, by the positive
Lyapunov lower bound. The determinant argument for
\eqref{jet:split} works also on complex vectors, using a unitary
basis and taking absolute values of determinants.

For $z\in[0,1]$ the whole-line resolvent applied to the point
source $\delta_z$ has $H^1$ norm at most $C_h/\eta$. Indeed point
evaluation on $H^1$ is bounded and the shifted form norm of
$H+b'$ is equivalent to the $H^1$ norm for fixed large $b'$.
Use the spectral bound $C_h/\eta$ for
$(H+b')(H-s\mp i\eta)^{-1}$. This argument applies to each
Dirichlet problem as well. The data at the ends of the two blocks
are $O_h(1/\eta)$ by the homogeneous equation there and local
observability. The preceding center estimate and bounded unit
propagation allow a smooth cutoff of the whole-line solution
in unit strips at those centers, retaining the central cell.
On the whole line and either Dirichlet interval the cutoff has
residual relative to $\delta_z$ of norm $O_h(e^{-c'l}/\eta)$
in $L^2$, with the residual computed in distributions. Indeed the
commutator with the smooth cutoff $\xi$ on the solution $w$ gives
$-h^2(2\xi'w'+\xi''w)$. After subtraction of the exact solution
the point sources cancel, so the difference belongs to the form
domain and has image in $L^2$, hence belongs to the operator domain.
The resolvent bound gives an $L^2$ difference
$O_h(e^{-c'l}/\eta^2)$ between each exact solution and the
same cutoff.

For $M=N,2N$ let $R_M^\pm$ denote the extended resolvents at
$s\pm i\eta$. Integrating the squared kernel estimates in $z$ over
$[0,1]$, we obtain
\[
 \|R_M^\pm Q_0\|_{\rm HS}\le C_h/\eta,\qquad
 \|(R_N^\pm-R_{2N}^\pm)Q_0\|_{\rm HS}\le C_h e^{-c'l}/\eta^2 .
\]
Since $\operatorname{Im}R_M^+=(R_M^+-R_M^-)/(2i)$, taking the
difference of the squared norms in the formula for $D_{M,x}$
yields
\[
 |D_{N,x}(s)-D_{2N,x}(s)|
 \le C_h\eta\cdot\eta^{-1}\cdot e^{-c'l}\eta^{-2}
 \le C_h\eta^{c'B'-2}.
\]
Choosing $c'B'>3$ proves \eqref{partner:trace}.

\paragraph{Removing energy smoothing.}
We first record the bound
\begin{equation}\label{center:variation}
 \int_{\T^d}\sum_i\big(|\nabla M_i|+\|D v_i\|\big)\dd x\le C N^C ,
\end{equation}
where the sum need only use labels meeting the fixed enlargement
of the energy window. To prove this, approximate $M_i$ and each
component of $v_i$ with first derivatives by the algebraic
expressions of \S\ref{sec:partners}, uniformly to error
$e^{-N^2}$. All these scalar values are uniformly bounded.
On almost every coordinate line the approximants have polynomially
many monotonicity intervals, by subdivision at the zeros of the
cleared derivatives and the ordered-root decompositions.
On each interval the variation where their absolute values are
at most $C$ is at most $2C$. Summing over the charts and labels
and integrating in the other coordinates gives \eqref{center:variation}.

We write $a=e^{-N^{\gamma/4}}$. Integration by parts on the phase torus
gives, for smooth compactly supported $\phi$,
\[
 \int\phi'(s)\dd\tau_N^c(s)=
    -\int_{\T^d}\sum_i \phi(\lambda_i)
         \operatorname{div}\!\left(
     M_i c(x,\lambda_i,v_i)\frac{v_i}{|v_i|^2}\right)\dd x .
\]
The coefficient extends by zero near $v_i=0$.
Consequently
\[
 \|\partial_E\tau_N^c\|_{\rm TV}\le
    C N^C a^{-2}(1+\|c\|_{C^1})\le C N^C e^{2N^{\gamma/2}}
\]
by \eqref{center:variation}, $0\le M_i\le1$ and the uniform first
derivative bound on the levels. Here total variation denotes the norm
of a finite signed measure. If $|(v_i)_j|\ge a$ is the cutoff condition,
replace the vector quotient by $e_j/(v_i)_j$. This proves the identical
bound even for $\phi(s,x_{\widehat j})$, since differentiation in
$x_j$ does not act on the additional output. Only energy is smoothed.
The derivative bound and the first moment of the kernel imply
\[
     \|\tau_N^c-k_\eta*\tau_N^c\|_{\rm TV}
              \le C\eta N^C e^{2N^{\gamma/2}} .
\]
In fact, translation by $t$ in energy changes a measure with finite
distributional derivative by at most $|t|$ times the total
variation of that derivative. This follows by integrating the
derivative of a translated smooth test function and using duality.
Integration against $k_\eta(t)\dd t$ gives the stated estimate.
For $2N$ we use the same cutoff, lower bound $a$ and smoothing
parameter $\eta$.

In \eqref{partner:trace} discard terms with
$|s-\lambda_i|>\sqrt\eta$. The integrated loss on $J$ is at most
$C(\eta^{3/2}+\eta^3)$ uniformly in phase. This follows from the
scalar tail integral on a fixed enlargement of $J$ and the high
energy cell trace bound outside. The weighted tails outside $J$
cost $O(\eta^3)$ by the energy margin.
Use all pairs of algebraic approximants from the union of the
two volumes. By Lemma~\ref{jet:small}, outside a single phase set
of measure $O(N^C\eta^{1/12})$, each pair with difference at most
$3\sqrt\eta$ has gradient difference at most $C\eta^{5/12}$.
Here the multiplier is $\eta^{-1/12}$. By the $e^{-N^2}$ accuracy
through first order, any two terms retained at the same $s$
therefore have velocities within $\eta^{1/3}$ of one another,
simultaneously for all $s$. For each $(x,s)$ let $c_0$ be the cutoff evaluated at the first
retained label in the union of the two lists, with $c_0=0$ if the
union is empty. On the good set each retained term satisfies
\[
 |c(x,\lambda_i,v_i)-c_0|
 \le e^{N^{\gamma/2}}\big(2\sqrt\eta+\eta^{1/3}\big).
\]
By the second estimate in \eqref{partner:trace}, the cost of this
replacement after integration is at most
$C(e^{N^{\gamma/2}}\eta^{1/3}+N^C\eta^{1/12})$, including the
exceptional phases. For the common factor $c_0$ we use the first
estimate in \eqref{partner:trace} and the tail bounds. Since the
absolute errors are integrated in $(x,s)$, we can retain
$x_{\widehat j}$ in the output. Combining these estimates, we have
\[
 \|\tau_N^c-\tau_{2N}^c\|_{\rm TV}
 \le C\left(\eta N^C e^{2N^{\gamma/2}}+\eta+
       e^{N^{\gamma/2}}\eta^{1/3}+N^C\eta^{1/12}\right).
\]
Fix $N$ and an admissible $c$. Since $c$ remains admissible at
each $2^kN$, we can sum the preceding inequality with this same
$c$. The right hand side at $2^kN$ is at most
$C\exp(-c_1'(2^kN)^\gamma)$ for some $c_1'>0$. Summing in $k$
and using the weak convergence already proved, we obtain
\eqref{one:tv} with $0<c_1<c_1'$.

Finally, for a fixed smooth cutoff supported away from $v=0$,
we can locally replace a phase coordinate by $\lambda_i(x)$
since at least one partial derivative is nonzero. Thus $\tau_N^c$
is absolutely continuous. When the cutoff is supported away from
$v_j=0$, the change of variables $x\mapsto(\lambda_i(x),x_{\widehat j})$
has Jacobian of absolute value $|(v_i)_j|$ and proves the joint
assertion for the finite measures. By \eqref{one:tv} both properties
pass to the limits. Taking an increasing sequence of cutoffs
exhausting the respective sets and recalling \eqref{jet:velocity},
we obtain the lemma.
\end{proof}

We write $\rho(\dd E)=w(E)\dd E$. The density of $\tau^c$ is thus
$w(E)\int c(x,E,v_x)\dd\nu_E(x)$, interpreted as zero where $w=0$.

\section{Phase velocities and returns}\label{part:4}

In this section we relate small values of the conditional velocity seminorm $A_E(p)$ to uniform transfer growth along the entire phase segment $x+[0,1]p$ (Proposition~\ref{shadow:line}) and combine this with a lifted Sturm winding count to establish a lower bound on phase velocities along arithmetic returns (Theorem~\ref{loop:main}). We also record the basic flat-direction dichotomy for pairs of samples at the same energy.

\subsection{Growth on a whole phase segment}\label{sec:shadow}

For $\rho$-almost every $E$ put $w(E)=\dd\rho/\dd E$ and set
\[
 A_E(p)=\int_{\T^d}|p\cdot v_x(E)|\dd\nu_E(x),\qquad p\in\R^d.
\]
We use the Euclidean norm for phase vectors. Since the velocities are
uniformly bounded, $A_E$ is a seminorm with a uniform Lipschitz bound.

\begin{proposition}\label{shadow:line}
Fix a compact interval $J\Subset U$, $D\ge1$ and
$0<c_*<\inf_J L$. There are $a>0$ and $C>0$ such that for
$\rho$-almost every $E\in J$, for all sufficiently large integers $m$,
simultaneously for all $|p|\le D$,
\begin{equation}\label{shadow:bound}
 \mes\{x\in\T^d:\ \exists\,t\in[0,1],\
           \|M_m(x+tp,E)\|< e^{c_*m}\}
 \ \le\ C m^C\big(w(E) A_E(p)+ e^{-m^a}\big).
\end{equation}
\end{proposition}
The exceptional set is in energy. Once an energy has been retained,
one can choose the segment direction from its conditional velocity law.

\begin{proof}
We first reduce \eqref{shadow:bound} to an estimate for the
Dirichlet eigenvalues on a shorter interval. We then use
Lemma~\ref{one:local} to estimate the contribution of their
directional derivatives uniformly in $p$.

\paragraph{Scale hierarchy guide.}
Let $K$ be dyadic with $m^\delta\le K<2m^\delta$,
$0<\delta<\min\{1,1/C_0\}$ and let $l=\lfloor K^\zeta\rfloor$
with $0<\zeta<\min\{1,1/C_0\}$. Thus $1\ll l\ll K\ll m$
with successive ratios tending to zero as $m\to\infty$. In fact,
$l^{C_0}=o(K)$ and $K^{C_0}=o(m)$. We use radius $K$ to
find a peak in the interval of length $m$ and radius $l$ to cut
off the corresponding solution on both sides of the peak.

We say that there is a $K$-peak at $j$ if some real solution
satisfies $\|Y(j)\|=1$ and $\|Y(j+k)\|\le2$ for every integer
$|k|\le K$. Suppose that at phase $z$ there is no $K$-peak for
$K\le j\le m-K$. By Corollary~\ref{ret:sharp}, at most $CmK^{-2}$
sites are bad at radius $K$. Starting from $j_0=\lfloor m/2\rfloor$ with any
real unit vector $Y(j_0)$, keep increasing the norm. At a good site
take a step of length $K$ with gain $\exp(K(L(E)-o(1)))$, using
\eqref{goodstep}. At a bad site the absence of a peak gives a step
of length at most $K$ with gain greater than two. Stop outside
$[K,m-K]$. The strict increase prohibits all repetitions, so the path
ends and its bad steps have total length at most $C m/K$. Thus its
good steps have total length at least $m/2-O(K+m/K)$. The remaining
propagation to the nearer endpoint loses at most $e^{CK}$.

Denote by $A$ and $B$ the transfer matrices from $j_0$ to $0$ and
$m$, respectively. Since the initial unit vector was arbitrary, we
obtain the quadratic form inequality
\[
 A^{\mathsf T}A+B^{\mathsf T}B
   \ \ge\ e^{m(L(E)-o(1))}\operatorname{Id}_2.
\]
Conjugating the form by $A^{-1}$ and using
$BA^{-1}=M_m(z,E)$ and $\det A=\det B=1$, we obtain
\[
  e^{2m(L(E)-o(1))}
  \le \det(A^{\mathsf T}A+B^{\mathsf T}B)
  =2+\operatorname{tr}\!\left((BA^{-1})^{\mathsf T}(BA^{-1})\right)
  \le 2+2\|M_m(z,E)\|^2 .
\]
All errors are uniform on $J$. A transfer with norm $<e^{c_*m}$
therefore gives a $K$-peak at some $j$ in the stated range.

\paragraph{Recording an interior mode.}
Translate the peak to zero. Let $\lambda_i,u_i$ be the Dirichlet
eigenpairs on $[-K,K]$ with $\|u_i\|_2=1$ and set
$M_i=\|Q_0u_i\|_2^2$ and $v_i=\nabla\lambda_i$ in this proof.
Here $M_i$ with a mode index denotes a mass, whereas $M_m(z,E)$
denotes the transfer. For some fixed $\alpha>0$ and $B_0>0$ a peak
implies
\begin{equation}\label{shadow:root}
        |\lambda_i-E|\le \epsilon,\qquad M_i\ge r,\qquad
        \epsilon=e^{-K^\alpha},\quad r=K^{-B_0}
\end{equation}
for at least one $i$. In fact, by Corollary~\ref{ret:sharp} we
can choose good sites at radius $l$ at distances between $K/2$
and $3K/4$ on both sides of zero. The peak bounds and \eqref{goodstep}
give data of norm at most $C e^{-cl}$ at both sites. Cutting off on
the two unit strips there gives a Dirichlet vector with residual
$O(e^{-cl})$, norm at most $C\sqrt K$ and norm on $[0,1]$ at least
$c>0$ by unit observability. Denote the normalized cutoff by $u$
and let $P_\epsilon$ be the spectral projection onto
$[E-\epsilon,E+\epsilon]$. Taking $0<\alpha<\zeta$, we obtain
$\|(1-P_\epsilon)u\|\le Ce^{-cl}/\epsilon=o(K^{-1/2})$. Hence
\[
 c'K^{-1/2}\le\|Q_0 P_\epsilon u\|
 \le\left(\sum_{|\lambda_i-E|\le\epsilon} M_i\right)^{1/2}
\]
by the Cauchy--Schwarz inequality. Since at most $CK$ labels occur
in the sum, \eqref{shadow:root} follows for any fixed $B_0>2$.

\paragraph{Sweeping the test along the segment.}
Fix smooth functions $\chi,\psi$ taking values in $[0,1]$, with
$\chi=1$ on $[-1,1]$ and zero outside $[-2,2]$ together with $\psi=1$
on $[1,\infty)$ and zero on $(-\infty,1/2]$. Define
\[
       \Phi_i(x,E)=\chi((\lambda_i(x)-E)/\epsilon)\psi(M_i(x)/r).
\]
All mode sums may be restricted to a fixed set of $O(K)$ labels
whose energy ranges meet a compact enlargement of $J$ in $U$.
Their energies at other phases stay in a fixed bounded interval by
min-max. If \eqref{shadow:root} holds at $x+tp$ for some $t$, then
$\sum_i\sup_{0\le t\le1}\Phi_i(x+tp,E)\ge1$. Integrating the
fundamental theorem of calculus along the segment bounds the
measure of these initial phases by
\begin{equation}\label{shadow:sweep}
 \int_{\T^d}\sum_i(\Phi_i+|p\cdot\nabla_x\Phi_i|)\dd x
       \le B_K(E)+C r^{-1} H_K(p,E).
\end{equation}
Here, with a fixed even smooth probability kernel $q$ of compact
support strictly positive on $[-2,2]$ and
$q_\epsilon(s)=\epsilon^{-1}q(s/\epsilon)$, we take
\[
\begin{aligned}
 B_K(E)&=C_D\int_{\T^d}\sum_i
     {\bf1}_{|\lambda_i-E|\le 2\epsilon}
      (1+r^{-1}|\nabla M_i|)\dd x,\\
 H_K(p,E)&=\int_{\T^d}\sum_i M_i\, |p\cdot v_i|\,
                    q_\epsilon(E-\lambda_i)\dd x .
\end{aligned}
\]
Indeed, differentiating $\chi$ in the direction $p$ contributes
at most $C|p\cdot v_i|q_\epsilon(E-\lambda_i)$ and on the support
of $\psi(M_i/r)$ we have $1\le2M_i/r$. The term obtained by
differentiating $\psi$ is bounded by $C_Dr^{-1}|\nabla M_i|$
on $|\lambda_i-E|\le2\epsilon$. Integrating first in $E$ and
using \eqref{center:variation} at scale $K$, we obtain
$\int_J B_K(E)\dd E\le C K^C\epsilon$.

\paragraph{Uniform control by the conditional law.}
We claim that for some $b>0$ and Lebesgue-almost every $E\in J$,
for all large dyadic $K$ and every $|p|\le D$,
\begin{equation}\label{shadow:velocity}
            H_K(p,E)\le w(E)A_E(p)+e^{-K^b}.
\end{equation}
Take $0<b_1<b_2<\min(\alpha,\gamma/4)$, where $\gamma$ is
the exponent in \eqref{one:tv}. We write $a_1=e^{-K^{b_1}}$,
$a_2=e^{-K^{b_2}}$.
Take an $a_1$-net of the closed ball of radius $D$ with
$\le C_D a_1^{-d}$ points. For each point $p'$ use a smooth cutoff
of the form
\[
 c_{p'}(s,v)=C_D^{-1}\chi_0(s)\chi_1(v)\psi(|v|/(2a_2))
                  \big(\sqrt{|p'\cdot v|^2+a_2^2}-a_2\big)
\]
where $\chi_0$ is supported compactly in $U$ and equals one on a
neighborhood of $J$ and $\chi_1$ is compactly supported and equals
one on the fixed ball of all possible velocities. Both cutoffs
take values in $[0,1]$ and the constant is chosen large enough
to make $c_{p'}\le1$. In the indicated energy and velocity ranges
$C_D c_{p'}$ differs from $|p'\cdot v|$ by at most $C'_D a_2$,
always from below. Its $C^1$ norm is at most $C'_D a_2^{-1}$ and
it vanishes for $|v|\le a_2$.

The same integration by parts with
$v_i/|v_i|^2$ as in \eqref{one:tv} gives
$\|\partial_E\tau_K^{c_{p'}}\|_{\rm TV}\le C K^C a_2^{-C}$,
since at most fixed powers of the reciprocal cutoff and the
polynomial integral bounds for $\nabla M_i,\nabla v_i$ occur.
Thus
\[
 \|q_\epsilon*\tau_K^{c_{p'}}-\tau^{c_{p'}}\|_{\rm TV}
      \le C K^C\epsilon a_2^{-C}+C e^{-cK^\gamma}.
\]
Here $b_2<\gamma/4$ ensures both cutoff conditions of
Lemma~\ref{one:local}. For $b_2<b_3<\min\{\alpha,\gamma\}$ the
last bound is at most $e^{-K^{b_3}}$ for all large $K$. Since
both measures are absolutely continuous, Chebyshev's inequality
bounds the length of the set where some density difference on the
net exceeds $e^{-K^{b_3}/2}$ by
\[
 C_D a_1^{-d}e^{-K^{b_3}/2}
 =C_D\exp(dK^{b_1}-K^{b_3}/2).
\]
This is summable in dyadic $K$. Moreover, the density of
$C_D\tau^{c_{p'}}$ is at most $w(E)A_E(p')$ on $J$.

The uncut expression
$D_K(E)=\int\sum_i M_i q_\epsilon(E-\lambda_i)\dd x$
has integral $O(K)$ over $J$. Hence $D_K(E)\le a_1^{-1/2}$
eventually for almost every $E$ by Borel--Cantelli. Fix such
an $E$ for which all the preceding estimates hold and $w(E)<\infty$.
For any $|p|\le D$ choose $p'$ on the net with $|p-p'|\le a_1$.
By the uniform bound on the velocities,
\begin{align*}
 H_K(p,E)&\le w(E) A_E(p')+
 C_D\big(e^{-K^{b_3}/2}+(a_1+a_2)D_K(E)\big)\\
 &\le w(E) A_E(p)+C_D\big(w(E)a_1+e^{-K^{b_3}/2}
                                      +2a_1^{1/2}\big).
\end{align*}
This proves \eqref{shadow:velocity} for any $0<b<b_1$. Only
countably many density representatives were used.

By the integral bound on $B_K$, we also have
$B_K(E)\le e^{-K^\alpha/2}$ eventually for almost every $E$.
All the exceptional sets are $\rho$-null by Lemma~\ref{one:local}.
A peak at $j$ corresponds to the test at $x+j\omega+tp$. Applying
\eqref{shadow:sweep} for $0\le j\le m$ and using translation
invariance, we obtain the upper bound
\[
 (m+1)\left[e^{-K^\alpha/2}
   +C K^{B_0}\big(w(E)A_E(p)+e^{-K^b}\big)\right].
\]
Since $K\asymp m^\delta$, this implies \eqref{shadow:bound} with
$0<a<\delta b$.
\end{proof}

\subsection{A lower bound on velocities in the directions of returns}
\label{loop:section}

We write $T x=x+\omega$. Use the seminorm $A_E$ defined in \S\ref{sec:shadow}.
Its kernel may be nontrivial. We give a quantitative lower bound on
a family of vectors that can approach the kernel as the orbit length
increases. The main input is the estimate of Proposition~\ref{shadow:line} on whole segments. In this subsection $|\cdot|$ on
real vectors denotes the Euclidean norm.
\begin{theorem}\label{loop:main}
Fix $0\le b<1$ and $D\ge1$. For $\rho$-almost every $E\in U$, for
all sufficiently large $|n|$ and all $m\in\Z^d$ we have
\begin{equation}\label{loop:bound}
 p=n\omega-m,\qquad |p|\le D|n|^b
 \quad\Longrightarrow\quad A_E(p)\ge |n|^{-C_0}.
\end{equation}
One may take $C_0=3+(d+6)(A+d+2)$, where $A$ is the
Diophantine exponent. The threshold may depend on the energy and on
the fixed parameters. The case $b=0$ includes every bounded choice of
lifts, without a nearest-integer requirement.
\end{theorem}

\begin{proof}
Since $A_E(-p)=A_E(p)$, it suffices to consider $n>0$. We work
on a compact interval $J\Subset U$ and take a countable exhaustion
at the end. Denote by $\mathcal N$ the integrated density of states,
\[
 \mathcal N(E)=\int_{\T^d}\operatorname{Tr}
 (Q_0\mathbf1_{(-\infty,E]}(H_x)Q_0)\dd x.
\]
Here $H_x$ is the whole-line operator at the fixed parameters.
The function $\mathcal N$ is absolutely continuous on $J$ with
$\mathcal N'(E)=w(E)$ almost everywhere, where
$\rho(\dd E)=w(E)\dd E$. In particular
$0<\mathcal N'(E)<\infty$ for $\rho$-almost every $E\in J$.

We shall show that if $A_E(n\omega-m)$ is too small, then the
mean angular displacement over $n$ steps differs from the
displacement along the segment of direction $n\omega-m$ by almost
an integer. We will exclude these energies simultaneously for
all the admissible pairs $(n,m)$ by using $\mathcal N'(E)>0$.

\paragraph{An angular form at a finite scale.}
Represent a real Cauchy line by
$(\sin(\pi s),\cos(\pi s))^{\mathsf T}$ with $s\in\R/\Z$.
The angle displacement over one unit of time defines
\[
 \Delta(x,E,s)=F_{x,E}(s)-s ,
\]
where $F_{x,E}$ is the real lift obtained by following the solution
angle continuously from time $0$ to time $1$. In this subsection $F_{x,E}$
always denotes this lift. Indeed the lifted angle satisfies
\[
 \dot s=\frac{1}{\pi h}\big(\cos^2(\pi s)
       +(E-V(t,x+t\omega))\sin^2(\pi s)\big).
\]
Thus $F_{x,E}$ is increasing, $F_{x,E}(s+1)=F_{x,E}(s)+1$ and
$\Delta$ and its first derivatives are uniformly bounded on our
window.

Choose $0<c_1<c_2<c_3<\inf_J L$. For large integers $R$ take a
periodic $C^2$ piecewise polynomial approximation $B_R$ to $M_R$ on
$\T^d\times J$, of degree $O(R^2)$ on a fixed finite partition and
with error $\le e^{-R^2}$ through order two. For instance, take
tensor products of translates of a cardinal cubic B-spline on a
sufficiently small fixed grid. A cardinal cubic B-spline is the
fourfold convolution of the indicator of $[0,1]$ with itself.
It is $C^2$ and its integer translates sum to one. Scale and periodize
in the phase variables and keep every translate meeting $J$ in the
energy variable. Multiply the Taylor approximations in the individual
support boxes by these weights and sum. The uniform complex
neighborhood and $e^{CR}$ bound for transfers give the stated
error by taking a sufficiently large degree constant.

We set $q=\operatorname{tr}(B_R^{\mathsf T}B_R)$ and
$\chi_R=\chi(qe^{-2c_2 R})$, where $\chi$ is $C^2$, piecewise
polynomial, takes values in $[0,1]$, is zero on $(-\infty,1]$
and is one on $[2,\infty)$. Choose it by integrating a positive
multiple of $(u-1)^2(2-u)^2$ on $[1,2]$. On $q>e^{2c_1R}$ the right
singular line $s_R$ of the smaller singular value is unique, since
$\det B_R=1+o(1)$ uniformly. Its circular coordinates
$\cos(2\pi s_R),\sin(2\pi s_R)$ are $C^2$ semialgebraic functions
on each box, obtained from the orthogonal projection on that
eigenline by the quadratic formula. Use the following form and scalar,
extended by zero where the line is undefined:
\[
 \alpha_R=\chi_R\dd s_R,\qquad
 \delta_R=\chi_R\Delta(x,E,s_R).
\]
The local angle differentials agree on overlaps. Hence both expressions
are globally $C^1$ and
$\mathrm d\alpha_R=\mathrm d\chi_R\wedge\mathrm d s_R$ on the
defining region, zero elsewhere.

We record the uniform variation bounds used below. On every unit
coordinate segment or phase segment of length $\le1$, the integrals
of the absolute pullback of $\alpha_R$ and of the variation of
$\delta_R$ are at most $CR^C$. On every parametrized rectangle
in two coordinates of bounded lengths the absolute integral of the
pullback of $\mathrm d\alpha_R$ is at most $CR^C$. We include
rectangles given by
$(u,t)\mapsto(x+u e_j+tp,E)$ with $0\le u,t\le1$ and $|p|\le1$.
Indeed there are boundedly many polynomial boxes in these lifts.
The circular coordinates and $\chi_R$ have bounded range and
polynomially many monotonicity intervals on every such segment by
fixed-dimensional semialgebraic decomposition. The total variation
of the angle is bounded by the sum of the variations of its two
circular coordinates, by the arc length formula. This proves the
one-dimensional assertion, using the bounded derivatives of
$\Delta$. For the area assertion apply the change-of-variables
formula with multiplicity to the map
$(\chi_R,s_R)$ into $[0,1]\times(\R/\Z)$ on the defining region
of a rectangle. Its absolute Jacobian is exactly the absolute
coefficient of the pulled-back two-form. Fibers at points with
nonzero Jacobian have at most $CR^C$ such preimages, since they
are isolated in the fibers of the semialgebraic map with the two
circular coordinates. The bound follows also by decomposing the
nonzero-Jacobian part into one-to-one charts and summing the ordinary
change-of-variables formula. Zero-Jacobian points have zero integrand.
These bounds use only the degrees, uniformly in the coefficients
and the direction of a segment.

Let $\alpha_{R,j}$ and $\alpha_{R,E}$ be the phase and energy
coefficients of $\alpha_R$, respectively. Define
\[
 B_R^*(E)=\left(\int_{\T^d}\alpha_{R,j}(x,E)\dd x\right)_{j=1}^d,
 \qquad
 H_p(x,E)=\int_0^1\alpha_R(x+tp,E)[(p,0)]\dd t .
\]
In particular $\int H_p(x,E)\dd x=B_R^*(E)\cdot p$. We have
\begin{align}
 \sup_J|B_R^*|+\int_J |(B_R^*)'|\dd E&\le CR^C ,
   \label{loop:bv}\\
 \|H_p(\cdot,E)\|_\infty+\|\nabla_x H_p(\cdot,E)\|_{L^1}
   &\le CR^C(1+|p|),\qquad
 \|\nabla_x\delta_R(\cdot,E)\|_{L^1}\le CR^C.
   \label{loop:hbound}
\end{align}
For \eqref{loop:bv}, integrate
$\partial_E\alpha_{R,j}-\partial_j\alpha_{R,E}$ in phase. The
second term integrates to zero by periodicity and the first
difference is controlled in $L^1$ by the rectangle bound in the
$(x_j,E)$ variables. For \eqref{loop:hbound}, when $|p|\le1$, use
\[
 \partial_j H_p=\alpha_{R,j}(x+p,E)-\alpha_{R,j}(x,E)
   +\int_0^1\mathrm d\alpha_R(x+tp,E)[(e_j,0),(p,0)]\dd t.
\]
The last term is controlled in $L^1$ by the rectangles in $(u,t)$
and the endpoints by the one-dimensional bound. For longer paths
subdivide into at most $1+|p|$ paths of length at most one.

\paragraph{Mean displacement and the integrated density of states.}
We write $G_R(E)=\{x:\|M_R(x,E)\|\ge e^{c_3R}\}$. At these points
$\chi_R=1$. At $Tx$ it also equals one by
\[
 M_R(Tx,E)=M_1(T^R x,E)M_R(x,E)M_1(x,E)^{-1}.
\]
Uniformly on $G_R(E)$,
\begin{equation}\label{loop:lines}
 \|s_R(Tx,E)-F_{x,E}(s_R(x,E))\|_{\T}
 +\|s_{R+1}(x,E)-s_R(x,E)\|_{\T}\le Ce^{-cR}.
\end{equation}
Indeed a unit vector on the smaller line for $B_R$ has image of
norm $O(e^{-c_3R})$ under $M_R$ by the determinant bound and the
approximation. Its normalized image under $M_1(x,E)$ has the same
estimate for $M_R(Tx,E)$ and the original vector has it for
$M_{R+1}(x,E)$. Each corresponding larger singular value of the
approximant is at least $c e^{c_3 R}$. Projection onto the larger
right singular line proves \eqref{loop:lines}.

By \eqref{fm:line}, $\mes(G_R(E)^c)\le Ce^{-cR^a}$ uniformly
in $E\in J$ for some $a>0$. Extend $s_R$ measurably by zero
where it is undefined. The second estimate in \eqref{loop:lines}
implies
\[
 \sum_{k\ge R}\int_{\T^d}\|s_{k+1}-s_k\|_{\T}\dd x
 \le C e^{-c' R^a}.
\]
Thus for each $E$ the sequence converges almost everywhere and
in mean in the circle metric to $s_\infty$. Passing to the limit
in the first estimate in \eqref{loop:lines}, we have
$s_\infty(Tx,E)=F_{x,E}(s_\infty(x,E))$ modulo one almost everywhere.
We claim that
\begin{equation}\label{loop:mean}
 \left|\int_{\T^d}\delta_R(x,E)\dd x-\mathcal N(E)\right|
 \le Ce^{-cR^a}.
\end{equation}
In detail, the average of $\Delta(x,E,s_\infty(x,E))$ is the mean
displacement over any positive integer length $l$ divided by $l$,
by translation invariance. Switching to initial angle zero changes
the displacement by at most one, by monotonicity and degree one of
the lift. For this initial angle the number of zeros in $(0,l]$
differs from the displacement by at most one, since every crossing
of an integer is upward by the angle equation. Sturm oscillation
identifies this number with the Dirichlet eigenvalue count up to
and including $E$. The phase-averaged count divided by $l$ tends to
$\mathcal N(E)$ by the translated cell trace limit, using continuous
approximation at the non-atom $E$ and the common spectral lower
bound. This identifies the limiting mean. The boundedness and
Lipschitz bound of $\Delta$ then give \eqref{loop:mean}.

\paragraph{An almost integral displacement.}
Let $p=n\omega-m$. To compare the two displacements we introduce
the real periodic function
\[
 K(x)=\sum_{j=0}^{n-1}\delta_R(T^j x,E)-H_p(x,E).
\]
Take $E$ in the full-measure set of Proposition~\ref{shadow:line} for unit
segments and threshold $c_3$. For all sufficiently large $R$, the
phase measure of paths $x+tp$, $0\le t\le1$, failing to stay in
$G_R(E)$ is bounded by
\[
 \mathcal B=C R^C\big(w(E)A_E(p)+(1+|p|)e^{-cR^a}\big).
\]
In fact, divide the path into $k=\max\{1,\lceil|p|\rceil\}$
equal parts and use Proposition~\ref{shadow:line} with $D=1$,
noting that $kA_E(p/k)=A_E(p)$. Suppose that the path and the
orbit points $x,Tx,\ldots,T^{n-1}x$ lie in $G_R(E)$. Then $H_p$
is the change of a continuous lift of $s_R$ on the path. On
summing the first estimate in \eqref{loop:lines} modulo one, the
intermediate angles cancel. Since $x+p=T^n x$ on $\T^d$, we obtain
\[
 \dist(K(x),\Z)\le C n e^{-cR}.
\]
The exceptional phase measure is bounded by
$\mathcal B+C n e^{-cR^a}$. On every good path the two lifted
angles at $x+tp$ and $T(x+tp)$ satisfy \eqref{loop:lines} with
a single integer adjustment throughout, by continuity. The second
path also has $\chi_R=1$ throughout by the bounded unit conjugation.
Consequently
\[
 H_p(Tx,E)-H_p(x,E)=
       \delta_R(x+p,E)-\delta_R(x,E)+O(e^{-cR}).
\]
The first term in $K$ has exactly the same telescoping difference
without error. On bad paths use \eqref{loop:hbound} to obtain
\begin{align}
 \|K\circ T-K\|_{L^1}&\le Ce^{-cR}+CR^C(1+|p|)\mathcal B ,
    \label{loop:near}\\
 \|\nabla K\|_{L^1}&\le CR^C(n+1+|p|).
    \label{loop:grad}
\end{align}
For $0<r<1/2$ and $\bar K=\int K\dd x$, the Diophantine inequality
gives
\begin{equation}\label{loop:fourier}
 \|K-\bar K\|_{L^1}
 \le C r\|\nabla K\|_{L^1}
       +C r^{-A-d}\|K\circ T-K\|_{L^1}.
\end{equation}
Indeed convolve with a smooth unit mass kernel at scale $r$.
Translations give the first term. For each nonzero Fourier mode
$k$, the coefficient of $K$ has absolute value at most
$C |k|^A\|K\circ T-K\|_1$ by the geometric multiplier.
The kernel contributes $C_B(1+r|k|)^{-B}$ with any $B>A+d$,
yielding the second term by summation.

Let $Q\le n<2Q$ with $Q$ dyadic. Take $R=\lceil(\log Q)^B\rceil$
with $B>2$, $Ba>2$ (decreasing $a$ to at most one) and
$r=Q^{-d-6}$. Assume $|p|\le Dn^b$ and $A_E(p)<n^{-C_0}$.
Substituting \eqref{loop:near} and \eqref{loop:grad} into
\eqref{loop:fourier}, we obtain
\[
 \|K-\bar K\|_1
 \le C_E R^C\big(Q^{-d-5}+Q^{(d+6)(A+d)+1-C_0}\big)
       +o(Q^{-d-5})=o(Q^{-d-4}),
\]
since $(d+6)(A+d)+1-C_0=-2d-14$. On a set $G$ of measure
$1-o(1)$ we also have $\dist(K(x),\Z)\le Cne^{-cR}$. Consequently
\[
 \dist(\bar K,\Z)\le(\mes G)^{-1}\|K-\bar K\|_1+Cne^{-cR}.
\]
Using $\int H_p\dd x=B_R^*(E)\cdot p$ and \eqref{loop:mean}, we
conclude that
\begin{equation}\label{loop:quant}
 \dist\big(n\mathcal N(E)-B_R^*(E)\cdot p,\Z\big)\le Q^{-d-3}.
\end{equation}
All these assertions hold simultaneously over the specified $n,m$
for a sufficiently large $Q$ depending on $E$.

\paragraph{An energy exclusion shared by all the lifts.}
By \eqref{loop:bv}, outside a set of energies of length at most
$CR^{-2}$, the restriction of $B_R^*$ is Lipschitz with constant
$R^{C'}$ for some fixed $C'$. Indeed exclude energies where the
uncentered interval maximal function of $|(B_R^*)'|$ exceeds
$R^{C'}$, using the weak $(1,1)$ inequality and extending this
derivative norm by zero. Since $B>2$, the exclusions
are summable over dyadic $Q$, so their limsup is $\rho$-null by
absolute continuity. This exclusion is independent of $n,m$.

Decompose the energies with $0<\mathcal N'(E)<\infty$ into countably
many sets on each of which
$|\mathcal N(E)-\mathcal N(E')|\ge c' |E-E'|$ for all pairs.
Indeed at each such point the lower bound holds with some rational
$c'>0$ out to some inverse integer radius and one can subdivide
into intervals shorter than this radius. On a fixed such set after
the common exclusion at $Q$, the expression inside the distance in
\eqref{loop:quant} separates any two energies by at least
\[
 (Q c'-D(2Q)^b R^{C'})|E-E'|\ge \tfrac12 Q c'|E-E'|.
\]
Here we used $Q^{b-1}R^{C'}=o(1)$. By \eqref{loop:bv} the
expression in \eqref{loop:quant} is $O(Q)$. For any given integer
the corresponding inverse image of the interval of radius
$Q^{-d-3}$ has diameter at most $4(c')^{-1}Q^{-d-4}$. There are
$O(Q)$ such integers and $O_D(Q^{d+1})$ admissible pairs $(n,m)$.
Hence the total length excluded at scale $Q$ on this fixed set is
$O_{D,c'}(Q^{-2})$. By Borel--Cantelli and the absolute continuity
of $\rho$, \eqref{loop:quant} fails eventually for $\rho$-almost
every energy in this set. Taking the countable union over the
sets and the windows $J$ proves \eqref{loop:bound}.
\end{proof}

\subsection{Flat directions at two samples of the same energy}
\label{pair:sec}
Recall the spaces in \eqref{main:jet}. For a jet $F_{x,E}$ the space
$V_x$ is spanned by
\[
 \big\{\nabla\partial^\alpha F_{x,E}(0):\alpha\in\N_0^d\big\},
 \qquad W_x=V_x^\perp.
\]
The dependence on $E$ is suppressed. In particular $v_x\in V_x$.
A vector $u$ lies in $W_x$ exactly when
$u\cdot\nabla F_{x,E}=0$ as a formal series.
These subspaces are measurable, by choosing a basis from
the displayed list in a fixed enumeration.

\begin{lemma}\label{pair:lemma}
For $\rho$-almost every $E$, for
$\nu_E\otimes\nu_E$-almost every $(x,y)$,
\[
                   v_y\in V_x\quad\Longleftrightarrow\quad V_y\subset V_x.
\]
\end{lemma}

\begin{proof}
Since $v_y\in V_y$, it suffices to show that $v_y\in V_x$
implies $V_y\subset V_x$. We may assume $r=\dim V_x<d$.
The point is to differentiate the dependence relation on a chart
where the two energies agree.

Fix $i,j$. By Lemma~\ref{one:local}, on $|(v_x)_i|>0$ the law
of $(E,x_{\widehat i})$ is absolutely continuous. Disintegrating
its density and dividing by $w(E)$ on $\{0<w(E)<\infty\}$, we
see that the projection of the restricted $\nu_E$ onto
$x_{\widehat i}$ is absolutely continuous for $\rho$-almost every
$E$. We have the corresponding assertion at $y$ with coordinate
$j$ omitted. Taking the product of these two conditional densities
and multiplying by $w(E)$, we see that the law of
\[
                  (E,x_{\widehat i},y_{\widehat j})
\]
under $\rho(\dd E)\nu_E(\dd x)\nu_E(\dd y)$, restricted to
$|(v_x)_i|,|(v_y)_j|>0$, is absolutely continuous.
We can use these charts since both velocities are nonzero almost surely.

Take tracking selections $f_R,g_R$ at the two samples, for any fixed
admissible growth bounds. With $E$ in an interior window and $R$
large dyadic, we have the phase estimates of the jet construction
at both samples, since each marginal is $\nu$. In particular the
first derivatives in coordinates $i,j$ are bounded away from zero,
the selections persist on inverse-power balls and the derivatives
through any fixed order have polynomial bounds there. By the implicit
function theorem, with polynomial second derivative bound, there
are inverse charts
\[
 X=X_R(s,z),\quad X_{\widehat i}=z,\quad f_R(X)=s,\qquad
 Y=Y_R(s,w),\quad Y_{\widehat j}=w,\quad g_R(Y)=s
\]
near $(E,x_{\widehat i},y_{\widehat j})$.
At this point $|X-x|+|Y-y|\le e^{-R^a}$ for some $a>0$ by the
tracking error, decreasing its exponent. Implicit differentiation
and \eqref{jet:tail} show that the Taylor coefficients of these charts
and the corresponding pulled-back derivatives of $f_R,g_R$ through
any fixed order agree up to $e^{-R^{a'}}$ with the formal inverses
and formal derivatives of the two limiting jets, with some $a'>0$.
Indeed at fixed order only polynomial factors and powers of the
reciprocals of the two nonzero derivatives occur.

Choose multiindices $\alpha_1,\ldots,\alpha_r$ giving a basis of
$V_x$. Consider any $(r+1)$-row minor of the matrix
whose columns are
\[
 \nabla\partial^{\alpha_1} f_R(X),\ldots,
 \nabla\partial^{\alpha_r} f_R(X),\quad\nabla g_R(Y).
\]
This is a function of $(s,z,w)$, of polynomial semialgebraic
complexity for each fixed list and fixed derivative order.
One can take all regular implicit inverse charts with these same
bounds simultaneously. Indeed their graphs are given by the original
selection graphs, coordinate equalities and nonvanishing derivatives
and local regular inverses over the open cells of a decomposition
are the simple ordered branches. Boundaries in the output variables
can be removed by absolute continuity. There are only polynomially
many branches at each scale.

If $v_y\in V_x$, every such minor at the base point has absolute
value at most $e^{-R^{a''}}$ for some $a''>0$. Apply the
small-value derivative estimate of Lemma~\ref{jet:small}
in the output coordinates to all the minors with this threshold
and with a sufficiently large polynomial multiplier, iterating
through any prescribed fixed order. The sum of exceptional volumes
is finite over dyadic $R$, since along coordinate lines the number
of monotone arcs of the functions and their fixed derivatives
is polynomial. The limsup has measure zero also for the projected
joint law above. All fixed orders, growth bounds, lists and rational
positive losses in the exponents are countable choices. Hence every
limiting minor vanishes as a formal series on the common-energy
chart.

Denote the first $r$ limiting columns by the matrix $\mathcal A$
and the last column by $b$. There is a set $I$ of $r$ rows such
that $\det\mathcal A_I(0)\ne0$. Hence $\mathcal A_I$ is invertible
over the ring of formal power series. Expanding the vanishing
minors on $I$ and one additional row, we obtain
\[
                  b=\mathcal A\,\mathcal A_I^{-1} b_I .
\]
All coefficients of $\mathcal A$ belong to $V_x$, since formal
substitution preserves this property. Thus all coefficients of
$b$ belong to $V_x$ as well. Fixing $z$ at its base value and
inverting the formal change $(s,w)\mapsto Y$, we see that every
coefficient of $\nabla F_{y,E}$ lies in $V_x$. This proves
$V_y\subset V_x$.
\end{proof}

\section{Parallel velocities and horizontal inverse branches}\label{part:5}

We now begin the proof of localization on the stratum where conditional phase velocities are parallel. In this section we show that the corresponding flat space comes from a rational subspace of space-time (Theorem~\ref{parallel:main}), pass to adapted torus coordinates and construct uniform horizontal inverse branches together with a common finite list of inverse derivatives (Proposition~\ref{uniform:main} and Theorem~\ref{table:main}).

\subsection{Parallel velocities and the rational directions of a level}
\label{sec:parallel}

We write $\beta=(1,\omega)$ and let
\[
 P(j,l)=j\omega-l,\quad
 W_E=\ker A_E,\qquad
 D_E=P^{-1}(W_E)=\R\beta+(\{0\}\times W_E).
\]
Here $j\in\R$, $l\in\R^d$ and $A_E$ is the conditional seminorm in
\S\ref{sec:shadow}. We say that the velocities are parallel at
$E$ when $\dim W_E=d-1$. This means that the conditional distribution
is supported on one line through zero and is not concentrated at zero.

\begin{theorem}\label{parallel:main}
For $\rho$-almost every energy in $U$ with parallel velocities,
\[
 \rank(D_E\cap\Z^{d+1})=d-1,\qquad
 D_E=\R\beta+H_E,\qquad H_E=\operatorname{span}_{\R}(D_E\cap\Z^{d+1}).
\]
There is a countable choice of integral changes of torus coordinates
and constant changes of time taking such energies to energies at
which all conditional velocities are parallel to the first phase axis.
The precise transfer of spectral samples is given below.
\end{theorem}

\paragraph{Proof of Theorem~\ref{parallel:main}.}
For $d=1$, $D_E=\R\beta$ and the assertion follows from the
irrationality of $\omega$. Let $d\ge2$. The main point is to find
$d-1$ independent integral vectors in $D_E$. To this end we first
move the crossings of $E$ in the directions of $W_E$. By estimating
the number of the resulting roots on a fixed coordinate line we
obtain many integral vectors exponentially close to $D_E$. We then
apply Theorem~\ref{loop:main} and the Diophantine condition to
determine their rank.

Fix a compact interval $J\Subset U$. For each $E\in J$ with parallel
velocities, the matrix $\int v_xv_x^{\mathsf T}\dd\nu_E(x)$ has rank
one and kernel $W_E$. Dividing a nonzero row by an entry of largest
modulus, we obtain a normal $a$ to $W_E$ with $a_i=1$ and
$|a|\le\sqrt d$. Taking the first possible row and index makes the
choice measurable. For simplicity we place the $i$th coordinate
first, denote $x=(x_i,x')$, $a=(1,a')$ and define
\[
        B u=(-a'\cdot u,u),\quad u\in\R^{d-1}.
\]
Since $Bu\in W_E$, we have $A_E(Bu)=0$. Moreover
$p=(a\cdot p)e_i+Bp'$, so that $A_E(p)=|a\cdot p|A_E(e_i)
\le C|a\cdot p|$. By \eqref{jet:velocity}, $(v_x)_i\ne0$ at
$\nu_E$-a.e.\ sample for $\rho$-a.e.\ energy on this stratum.
Applying the last assertion of Lemma~\ref{one:local} and
disintegrating in $E$, we see that the projection of $\nu_E$
onto $x'$ is absolutely continuous at such energies.

\subsubsection{Initial crossings in translated intervals}

Let $R$ be a large dyadic integer and let
$\mathcal K_R=[R/3,2R/3]\cap\Z$. On $[-k,R-k]$, $k\in\mathcal K_R$,
impose separated boundary conditions on the Cauchy vector. At each end
allow any of a fixed family of three equally spaced real projective lines, including the Dirichlet line.
We need the following assertions at almost every spectral sample
$(x,E)$ in the stratum. For some fixed $c>0$, at all sufficiently
large $R$, every one of the intervals and boundary pairs has an
eigenvalue within $e^{-R^c}$ of $E$. Moreover for any sufficiently small
fixed $b>0$ and $\epsilon=e^{-R^b}$, all labels $\lambda$ in these
problems with $|\lambda(x)-E|\le\sqrt\epsilon$ satisfy
\begin{equation}\label{parallel:velocity}
 \sup_{|s|\le 2\epsilon}
     |\partial_i\lambda(x+s e_i)-(v_x)_i|=o(1).
\end{equation}

We first prove the assertion on the existence of an eigenvalue.
Let $y$ be a real polynomially bounded solution at $(x,E)$. Taking
the two cuts in the proof of Lemma~\ref{jet:thin} in $[-R/4,R/4]$,
we obtain a normalized quasimode with residual bounded by $e^{-R^c}$
for some $c>0$. Since $[-R/4,R/4]$ lies in the interior of every
$[-k,R-k]$, the same quasimode belongs to the domains of all nine
boundary problems. The assertion follows from the spectral theorem.

To prove \eqref{parallel:velocity}, we compare the eigenvalues with
the tracking selection at scale $R$, taking $b$ smaller than $c$
and the thin-fiber exponent. We explain how to apply polynomial approximation as in \S\S\ref{jet:section} and~\ref{sec:partners} to the present boundary conditions. The parameters and growth bounds can be taken from
countable families.

Let $u_0,u_1$ be fixed unit vectors on the two prescribed lines.
The characteristic function is
\[
    D(z,s)=\det(M_{[-k,R-k]}(z,s)u_0,u_1)
\]
at phase $z$ and energy $s$. It is holomorphic and bounded by
$e^{CR}$ on a fixed complex neighborhood of the real compact range.
At a real root let $Y$ start at $u_0$ and end at $r_1u_1$. Then
\[
       |D_s|=\frac{\int_{-k}^{R-k}|y(t)|^2\dd t}{h |r_1|}
                \ge e^{-C'R}
\]
by the differentiated Wronskian identity, unit observability and
bounded propagation. Every root is simple. There are $O(R)$ labels
in a fixed bounded energy window over all phases by min-max and
the Dirichlet comparison. Indeed the common restriction to functions
vanishing at the endpoints has form codimension at most two and the
change of potential has bounded norm.

As in \S\ref{sec:partners}, on slightly smaller complex boxes
we approximate $D$ by polynomials to accuracy $e^{-R^4}$ through
the first three derivatives. On the circle of radius $e^{-R^3}$
about a true real root, the linear term has modulus at least
$e^{-C'R-R^3}$ whereas the quadratic remainder and the approximation
error together are $O(e^{CR-2R^3}+e^{-R^4})$. By Rouch\'e's theorem
there is a unique polynomial root in this disk. It is simple and
real for real phases. Implicit differentiation costs at most
$e^{O(R)}$ through order two by the lower bound on $|D_s|$.
Thus the errors in the root and its derivatives through order two
are at most $e^{-R^2}$. Uniqueness and continuity identify the
approximant with the same ordered branch while it remains within
the chart margins. A fixed overlapping cover suffices by the
uniform Lipschitz estimate for the true branches.

For each comparison of an algebraic root with a tracking selection
we use Lemma~\ref{jet:small} with threshold $3\sqrt\epsilon$ and
multiplier $R^B$. Including all translates and boundary pairs
costs at most $R^{C-B}$ in phase measure, which is summable for
$B$ sufficiently large. Outside these exceptions the derivative
error at the original phase is at most $3R^B\sqrt\epsilon=o(1)$
for the approximants. Combining this with \eqref{jet:tail} gives
$\partial_i\lambda(x)=(v_x)_i+o(1)$ for all the labels in
\eqref{parallel:velocity}.

To obtain the estimate on $|s|\le2\epsilon$, apply
Lemma~\ref{jet:small} to the first derivatives of the approximants,
starting at a fixed threshold larger than the uniform bound for
the true first derivatives. On each line parallel to $e_i$ the
exceptional set has polynomially many components by semialgebraic
decomposition. Enlarging each component by $2\epsilon$ adds at
most $R^C\epsilon$ to the total measure. On the remaining set
$|\partial_i^2\lambda(x+s e_i)|\le R^C$ throughout the segment,
so the additional error is at most $2R^C\epsilon=o(1)$.
The bounded phase marginal and Borel--Cantelli now prove
\eqref{parallel:velocity} at almost every joint sample.

For offsets
\[
       s_-\in[-2\epsilon,-\epsilon],\qquad
       s_+\in[\epsilon,2\epsilon]
\]
we claim that $E$ is crossed on $[s_-,s_+]$ for each boundary
pair and that all the crossings have the same sign. In fact, for
the label constructed above, $|\lambda(x)-E|\le e^{-R^c}=o(\epsilon)$.
Integrating \eqref{parallel:velocity}, we have
\[
 \lambda(x+s_\pm e_i)-E=s_\pm(v_x)_i+o(\epsilon).
\]
Since $(v_x)_i\ne0$, the two differences have opposite signs. On
the other hand, any label crossing $E$ in this interval satisfies
$|\lambda(x)-E|\le 2C\epsilon<\sqrt\epsilon$ by the Lipschitz
estimate. Thus \eqref{parallel:velocity} applies to every such
label, proving the claim.

\subsubsection{Growth along the sides of a rectangle}

Fix $0<c_*<c_{**}<\inf_J L$ and use Proposition~\ref{shadow:line}
with threshold $c_{**}$ for segments of length at most one, with
exponent $a_0>0$. Choose small $\kappa,\delta>0$ as specified below,
with $\delta<1/4$; we also take $b$ in the preceding argument
less than $\kappa a_0/3$. We set
\[
       m_0=\lfloor R^\kappa\rfloor,\qquad
       \ell=\lfloor R^{b/2}\rfloor,\qquad
       \mathcal U_R=[-R^\delta,R^\delta]^{d-1},
\]
where we take $b$ sufficiently small that $b/2<\kappa<1$.

\paragraph{Scale hierarchy guide.}
We have $1\ll\ell\ll m_0\ll R$, where consecutive ratios tend to
zero. We compare singular directions at length $\ell$, use the
discrepancy estimate \eqref{fm:sliding} up to $m_0$ and estimate
the remaining lengths up to $R$ by integration in the phase. We
shall prove that for a set of pairs $(k,u)\in\mathcal K_R\times
\mathcal U_R$ of relative measure $1-o(1)$ there exist $s_-,s_+$
in the above intervals such that
\begin{equation}\label{parallel:sides}
\begin{aligned}
 \|M_m(x-k\omega+s_\pm e_i+tBu,E)\|&\ge e^{c_*m},\\
 \|M_m(x+(R-k-m)\omega+s_\pm e_i+tBu,E)\|&\ge e^{c_*m}
\end{aligned}
\end{equation}
for every $t\in[0,1]$ and every integer $\ell\le m\le R$.
The second inequality controls the inverse transfer from the right
endpoint by determinant one.

For $\ell\le m<m_0$ use a semialgebraic cover of
\[
   \{z:\exists t\in[0,1],\ \|M_m(z+tBu,E)\|<e^{c_*m}\}
\]
contained in the corresponding set with $c_{**}$ in place of $c_*$.
Indeed approximate the matrix by polynomials of degree $O(m^2)$
on fixed boxes with error $e^{-m^2}$ and test the squared Frobenius
norm at an intermediate exponent. After inserting the line there
are polynomially many lift boxes in $1+|u|$ and projecting out $t$
gives complexity at most $C[m(1+|u|)]^C$.
Its measure is at most
\[
         C m^C(1+|u|)e^{-m^{a_0}}
\]
by subdividing into unit or shorter segments, since $A_E(Bu)=0$.
For fixed $u,s_-,s_+$, the phase at either end runs through a
translate of the orbit with step $-\omega$ as $k$ varies. Applying
\eqref{fm:sliding} with $p=\#\mathcal K_R\asymp R$ and mesh
$R^{-\eta}$, we obtain for each $m$ an error bounded by
\[
       C R^{C(\kappa+\delta)-\eta}
                         +C R^{d\eta-\eta_0}
\]
with $\eta_0>0$ from the box discrepancy, using the polynomial
boundary count as in the good-site estimate. Choose first
$0<\eta<\eta_0/(2d)$, then $\kappa,\delta$ so small that both powers
remain negative after summing $O(R^\kappa)$ lengths. The bad fraction
of $k$ is $o(1)$ uniformly in the initial phase, offsets and $u$.

For $m_0\le m\le R$, fix $k,u$. For a phase $(z_i,y)$ distributed by
Haar measure, replacing $x+s_\pm e_i$ by $(z_i,y)$ in
\eqref{parallel:sides}, Proposition~\ref{shadow:line} bounds the
measure of violations by $C R^C e^{-R^{\kappa a_0}/C}$ summed
over $m$. Take the average over $k,u$. By Fubini, Chebyshev's
inequality and dyadic summation, for almost every $y$ the average
over $k,u$ of the length of bad $z_i$ is at most
$e^{-R^{\kappa a_0/2}}$ eventually. This applies at the sample
$y=x'$ by the absolute continuity of its conditional projection.
For each choice of sign, the relative measure of bad offsets in
the corresponding interval is therefore bounded on average by
\[
 \epsilon^{-1}e^{-R^{\kappa a_0/2}}
 =\exp(R^b-R^{\kappa a_0/2})=o(1),
\]
uniformly in $x_i$. Combining the two bounds with the short-length
estimate and integrating in both offsets, we see that the set where
\eqref{parallel:sides} fails has relative product measure $o(1)$.
In particular, the same upper bound holds for the fraction of pairs
$(k,u)$ for which no choice of offsets is admissible.

\subsubsection{Moving the crossing number}

Fix such a pair $(k,u)$ with admissible offsets. For the intervals at
phase $x+s_\pm e_i+tBu$ denote the smaller right singular lines of
the full transfer, at the left endpoint, by $S_\pm(t)$. Denote the
corresponding lines for the inverse full transfer, at the right
endpoint, by $T_\pm(t)$. Distances on the projective circle are
measured by angles modulo $\pi$. We compare the directions at
length $R$ with those at length $\ell$. For either orientation
denote by $G_m$ the transfer of length $m$ starting at the given
endpoint and let $v$ be a unit vector on the smaller right singular
line of $G_{m+1}$. By \eqref{parallel:sides} and bounded unit
propagation,
\[
 \|G_mv\|\le C\|G_{m+1}v\|\le Ce^{-c_*m}.
\]
As $\|G_m\|\ge e^{c_*m}$, the projection of $v$ onto the larger
right singular line of $G_m$ has norm at most $Ce^{-2c_*m}$.
Summing over $\ell\le m<R$ bounds the angle between the two
smaller lines at lengths $\ell,R$ by $Ce^{-2c_*\ell}$.
At length $\ell$ changing either offset to zero perturbs the
matrix by $O(\epsilon e^{C\ell})=o(e^{-c_*\ell})$ by the ODE.
Hence the zero-offset matrices have norm at least
$e^{c_*\ell}/2$ and their smaller right singular lines, denoted
by $S(t),T(t)$, are continuous in $t$. Projecting as above, we have
\[
 \sup_{t\in[0,1]}
    \big(\dist(S(t),S_\pm(t))+\dist(T(t),T_\pm(t))\big)=o(1).
\]

Choose a continuous left boundary line $U_0(t)$ separated by a fixed
angle from $S(t)$ and a continuous right boundary line $U_1(t)$
similarly separated from $T(t)$. At $t=0,1$ both can be chosen from
the fixed three-line family. In fact the relative angles avoiding
a fixed small open arc about zero in the projective circle form
a closed interval, in which one can interpolate between the two
chosen end values. On either vertical edge a vector of input line
$U_0(t)$ is sent by the length-$R$ matrix to a line at distance
$O(e^{-2c_*R})$ from $T_\pm(t)$, by the singular value decomposition.
Thus neither edge admits a solution of energy $E$ with the chosen
boundary lines.

To see that the number of signed crossings is preserved, denote by
$\varphi(s,t)$ a continuous lift, in units of $\pi$, of the angle of
the image of $U_0(t)$ relative to $U_1(t)$. Such a lift exists on
the rectangle $[s_-,s_+]\times[0,1]$. Since $\varphi(s_\pm,t)\notin
\Z$, the integer
\[
 \lfloor\varphi(s_+,t)\rfloor-\lfloor\varphi(s_-,t)\rfloor
\]
is independent of $t$. At $t=0$ each crossing contributes the
same sign to this difference. In fact, with the convention of
\S\ref{loop:section}, the differentiated Wronskian identity
implies $\partial_E\varphi>0$ and along an eigenvalue branch
$\partial_s\varphi=-(\partial_E\varphi)\partial_i\lambda$ at the
crossing. Thus the difference is nonzero also at $t=1$ and
$\varphi(s,1)\in\Z$ for some $s\in[s_-,s_+]$. Translating the
interval to $[0,R]$, we obtain a root at energy $E$ for one of
the nine boundary pairs at the phase
\begin{equation}\label{parallel:transport}
          x-k\omega+Bu+s e_i\pmod{\Z^d},
                   \qquad |s|\le2\epsilon .
\end{equation}

\subsubsection{Counting the transported roots}

For $[0,R]$ denote the characteristic function for each boundary
pair by $D_R(z_i,y,E)$. At Lebesgue-almost every $E$, for all large
dyadic $R$, outside a set of $y\in\T^{d-1}$ of measure $o(1)$,
\begin{equation}\label{parallel:jensen}
             \#\{z_i\in\T:D_R(z_i,y,E)=0\}\le CR
\end{equation}
for each boundary pair. To prove this, first fix the phase
$(0,y)$. The number of levels in an enlarged window is $O(R)$.
Hence the set of pairs $(E,y)$ where the distance from $E$ to
the spectrum is less than $R^{-4}$ has measure $O(R^{-3})$.
The energies for which the exceptional $y$-set has measure larger
than $R^{-1}$ therefore have measure $O(R^{-2})$, summable in $R$.

We claim that $|D_R(0,y,E)|\ge cR^{-4}$ for every remaining pair.
In fact, for the unit initial-data solution subtract a smooth
function on the last unit cell with terminal Cauchy data of
determinant one against $u_1$, multiplied by $D_R(0,y,E)$.
We obtain a vector satisfying both boundary conditions, of norm
at least $c$ by observability on the first cell and residual
bounded by $C|D_R(0,y,E)|$. The claim follows by the spectral
theorem.

Finally let $M(z,t)$ denote the maximum of $|D_R(\cdot,y,E)|$
on the disk of radius $t$ about $z$. Choose $r>0$ fixed so that
all disks of radius $10r$ centered on the real axis lie in the
strip of holomorphy. For $z,z'$ real with $|z-z'|\le r$,
the three-circle inequality implies
\[
 M(z,r)^2\le M(z',2r)^2\le M(z',r)M(z',4r)
 \le M(z',r)e^{CR}.
\]
Starting from zero and using a fixed grid of mesh at most $r$,
we obtain $M(z,r)\ge e^{-C'R}$ at all grid points. Jensen's
formula at a maximizing point with radii $3r,6r$ bounds the
number of zeros on each small disk by $O(R)$. This proves
\eqref{parallel:jensen} for Lebesgue-a.e.\ $E$ and hence for
$\rho$-a.e.\ $E$ by Lemma~\ref{one:local}.

We now count the preimages of the roots in
\eqref{parallel:jensen}. For $y\in\T^{d-1}$, let $N_R(y)$ denote
the number of good pairs $(k,u)$ with $y=x'-k\omega'+u\bmod\Z^{d-1}$.
For each $k$ there are at most $C R^{\delta(d-1)}$ possible lifts
$u\in\mathcal U_R$. Hence
\[
 \sup_y N_R(y)\le C R^{1+\delta(d-1)},\qquad
 \int N_R(y)\dd y=(1-o(1))\#\mathcal K_R\,(2R^\delta)^{d-1},
\]
where we used \eqref{parallel:sides} in the last equality. The
exceptional set in \eqref{parallel:jensen} contributes
$o(R^{1+\delta(d-1)})$ to the integral. Thus there exists a
nonexceptional $y$ with $N_R(y)\ge cR^{1+\delta(d-1)}$.
By \eqref{parallel:transport} each of these pairs gives a root
whose first coordinate is within $2\epsilon$ of
$x_i-k\omega_i-a'\cdot u$ modulo one. Since there are at most
$CR$ roots for all nine boundary pairs, one root corresponds to
at least $cR^{\delta(d-1)}$ distinct pairs.

Subtract a fixed preimage $(k_0,u_*)$ from all these preimages.
Writing $j=k-k_0$, we have $u-u_*=j\omega'-l'$ for an integer
vector $l'$. The common first coordinate permits a choice of
$l_i\in\Z$ such that
\begin{equation}\label{parallel:difference}
 |j|\le R,\qquad |P(j,l)|\le C R^\delta,\qquad
                   |a\cdot P(j,l)|\le4\epsilon .
\end{equation}
Indeed the last inequality fixes $j\omega_i-l_i$ within
$4\epsilon$ of $-a'\cdot(u-u_*)$, giving the middle bound.
The integer vectors $(j,l)$ are distinct since $j,l'$ determine
$k,u$. Fix
\[
             \max\{\delta,(d-2)/(d-1)\}<b_0<1 .
\]
If $|j|\ge R^{\delta/b_0}$, then $|P(j,l)|\le C|j|^{b_0}$.
Applying \eqref{loop:bound} with $b=b_0$, we would have
\[
 R^{-C_0}\le |j|^{-C_0}\le A_E(P(j,l))\le 4C e^{-R^b},
\]
which is impossible for large $R$. Consequently all the vectors
$(j,l)$ have norm at most $C R^{\delta/b_0}$. If their rank were
$q\le d-2$, projecting onto $q$ independent coordinates on their
span would bound their number by
\[
 C R^{q\delta/b_0}\le C R^{(d-2)\delta/b_0}
 =o(R^{\delta(d-1)}),
\]
a contradiction. Hence the rank is at least $d-1$.

We next prove the opposite inequality for the rank, even for
the union of two consecutive dyadic scales. Otherwise take $d$
independent integral columns $h_1,\ldots,h_d$ from this union.
Expanding along $\beta$ and using \eqref{fm:dc}, we have
\[
 |\det(Ph_1,\ldots,Ph_d)|=|\det(\beta,h_1,\ldots,h_d)|
 \ge c R^{-dA},
\]
since the cofactors of $\beta$ form a nonzero integral vector
of size $O(R^d)$. On the other hand, in the projected determinant
we may replace the first row by the sum of all the rows with the corresponding
weights from $a$, since the weight on the first row is one. By
\eqref{parallel:difference} its absolute value is then at most
$C R^C e^{-R^b}$, a contradiction.

It follows that the spans have dimension $d-1$ and coincide at
successive dyadic scales. Denote this fixed rational subspace
by $H$. For any $h\in H$, Cramer's rule applied to a nonzero
integral minor expresses $h$ as a linear combination of $d-1$
columns at every sufficiently large scale with coefficients
bounded by $C_h R^C$. By \eqref{parallel:difference},
$|a\cdot Ph|\le C_hR^Ce^{-R^b}$.
Letting $R\to\infty$, we obtain $H\subset D_E$. Since $\beta$
belongs to no proper rational subspace and $\dim D_E=d$, we
have $D_E=\R\beta+H$. An additional independent integral vector
would make $D_E$ rational, which is impossible. This proves the
first assertion of Theorem~\ref{parallel:main}.

\subsubsection{Changing torus coordinates and transferring spectral samples}
\label{parallel:change}

The possible $H$ are countable. Fix one and take an integral
unimodular matrix $C$ on time and phase coordinates numbered
$0,\ldots,d$ with
\[
        C H=\operatorname{span}(e_2,\ldots,e_d).
\]
Such a matrix exists by the integer basis theorem, since
$H\cap\Z^{d+1}$ is primitive. We set $\alpha=C\beta=(\alpha_0,\alpha')$
and change the sign of the first row if necessary so that
$\alpha_0>0$. We set
\[
 \Omega=\alpha'/\alpha_0,\quad \widetilde h=h\alpha_0,\quad
 \widetilde V(z)=V(C^{-1}z),\quad
 Q x=(C(0,x))'-\Omega(C(0,x))_0 .
\]
Here the prime denotes the $d$ phase components. For a real lift
$x$ of the phase, let $s=\alpha_0t+(C(0,x))_0$. Then
\[
 C(t,x+t\omega)=(s,Qx+s\Omega).
\]
It follows that the unitary map $y(t)\mapsto\alpha_0^{-1/2}y(t(s))$
takes $H_x$ to the operator with data
$(\widetilde V,\widetilde h,\Omega)$ at phase $Qx$. Throughout
this argument the linear maps act on real lifts before reduction
modulo the lattice. For $k\in\Z^d\setminus\{0\}$
and $n$ nearest to $k\cdot\Omega$, the vector
$C^{\mathsf T}(-n,k)$ is a nonzero integer vector of size $O(|k|)$.
By the Diophantine condition on $\omega$,
\[
 \alpha_0|k\cdot\Omega-n|
 =|\langle C^{\mathsf T}(-n,k),\beta\rangle|\ge c'|k|^{-A}.
\]
If the phase components of $C^{\mathsf T}(-n,k)$ vanish, the
pairing is a nonzero integer. Thus $\Omega$ is Diophantine.

The real linear map $Q$ is invertible. Indeed $Qx=0$ would give
$C(0,x)\in\R C\beta$ and hence $x=0$. The inverse map is
\[
     Q^{-1}z=(C^{-1}(0,z))'-\omega(C^{-1}(0,z))_0,
\]
as is seen by taking the quotient by the flow direction.
In particular $QW_E=\operatorname{span}(e_2,\ldots,e_d)$ on the
energy stratum under consideration, now in the new phase space.
The images of normalized Lebesgue measure on the two unit cubes
under $Q$ and $Q^{-1}$ modulo the lattice have bounded densities,
by finite partition of the lifts. At each fixed energy,
\[
                      L(E)=\alpha_0\widetilde L(E).
\]
In fact the Cauchy data agree up to a common constant because
$\widetilde h\partial_s=h\partial_t$. The transformed interval of
length $n\alpha_0$ differs at both ends from
$[0,\lfloor n\alpha_0\rfloor]$ by bounded amounts uniformly in
the chosen lifts, changing the log norm by $O(1)$. The transformed
normalized log norms converge almost everywhere and in $L^1$ to
$\widetilde L(E)$ by the subadditive ergodic theorem and uniform
boundedness. Their averages against the bounded density have the
same limit. Thus a positive-exponent window transfers unchanged.

We detail the measure issue, since the transverse phase transformation
need not preserve Haar measure. At corresponding phases all local
trace measures on bounded intervals of positive length in the spatial variable
are mutually absolutely continuous. In fact, in the local spectral
representation the compression to any such interval has positive
trace density almost everywhere for a maximal spectral measure:
a nonzero generalized eigenfunction cannot vanish on an interval
by uniqueness of the ODE. Equivalently, the local trace domination
argument of \S\ref{sec:partners} works with that interval in
place of the unit cell. Under the unitary change of variables the
original unit cell becomes an interval of length $\alpha_0$,
so its measure is equivalent to the new unit-cell trace measure.
Apply this first with $x$ in the original unit cube and then with
$z$ in the new unit cube and $x=Q^{-1}z$. By the two bounded density
statements a joint null set in either system pulls back to a joint
null set in the other system under the corresponding lift. In
particular the energy marginals are equivalent. A phase translation
by an integer multiple of the frequency arising from changing a
time lift also preserves this equivalence, by the same observation
about spatial intervals.

For the inverse lift $z\mapsto x=Q^{-1}z$ the velocities satisfy
\begin{equation}\label{parallel:transform}
          \widetilde v_z(E)=(Q^{-1})^{\mathsf T}v_x(E)
\end{equation}
at almost every joint sample in the new system.
To see this, a polynomially bounded solution in either coordinate
gives one in the other by the linear time change, bounded shift of
the origin and bounded local propagation, after normalizing the
initial data. For fixed integer growth bounds in both systems
choose at each large dyadic $R$ tracking selections $f_R(x)$ and
$\widetilde f_R(z)$. At the sample their values differ by at most
$2e^{-R^\nu}$ for a common thin-fiber exponent $\nu>0$. On each
of the finitely many lift boxes the comparison
$\widetilde f_R(z)-f_R(Q^{-1}z)$ is semialgebraic with the same
polynomial complexity bounds as ordinary comparisons, since the
map is fixed and linear. Apply the slicing argument of
Lemma~\ref{jet:small} with threshold $2e^{-R^\nu}$ and a sufficiently
large polynomial multiplier. For almost every $z$ the gradients
differ by $o(1)$ after applying the chain rule, simultaneously for
all admissible comparisons at large $R$. The velocity limits give
\eqref{parallel:transform}. Countable intersections over the growth
bounds, coordinate choices and compact windows are legitimate, since
all phase marginals on these windows are bounded by a constant
times Haar measure. For the direct lift we compare
$\widetilde f_R(Qx)-f_R(x)$ on its finitely many charts. Applying
Lemma~\ref{jet:small} with the same threshold now gives
$Q^{\mathsf T}\widetilde v_{Qx}(E)=v_x(E)$ almost surely.

Finally, for a.e.\ energy in the stratum corresponding to $H$,
$v_x(E)$ annihilates $W_E$ for $\nu_E$-a.e.\ $x$. By the
equivalence of the energy marginals and the null set property of
the inverse lift, \eqref{parallel:transform} implies that
$\widetilde v_z(E)$ annihilates $QW_E$ at almost every transformed
conditional sample. Hence $\widetilde v_z(E)\in\R e_1$. This
reduction concerns the velocities only, as $\widetilde V$ may
depend on all the phase variables.

The exceptional phases for localization pull back to a null set
by the bounded density of the direct lift. Since
$s/t\to\alpha_0$ at either infinity, unitary equivalence carries
pure point spectrum back to the original operator and multiplies
both decay rates by $\alpha_0$, in agreement with
$L(E)=\alpha_0\widetilde L(E)$.
This completes the proof of Theorem~\ref{parallel:main}.

\subsection{Uniform projection and transfer of centered roots}
\label{sec:uniform}

Work in coordinates $(\sigma,\psi)\in\T\times\T^{d-1}$ with frequency
$(\Omega,\eta')$. Fix $J\Subset U$ compact and restrict to energies
at which the conditional velocities are supported on $\R e_1$.
We use Dirichlet restrictions with normalized real eigenfunctions.
At length $2R$, centered at zero, let $\lambda_i$ denote the
ordered levels and $M_i$ the masses of their modes on $[0,1]$.

\begin{proposition}\label{uniform:main}
There are constants $0<b<b_0<b_1<1$, $c>0$ and $M<\infty$
such that for each fixed $B_0>0$ the following holds for
$\rho$-almost every such $E$ and every sufficiently large dyadic
$R$. Outside a set of $\psi$ of measure at most $e^{-R^b}$,
consider all roots
\begin{equation}\label{uniform:root}
    \lambda_i(\sigma,\psi)=E,\qquad M_i(\sigma,\psi)\ge R^{-B_0},
    \qquad |\partial_\sigma\lambda_i(\sigma,\psi)|\ge e^{-R^{b_0}} .
\end{equation}
There is a common list of at most $M$ first coordinates $\sigma_g$
of such roots with
\begin{equation}\label{uniform:list}
    \min_{g,\ l\in\Z,\ |l|\le R}\|\sigma-\sigma_g-l\Omega\|_\T
                                 \le 5 e^{-R^{b_1}}
\end{equation}
for every root in the family, across all retained $\psi$.
For each retained $\psi$, outside a set of $\psi'$ of measure at most
$e^{-R^b}$, the following assertions hold simultaneously at all the
roots \eqref{uniform:root} there. For each of the two choices
$\psi_k=\psi'$ and $\psi_k=\psi'-k\eta'$ there are at least $cR$
integers $2R/5\le k\le3R/5$ such that for some $\theta$ satisfying
\begin{equation}\label{uniform:transport}
                   \|\theta-\sigma+k\Omega\|_\T\le2e^{-R^{b_1}}
\end{equation}
the Dirichlet restriction on $[0,R]$ at phase $(\theta,\psi_k)$
has a normalized eigenfunction $u$ at $E$ with
\begin{equation}\label{uniform:mark}
                       |h u'(0)|+|h u'(R)|\le e^{-R^b}.
\end{equation}
In the second case this is a mode on $[-k,R-k]$ at phase
$(\theta+k\Omega,\psi')$.
The constants $M$ and the exponents can be fixed independently of
$B_0$. The starting threshold may depend on it.
\end{proposition}

\begin{proof}
We first prove \eqref{uniform:transport} and \eqref{uniform:mark}.
In the argument of \S\ref{sec:parallel} we could choose the
two boundary lines at the final phase. Here we have to prescribe
both lines to be Dirichlet. For this purpose we estimate the
expansion of the Dirichlet direction at a shorter length. Once the
transport is established, \eqref{uniform:list} follows by counting
the roots at a common auxiliary phase.

\paragraph{Scale hierarchy guide.}
Let $0<c_*<c_{**}<\inf_J L$ and let $a_0$ be the exponent of
Proposition~\ref{shadow:line} for $c_{**}$ and unit segments.
For $\kappa>0$ sufficiently small, as in
\S\ref{sec:parallel} for all the coordinate projections, let
\[
 m_0=\lfloor R^\kappa\rfloor,\quad
 0<b_1<\min(\kappa a_0/3,\kappa/2),\quad
 \epsilon=e^{-R^{b_1}},\quad \ell=\lfloor R^{b_1/2}\rfloor .
\]
We have $1\ll\ell\ll m_0\ll R$ with successive ratios tending to
zero. We test the Dirichlet condition at $\ell$ and pass from the
discrepancy estimate to the phase average at $m_0$. We also take
$b_1$ smaller than the cut exponent below, choose $0<b_0<b_1/4$
and finally take $b>0$ sufficiently small. The two offsets will be
$s_-\in[-2\epsilon,-\epsilon]$ and $s_+\in[\epsilon,2\epsilon]$.

\paragraph{Uniform initial crossing.}
Let $(\sigma,\psi)$ be a root as in \eqref{uniform:root}.
Unit observability bounds the Cauchy norm of the normalized mode
uniformly throughout $[-R,R]$. We take good cuts inside
$[-R/4,R/4]$, one on each side of $[0,1]$, with local length
$\lfloor R^\zeta\rfloor$, $\zeta>0$ sufficiently small for
Corollary~\ref{ret:sharp}. By \eqref{goodstep} the cutoff error
is at most $Ce^{-c' R^\zeta}$. Since the norm on the central
cell is at least $R^{-B_0/2}$, the normalized residual is bounded by
\[
 CR^{B_0/2}e^{-c'R^\zeta}\le e^{-R^c}
\]
for any fixed $c<\zeta$ and large $R$ depending on $B_0$.
We choose $b_1<c$. Each $[-k,R-k]$, $2R/5\le k\le3R/5$,
therefore has an eigenvalue within $e^{-R^c}$ of $E$ for each
of the nine boundary pairs in \S\ref{sec:parallel}.

Outside a phase set of measure at most $e^{-R^{b_1}/20}$ the following
comparison holds for every centered label $\lambda_i$ and every
label $\lambda$ of the indicated translated problems:
\begin{equation}\label{uniform:initial}
 |\lambda-\lambda_i|\le\sqrt\epsilon
 \quad\Longrightarrow\quad
 \sup_{|s|\le2\epsilon}
 |\partial_\sigma\lambda(\sigma+s,\psi)
       -\partial_\sigma\lambda_i(\sigma,\psi)|\le e^{-R^{b_1}/4}.
\end{equation}
We verify \eqref{uniform:initial} in a fixed enlargement of the
energy window. Applying Lemma~\ref{jet:small} to the differences
of the algebraic approximants of \S\ref{sec:parallel}, with
threshold $2\sqrt\epsilon$ and multiplier $e^{R^{b_1}/10}$, we
obtain a derivative error at the initial point of at most
$2e^{-2R^{b_1}/5}$ for the approximants. Applying the lemma to
their first derivatives with a fixed upper threshold and the same
multiplier, we obtain a second derivative bound $Ce^{R^{b_1}/10}$.
Enlarging the exceptional intervals on each horizontal line by
$2\epsilon$ costs at most $R^C\epsilon$ by polynomial complexity.
Thus the total measure lost over all labels and shifts is at most
$R^C(e^{-R^{b_1}/10}+\epsilon)$. On the remaining set the error in
\eqref{uniform:initial} is bounded by
\[
 2e^{-2R^{b_1}/5}+C\epsilon e^{R^{b_1}/10}+C e^{-R^2}
 \le e^{-R^{b_1}/4},
\]
where the last term on the left accounts for the approximation.

For the application at all roots, map the exceptional set for
\eqref{uniform:initial} into $(E,\psi)$ by
$(\sigma,\psi)\mapsto(\lambda_i(\sigma,\psi),\psi)$ for each
centered label. By the uniform Lipschitz bound the total measure
of these images is at most $CR e^{-R^{b_1}/20}$. Hence for
a.e.\ $E$, Chebyshev's inequality and dyadic summation allow us
to exclude a set of $\psi$ of measure at most $e^{-R^{b_1}/50}$
at all sufficiently large scales. Every crossing label starts
within $C\epsilon<\sqrt\epsilon$ of $E$ by min-max. Thus
\eqref{uniform:initial} and \eqref{uniform:root} imply that all
crossings have the same sign and
$|\partial_\sigma\lambda|\ge e^{-R^{b_0}}/2$ throughout the
offset interval for these labels. The nearest label must cross
since $e^{-R^c}=o(\epsilon e^{-R^{b_0}})$.

\paragraph{A Dirichlet condition at the target.}
Fix $0<\lambda_*<c_*/4$ and use $e_{\mathrm D}=(0,1)^{\mathsf T}$
for the Dirichlet line. For each large integer $\ell$, for the
transfer $G$ between the endpoints of $[0,\ell]$ or any integral translate
in either orientation, we use the test
\begin{equation}\label{uniform:dir}
              \|G e_{\mathrm D}\|\ge e^{-\lambda_*\ell}\|G\|.
\end{equation}
We claim that for almost every energy and every sufficiently large
$\ell$ the set of phases failing \eqref{uniform:dir} has a
semialgebraic cover of complexity $\ell^{O(1)}$ and measure at
most $e^{-\ell^{a_1}}$ for some $a_1>0$. It suffices to treat
$[0,\ell]$ in both orientations, since integral translates only
translate the phase sets. By approximating the matrix entries to
accuracy $e^{-\ell^2}$ and testing at an intermediate threshold,
we can take the cover inside
$\{\|G e_{\mathrm D}\|<e^{-\lambda_*\ell/2}\|G\|\}$. Here we used
$\det G=1$ and $\|G\|+\|G^{-1}\|\le e^{C\ell}$.

The part with $\|G\|<e^{c_*\ell}$ is estimated by
\eqref{fm:line}. On the remaining part the projection of
$e_{\mathrm D}$ onto the expanding right singular line has norm
at most $e^{-\lambda_*\ell/2}$. Thus the solution starting from
a unit vector on the contracting line has initial Dirichlet
mismatch $O(e^{-\lambda_*\ell/2})$ and terminal Cauchy norm at
most $e^{-c_*\ell}$. Correcting the two boundary values by smooth
lifts as in the proof of \eqref{parallel:jensen} gives a Dirichlet
quasimode of norm bounded below by observability and residual at
most $C e^{-\lambda_*\ell/2}$. In particular $E$ lies within
$C e^{-\lambda_*\ell/2}$ of the Dirichlet spectrum. For each phase
the length of this energy set in $J$ is at most
$C\ell e^{-\lambda_*\ell/2}$. The claim follows by Fubini,
Chebyshev's inequality and summation over $\ell$.

\paragraph{Transport between auxiliary coordinates.}
Start at left phase
$(\sigma-k\Omega,\psi-k\eta')$ and end at
$(\sigma-k\Omega,\psi_k)$, ignoring the horizontal offset for now.
Move the auxiliary coordinates one at a time in their fixed order
along circle arcs of length at most one. All requirements on an
arc may be imposed on the entire coordinate circle. We verify
\eqref{parallel:sides} along this piecewise path for both offsets.
At the final phase with zero offset also require
\eqref{uniform:dir} for the inward transfers of length $\ell$ at
both ends. We prove that outside the asserted auxiliary exceptions,
for every $\sigma$ a fraction $1-o(1)$ of $k$ admit suitable offsets
and meet the final tests. The offsets may depend on $k$.
When there are no auxiliary coordinates the path is constant and
the same bounds follow by the ordinary phase estimates interpreted
on the first circle.

For the short lengths $\ell\le m<m_0$ and a fixed arc, consider
the failure set in the phase at which the length-$m$ transfer starts.
Use the semialgebraic cover of \S\ref{sec:parallel} with the
corresponding unit coordinate vector as direction. Its complexity
is $\le C m^C$ and its measure $\le e^{-m^{a_2}}$ for some $a_2>0$,
by \eqref{shadow:bound}. The cover includes the entire circle of
the moving coordinate whenever failure occurs somewhere on it.
Equivalently take the projection that forgets this coordinate and
then its full inverse image. Use translations by $(R-m)(\Omega,\eta')$
for the right-end tests, which preserve the bounds. Include the
two final test covers from \eqref{uniform:dir} with the analogous
translations. All these statements on energy hold simultaneously
by $\rho\ll\dd E$.

For $\psi_k=\psi'-k\eta'$, at any arc the already moved coordinates
are $\psi'_j-k\eta'_j$ and the other fixed coordinates are
$\psi_j-k\eta'_j$. Both the first coordinate and all these fixed
coordinates follow the same shift $-k(\Omega,\eta')$ on the
corresponding subtorus. Since the moving coordinate is free we
may insert any value there with that same shift. Hence the short
tests fail for only $o(R)$ choices of $k$ by the grid discrepancy
argument, uniformly in initial and target auxiliary coordinates and
both offsets.

For $\psi_k=\psi'$, the already moved coordinates instead have fixed
values $\psi'_j$. Slice each short cover at those coordinates.
Outside a set of $\psi'$ of measure at most $e^{-m^{a_2}/2}$ the
resulting set has measure at most $e^{-m^{a_2}/2}$ by Fubini and
Chebyshev. Decrease $a_2$ first to include the final length-$\ell$
tests as well, for which all auxiliary coordinates are fixed.
Apply discrepancy in the remaining coordinates, which always
include the first. The Diophantine estimate holds for every coordinate
subvector by inserting zero coefficients. The slice complexities
are still bounded by $C m^C$. In both cases the error for one test
is bounded by
\[
           C R^{C\kappa-\eta}+C R^{d\eta-\eta_0},
\]
uniformly in all values of the retained fixed coordinates. There
are only $O(R^\kappa)$ tests. Choose $\eta$ and then $\kappa$ as
in \S\ref{sec:parallel}. Summing these errors gives $o(1)$.
The total $\psi'$ exclusion from the slices is at most
$C R^\kappa e^{-\ell^{a_2}/2}$.

We then turn to $m_0\le m\le R$. For fixed $k$ take independent
uniform variables $z,\psi,\psi'$ and replace $\sigma+s_\pm$ by
$z$. On each arc the fixed auxiliary coordinates are translates
of distinct coordinates of the two independent vectors. Thus
for either choice of target the measure of failure somewhere on
the arc is at most $Cm^C e^{-m^{a_0}}$ by \eqref{shadow:bound},
since the moving coordinate ranges over a full circle. Summing
over all $k,m$, arcs, endpoints and targets, we obtain a total
measure bounded by $CR^C e^{-R^{\kappa a_0}/C}$.

Let $u_R=e^{-R^{\kappa a_0/2}}$. The last bound is $o(u_R^3)$.
Applying Fubini and Chebyshev twice, we may first exclude a set
of $\psi$ of measure at most $u_R$, then for each remaining $\psi$
a set of $\psi'$ of measure at most $u_R$, so that the excluded
length in $z$ is at most $u_R$. As $u_R/\epsilon=o(1)$, the
lost proportion on either offset interval is $o(1)$ uniformly
in $\sigma$. Combining with the short tests and averaging in
both offsets proves the assertion for a fraction $1-o(1)$ of
the $k$'s. All auxiliary exceptions are bounded by $e^{-R^b}$
for $b$ sufficiently small.

\paragraph{Prescribing the final boundary lines.}
Apply the crossing transport of \S\ref{sec:parallel} to
this continuous path. At the final zero offset, the length-$\ell$
matrix has norm $\ge e^{c_*\ell}/2$ by the edge bounds and
$O(\epsilon e^{C\ell})$ perturbation, at both ends. By
\eqref{uniform:dir} the angle of its smaller line to the Dirichlet
line is at least $e^{-\lambda_*\ell}/2$. In fact if the angle is
$\vartheta$, then
$\|G e_{\mathrm D}\|/\|G\|\le |\sin\vartheta|+\|G\|^{-2}$.
We may therefore interpolate the relative angles as in
\S\ref{sec:parallel}, beginning with the fixed family of
boundary lines and ending with the two Dirichlet lines. Throughout
the path the separation from the zero-offset contracting lines
of length $\ell$ can be taken at least $e^{-\lambda_*\ell}/3$.
The error in passing to the full contracting lines on either edge
is $O(e^{-c_*\ell})=o(e^{-\lambda_*\ell})$. Hence the projection
of the prescribed input onto the expanding line has modulus at
least $c e^{-\lambda_*\ell}$, so its image makes an angle at most
$C e^{-2c_*R+\lambda_*\ell}$ with the contracting line of the
inverse. In particular the two boundary conditions cannot match
on the vertical edges. The nonzero initial crossing number is
therefore preserved and the target admits a Dirichlet root
satisfying \eqref{uniform:transport}.

It remains to prove \eqref{uniform:mark}. The change of each inward
transfer of length $\ell$ from zero offset to the root is bounded
by $C\epsilon e^{C\ell}=o(1)$. Thus by \eqref{uniform:dir} the
expansion of $e_{\mathrm D}$ at either end is at least
$e^{(c_*-\lambda_*)\ell}/3$. Since $u$ vanishes at both endpoints,
its Cauchy data there are multiples of $e_{\mathrm D}$. Using unit
observability at $\ell$ and $R-\ell$ and $\|u\|_2=1$, we obtain
\[
 |h u'(0)|+|h u'(R)|\le C e^{-(c_*-\lambda_*)\ell}
 \le e^{-R^b}
\]
provided $b<b_1/2$ is sufficiently small.

\paragraph{A finite list in the first coordinate.}
Take any fixed finite number $m_*$ of the retained roots with
first coordinates pairwise separated modulo all $l\Omega$,
$|l|\le R$, by more than $5\epsilon$. For all sufficiently large
$R$ a common target $\psi'$ satisfies their transport assertions
and the Jensen bound \eqref{parallel:jensen}, since the total
exception is $o(1)+m_* e^{-R^b}$. Taking $\psi_k=\psi'$, we
obtain at least $cR$ distinct roots from each source, by the
Diophantine separation of $k\Omega$. If the same root were obtained
from two sources $\sigma,\widetilde\sigma$, then
\[
 \|\sigma-\widetilde\sigma-(k-\widetilde k)\Omega\|_\T
 \le4\epsilon,\qquad |k-\widetilde k|\le R,
\]
contrary to the separation. Hence $m_*cR\le CR$ by
\eqref{parallel:jensen}. Choosing the fixed integer $m_*>C/c$
shows that a maximal separated family has at most $M=m_*-1$
members for all sufficiently large $R$. By maximality we have
\eqref{uniform:list}. The loss $CR^{B_0/2}$ in the initial cutoff
affects only the starting scale, so $M$ and the exponents are
independent of $B_0$.
\end{proof}

\subsection{A common list of horizontal inverse derivatives}
\label{sec:table}

Continue on the energy set of Proposition~\ref{uniform:main}.
The horizontal derivative is $\partial=\partial_\sigma$.
The notation $v$ for a scalar velocity in the rest of the proof
means its first component. We write $\mathcal V(E)$ for the closed
support of this scalar under $\nu_E$. We work on compact intervals
$J\Subset U$, allowing an interior margin in all energy comparisons.

\begin{theorem}\label{table:main}
For $\rho$-almost every such $E$, the set $\mathcal V(E)$ has at
most $M$ elements (all nonzero) and contains elements of both signs.
Given a fixed positive $B_0$ and an integer $m\ge 3$, there are
$C>0$ and $\beta>0$ with the following properties for all large
dyadic $R$. There are at most $M$ representatives $z_g\in\T$,
carrying velocities $v_g\in\mathcal V(E)$ and real functions
$\theta_g$ in bounded lifts, such that
\[
 \theta_g(E)=z_g,\qquad
 |\theta_g'(E)-1/v_g|\le e^{-R^\beta},\qquad
 \|\theta_g\|_{C^m}\le R^C\quad (|s-E|\le R^{-C}).
\]
Outside a set of $\psi$ of measure $\le e^{-R^\beta}$, the following
holds at every centered root
\[
 \lambda_i(\sigma,\psi)=E,\qquad M_i\ge R^{-B_0},\qquad
 |\partial\lambda_i|\ge e^{-R^\beta}.
\]
For some $g$ and $l\in\Z$ with $|l|\le R$, its horizontal inverse
through order $m$ at $E$ agrees with $\theta_g+l\Omega$ to
$e^{-R^\beta}$ in each entry, with values compared modulo one.
The representatives and coefficients may depend on $E,R$ but are
chosen independently of the phase of the sample. Given the energy,
by taking $B_0$ sufficiently large the list includes every velocity
for all sufficiently large scales.
\end{theorem}

\begin{proof}
The first task is to pass from the estimate for the values in
\eqref{uniform:list} to one for the derivatives of the inverses.
For two roots chosen at different auxiliary phases we do this by
transporting both roots to a common phase. We then identify the
velocities of the representatives by means of \eqref{one:tv}.

Let $b,b_0,b_1$ be as in Proposition~\ref{uniform:main} and let
$\varepsilon=e^{-R^{b_1}}$. We may take $b_0,b$ smaller than
$\gamma/8$ in \eqref{one:tv}, with $0<b<b_0$. For a.e.\ $E$
and all sufficiently large dyadic $R$ we further restrict the
roots in \eqref{uniform:root} by excluding sets of auxiliary
coordinates of measure at most $e^{-R^{b'}}$ for some $b'>0$.
In the integrated estimates we first use Lebesgue measure in $E$
and then the absolute continuity of $\rho$.

\paragraph{Comparing roots at two auxiliary phases.}
We use the centered interval, $[0,R]$ and all translates
$[-k,R-k]$ in Proposition~\ref{uniform:main}. For each label
at a fixed auxiliary phase, the image of the horizontal set
$\{|\partial\lambda|\le e^{-R^{b_0}}\}$ has length at most
\[
 \int_{\{|\partial\lambda|\le e^{-R^{b_0}}\}}
              |\partial\lambda|\dd\sigma\le e^{-R^{b_0}} .
\]
This includes the case of a constant label, whose image has
measure zero. Integrating in $\psi$ and summing over the labels
and intervals, we find that outside a set of pairs $(E,\psi)$
of measure $O(R^C e^{-R^{b_0}})$ every horizontal root at $E$
has $|\partial\lambda|>e^{-R^{b_0}}$.

On this regular part use the horizontal inverse branches in
the variable $s$ near $E$. The ordered algebraic approximations of
\S\ref{sec:partners} give errors $\le e^{-R^{3/2}}$ through
any fixed order on the inverse jets at $E$. To see this, approximate
the characteristic determinant on fixed boxes to error $e^{-R^5}$
with degree $O(R^5)$, including the prescribed derivatives.
The implicit energy derivative bounds cost $e^{O_m(R)}$ at a real
root. A horizontal derivative of size at least $e^{-R^{b_0}}$
persists up to a factor two on a radius $e^{-C R}$ by the bound
for second derivatives, using $b_0<1$. The approximating level
therefore attains $E$ within $e^{-2R^2}$ and inverse differentiation
costs at most $e^{O_m(R)}$ again. Use overlapping lifts for points
on chart faces. All regular algebraic inverse branches have polynomial
complexity by decomposition with the energy variable first. This
can be done on each fixed auxiliary slice, with uniform degree bounds.

For any two of these problems at auxiliary phases $y,y'$ compare
the inverses $\theta,\widetilde\theta$ with shifts $|r|\le 5R$.
Except on a set of triples $(E,y,y')$ of measure
$\le e^{-R^{b_0}/2}$ we have
\begin{equation}\label{table:links}
 \|\theta(E)-\widetilde\theta(E)-r\Omega\|_\T\le 20\varepsilon
 \ \Longrightarrow\
 |\theta^{(j)}(E)-\widetilde\theta^{(j)}(E)|
 \le e^{-R^{b_1}/2}\quad (1\le j\le m).
\end{equation}
Indeed, on each pair of fixed slices apply Lemma~\ref{jet:small}
in the energy variable to the successive derivatives of the
difference of the lifted algebraic inverses. The thresholds at
orders $0\le j\le m$ are
\[
 T_j=30\varepsilon\exp\big(jR^{b_1}/(4m)\big),\qquad
 T_m=30e^{-3R^{b_1}/4}.
\]
The loss over the polynomially many lifts, charts and shifts is
at most $C_mR^C e^{-R^{b_1}/(4m)}$. Including the regularity
exclusions and the errors $e^{-R^{3/2}}$ in the inverse jets
proves \eqref{table:links}. Repeating the slicing in $E$ with
$y'=y$ fixed gives the same estimate for the exceptional set in
$(E,y)$. This separate estimate on the diagonal is needed since
the product measure bound alone gives no control there.

\paragraph{A common target for two sources.}
By Fubini and Chebyshev's inequality, for a.e.\ $E$ and all large
dyadic $R$ the diagonal exclusion has measure at most
$e^{-R^{b_0}/8}$ in the auxiliary phase. Moreover, after excluding
a set of $y$ of measure at most $e^{-R^{b_0}/8}$, the exceptional
set of $y'$ in \eqref{table:links} for $(E,y,y')$ has measure at
most $e^{-R^{b_0}/8}$. Indeed both losses in energy are bounded
by $C e^{-R^{b_0}/4}$, summable over dyadic $R$. Include the
regularity exclusions and intersect the allowed source sets with
those of Proposition~\ref{uniform:main}. For each retained $y$,
outside a set of $y'$ of measure at most $e^{-R^{b'}}$ for some
$b'>0$, we can simultaneously use the transport, the comparison
from $y$ to $y'$ and the diagonal comparison at $y'$. We may
decrease $b'$ in what follows.

Consider any two retained centered roots with horizontal coordinates
$\sigma_1,\sigma_2$ (at possibly different auxiliary phases) and
horizontal inverses $\vartheta_1,\vartheta_2$. Suppose that
$\|\sigma_1-\sigma_2-l\Omega\|_\T\le5\varepsilon$ for some
integer $|l|\le R$. Choose a common allowed target $\psi'=y'$ and use
$\psi_k=y'$ in \eqref{uniform:transport}. Obtain two roots for
$[0,R]$ at this same auxiliary phase, with coordinates $a_1,a_2$
and transport indices $k_1,k_2$. Then
\[
 \|a_i-\sigma_i+k_i\Omega\|_\T\le 2\varepsilon,\qquad
 \|a_1-a_2-(l-k_1+k_2)\Omega\|_\T\le9\varepsilon.
\]
Since $|l-k_1+k_2|\le 3R$, we can apply \eqref{table:links}
to the two inverses at the target with this shift. Applying
\eqref{table:links} also to each source and its image and adding
the three errors, we obtain
\begin{equation}\label{table:pair}
 |\vartheta_1^{(j)}(E)-\vartheta_2^{(j)}(E)|
          \le 3 e^{-R^{b_1}/2},\qquad 1\le j\le m.
\end{equation}
The target may depend on the pair. Thus \eqref{table:pair} holds
for every such pair of retained sources, even if the two sources
are selected after the exceptional sets have been removed.

\paragraph{Polynomial bounds at a target.}
For almost every $E$, outside $o(1)$ of the target phases, all
horizontal roots for $[0,R]$ have genuine inverses with $C^m$
norm at most $R^C$ on $|s-E|\le R^{-C}$, in suitable bounded lifts.
Fix an integer $K\ge 6$. At fixed auxiliary phase
the image under any label of the set
$|\partial\lambda|\le R^{-K}$ has length at most $R^{-K}$,
by integrating its absolute derivative there. There are $O(R)$
labels meeting the window. Off a horizontal phase set of length
$O(R^{-K-3})$ all the labels have derivatives through order $m$
bounded by a fixed power of $R$ on a neighborhood of radius $R^{-C'}$.
Indeed apply Lemma~\ref{jet:small} to the algebraic approximants
successively starting with the uniform bound on first derivatives,
using a sufficiently large power of $R$ as multiplier. Take the
$R^{-C'}$ enlargement of the exceptional intervals and chart
boundaries (polynomially many) and transfer the estimates to
the true labels. The degree bounds in Lemma~\ref{jet:small} are
uniform in the auxiliary phase. Hence the number of intervals
and the measure estimate admit uniform bounds on almost every
horizontal slice. The image of
the excluded phase set under all labels has length $O(R^{-K-2})$
by the first derivative bound. Integrating in the auxiliary phase,
the exceptional $(E,\psi)$-measure is $O(R^{1-K})$. Thus the set
of energies with auxiliary exceptions larger than $R^{-1}$ has
length $O(R^{2-K})$, summable on the dyadic scales. On the retained neighborhoods shrink
the radius by a further inverse power to preserve a derivative of
magnitude at least $R^{-K}/2$. The intermediate value theorem and
implicit differentiation now give the claimed inverse bounds.

Consequently for any retained source we can also use a target with
these polynomial bounds. If the transported root there has inverse
$\vartheta$ with $\vartheta(E)=a$, the function
$\sigma+\vartheta(s)-a$ has value $\sigma$ at $E$ in the chosen
lift and its derivatives of positive order through $m$ differ from
the source inverse derivatives by at most $e^{-R^{b_1}/2}$ by
\eqref{table:links}. This construction will give $\theta_g$ once
the sources are selected.

\paragraph{Detection of the sample velocities.}
The joint measure on $(E,\psi)$ in the present energy set is
absolutely continuous by Lemma~\ref{one:local} and nonvanishing
of the first component of the sample velocity. Thus all the
summable auxiliary exclusions at almost every energy can be
imposed eventually on almost every sample. The phase marginal
bound allows the ordinary phase estimates simultaneously.
We give the details ensuring that real samples supply centered
roots.

Fix a sample with a solution satisfying \eqref{jet:growth}.
As in the proof of \eqref{shadow:root}, two good cuts well inside
$[-R,R]$ and projection onto its Dirichlet levels within
$e^{-R^a}$ of $E$, for a sufficiently small fixed $a>0$, give
at least one level satisfying
\[
       |\lambda_i(\sigma,\psi)-E|\le e^{-R^a},\qquad
                         M_i(\sigma,\psi)\ge R^{-C_1}.
\]
Indeed the cut solution has norm at most $C_P R^{p+1/2}$ and its
central cell norm is bounded below. Let $w$ be its normalization
and $\Pi$ the projection onto the indicated levels. For $a$ smaller
than both the cut and thin-fiber exponents, $\|(1-\Pi)w\|_2$ is
exponentially small. By Cauchy--Schwarz,
\[
 c_P R^{-p-1/2}\le \|{\bf1}_{[0,1]}\Pi w\|_2
 \le\Big(\sum_{|\lambda_i-E|\le e^{-R^a}} M_i\Big)^{1/2}.
\]
Since the sum has $O(R)$ terms, we may take $C_1>2p+2$.
At almost every input phase, each such label satisfies
\[
              \partial\lambda_i(\sigma,\psi)=v_x+o(1)
\]
in the scalar convention of this subsection. Compare its algebraic
approximant to the tracking selection at threshold $3e^{-R^a}$
using Lemma~\ref{jet:small} with a sufficiently large polynomial
multiplier, then use \eqref{jet:tail}. These exclusions are over
all labels and selections with the fixed growth bounds, before
choosing the energy. Also on an inverse-power horizontal neighborhood
all second derivatives of these levels and first derivatives of
the masses are bounded by a power of $R$. In fact, we apply
Lemma~\ref{jet:small} to the bounded first derivatives and masses
with a multiplier $R^K$ large enough to make the exceptional
measure $O(R^{-3})$. On a horizontal slice there are at most
$R^{C_K}$ exceptional intervals and chart boundaries. Enlarging
them by $R^{-C_K-4}$ costs at most $O(R^{-4})$ more in phase. Since $v_x\ne0$,
the level therefore attains $E$ within $O_{x,E}(e^{-R^a})$ horizontally,
with derivative still $v_x+o(1)$ and mass at least $R^{-C_1}/2$.
This is a root in \eqref{uniform:root} for any sufficiently large
fixed $B_0$. All these assertions can be made simultaneously for
integer $B_0$ and integer growth bounds.

We now prove that $\#\mathcal V(E)\le M$. By disintegration, for
a.e.\ retained $E$ the previous construction works on a set of
full $\nu_E$-measure. Suppose that $M+1$ samples in this set have
distinct velocities. Choose common integer growth and mass bounds
for these samples. At each sufficiently large $R$ take a maximal
family of retained sources separated by more than $5\varepsilon$
modulo the shifts $l\Omega$, $|l|\le R$. By the counting argument
of Proposition~\ref{uniform:main} there are at most $M$ members,
independently of the bounds just chosen. Maximality assigns every
source to one of these members within $5\varepsilon$ modulo an
allowed shift. Thus two of the $M+1$ samples have a common
representative. Applying \eqref{table:pair} twice, we obtain a
difference of at most $6e^{-R^{b_1}/2}$ between their inverse
first derivatives. This is impossible for large $R$ since the
$M+1$ limits are distinct reciprocal velocities.

Consequently the support $\mathcal V(E)$ consists of at most $M$
realized nonzero velocities. Since their conditional mean is zero
by Proposition~\ref{pr:partner}, both signs must occur.

\paragraph{Identifying all relevant centered roots.}
For the prescribed $B_0$ we now make a further summable exclusion
in $\psi$ at almost every $E$, so the estimate is uniform even at
roots selected by later tests. We set $a_R=e^{-R^{b_0}}$. Cover the
bounded scalar velocity range with $|v|\ge a_R$ by intervals on
which smooth bumps equal one, with supports of diameter at most
$a_R/2$ in $|v|\ge a_R/2$. Use $O(1/a_R)$ bumps with values in
$[0,1]$ and first derivatives bounded by $C/a_R$. Multiply by a
fixed energy cutoff supported in $U$ and equal to one on $J$.
As functions of the full velocity the bumps depend on its first
coordinate. The bounds in Lemma~\ref{one:local} hold since
$b_0<\gamma/8$.

Apply \eqref{one:tv} with output $(E,\psi)$ to all these cutoffs
$c$. On regular roots the finite density is
\[
 D_R^c(E,\psi)=
     \sum_{i,\ \sigma:\lambda_i(\sigma,\psi)=E}
       \frac{M_i(\sigma,\psi)c(E,\partial\lambda_i(\sigma,\psi))}
            {|\partial\lambda_i(\sigma,\psi)|},
\]
where zero-velocity terms are omitted. This follows by change of
variables on the horizontal circle. For each cutoff the limiting
density vanishes almost everywhere on the set where its velocity
support misses $\mathcal V(E)$, by disintegration in $E$ and
nonnegativity. These statements involve only a countable collection
of cutoffs. By \eqref{one:tv} and Chebyshev's inequality the set
where any density differs from its limit by more than
$e^{-c_1 R^\gamma/2}$ has measure at most
$C a_R^{-1}e^{-c_1R^\gamma/2}$ in $(E,\psi)$. Applying Chebyshev
in $E$ once more costs at most $C a_R^{-1}e^{-c_1R^\gamma/4}$,
which is summable since $b_0<\gamma$. Thus for a.e.\ $E$ and all
large dyadic $R$ we exclude at most $e^{-c_1R^\gamma/4}$ in
auxiliary measure. For a bump equal to one at any remaining root
in \eqref{uniform:root}, its limiting density is bounded below by
\[
 \frac{R^{-B_0}}{1+\|\partial_\sigma V\|_\infty}
     -e^{-c_1R^\gamma/2}>0 .
\]
Its support must therefore meet $\mathcal V(E)$, which proves
\begin{equation}\label{table:support}
          \dist(\partial\lambda_i,\mathcal V(E))\le a_R/2 .
\end{equation}
Lebesgue null energy exceptions throughout are also $\rho$-null.

\paragraph{Selection and transport of the representatives.}
We again take a maximal separated family after all the exclusions.
For each representative $(z_g,y_g)$ let $v_g$ be the element of
$\mathcal V(E)$ nearest to its horizontal derivative. The choice is
unique for large $R$ by \eqref{table:support} and finiteness. With
$\vartheta$ the inverse at a target having the polynomial bounds,
let
\[
 \theta_g(s)=z_g+\vartheta(s)-\vartheta(E).
\]
Since $\min_{v\in\mathcal V(E)}|v|>0$, taking reciprocals in the
comparison with $v_g$ costs only a constant depending on $E$.
Thus by \eqref{table:support} and \eqref{table:links},
\[
 |\theta_g'(E)-1/v_g|\le e^{-R^{b_1}/2}+C_E a_R.
\]
For a root assigned to $g$, the error in each derivative of positive
order through $m$ is at most $4e^{-R^{b_1}/2}$ by
\eqref{table:links} and \eqref{table:pair}. The error in value is
at most $5\varepsilon$ modulo the appropriate shift by maximality.
Taking $\beta>0$ smaller than $b_0,b_1$ and all the exponents of
the auxiliary exclusions proves the desired bounds. The threshold
$e^{-R^\beta}$ only restricts the family of roots. For each of the
finitely many velocities take a witnessing sample in the conditional
full-measure set above, now also imposing the last auxiliary
exclusions for every positive integer mass exponent. Their centered
roots force representatives of those same velocities eventually,
by \eqref{table:pair} and the fixed separations. Increasing $B_0$
as necessary gives the last assertion. For noninteger mass
exponents the same conclusions hold by running the estimates for
the prescribed exponent, or by imposing the exclusions for its
integer ceiling and then choosing the maximal family from its own
retained roots.

In particular each $y_g$ is an allowed source for
\eqref{uniform:transport} and \eqref{table:links} outside an
exception of size at most $e^{-R^\beta}$ in the target $y'$,
decreasing $\beta$ once more. This also gives the comparison with
a transported mark in the second choice of
\eqref{uniform:transport}. In site coordinates its interval is
$[-k,R-k]$ and its horizontal inverse at $y'$ is the target
inverse shifted by $k\Omega$. Its value at $E$ differs from $z_g$
modulo one by at most $2\varepsilon$. Applying
\eqref{table:links} with this translated interval and zero shift
compares all its positive-order derivatives through $m$ at $E$
with those of the retained source. This uses no regularity
assumption on a subsequently chosen pair $(y_g,y')$ beyond the
indicated target exclusion.

For precision, all lists can be taken measurable in the completed
energy measure, independently of the phase of the sample.
The finite-interval root relations, separations, transport tests
and inverse bounds have Borel descriptions. For instance the
ordered levels and normalized masses are continuous, isolated
regular roots are enumerated on countably many rational coordinate
arcs of strict monotonicity and inequalities throughout compact
intervals can be tested on countable dense subsets. For transport
one can also project the closed conditions on the compact target
circle for each of finitely many indices. The exclusions formed
by section measures are measurable by Fubini, using Borel versions
of the conditional laws and densities. Taking Borel null covers
of exceptional sets is harmless. For each $r\le M$ use the relation
of $r$ retained separated source roots together with admissible
target witnesses for their polynomial inverse bounds and comparisons.
Its projection on energy is analytic and hence universally measurable.
On the set where $r$ is maximal, select such a tuple using the
Jankov--von Neumann measurable selection theorem applied to the
relation before restricting to that set. An empty list is used when
there is no source. Nearest elements of the finite support can be
selected measurably since the measure of each rational interval is
measurable in $E$. Inverting the chosen monotone branches and
correcting their constants preserves measurability. Equivalently
one can use Borel versions of the resulting finite data after
removing a null set of energies, simultaneously for countably
many scales and parameter choices.
\end{proof}

\section{Moving phases and the ordering of coincidences}\label{part:6}

Building on the horizontal inverse branches of Section~\ref{part:5}, we now control resonances along moving one-dimensional phase slices with auxiliary coordinates. We establish moving-phase growth tests (Proposition~\ref{mov:main}), construct a deterministic list of distant peaks (Theorem~\ref{cmp:main}) and prove an ordering theorem for possible coincidences of local energy branches (Theorem~\ref{one:order}).

\subsection{Tests at moving phases with auxiliary phase coordinates}
\label{sec:moving}
We work in coordinates $(\sigma,\psi)\in\T\times\T^{d-1}$ with frequency
$(\Omega,\eta')$ in a compact interval $J\Subset U$ and restrict
attention to the energies for which the conditional velocities lie on
the first coordinate axis. Thus each coordinate direction in $\psi$
lies in $\ker A_E$. We write $\partial$ for differentiation in $\sigma$.
Translations of $\psi$ must be included even though our perturbations
will only change $\sigma$.

\paragraph{The inputs from the table at the original energy.}
For clarity we state explicitly the properties used. Take a sufficiently
large fixed $B_0$. For the centered Dirichlet problem on $[-R,R]$
write $\lambda_i$ for the ordered eigenvalues and $M_i$ for the
squared $L^2$ masses of their normalized modes on $[0,1]$.
At the original energy $E$ use a list of inverse functions
$\theta_g(s)$ and signed nonzero speeds $v_g$, with
\[
 \theta_g'(E)=1/v_g+O(e^{-R^\beta}),\qquad
 \|\theta_g\|_{C^m}\le R^C
 \quad\text{on } |s-E|\le R^{-C}.
\]
Bounded lifts are used for circle coordinates. The speed magnitudes
are bounded above and away from zero. At every root
\begin{equation}\label{mov:input}
 \lambda_i(u,y)=E,\qquad M_i(u,y)\ge R^{-B_0},\qquad
 |\partial\lambda_i(u,y)|\ge e^{-R^\beta}
\end{equation}
outside a set of auxiliary phases $y$ of measure at most $e^{-R^\beta}$,
the inverse in $u$ at fixed $y$ has Taylor data at $E$ through order
$m-1$ within $e^{-R^\beta}$ of those of
$\theta_g(s)+l\Omega$ for some $g$ and $l\in\Z$, $|l|\le R$.
For the value this is understood modulo one. The bounds are used on
countably exhaustible sets. The same proof works with any fixed power
of $R$ in place of the bound on $|l|$.

Let $R$ run through the large dyadic integers. Use a fixed finite
family of tests $S_R^{P,p}$ (including $(2,0)$) and any prescribed
polynomial number of Dirichlet intervals with integer endpoints in
$[-R^4,R^4]$ and lengths at least one. Include the centered interval
and all lower labels up to the enlarged energy window. One may include
all such intervals. All constants in polynomial factors below can
depend on the fixed tests and on the number of derivatives.

\begin{proposition}\label{mov:main}
Fix $H>1$, an integer $m>3H+10$ and a sufficiently small constant
$a>0$ depending on $m$. Choose $0<\xi,\epsilon$ with
$\xi+\epsilon<a/8$. Let $S$ be a prescribed scale satisfying
\[
  c R^{1/B}\le \log S\le C R^{1/B},\qquad
  q=S^{1-\xi/2}\text{ a convergent denominator of }\Omega.
\]
Take $B$ sufficiently large as specified below. We write $\rho_0=S^{-1+\xi}$.
At each $R$ allow a polynomial number of such scales, prescribed
independently of the sample. For each $E$ allow a list of
$R^{O(1)}$ pairs $(u_0,n)$, $u_0\in\T$, $n\in\Z$, independent of
$\psi$, chosen measurably. No size restriction on $n$ is needed.

For almost every retained energy and almost every $\psi$, the
following holds for all sufficiently large $R$. It holds simultaneously
for the indicated lists and for every integer $|k|\le 4S^{1+\epsilon}$.
We set
\[
 y=\psi+(n+k)\eta',\qquad
 \|u-u_0-(n+k)\Omega\|_{\T}\le C_0\rho_0,\qquad
 |s-E|\le C_0\rho_0 ,
\]
with fixed $C_0$. Suppose $((u,y),s)$ passes one of the tests.
For some $g,l$ in the table comparison one has
\begin{equation}\label{mov:conclusion}
 \|u-\theta_g(s)-l\Omega\|_\T\le S^{-H}.
\end{equation}
Every listed Dirichlet label $b$ with $|b(u,y)-s|\le e^{-R^{a_0}}$
satisfies $\partial b(u,y)=v_g+o(1)$ for this same $g$. For every
listed label, including the lower labels regardless of energy
distance, the second $\sigma$ derivative is bounded by $S^{2a}$.
Here $a_0>0$ is fixed below the thin-fiber and good-cut exponents.
All error bounds are uniform in these choices.
The almost-everywhere assertion applies in particular to the joint
spectral measure, by absolute continuity in $(E,\psi)$.
\end{proposition}

\begin{proof}
We first reduce the assertion to a statement about a centered
eigenvalue. The difficulty in applying Theorem~\ref{table:main} is
that the energy of the test may vary with the translate. We shall
show that the centered eigenvalue can be continued horizontally
back to $E$ with a quantitative bound on the inverse derivatives.

\paragraph{Scale hierarchy guide.}
At the prescribed scales we have
\[
 1\ll R\ll q\ll S\ll S^{1+\epsilon},\qquad
 \rho_0\ll S^{-6a}\ll S^{-4a}\ll S^{-3a},
\]
where consecutive ratios tend to zero. The test is imposed at
length $R$. We count the translates up to $4S^{1+\epsilon}$ in
blocks of $q$ consecutive integers. The phase and energy errors
are of order $\rho_0$, while the two intermediate radii are used
to vary the transverse coordinates and solve the level equation
inside the ball of derivative control of radius $S^{-3a}$.

As in the proof of \eqref{shadow:root}, we take good cuts on both
sides of zero with local length $\lfloor R^\zeta\rfloor$ for
$\zeta>0$ sufficiently small. A test supplies a normalized solution
with a polynomial growth
bound, so after cutoff and normalization the residual is at most
$e^{-cR^\zeta}$ and the norm on $[0,1]$ is at least $R^{-C_1}$.
Projection onto the modes within $e^{-R^{a_2}}$ of $s$, with
$a_0<a_2<\zeta$, changes the norm by $o(R^{-C_1})$. By Cauchy--Schwarz
and free comparison there is a centered label $\lambda_i$ satisfying
\begin{equation}\label{mov:anchor}
 |\lambda_i(u,y)-s|\le e^{-R^{a_2}},\qquad
 M_i(u,y)\ge 4r,\qquad r=R^{-B_0},
\end{equation}
with $B_0$ sufficiently large and fixed. The proof below only needs
\eqref{mov:anchor}.

\paragraph{Excluding small full gradients by energy.}
Use the semialgebraic approximations of the actual ordered Dirichlet
labels and masses with errors at most $e^{-R^2}$ through order $m+1$,
in a fixed enlarged range. This is obtained by increasing the fixed
power in the polynomial approximation of the characteristic functions.
Chart margins and a bounded enlargement of the energy window account
for the Lipschitz motion of true labels under phase variation.
For clarity, in constructing covers below we may discard spurious
roots as follows. Use $N=3R^4$ in the characteristic function
approximation and keep only real polynomial roots with absolute
energy derivative of the approximating polynomial at least $e^{-N^2}$.
Every genuine mode has such an approximant by the derivative lower
bound at a true root. Conversely at any retained root, the true
characteristic function is at most $e^{-N^4}$ in modulus, its
derivative has modulus at least $e^{-N^2}/2$ and its second derivative
is bounded by $e^{CN}$. The two values at distances $e^{-N^3}$ on
opposite sides therefore have opposite signs. The true root in
between has this approximant as its unique nearby polynomial root,
by the preceding simple-root estimates. Thus every retained value
is close to a true label, including in the covers used for integration
in energy.
We next estimate the measure of the energies for which the full
gradient may be small. For each centered approximant $b_0$ we claim
that the image of $\{|\nabla b_0|\le5S^{-a}\}$ in its chart is
covered by $R^C$ intervals of length at most $R^C S^{-a}$.
In fact, decompose the corresponding part of the graph into connected
smooth semialgebraic cells on which the root is simple. Any two
points in one cell can
be joined in it by a piecewise smooth path of polynomial complexity.
For example on a cylindrical cell lift a path in the base using the
graph or the midpoint of the two bounding graphs and add vertical
segments at the ends in a band. All coordinates are bounded and
there are only polynomially many monotone pieces, so the length
of its phase projection is at most $R^C$. Integrate the gradient
along this path. Enlarging the resulting energy cover by
$(C_0+2)\rho_0$ on either side costs a summable total length over
the scales. Thus, for almost every $E$, throughout the full phase
torus,
\begin{equation}\label{mov:grad}
       |\lambda_i-E|\le (C_0+1)\rho_0
              \quad\Longrightarrow\quad |\nabla\lambda_i|>4S^{-a}
\end{equation}
eventually. This exclusion precedes the choice of an orbit site.

\paragraph{Removing irregular phases only at possible encounters.}
At each scale define a semialgebraic set $D\subset\T^d$ of complexity
$R^C$, independent of $E$, of measure at most $R^C S^{-a}$.
We choose it so that on the ball of radius $S^{-3a}$ about every
point outside $D$, second derivatives of centered and listed labels
and first derivatives of centered masses are bounded by $S^{2a}$.
Higher label derivatives through order $m$ are bounded by $S^{2ma}$.
We also require at every point outside $D$,
\begin{equation}\label{mov:agreement}
 |b-\lambda_i|\le 2e^{-R^{a_0}}
 \quad\Longrightarrow\quad
             |\partial b-\partial\lambda_i|\le e^{-R^{a_0}/2}.
\end{equation}
Here and in the derivative bounds only labels in the indicated
enlargement need be considered.

To construct $D$, we first apply Lemma~\ref{jet:small} to the
derivatives of the approximating branches. Starting with the fixed
bounds on the first derivatives of the labels and on the masses,
we multiply the threshold by $S^a$ at each step. The resulting
bounds for second derivatives of labels and first derivatives of
masses are $O(S^a)$, while those for label derivatives of order
$j\le m$ are $O(S^{(j-1)a})$. The exceptional measure over all
comparisons is at most $R^CS^{-a}$. We include the $2S^{-3a}$
neighborhoods of the chart boundaries and of the boundaries of
all threshold sets. By the grid estimate preceding
\eqref{fm:sliding} the additional cost is at most $R^C S^{-3a}$.
This proves the asserted bounds on the whole ball after passing
back to the true labels. Finally, applying Lemma~\ref{jet:small}
to the differences with threshold $3e^{-R^{a_0}}$ and multiplier
$S^a$ gives \eqref{mov:agreement}, since
$3S^ae^{-R^{a_0}}+O(e^{-R^2})=o(e^{-R^{a_0}/2})$ by $Ba_0>1$.

Let $Z_E$ be the set of phases $(u',y)$ such that for some
$\|u-u'\|_\T\le C_0\rho_0$ one has $(u,y)\in D$ and
$|\lambda_i(u,y)-E|\le (C_0+1)\rho_0$ for some centered label.
Use the algebraic approximations with $(C_0+2)\rho_0$ in this
definition to obtain a semialgebraic cover, still called $Z_E$.
We write $\pi_y$ for projection to the auxiliary coordinates. Then
\begin{equation}\label{mov:fubini}
 \int_J |Z_E|\dd E\le R^C\rho_0 S^{-a},\qquad
 \int_J |\pi_y Z_E|\dd E\le R^C S^{-a}
\end{equation}
where bars on measurable sets denote Haar measure.
We prove the two estimates separately. On each horizontal fiber
$D_y$, the $C_0\rho_0$ enlargement increases the length by at most
$R^C\rho_0$ since $D_y$ has at most $R^C$ components. At a point
of this enlargement, the possible energies are within $C\rho_0$
of one of $O(R)$ true centered levels by the Lipschitz estimate.
Thus $\int_J|Z_E|\dd E\le R^C\rho_0(|D|+\rho_0)$. For the
projected set, fix $y$. The image of $D_y$ under each true
centered level is a union of at most $R^C$ intervals of total
length at most $C|D_y|$. Enlarging them by $C\rho_0$, summing
over the labels and integrating in $y$, we obtain
$\int_J|\pi_y Z_E|\dd E\le R^C(|D|+\rho_0)$. Both arguments
apply to the algebraic cover, since every retained polynomial
root is within $e^{-R^2}=o(\rho_0)$ of a true label. This proves
\eqref{mov:fubini} as $\rho_0=o(S^{-a})$.

Chebyshev and summation give, for almost every $E$ and all large
scales, $|Z_E|\le\rho_0 S^{-a/2}$ and $|\pi_y Z_E|\le S^{-a/2}$.
For each prescribed $(u_0,n)$ use translation invariance in the
auxiliary coordinates separately for each $k$. The measure of
initial $\psi$ for which some indicated translate hits $Z_E$ is at most
\begin{align*}
 &\int_{\T^{d-1}}\sum_{|k|\le 4S^{1+\epsilon}}
             \mathbf1_{Z_E}(u_0+(n+k)\Omega,y)\dd y\\
 &\hspace{8mm}\le R^C\left(S^{1+\epsilon}|Z_E|
              +(1+S^{1+\epsilon}/q)|\pi_yZ_E|\right)
 \le R^C S^{\xi+\epsilon-a/2}.
\end{align*}
To verify the first inequality, divide the $k$'s into blocks of
$q$ consecutive integers, completing the last block if necessary.
The convergent estimate places the $q$ points in a block within
$1/q$ of a translated grid of mesh $1/q$. Thus each interval $I$
in a horizontal fiber contains at most $q|I|+3$ points per block.
There are at most $R^C$ intervals in a nonempty fiber. Integrating
the constant term over $\pi_y Z_E$ and using $q=S^{1-\xi/2}$
gives the stated bound. Since $\xi+\epsilon<a/8$, the bound is
summable even after taking the prescribed polynomial unions.
By \eqref{mov:fubini} and Borel--Cantelli, no witness in
\eqref{mov:anchor} belongs to $D$ at sufficiently large scales.

\paragraph{A transverse derivative would contradict the segment bound.}
We now show that $|\partial\lambda_i(u,y)|>S^{-a}$. For $d=1$
this follows from \eqref{mov:grad}. Otherwise, supposing the
contrary, we obtain $|\partial_{y_j}\lambda_i|\ge c_d S^{-a}$
for some $j$, by \eqref{mov:grad}. In the ball of radius $S^{-4a}$
the variation of this derivative and of $M_i$ is at most
$C S^{-2a}=o(\min(S^{-a},r))$. Thus the derivative has constant
sign and modulus at least $c_d S^{-a}/2$, while $M_i\ge2r$.
Vary all the other coordinates in a ball of radius $S^{-6a}$.
By \eqref{mov:anchor} and the Lipschitz estimate the resulting
error in the energy is $O(\rho_0+S^{-6a})=o(S^{-5a})$. Varying
$y_j$ by $\pm S^{-4a}/2$ changes the energy in opposite directions
by at least $c_d S^{-5a}/4$. Hence $\lambda_i=E$ at an
intermediate point.

For any such point the mode at $E$, normalized to unit Cauchy norm
at zero, has polynomial growth bound in $R$ throughout $[-R,R]$
by the mass bound, unit observability and normalization.
At $l=\lfloor\sqrt R\rfloor$ the splitting inequality and the
uniform upper transfer bound thus give
$\log\|M_{[-l,l]}\|\le l L(E)+o(l)$ uniformly. Applying
Proposition~\ref{shadow:line} to the corresponding unit auxiliary
direction, with a threshold strictly between $L(E)/2$ and $L(E)$,
shows that the projection of this bad set along that coordinate
has measure at most $e^{-R^{b_1}}$ for some fixed $b_1>0$.
Here we can work on a smaller interval about $E$ on which the
chosen threshold is below the infimum of $L$, using a countable
cover. Translation by $-l(\Omega,\eta')$ does not change the
measure of the projection. Since a unit segment covers the entire
coordinate circle, the projection contains the ball just constructed.
It follows that
\[
 c S^{-6a(d-1)}\le e^{-R^{b_1}},
\]
which is impossible for $Bb_1>1$ in view of $\log S\le C R^{1/B}$.
This proves the lower bound on the horizontal derivative.

\paragraph{Returning to the table at exact energy.}
We return to the energy $E$ along the horizontal inverse $\theta$
of the centered label. For horizontal displacements at most
$S^{-4a}$ the derivative varies by at most $S^{-2a}$, so
$|\partial\lambda_i|\ge S^{-a}/2$ and $M_i\ge2r$ there. The
image therefore contains the interval of radius $S^{-5a}/2$
about $\lambda_i(u,y)$ and hence the whole interval
$|s'-E|\le(C_0+2)\rho_0$ by \eqref{mov:anchor}. Implicit
differentiation bounds the derivatives of $\theta$ through order
$m$ by $S^{C_m a}$, where $C_m$ depends only on $m$. We take
$a$ sufficiently small that $C_m a<1/4$ and $6a<1/2$. Moreover,
\eqref{mov:anchor} implies $|\theta(s)-u|\le2S^a e^{-R^{a_2}}$
in the local lift.
The auxiliary exceptions in \eqref{mov:input} cost at most
$R^C S^{1+\epsilon}e^{-R^\beta}$, by translation invariance for
each prescribed pair and each $k$. This is summable for $B\beta>1$.
Since $B\beta>1$ also implies $S^{-a}/2>e^{-R^\beta}$ for large
$R$, the root $(\theta(E),y)$ satisfies \eqref{mov:input}. We can
therefore compare its inverse through order $m-1$ with a single
$\theta_g+l\Omega$. Taylor's formula at $E$ implies
\[
 \|u-\theta_g(s)-l\Omega\|_\T
 \le C_m\left(S^a e^{-R^{a_2}}+ e^{-R^\beta}
                +(S^{C_m a}+R^C)(C_0\rho_0)^m\right)
 \le S^{-H}.
\]
Here $S^{C_m a}\rho_0^m=S^{C_m a-m(1-\xi)}=o(S^{-H})$ by the
choices of $m,a,\xi$. This proves \eqref{mov:conclusion}.
Since $\theta'(E)=1/v_g+o(1)$, the derivative
of $\lambda_i$ at $(\theta(E),y)$ equals $v_g+o(1)$. Returning to
$u$ changes this derivative by at most $C S^{3a}\rho_0=o(1)$.
For any listed $b$ with $|b-s|\le e^{-R^{a_0}}$ we have
$|b-\lambda_i|\le e^{-R^{a_0}}+e^{-R^{a_2}}\le2e^{-R^{a_0}}$.
Applying \eqref{mov:agreement} proves the velocity assertion with
the same $g$. The second derivative estimate for all listed labels
follows from the exclusion of $D$. This finishes the proof.
\end{proof}

\subsection{A static table and a deterministic list of distant peaks}
\label{cmp:section}

Continue with the tests and the centered masses in \eqref{mov:anchor}.
Let $a_{\rm f}$ be a common exponent of Lemma~\ref{jet:thin}. Take
\begin{equation}\label{cmp:powers}
 0<b<\min(a_{\rm f},a_2,\beta,1/2),\qquad B b>4,
\end{equation}
decreasing $b$ below all relevant error exponents. We set
\begin{equation}\label{cmp:scales}
 T=\lceil\exp(R^{1/B})\rceil,\qquad \delta_R=e^{-R^b}.
\end{equation}
\begin{lemma}\label{static:table}
For almost every retained $E$ and almost every $\psi$, at all
sufficiently large dyadic $R$, for $|j|\le4T$,
a test at $(u,\psi+j\eta',s)$ with $|s-E|\le\delta_R$ implies
\[
     \|u-z_i-l\Omega\|_\T\le e^{-R^{b/2}}
              \quad\text{for some }i,\quad l\in\Z,\quad |l|\le R.
\]
\end{lemma}
\begin{proof}
Fix an auxiliary phase $y$. We apply the polynomial approximation
in the proof of Proposition~\ref{mov:main} to the centered
eigenvalues and masses. Denote by $\lambda(w)$ and $D(w)$ the
corresponding approximants in the horizontal variable. By
semialgebraic decomposition we can divide their graphs into
$R^{O(1)}$ points and regular arcs according to the chart domains
and the inequalities
\[
 D>2r,\qquad |\partial\lambda|>\delta_R^{1/4}.
\]
We exclude the $10\delta_R$ neighborhoods of the point values,
the endpoint values (including one-sided limits) and the images
of the arcs with $|\partial\lambda|\le\delta_R^{1/4}$. By the
mean value theorem their total length is at most
$R^C\delta_R^{1/4}$.

By \eqref{mov:anchor}, the approximant at the test point has
$D(u)>2r$ and $|\lambda(u)-E|<2\delta_R$. Hence it belongs to a
retained arc whose image contains $[E-2\delta_R,E+2\delta_R]$.
The preimage of this interval has length at most
$4\delta_R^{3/4}$. The same ordered eigenvalue is tracked
throughout by uniqueness of the nearby root. Its values at the
two ends straddle $E$, so at some $w$ with
$|w-u|\le5\delta_R^{3/4}$ the true eigenvalue equals $E$,
its mass exceeds $r$ and its speed exceeds $\delta_R^{1/4}/2$
in modulus. As $b<\beta$, Theorem~\ref{table:main} implies
\[
 \|u-z_i-l\Omega\|_\T\le5\delta_R^{3/4}+e^{-R^\beta}
 \le e^{-R^{b/2}}
\]
outside the auxiliary exception of that theorem.

For $y=\psi+j\eta'$, $|j|\le4T$, the total loss for the arc
exclusions in $\dd E\,\dd\psi$ is at most
$(8T+1)R^C\delta_R^{1/4}$. The auxiliary exceptions cost at most
$(8T+1)e^{-R^\beta}$ in $\psi$ at each retained $E$.
Both bounds are summable by \eqref{cmp:powers} and
\eqref{cmp:scales}. Borel--Cantelli and the absolute continuity of
$\rho$ prove the lemma. Absolute continuity in $(E,\psi)$ also
gives the assertion at joint samples on the stratum.
\end{proof}

\begin{lemma}\label{ret:chart}
Let $f,g$ be analytic semialgebraic functions on open subsets of
$[0,1]^d$ with graph complexities at most $D\ge2$. For pairs
$x=(x_1,x'), z=(z_1,z')$ satisfying
\[
 \begin{gathered}
 |f(x)-g(z)|+|\partial f(x)-\partial g(z)|\le\epsilon,\quad
 |\partial g(z)|\ge K^{-1},\\
 |\nabla_{x'}f(x)|+|\nabla_{z'}g(z)|\le\epsilon
 \end{gathered}
\]
the differences $z_1-x_1$ lie in $C D^C$ intervals of radius
$C K D^C\epsilon$.
\end{lemma}
\begin{proof}
Let $s=z_1-x_1$. By cylindrical decomposition, on each interval of
the projection onto $s$ we can select $x(s),z(s)$ of polynomial
complexity realizing the prescribed difference. We further divide
the projection into $O(D^C)$ points and smooth intervals on which
all coordinates and $w=f(x)-g(z)$ are monotone. Differentiating
$z_1=x_1+s$ and $w$ on such an interval, we obtain
\[
 \partial g(z)=(\partial f(x)-\partial g(z))\dot x_1
       +\nabla_{x'}f(x)\cdot\dot x'-\nabla_{z'}g(z)\cdot\dot z'-\dot w .
\]
For each interval $I$, every coordinate has variation at most one
and $\operatorname{Var}_I(w)\le2\epsilon$. Taking absolute values
and integrating, we have
\[
 K^{-1}|I|\le\int_I|\partial g(z(s))|\dd s
 \le 2d\epsilon+\operatorname{Var}_I(w)\le(2d+2)\epsilon.
\]
Together with the point components this proves the lemma.
\end{proof}
\begin{theorem}\label{cmp:main}
For each large dyadic $R$ there is a list
$\mathcal P_T\subset[-T,T]\cap\Z$ of size $\le R^C$ chosen
independently of phase and energy. At almost every $x$ and all
sufficiently large such $R$ the following holds simultaneously for
all the tests. Suppose $(x,E)$ and $(x+j\omega,E')$ pass tests,
$|E-E'|\le\delta_R$, $|j|\le T$ and the tracking selection $f$
at $x$ satisfies $|\partial f(x)|\ge 2/R$ and $|\nabla_\psi f(x)|\le\delta_R$. Then $j\in\mathcal P_T$.
\end{theorem}
\begin{proof}
We first compare the selection branches $f(x)$ and $g(x+j\omega)$
for all $|j|\le T$. Excluding the null chart boundaries and using
Lemma~\ref{jet:small} with threshold $3\delta_R$ and multiplier
$T^4$, we lose a set of measure at most $C R^C T^{-3}$. Under
the assumptions of the theorem,
\[
 |f(x)-g(x+j\omega)|\le\delta_R+2e^{-R^{a_{\rm f}}}
 \le3\delta_R.
\]
Hence off the exceptional set the difference of the gradients is
bounded by $C T^4\delta_R$. Since $Bb>4$, the two hypotheses on
the derivatives of $f$ imply that the pair $x,z=x+j\omega$
satisfies the assumptions of Lemma~\ref{ret:chart} with $K=R$ and
$\epsilon=e^{-R^b/2}$.

To obtain a list independent of $x$ and $E$, we apply the lemma
to every pair of \emph{untranslated} charts and reduce the projected
intervals modulo one. We obtain $R^{O(1)}$ fixed intervals of
diameter at most $e^{-R^b/3}$. For distinct $j,j'$ in $[-T,T]$,
\eqref{fm:dc} implies
$\|(j-j')\Omega\|_\T\ge c(2T)^{-A}>e^{-R^b/3}$.
Thus each interval contains at most one $j\Omega$. We take the
corresponding integers, together with zero, as $\mathcal P_T$.
The exceptional measures are summable over the dyadic scales,
which completes the proof.
\end{proof}

A peak at an integer $k$ for a phase and energy means that some
real solution, normalized at $k$, has Cauchy norm at most two
at $k+l$ for all integers $|l|\le R$. Translating to the origin
gives a witness for $S_R^{2,0}$. For typical $x$, the derivative
threshold at the original phase in Theorem~\ref{cmp:main} holds
eventually for any fixed polynomially bounded solution with nonzero horizontal velocity and vanishing transverse velocities by \eqref{jet:tail}.

\subsection{Short Dirichlet branches with small boundary values}
\label{sec:marks}

\begin{lemma}\label{lem:marks}
Fix any derivative order $m\ge3$. Use a finite family of fixed tests as in \S\ref{cmp:section}.
At all sufficiently large dyadic $R$, outside phase sets of measure $O(R^{-C_0})$ for any prescribed $C_0$, every test point $(y,E)$ with tracking selection $f_R$ admits a true ordered Dirichlet eigenvalue $g$ such that
\[
  |g(y)-E|+\sum_{1\le|\mu|\le m}|\partial^\mu(g-f_R)(y)|
                   \le e^{-R^{a_*}} .
\]
Here $a_*>0$ can be fixed independently of $C_0$.
The corresponding interval has ends at distances in $[R/3,4R/5]$ on the two sides of zero, from a fixed family of $O(R^2)$ choices.
On the real ball of radius $R^{-C}$ at $y$ the $C^m$ norm of $g$ is at most $R^C$. At every phase in this ball the normalized eigenfunction has norm on $[-1,1]$ at least $R^{-C}$ and absolute endpoint derivatives at most $e^{-R^{a_*}}$. Its cutoff inside the two end strips of width one has norm at least $1/2$ and residual at most $e^{-R^{a_*}}$ in any containing interval.
Call the selected Dirichlet branch a \emph{mark} for the test point.
The conclusions apply at any prescribed polynomial number of translates
simultaneously, increasing $C$ as needed.
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{jet:thin}, the solution in
\eqref{jet:rough} is small at two good cuts. In
order to make the endpoint derivatives of the selected Dirichlet
mode small as well, we use the growth of the transfer at a shorter
length about each cut.

\paragraph{Scale hierarchy guide.}
Choose $0<\zeta<1$ so that $\zeta C_0'<1$, where $C_0'$ denotes
the exponent $C_0$ in Corollary~\ref{ret:sharp}. Let
\[
 l'=\lfloor R^{\zeta/3}\rfloor,\qquad
 l=\lfloor R^\zeta\rfloor,\qquad
 1\ll l'\ll R^{\zeta/2}\ll l\ll R.
\]
The successive ratios tend to zero. At length $l$ we estimate
the cutoff error, while at length $l'$ we prescribe the Dirichlet
endpoints. The intermediate exponent $R^{\zeta/2}$ determines the
spectral window.

Since each of $[-3R/4,-R/2]$ and $[R/2,3R/4]$ contains at least
$R/5\ge l^{C_0'}$ consecutive integers, the proportion of sites
bad at either length is at most $l^{-2}+(l')^{-2}<1$. Choose
$j_-,j_+$ in the respective intervals good at both lengths.
By \eqref{goodstep} at length $l$ and polynomial growth,
the Cauchy data of the given solution are $O(e^{-cl})$ on strips
of fixed width about $j_\pm$. Let $G_{\rm in}$ be the transfer
from either center a distance $l'$ towards zero and $G_{\rm out}$
the transfer by $l'$ in the opposite direction. Since the norm of
a unimodular two by two matrix equals that of its inverse, we have
\[
 \log\|G_{\rm in}\|
 \ge\log\|G_{\rm in}G_{\rm out}^{-1}\|-\log\|G_{\rm out}\|
 \ge \tfrac32l'L(E)-l'L(E)-o(l')\ge cl',
\]
where we used the good-site condition at $l'$ and \eqref{jet:upper}.

At each end allow the Dirichlet endpoint either at the center or a fixed
small distance $\delta_h>0$ further outward. The two unit Dirichlet vectors
$(0,1)^\top$ at these endpoints, propagated back to the center, form a basis
with uniformly bounded inverse. Indeed the scalar component from the second
endpoint equals $\pm\delta_h/h+O_h(\delta_h^2)$ there. Hence for one of the
two choices the transfer to the interior end applied to that Dirichlet
vector has norm at least $c_h e^{cl'}$. The same lower bound up to a factor
two holds at all energies within $e^{-R^{\zeta/2}}$ of $E$ by the
$e^{C_h l'}$ energy derivative bound. At these chosen endpoints every
normalized Dirichlet eigenfunction in that window has endpoint derivatives
$O_h(e^{-cl'})$, by observing its Cauchy norm in an interior unit interval.

We now cut off the given solution near the chosen endpoints.
Denote the cutoff by $w$ and the spectral projection onto the
window of radius $e^{-R^{\zeta/2}}$ by $\Pi$. Since the residual
is $O(e^{-cl})$, we have
$\|(1-\Pi)w\|_2\le Ce^{-cl+R^{\zeta/2}}=o(1)$.
On the other hand $\|{\bf1}_{[-1,1]}w\|_2\ge c$ by normalization.
Expanding in the normalized modes $\phi_i$ of the window, we obtain
\[
 c/2\le\|{\bf1}_{[-1,1]}\Pi w\|_2
 \le\|w\|_2\Big(\sum_i\|{\bf1}_{[-1,1]}\phi_i\|_2^2\Big)^{1/2}.
\]
Since $\|w\|_2$ grows at most polynomially and there are $O_h(R)$
modes, some $\phi_i$ has norm at least $R^{-C}$ on $[-1,1]$.
By bounded unit propagation the same lower bound, with a possibly
larger $C$, holds for its Cauchy norm at zero. Let $g$ be the
corresponding ordered eigenvalue.

It remains to compare $g$ with $f_R$ at the original phase and
to control the selected mode in a neighborhood of that phase.
As in \S\ref{sec:partners} we use polynomial approximations
on overlapping charts with fixed margins. For a solution $w$ with
fixed initial Dirichlet data, the squared endpoint derivatives and
the local mass of its normalization are quotients with denominator
$\int w^2$. At the true eigenvalues the approximation errors in
these quantities are at most $e^{-R^2}$ through order $m$.
The derivative lower bound and the second derivative upper bound
for the characteristic function imply uniqueness of the polynomial
root within $e^{-R^2}$ of the true root, since the determinant
approximation error is much smaller. The Lipschitz continuity of
the ordered eigenvalue then identifies these local choices on the
smaller charts.

Let $a_{\rm f}$ be as in Lemma~\ref{jet:thin} and fix
$0<a'<\min(a_{\rm f},\zeta/2)$. The initial difference of the
approximating root and $f_R$ is bounded by $3e^{-R^{a'}}$.
Applying Lemma~\ref{jet:small} successively in every coordinate,
with multiplier $R^{C'}$ at each step, we obtain the bounds
$3R^{jC'}e^{-R^{a'}}$ for the differences of derivatives of order
$j\le m$. For the individual derivatives we start instead with the
fixed bound on the energy. The total exceptional measure is at
most $R^{C_m-C'}$ over all tests, endpoints and labels.

To extend the individual bounds to a ball we use the boundary
exclusion in the proof of \eqref{jet:ball}. We include the
inequalities imposing the upper bound $e^{-R^{\zeta/4}}$ on
each squared endpoint derivative and the lower bound $R^{-C''}$
on the local mass, taking $C''$ sufficiently large. These
inequalities hold at the center for the algebraic approximants
by the estimates just proved. Their boundaries have polynomial
complexity by the description of simple roots and clearing the
denominators. Thus we can take $C'$ and the exponent of the
ball radius sufficiently large to attain the prescribed measure
loss, also after summing over the prescribed translates.

Passing back to the true branch and taking
$0<a_*<\min(a',\zeta/4)$ gives the asserted derivative and mass
bounds. In the end strips of width one the Cauchy data are
$O_h(e^{-R^{\zeta/4}/2})$ by propagation from the Dirichlet
endpoints. For a smooth cutoff $\chi$ supported inside the
interval and equal to one off the strips, the residual equals
$-h^2(2\chi'\phi_i'+\chi''\phi_i)$. It has norm at most
$e^{-R^{a_*}}$ after zero extension to any containing interval,
while $\|\chi\phi_i\|_2=1-o(1)$. This proves the lemma.
\end{proof}

\subsection{Ordering the possible coincidences in one phase}
\label{sec:one-order}

In this arithmetic subsection $\omega$ denotes the scalar $\Omega$ and
$x$ a scalar phase. The bound \eqref{fm:dc} for this frequency follows
by taking integer vectors supported on the first coordinate.

Only in this subsection $\nu$ denotes a vector and $P$ a linear
projection. The parameter $\rho$ in the incidence estimate below
will denote a length. We set
\[
 \nu=(1,\omega),\qquad P(t,l)=t\omega-l,\qquad \iota u=(0,-u),
 \qquad r=r_0\nu+\iota Pr .
\]
The height of a rational matrix or vector is the maximum of the
absolute values of its entries and their least common positive
denominator. We first treat a finite list of positions and velocities.
No regularity assumption on the choice of the positions is needed.

Let $x,y_1,\ldots,y_m\in[0,1]$ be lifts of phases and let
$v_f,v_1,\ldots,v_m$ be nonzero real velocities. For a nonzero
integer $n$ write
\begin{equation}\label{one:ord-data}
 \begin{gathered}
 w=(n,\lfloor n\omega+\tfrac12\rfloor),\qquad p=Pw,\qquad
 s_g=v_g^{-1}-v_f^{-1},\\
 z_g^\sigma=y_g-x-\sigma p,\qquad
           1\le g\le m,\quad \sigma\in\{0,1\}.
 \end{gathered}
\end{equation}
Call $(g,\sigma)$ an endpoint if $s_g\ne0$. We use the shifts $0,n$
in either order. A certificate from an endpoint $(g,\sigma)$ to
a pair $(r,\tau)$, where $s_r$ may vanish, consists of a rational
$2$ by $2$ matrix $L$ and a rational vector $b$ in $\R^2$ of
heights at most $S^D$ satisfying
\begin{equation}\label{one:certificate}
 \begin{gathered}
 m_L=PL\iota,\qquad \lambda_L=(L\nu)_0,\\
 |PL\nu|\le S^{-H},\qquad
 |m_L-s_r/s_g|\le S^{-H},\qquad
 |Pb-z_r^\tau+m_L z_g^\sigma|\le S^{-H}.
 \end{gathered}
\end{equation}
Here $PL\iota$ is identified with its scalar value on $1$.
The lifts in \eqref{one:ord-data} are kept fixed throughout a block
of scales.

\begin{theorem}\label{one:order}
Fix a bound $M$ on $m$, a finite set of allowed nonzero velocities,
$D\ge4$, $0<\delta_0<1$, $0<\xi<1/4$ and $0<\gamma<1/4$.
There exist $0<\delta_1<\delta_0$ and $H_0>1$ depending only on
$M,A,D,\delta_0,\gamma$ such that the following holds for $H\ge H_0$
and all sufficiently large $|n|$. The threshold may depend on the
allowed velocities. Suppose some $v_g\ne v_f$. Then one can choose
\begin{equation}\label{one:ord-scale}
  |n|^{\delta_1}\le S\le |n|^{\delta_0},\qquad
  S=q_i^{1/(1-\xi/2)}
\end{equation}
for a convergent denominator $q_i$ of $\omega$ and an endpoint
$(g,\sigma)$, with the following properties.
\begin{enumerate}
\item For $u,v\in\{x,y_1,\ldots,y_m\}$, $a,a'\in\{0,1\}$
and an integer $|k|\le 2S^2$,
\begin{equation}\label{one:ord-static}
 \|u+a n\omega+k\omega-v-a' n\omega\|_{\T}\le S^{-H}
                      \quad\Longrightarrow\quad |k|< S^\gamma/4 .
\end{equation}
\item Among all certificates \eqref{one:certificate} from the chosen
endpoint, the matrix $L$ depends only on $v_r$. For $v_r=v_f$
it is zero and for $v_r=v_g$ it is $I$. Each $v_r\ne v_f$
occurs on at most one of the two sides $\tau=0,1$.
\item Fix $J=(j,l)\in\Z^2$ with $S\le j\le 2S$ and $|PJ|\le4$.
Consider any integer $k$ satisfying, for some such certificate,
\begin{equation}\label{one:ord-realization}
              |k-(LJ+b)_0|\le S^{\gamma/2}.
\end{equation}
For $v_r=v_f$ one has $|k|<S^\gamma/4$. Otherwise
\begin{equation}\label{one:ord-sign}
   S^{1-\gamma}\le |k|\le S^{1+\gamma},\qquad
   k>0\ \text{if }\tau=\sigma,\qquad
   k<0\ \text{if }\tau\ne\sigma .
\end{equation}
Two such integers for the same $J$ differ by less than $S^\gamma$
if their velocities are equal and by at least $S^{1-\gamma}$
if their velocities differ. In particular all those with velocity
$v_g$ lie within $S^\gamma$ of $j$.
\end{enumerate}
The scale selection and all conclusions are uniform in the positions.
\end{theorem}

\begin{proof}
We first choose a scale at which all the certificates have small
height. To determine the signs in \eqref{one:ord-sign} we then
order the endpoints by means of an exact identity along closed
paths of certificates.

For a nonzero integer vector $h\in\Z^2$ (local notation), it
follows from \eqref{fm:dc} that
\begin{equation}\label{one:ord-dc}
       |Ph|,\ |h\cdot\nu|\ge c'(1+|h|)^{-A}.
\end{equation}
In fact, writing $h=(h_0,h_1)$, the two linear forms have
coefficients of $\omega$ equal to $h_0,h_1$, respectively. A form
with zero coefficient is a nonzero integer. Clearing the denominator
of a nonzero rational vector of height at most $S^B$ gives a nonzero
integer vector of size $O(S^{2B})$. Thus either projection of the
rational vector has modulus at least $c'' S^{-(2A+1)B}$.

\emph{A block of scales.}
Choose $0<\beta\ll\gamma$ in terms of $M,A,\gamma$ only, as
specified below. Take integers $I_*>4M^2+4(M+1)^2$ and
$K>(D+1)/\beta$, using the least admissible integers. With
$K'=K(A+2)$ choose a block
\begin{equation}\label{one:ord-block}
 |n|^{\delta_1}\le S_1,\qquad
 S_i^K\le S_{i+1}\le S_i^{K'},\qquad S_{I_*}\le |n|^{\delta_0}
\end{equation}
of scales of the form \eqref{one:ord-scale}. We write $p_i/q_i$ for
the continued fraction convergents of $\omega$. They satisfy
\[
 |q_i p_{i-1}-q_{i-1}p_i|=1,\qquad
 |q_i\omega-p_i|<1/q_{i+1}.
\]
The first identity follows from the convergent recurrence. For the
second, insert the next complete quotient $t_{i+1}$ into
$\omega=(p_it_{i+1}+p_{i-1})/(q_it_{i+1}+q_{i-1})$ and use
$q_it_{i+1}+q_{i-1}>q_{i+1}$. In particular
$q_{i+1}\le C q_i^A$ by \eqref{fm:dc}, so for all large $X$ there
is a scale in $[X,X^{A+2}]$. Start with $X=|n|^{\delta_1}$ and then
use $X=S_i^K$, choosing $\delta_1>0$ so small that
$\delta_1(A+2)(K')^{I_*}<\delta_0$. We now take $H_0$ sufficiently
large in terms of $A,D,M,1/\delta_1$. All later requirements on it
involve only these constants.

For each ordered source and target there is at most one certificate
over the entire block. Indeed the first two estimates of
\eqref{one:certificate} determine $PL$ on the basis $(\nu,\iota 1)$
up to $C S_1^{-H}$. For two candidates we thus have
\[
 |P(L-\widetilde L)|+|P(b-\widetilde b)|
                         \le C S_1^{-H}.
\]
The differences have heights at most $C S_{I_*}^{2D}$, so
\eqref{one:ord-dc} on each column forces equality for
$H_0>10(A+1)(D+1)/\delta_1$. The same argument shows that across
the block $L$ depends only on the ratio $s_r/s_g$ and gives
$L=0$ for ratio zero and $L=I$ for ratio one. Similarly each fixed
$(u,v,a,a')$ in \eqref{one:ord-static} has at most one possible
integer $k$ over the whole block, by subtracting two relations and
using \eqref{fm:dc}.

By \eqref{one:ord-block} we have
$S_{i+1}^\beta\ge S_i^{K\beta}>S_i^D$, so the intervals
$[S_i^\beta,S_i^D]$ are disjoint.
For each ordered pair of endpoints (allowing a target with
$s_r=0$), we delete the interval containing the larger of the
two heights if such an interval exists. We also delete the
interval containing $|k|$ for each static relation. By uniqueness
we delete at most $4M^2+4(M+1)^2<I_*$ intervals. At a remaining
scale $S$ both heights in any certificate are less than $S^\beta$
and every static relation has $|k|<S^\beta$, since $2S^2\le S^D$.
Taking $\beta<\gamma$ proves \eqref{one:ord-static} for large
$S$. In particular we have controlled both $b$ and $(L\iota)_0$
before choosing the endpoint.

\emph{Identities for the linear parts.}
We first verify that $L$ is invertible when $s_r\ne0$. Since
$|m_L-s_r/s_g|\le S^{-H}$ and the nonzero ratios come from a
fixed finite set, $L\ne0$ for large $S$. If $\rank L=1$, clearing
denominators in a nonzero column and taking a perpendicular vector
gives $0\ne h\in\Z^2$ with $h^{\mathsf T}L=0$ and $|h|\le C S^{2\beta}$.
Pairing $L\nu=\lambda_L\nu+\iota PL\nu$ with $h$, we obtain
\[
 |\lambda_L|\le \frac{|h|\,|PL\nu|}{|h\cdot\nu|}
 \le C S^{-H+(2A+2)\beta}
\]
by \eqref{one:ord-dc}. Hence $|L\nu|\le C S^{-H+(2A+2)\beta}$,
contradicting the same lower bound applied to a nonzero rational
row of $L$ after clearing its denominator.

Form an undirected graph on the labels with $s_g\ne0$. Join $g,r$
when some certificate connects their endpoints, in either direction.
Work in any connected component and choose a reference label $g_*$
and a spanning tree there. We set $L_{g_*}=I$. For $g$ in the component
define $L_g$ by multiplying the matrices on the tree path from $g_*$
to $g$, in traversal order with later factors on the left. Fix one
certificate for each tree edge and insert the inverse of its matrix
on a reverse step.

In the following estimates $C_M$ denotes a constant depending only
on $M$, which may increase finitely many times. Products and their
inverses and sums used below have heights at most $S^{C_M\beta}$.
Indeed the tree paths have length at most $M$ and a simple cycle
in the second graph below uses at most $M$ such edges and at most
$2M^2$ auxiliary certificate steps. The bound follows by the
two by two adjugate formula and multiplication of denominators.
This height convention leaves the large vector $w$ separate.
We take $\beta$ small enough that all losses $C_M(A+1)\beta$
below are less than $\gamma/10$. This choice precedes the block
and $H_0$.

In the basis $(\nu,\iota 1)$, \eqref{one:certificate} implies
$PL=(s_r/s_g)P+O(S^{-H})$. Multiplication on the right by $L^{-1}$
therefore gives $PL^{-1}=(s_g/s_r)P+O(S^{-H+C_M\beta})$.
The implicit constants may depend on the finite set of velocities.
Multiplying along the path, the scalar ratios telescope and the
accumulated error is still $O(S^{-H+C_M\beta})$. Hence
\[
        PL_g=(s_g/s_{g_*})P+O(S^{-H+C_M\beta}).
\]
Consequently for \emph{every} certificate between endpoints of
$g,r$ in this component we have
\begin{equation}\label{one:ord-product}
     L_r=L L_g .
\end{equation}
Indeed $P(L_r-L L_g)=O(S^{-H+C_M\beta})$ and
\eqref{one:ord-dc} on each column proves the exact identity.
Likewise $L_r=L_g$ for $s_r=s_g$, even if no direct certificate
joins the two labels.

\emph{An exact order on the endpoints.}
We now distinguish the two endpoints of each label. Identify
two endpoints if they are joined by an undirected path of
certificates within the component. Denote the resulting classes
by $[g,\sigma]$. In the graph on these classes draw the directed
edge $[g,0]\to[g,1]$ for each $g$ and assign to it the increment
$-L_g^{-1}$. Traversing an edge in the reverse direction changes
the sign of its increment. We claim that the sum of the matrix
increments along any closed walk is zero.

It suffices to consider a simple cycle, allowing a loop or a pair
of parallel edges. Lift the cycle to the endpoints, using simple
paths of certificates within each vertex to join consecutive edges.
We introduce a scalar
\[
           t_{g,\sigma}=P L_g^{-1}\iota z_g^\sigma
\]
on each endpoint. A forward certificate step gives
\begin{equation}\label{one:ord-cert-step}
 t_{r,\tau}-t_{g,\sigma}
       =P L_r^{-1}b+O(S^{-H+C_M\beta}).
\end{equation}
Indeed by \eqref{one:ord-product} the error is the projection under
$P L_r^{-1}$ of $\iota z_r^\tau-L\iota z_g^\sigma-b$.
This vector has norm $O(S^\beta)$ and projection under $P$ at most
$S^{-H}$. Also $P L_r^{-1}\nu=O(S^{-H+C_M\beta})$. Decomposing the
vector along $\nu$ and $\iota 1$ proves \eqref{one:ord-cert-step}.
A reverse step negates this equality. Along the edge for $g$,
\begin{equation}\label{one:ord-edge-step}
 t_{g,1}-t_{g,0}
       =-P L_g^{-1}w+O(|n|S^{-H+C_M\beta}),
\end{equation}
since $w=n\nu+\iota p$. We write $U$ for the sum of the $L_g^{-1}$
with traversal signs on the edges and $u$ for the sum of the
$L_r^{-1}b$ with traversal signs on the certificate paths.
We sum \eqref{one:ord-cert-step} and \eqref{one:ord-edge-step}
with these signs around the cycle. The increments telescope and we get
\begin{equation}\label{one:ord-cycle}
                |P(Uw-u)|\le C |n| S^{-H+C_M\beta}.
\end{equation}
We claim that $Uw=u$. Indeed, multiplying by a common denominator
at most $S^{C_M\beta}$, we obtain an integer vector of norm at most
$C|n|S^{C_M\beta}$. If it were nonzero, \eqref{one:ord-dc} and
\eqref{one:ord-cycle} would imply
\[
 c|n|^{-A}S^{-C_M(A+1)\beta}
 \le |P(Uw-u)|\le C|n|S^{-H+C_M\beta}.
\]
This is impossible since $|n|\le S^{1/\delta_1}$ and we may take
$H_0>(A+2)/\delta_1+C_M(A+1)+10$. Dividing $Uw=u$ by $n$, we have
\[
       |U\nu|=|u-U\iota p|/|n|\le C S^{C_M\beta}/|n|.
\]
A nonzero rational row of $U$ would give a lower bound
$c'' S^{-C_M(2A+1)\beta}$ by \eqref{one:ord-dc}. Since $S\le |n|$
and $\beta$ is small, $U=0$. This proves the cycle assertion.
In particular the graph has no loops.

Define
\[
                     d_g^*=(L_g^{-1}\nu)_0 .
\]
Fix a vertex in a connected component. For each other vertex sum
the increments $-d_g^*$, with traversal signs, along a path from
the fixed vertex to it. The cycle identity, applied to $\nu$ and
then projected onto the first coordinate, implies that the sum is
independent of the path. Moreover $d_g^*\ne0$ by
\eqref{one:ord-dc} applied to the first row of $L_g^{-1}$. If
$V_0$ minimizes this sum, every edge leaving $V_0$ increases it
strictly. Taking account of the orientation, we obtain
\begin{equation}\label{one:ord-min}
       [g,0]=V_0\ \Longrightarrow\ d_g^*<0,\qquad
       [g,1]=V_0\ \Longrightarrow\ d_g^*>0 .
\end{equation}
Thus the sets of velocities in the two boxes at this vertex are
disjoint, by the equality $L_r=L_g$ for $s_r=s_g$.

\emph{Signs and separations.}
Choose any endpoint $(g,\sigma)$ belonging to $V_0$. Every
certificate from it to $(r,\tau)$ with $s_r\ne0$ stays at this
vertex. By \eqref{one:ord-product},
\[
       d_g^*=\lambda_L d_r^*+O(S^{-H+C_M\beta}).
\]
All three scalars have modulus at least $c''S^{-C_M(2A+1)\beta}$
by \eqref{one:ord-dc}. Hence $\lambda_L>0$ if $\tau=\sigma$
and $\lambda_L<0$ otherwise, by \eqref{one:ord-min}.
For two different target velocities at this source the corresponding
matrices $L,\widetilde L$ are different by \eqref{one:certificate}.
Their first rows must differ. Otherwise
$(L-\widetilde L)\nu=O(S^{-H})$, which by \eqref{one:ord-dc}
forces equality of both rows. This yields
\[
          |\lambda_L-\lambda_{\widetilde L}|
                 \ge c''S^{-C_M(2A+1)\beta}.
\]
Finally
\[
     (LJ+b)_0=\lambda_L j+(L\iota)_0 PJ+b_0 .
\]
Since $|PJ|\le4$, the last two terms are $O(S^\beta)$.
Hence by \eqref{one:ord-realization},
\[
 |k-\lambda_Lj|\le S^{\gamma/2}+CS^\beta=o(S^\gamma).
\]
If $v_r=v_f$, then $L=0$ and this proves $|k|<S^\gamma/4$.
Otherwise $c S^{-\gamma/10}\le|\lambda_L|\le CS^\beta$.
Using $S\le j\le2S$ and the sign of $\lambda_L$ proves
\eqref{one:ord-sign}. For equal velocities the leading terms
coincide and the difference is $o(S^\gamma)$. For different
velocities the difference is at least
$cS^{1-\gamma/10}-o(S^\gamma)\ge S^{1-\gamma}$.
Finally the identity certificate at $(g,\sigma)$ realizes $k=j$,
which proves the last assertion.
\end{proof}

\begin{remark}\label{one:ord-shifts}
For $R\asymp(\log|n|)^B$, the allowance $S^{\gamma/2}$
absorbs $2R$ and every other fixed power of $\log|n|$ eventually.
In the moving comparison, a target $y_r+l\omega$ with
$l\in\Z$, $|l|\le R$, replaces the matching coordinate $k$ by
$k-l$. In the static test \eqref{one:ord-static}, replacing $u,v$
by $u+d_u\omega,v+d_v\omega$ for integers $|d_u|,|d_v|\le R$
replaces $k$ by $k'=k+d_u-d_v$. For $S^\gamma\le |k|\le S^2$
we have $S^\gamma/4<|k'|\le 2S^2$ for large $S$. An additional
phase error $O(e^{-R^\alpha})$ is $o(S^{-H})$ when $B\alpha>1$,
so it is absorbed whenever the initial discrepancy is $o(S^{-H})$.
The ordered endpoint is allowed to have
$\sigma=1$, in which case the second interval furnishes the
positive direction in \eqref{one:ord-sign}.
\end{remark}

\begin{lemma}\label{one:ord-inc}
Let $\rho=S^{-1+\xi}$. In Theorem~\ref{one:order} one can fix
$D$ sufficiently large in terms of $A,\xi$ before choosing
$\delta_1,H$. After choosing $H$, fix a sufficiently large integer
$m_0$, then choose $H'>H+2$ sufficiently large in terms of these
parameters; we finally take $\epsilon>0$
sufficiently small. For the selected endpoint put $z=z_g^\sigma$
and $I=[z-\rho/2,z+\rho/2]$. Suppose one has at most $S^\epsilon$
real $C^{m_0}$ functions $F$ on neighborhoods of $I$, each assigned
a pair $(r,\tau)$, satisfying on $I$
\begin{equation}\label{one:ord-input}
  \|F\|_{C^{m_0}}\le S^\epsilon,\qquad
  |F(z)-z_r^\tau|+|F'(z)-s_r/s_g|\le S^{-H-1}.
\end{equation}
There are $\gtrsim S^\xi$ integers $j\in[S,2S]$ with a lift
$J=(j,l)\in\Z^2$, $PJ\in I$, for which the following holds
simultaneously for all those functions and all $K=(k',l')\in\Z^2$.
If
\begin{equation}\label{one:ord-near}
           |k'|\le 4S^{1+\epsilon},\qquad
           |PK-F(PJ)|\le S^{-H'},
\end{equation}
then $K=LJ+b$ for a certificate \eqref{one:certificate}
from $(g,\sigma)$ to $(r,\tau)$. In particular
\eqref{one:ord-realization} applies to every $|k-k'|\le S^{\gamma/2}$.
\end{lemma}
\begin{proof}
We shall first show that if a function $F$ has sufficiently many
incidences, all its matches lie on the graph of a single rational
polynomial $Q$. The main point is to show that $\deg Q\le1$.
For this purpose we estimate the highest degree terms in two
different coordinate systems.

\paragraph{Scale hierarchy guide.}
Let $a=1-\xi$ and $b_*=1-\xi/2$, so $\rho=S^{-a}$ and $q_i=S^{b_*}$.
We have $1\ll \rho^{-1}\ll q_i\ll S\ll S^{1+\epsilon}$ with
successive ratios tending to zero. Here $\rho$ is the length of
the projection interval, $q_i$ determines the lattice basis,
$S$ is the scale of the sources and $S^{1+\epsilon}$ bounds the
first coordinates of the matches up to a fixed factor.

\emph{The lattice basis and the choice of parameters.}
Choose an integer $q_0\ge2$ with $b_*(q_0+1)>A+4$ and take
$D=10(q_0+1)+4$. After choosing $\delta_1,H$ in
Theorem~\ref{one:order}, fix
\[
 T>H+4+1000(A+1)(D+q_0+2),\qquad
 a m_0>2T+2q_0+20,\qquad H'>2m_0+T+H .
\]
We take $\epsilon$ sufficiently small after these choices. Constants
in the proof may depend on these fixed parameters.

Let $V_*$ have columns $(q_i,p_i)$ and $(q_{i-1},p_{i-1})$.
It is unimodular, with
\[
 \|V_*\|+\|V_*^{-1}\|\le C S^{b_*},\qquad
 \|PV_*\|\le C S^{-b_*}.
\]
The second bound uses the approximation by the two consecutive
convergents. In coordinates $(J_0/S,PJ/\rho)$ the column matrix
$W$ has norm $O(S^{-\xi/2})$ and absolute determinant
$(S\rho)^{-1}=S^{-\xi}$, hence $\|W^{-1}\|\le C S^{\xi/2}$.
The corresponding half-open fundamental cells tile the plane.
In these coordinates the source region $S\le J_0\le2S$, $PJ\in I$
is a translate of a unit square. Tiling its interior up to a boundary
strip of width $O(S^{-\xi/2})$ gives $\gtrsim S^\xi$ integer
sources $J$. Their first coordinates are distinct since $\rho<1$.
Moreover on the larger real region
\[
 \mathcal C=\{X\in\R^2: |X_0|\le2S,\ PX\in I\}
\]
we have
\begin{equation}\label{one:ord-coord}
       |V_*^{-1}(X-X')|\le C S^{\xi/2}
                        \qquad(X,X'\in\mathcal C).
\end{equation}

Call a source incident for $F$ if it has at least one match $K$
in \eqref{one:ord-near}. Discard all incident sources for each
function having fewer than $S^{\xi-2\epsilon}$ of them. The total
loss is at most $S^{\xi-\epsilon}$. For any remaining function with
at least $S^{\xi-2\epsilon}$ incidences we will prove the affine
conclusion for \emph{all} its matches, including any repeated choices
of $K$ at a source. In this argument we use the full set of its
incident sources before the discards.

\emph{Interpolation in a small square.}
By \eqref{one:ord-coord} the incident points $V_*^{-1}J$ lie in a
square of side $O(S^{\xi/2})$. Take $4\epsilon<\xi/2$ and partition
the square into at most $C S^{\xi-8\epsilon}$ squares of side at
most $S^{4\epsilon}$. Since there are at least $S^{\xi-2\epsilon}$
incident sources, some square contains at least $cS^{6\epsilon}$
of them. Fix one source $J_*$ therein. The sources in this square
are of the form $J_*+V_*y$ with $y\in\Z^2$, $|y|\le C S^{4\epsilon}$.
Choose a single match $K$ at each such point. The bounds on $k'$,
$F$ and $PK$ yield $|K|=O(S^{1+\epsilon})$.

We claim that evaluation at these points is injective on
polynomials of total degree less than $m_0$. Indeed a nonzero
such polynomial can vanish at only $O_{m_0}(S^{4\epsilon})$
integer points of the square. To see this, view it as a
polynomial in the second coordinate. A nonzero coefficient has
fewer than $m_0$ zeros in the first coordinate and on all other
vertical lines there are fewer than $m_0$ zeros per line.
Since $S^{4\epsilon}=o(S^{6\epsilon})$, the claim follows.

We can therefore select a square nonsingular evaluation matrix
for all monomials of degree less than $m_0$. Interpolating the
chosen $K$ on the corresponding subset gives a rational vector
polynomial $\widetilde Q(y)$. The matrix has integral entries,
its determinant has modulus at least one and its determinant
and cofactors have modulus at most $S^{C_{m_0}\epsilon}$ for
large $S$. By Cramer's rule, $\widetilde Q$ has common denominator
at most $S^{C_{m_0}\epsilon}$ and coefficients bounded by
$S^{1+C_{m_0}\epsilon}$.

We set $u_*=PJ_*$ and let $T_*$ be the Taylor polynomial of $F$ at
$u_*$ of degree $m_0-1$. Throughout the small square the projected
displacement is $O(S^{-b_*+4\epsilon})$. At the interpolation
points the Taylor remainder is at most
$C_{m_0}S^{\epsilon-m_0(b_*-4\epsilon)}$. Applying the inverse
evaluation matrix to the interpolation errors gives, for every
coefficient of the following scalar polynomial,
\begin{equation}\label{one:ord-interp}
 \left|[y^\lambda]\big(P\widetilde Q(y)-T_*(u_*+PV_*y)\big)\right|
 \le S^{-b_*m_0+C_{m_0}\epsilon}.
\end{equation}
Here $[y^\lambda]$ denotes a monomial coefficient. The matching
error $S^{-H'}$ is absorbed by the choice of $H'$.

If $|\lambda|>q_0$, the Taylor coefficient on the right-hand
polynomial $T_*(u_*+PV_*y)$ has size at most
$C_{m_0}S^{\epsilon-b_*|\lambda|}$. On the other hand, a nonzero
vector coefficient $\widetilde Q_\lambda$ satisfies
\[
       |P\widetilde Q_\lambda|
                    \ge c S^{-A-C_{m_0,A}\epsilon}
\]
by clearing its denominator and using \eqref{one:ord-dc}.
The choice of $q_0$ and \eqref{one:ord-interp} exclude such a
coefficient. Thus $\deg\widetilde Q\le q_0$, independently of $H$.

\emph{Extrapolation to the entire source region.}
Define
\[
                Q(X)=\widetilde Q\big(V_*^{-1}(X-J_*)\big).
\]
Since $V_*^{-1}$ is integral, the common denominator of $Q$ remains
at most $S^{C_{m_0}\epsilon}$. Its coefficients are bounded by
$S^{1+2q_0+C_{m_0}\epsilon}\le S^D$, using $|J_*|=O(S)$.
We claim
\begin{equation}\label{one:ord-global}
 \sup_{X\in\mathcal C}\max_{0\le k\le q_0}
              \|D^k(PQ-F\circ P)(X)\|\le S^{-T}.
\end{equation}
In fact, substitute $y=V_*^{-1}(X-J_*)$ in
\eqref{one:ord-interp}. Each $X$ derivative costs at most
$C_{m_0}S^{b_*}$. Using \eqref{one:ord-coord} to estimate the
remaining monomials and recalling $b_*-\xi/2=a$, we have
\begin{align*}
 \|D^k(PQ-T_*\circ P)(X)\|
 &\le C_{m_0}S^{-b_*m_0+C_{m_0}\epsilon+kb_*+m_0\xi/2}\\
 &\le C_{m_0}S^{-a m_0+q_0+C_{m_0}\epsilon}.
\end{align*}
On the other hand Taylor's theorem on $I$ implies
$\|D^k((T_*-F)\circ P)(X)\|\le C_{m_0}S^{\epsilon-a(m_0-k)}$.
Combining the two inequalities for $0\le k\le q_0$ proves
\eqref{one:ord-global} by the choice of $m_0$ and $\epsilon$.

For every matched pair $(J,K)$ this implies
$|P(Q(J)-K)|\le S^{-T}+S^{-H'}$. The rational vector $Q(J)-K$
has height at most $S^{D+q_0+2}$. Thus \eqref{one:ord-dc} gives
\begin{equation}\label{one:ord-exact}
                         Q(J)=K
\end{equation}
for every match.

\emph{Bounds in normalized coordinates.}
Let $A_S(t\nu+\iota u)=St\nu+\rho\iota u$ and put
\[
 \mathcal Q(w)=A_S^{-1}\big(Q(\iota z+A_Sw)-\iota F(z)\big).
\]
The normalized points $w=A_S^{-1}(J-\iota z)$ lie in a fixed ball.
At the matched points $\|\mathcal Q(w)\|\le C S^\epsilon$.
Indeed its time coordinate is $k'/S$ by \eqref{one:ord-exact} and
its projection under $P$ is $(PK-F(z))/\rho$, bounded by
$S^\epsilon+S^{-H'}/\rho$. The cells based at these points and
spanned by the columns of $A_S^{-1}V_*$ have diameter
$O(S^{-\xi/2})$ and area $S^{-\xi}$. Their union $\mathcal U$
has area at least $S^{-2\epsilon}$ and lies in a fixed larger
closed ball. On this ball write $\|\cdot\|_\infty$ for the
supremum norm. By fixed-degree norm equivalence for polynomials,
\[
 \sup_{\mathcal U}|\mathcal Q|
       \le C\big(S^\epsilon+S^{-\xi/2}\|\mathcal Q\|_\infty\big).
\]
A scalar polynomial $p$ of degree at most $q_0$ satisfies
$\|p\|_\infty\le C t^{-q_0}\sup_{\mathcal U}|p|$ if
$|\mathcal U|\ge t>0$. In polar coordinates about a maximizing
point, some ray meets $\mathcal U$ in a set of length at least $ct$.
Choose $q_0+1$ points there separated by at least $c_{q_0}t$.
Lagrange interpolation along the ray at the maximizing point
proves the bound. Applying it with $t=S^{-2\epsilon}$ to each
component, we obtain
\[
 \|\mathcal Q\|_\infty\le C S^{(1+2q_0)\epsilon}
 +C S^{2q_0\epsilon-\xi/2}\|\mathcal Q\|_\infty.
\]
Since $2q_0\epsilon<\xi/2$, absorbing the last term gives
\begin{equation}\label{one:ord-norm}
                \|\mathcal Q\|_\infty\le C S^{(1+2q_0)\epsilon}.
\end{equation}

\emph{Rational matrices from the highest homogeneous part.}
Suppose $Q$ has degree $q\ge2$. Let $U=(1/q!)D^q Q$ be its
symmetric $q$-linear tensor, so $U(X,\ldots,X)$ is the highest
homogeneous part. For every choice of standard basis vectors
$e_{i_2},\ldots,e_{i_q}$ let
\[
           L_I=U(\,\cdot\,,e_{i_2},\ldots,e_{i_q}).
\]
All these rational matrices have height at most $S^{D+2}$.
By \eqref{one:ord-global}, since $P\nu=0$,
\[
    |PL_I\nu|\le C S^{-T},\qquad
    L_I\nu=\lambda_I\nu+O(S^{-T}),\qquad
    \lambda_I=(L_I\nu)_0 .
\]
We show that they commute, are diagonalizable over $\C$ and are
invertible whenever nonzero.

We write $B=D+2$. The commutator of two such matrices has height at
most $S^{4B}$. It takes $\nu$ to a vector of norm at most
$C S^{-T+B}$ because the two leading scalar products cancel.
By \eqref{one:ord-dc} on each row, the commutator vanishes.
Next consider any singular rational matrix $L$ of height at most
$S^{4B}$ with $L\nu=\lambda\nu+O(S^{-T+B})$. If $L\ne0$,
clearing denominators in a nonzero column and taking its
perpendicular gives an integer left kernel vector $h\ne0$ with
$|h|\le C S^{8B}$. Pairing with $h$ and using \eqref{one:ord-dc}
gives
\[
       |\lambda|\le C S^{-T+B+8B(A+1)}.
\]
This bound for $|L\nu|$ contradicts the lower bound
$c S^{-4B(2A+1)}$ for any nonzero row applied to $\nu$.
Thus every singular matrix of this kind vanishes. This applies to
$L_I$ and also to $L_I-\tfrac12\operatorname{tr}(L_I)I_2$ if
$L_I$ has a repeated eigenvalue, where $I_2$ denotes the identity
matrix. Every such repeated-eigenvalue matrix is therefore scalar,
which proves diagonalizability.

We may now take a common complex eigenbasis $f_1,f_2$. In fact,
if some $L_I$ has distinct eigenvalues, its two eigenspaces are
invariant under all the others by commutation. If all $L_I$ are
scalar, any basis suffices. By multilinearity, for any tuple of
these basis vectors the value of $U$ lies in the span of its
first argument. By symmetry it also lies in the span of every
other argument. Hence all mixed terms vanish. Moreover neither
pure value can vanish, since this would put the corresponding
basis vector in the kernel of every $L_I$, while some $L_I$ is
nonzero and hence invertible. We conclude that in this basis
\[
 G(X):=U(X,\ldots,X)=(c_1X_1^q,c_2X_2^q),\qquad c_1c_2\ne0.
\]

\emph{A determinant obstruction to degree $q\ge2$.}
We give the two-variable determinant argument explicitly.
Let $\mathcal H_k$ be the complex space of homogeneous polynomials
of degree $k$ in two variables, with its monomial basis. For a
pair of degree $q$ forms $G=(G_1,G_2)$ write $\mathfrak R(G)$
for the determinant of the square map
\[
 \mathcal H_{q-1}\oplus\mathcal H_{q-1}\longrightarrow
          \mathcal H_{2q-1},\qquad
             (a_1,a_2)\longmapsto a_1G_1+a_2G_2 .
\]
It is a homogeneous polynomial of degree $2q$ in the coefficients
with integer coefficients. For invertible matrices $A,B'$,
\begin{equation}\label{one:ord-det}
 \mathfrak R(B'G\circ A)
          =(\det B')^q(\det A)^{q^2}\mathfrak R(G).
\end{equation}
Indeed mixing the two outputs by $B'$ acts on the pair of
multipliers by its transpose on each of the $q$ monomials.
Substitution by $A$ on $\mathcal H_k$ has determinant
$(\det A)^{k(k+1)/2}$, first for diagonal matrices by multiplication
of the monomial eigenvalues, then for diagonalizable matrices by
conjugation and for all matrices by continuity. For $G\circ A$,
substitute $A^{-1}$ on both multipliers and $A$ on the product.
The resulting exponent is $q(2q-1)-q(q-1)=q^2$.

For the pair of pure powers above the two sets of output monomials
are disjoint and together give a basis. Therefore
$\mathfrak R(G)\ne0$ also in the original coordinates by
\eqref{one:ord-det}. The coefficients of $G$ have the common
denominator of $Q$, so
\[
                  |\mathfrak R(G)|\ge S^{-2q C_{m_0}\epsilon}.
\]
The top homogeneous part $\mathcal G$ of $\mathcal Q$ is
$A_S^{-1}G\circ A_S$, with $\det A_S=S\rho=S^\xi$.
Using \eqref{one:ord-det} for the lower bound and
\eqref{one:ord-norm} with fixed-degree coefficient norm equivalence
for the upper bound gives
\[
 S^{\xi q(q-1)-2qC_{m_0}\epsilon}
       \le |\mathfrak R(\mathcal G)|
       \le C S^{2q(1+2q_0)\epsilon}.
\]
Dividing the exponents by $q$, we see that the lower exponent
exceeds the upper one whenever
$2(C_{m_0}+1+2q_0)\epsilon<\xi$, since $q-1\ge1$.
Thus $Q(X)=LX+b$, where we allow $L=0$.

The heights of $L,b$ are at most $S^D$. Evaluate
\eqref{one:ord-global} at $X=\iota z$ and differentiate there in
the directions $\nu$ and $\iota 1$. This yields
\[
 |m_Lz+Pb-F(z)|\le S^{-T},\qquad |PL\nu|\le \|\nu\|S^{-T},\qquad
 |m_L-F'(z)|\le S^{-T}.
\]
Combining these estimates with \eqref{one:ord-input} and
$T>H+1$, we obtain all three bounds in \eqref{one:certificate}.
Hence $K=LJ+b$ by \eqref{one:ord-exact} for every match of this
function. The functions with fewer than $S^{\xi-2\epsilon}$
incidences cost at most $S^{\xi-\epsilon}=o(S^\xi)$ sources.
For all remaining sources we have $|PJ|\le4$ by
\eqref{one:ord-data}. Consequently Theorem~\ref{one:order}
applies simultaneously to the prescribed functions, as desired.
\end{proof}

\section{Propagation and comparison of spectral clusters}\label{part:7}

In this section we develop the finite-volume propagation argument for parallel velocities. Using an exact holomorphic tridiagonal reduction on a fine mesh, we propagate two central eigenvalues across moving phase disks (Proposition~\ref{pr:exclude}), construct a common analytic energy for two clusters (Proposition~\ref{one:common}) and derive the one-sided boundary obstruction needed in Section~\ref{part:8}.

\subsection{Propagation of two central eigenvalues}
\label{sec:propagation}

We compare two long intervals at phases differing by $n\omega$.
Initially the eigenfunctions concentrate in a single zone at each
phase. As the phases move together, several zones may occur.
We shall prove \eqref{pr:match} off small disks in the complex
phase plane and treat the interior of the disks separately.

We write $x=(\sigma,\psi)$ and $\omega=(\Omega,\eta')$.
In Proposition~\ref{pr:exclude}, $x+t=x+te_1$ and primes
denote horizontal derivatives. We shall prove the comparison
for arbitrary real unit directions with a common exceptional set.

Throughout this subsection $h>0$ is fixed. The reference energies are
in a fixed compact subinterval of the interior of the window of
positive Lyapunov exponent. We use a slightly larger compact
subinterval for the real estimates. Constants may depend on these
intervals, the fixed operator, the Diophantine bounds and any
fixed uniform bounds in the hypotheses. A positive constant denoted
by $c$ can decrease from line to line.

Let $R$ run through large dyadic integers and take a nonzero integer
$n$ with $R\asymp(\log |n|)^B$. Use the scales
\begin{equation}\label{pr:scales}
 \begin{gathered}
 |n|^{\delta_1}\le S\le |n|^{\delta_0},\qquad
 0<\delta_1<\delta_0<1,\qquad \rho=S^{-1+\xi},\\
 N=\lfloor S^{1+\epsilon}/4\rfloor,\qquad K=\lfloor S^\alpha\rfloor,\qquad
 \delta=\exp(-R^{a_3}),\\
 1/B<b<a_1<a_3<a_4<1.
 \end{gathered}
\end{equation}
The two bounds on $S$ give $\log S\asymp R^{1/B}$. In particular,
for any fixed $C,c>0$ and $b'>1/B$,
\[
                     R^C=o(S^c),\qquad S^c=o(e^{R^{b'}}).
\]
At each $R$ the lists of possible pairs $(n,S)$ are prescribed
independently of the phase, with at most $R^{O(1)}$ entries. The
short intervals for the ordered Dirichlet labels $f$ below likewise
come from a prescribed list of polynomial size in $R$, with lengths
comparable to $R$ and endpoints $O(R)$ in local coordinates. One
may use the templates of Lemma~\ref{lem:marks}. Take $\alpha>0$
sufficiently small (in particular $\alpha<1/10$) and then
$\epsilon,\xi,\gamma>0$ such that
\[
                    \epsilon+\xi+2\gamma<\alpha/200 .
\]
The upper bound needed on $\alpha$ will be independent of the
positive constants $\delta_1,\delta_0$ and of the polynomial list
exponents. A fixed finite set of choices of $\epsilon$ is allowed.

We write $x_a=x+an\omega$ for $a=0,1$ and vary these phases as
$x_a+t$. A peak at site $k\in\Z$ at a specified phase and real energy
means that some real solution at these parameters has Cauchy norm
one at $k$ and norm at most two at every $k+l$, $l\in\Z$, $|l|\le R$.
This test imposes no boundary conditions.

\begin{proposition}\label{pr:exclude}
For almost every $x$, the following assertions hold for all
sufficiently large $R$ simultaneously for the prescribed lists.
The bounds in the hypotheses are fixed in advance and can be
exhausted countably. Suppose that the following conditions hold.
\begin{enumerate}
\item At each $x_a$ there is a real solution at a common energy $E$
satisfying \eqref{jet:growth} up to $|k|\le4N$, with fixed bounds.
For $|s-E|\le e^{-R^b}$ neither phase has a peak at energy $s$ at
any site with $S^\gamma\le |k|\le S^2$.
\item A short ordered label $f$ satisfies
\[
        |f(x)-E|\le e^{-R^{a_4}},\qquad |f'(x)|\ge 1/C,\qquad |\nabla_\psi f(x)|\le e^{-R^{a_4}} .
\]
\item For some real $|t_0|\le C_0\rho$, at $x_a+t$ and energy $s$
in the moving window
\[
                |t-t_0|\le\delta,\qquad |s-f(x+t)|\le4\delta ,
\]
all peaks with $|k|\le 2N$ lie in a fixed union of at most $M$
zones on that side. The zones have radius $S^\gamma$, have centers
in $[-N/4,N/4]$ separated by at least $S^{1/2}/2$ and include
the central zone about zero.
\end{enumerate}

For each side there are a long Dirichlet interval with endpoints
at distances between $N/2$ and $N$ on opposite sides of zero together with
disjoint Dirichlet cores about the zone centers, with endpoint
distances between $K/2$ and $K$ from their centers. The endpoint
tests and confinement estimate \eqref{pr:confine} hold at $t=0$
for the long and central intervals in the original window as well as for
all intervals in the moving window. In each of these applications
where the interval contains just one zone, any two levels in the
tested window are separated by at least $e^{-S^{2\gamma}}$.

There are distinguished central and long levels $F_a(0),\lambda_a(0)$
as in \eqref{pr:initial}. They extend holomorphically with
\eqref{pr:core} and \eqref{pr:long}, including the endpoint bounds
for the normalized central modes given below. Let
$\rho_*=4(C_0+1)\rho$ and $z=t/\rho_*$. Off a family of closed disks
of total radii at most
\[
                  C S^{\alpha/50}\exp(-S^{\alpha/8})
\]
there are, for $|z|\le1$, actual long eigenvalues $\Lambda_a(z)$
satisfying \eqref{pr:tracking} and
\[
 |\Lambda_0(z)-\Lambda_1(z)|\le
                   \exp\left(-\frac{cN}{R\log N}\right).
\]
They are holomorphic on a common connected open set containing
these points and zero, where they continue the original long levels.
\end{proposition}

The derivative assumptions on $f$ enter only in counting certain
short intervals at the original phases. We first separate this
count from the continuation of the eigenvalues.

Choose a fixed fine mesh of step $1/L_0$ as below. Take
$1/B<b'<b$, $\tau=R^{b'}$, $\sigma_*=e^{-10\tau}$ and
$r_0=\lceil R^{P_2}\rceil$ with $P_2$ sufficiently large. For
$G_*=S^{\alpha/2}$ the tolerance in \eqref{pr:tracking} will be
$\sigma_*e^{-2G_*}$. Denote by $H^D_J(y)$ the Dirichlet operator
at phase $y$ on $J$. We mark the nodes
\begin{equation}\label{pr:marked}
 \mathcal M_a(f)=
 \left\{i\in L_0^{-1}\Z\cap[-2N,2N]:
   \dist\big(f(x),\sigma(H^D_{[i-r_0,i+r_0]}(x_a))\big)
       \le e^{-\tau}\right\}.
\end{equation}
The test is independent of the cuts of the long intervals.
Here $\sigma(H)$ denotes the spectrum of $H$.

\begin{lemma}\label{pr:common}
Use the lists and scales of Proposition~\ref{pr:exclude}, allowing
$R^D\le S\le |n|^{\delta_0}$ for fixed $\delta_0>0$ in place
of the bounds on $S$ in \eqref{pr:scales}. Thus we use only
$\log N=O(R^{1/B})$ and $R\le S^{1/D}$. Take $\alpha$
sufficiently small, then $\epsilon,\xi,\gamma$ as above.
Fix $P_2$ sufficiently large, a constant $C_{\mathrm m}>0$
and finally $D$ sufficiently large.
Assume items 1 and 3 of the proposition along $x_a+tu$ for a real
unit vector $u$, using $f(x+tu)$ in the moving window. Replace
item 2 by
\[
  |f(x)-E|\le e^{-R^{a_4}},\qquad
  \#\mathcal M_a(f)\le R^{C_{\mathrm m}}\quad (a=0,1)
\]
for a short ordered label $f$ from the prescribed templates.
Then for almost every $x$ the conclusions of the proposition
hold eventually, simultaneously for all such data, with
$f(x+tu)$ in \eqref{pr:core}. The minors on each side satisfy
\eqref{pr:small} and \eqref{pr:lower} in the tube constructed below.
If an interval contains $m_1$ zones, each subinterval of length
$e^{-S^{2\gamma}}$ of the tested energy window contains at most
$m_1$ eigenvalues.
\end{lemma}

\paragraph{Proof of Lemma~\ref{pr:common}.}
We first use the absence of peaks to estimate the local mass of
the eigenfunctions and the spacing of the eigenvalues. This allows
us to single out, on each side, a central eigenvalue $F_a$ and a
long eigenvalue $\lambda_a$. The two central eigenvalues can be
compared throughout $|t|\le C_6\rho$, whereas the direct comparison
of the long eigenvalues is valid only in a much smaller disk.
To extend the latter estimate we reduce the eigenvalue equation
near $F_a$ to a matrix of small dimension and estimate one of its
minors.

\paragraph{Scale hierarchy guide.}
By $R\le S^{1/D}$ and the restrictions on the exponents, for
$D$ sufficiently large we have
\[
 1\ll R\ll S^\gamma\ll K\ll S^{1/2}\ll N\ll S^2,
\]
where successive ratios tend to zero. Here $R$ is the length in
the peak test, $S^\gamma$ the radius of a zone and $K$ the scale
of its core. The centers are separated by at least $S^{1/2}/2$.
The long intervals have length comparable to $N$, well within
the range of the original exclusion of peaks.

\subsubsection{Choice of cuts and spacing on the real axis}

Take a mesh of step $1/L_0$ for a sufficiently large fixed integer
$L_0$ depending on the operator and window. Choose the endpoints
of each interval in the ranges of Proposition~\ref{pr:exclude},
at mesh points.
We can work in the middle thirds of these ranges before shifting
an endpoint by one or two mesh steps. All cores are interior to
their respective long intervals and the separation of centers makes
the cores disjoint on each side. The phase exclusions will include
every mesh choice for the long intervals and the central cores.

We detail the endpoint tests. Choose $0<\zeta<b$, put
$l=\lfloor R^\zeta\rfloor$ and $r=\lfloor R^{\zeta/2}\rfloor$.
At integer centers in the endpoint ranges require a good transfer
at length $2l$ as in Corollary~\ref{ret:sharp} and good transfers at
length $2r$ at every integer within $4R$ of the center. Test at
$(x_a,E)$ and $(x_a+t_0u,f(x+t_0u))$ for long and central intervals,
using just the second test pair for the other cores. Such centers
have relative proportion $1-o(1)$ in each range. Indeed at either
length $l'=l,r$ and ambient length $M'\asymp K$ or $N$, the bad
proportion by Corollary~\ref{ret:sharp} is at most
\[
         e^{-c(l')^\sigma}+C(l')^{C_2}(M')^{-\kappa_1}=o(R^{-1}).
\]
Indeed $M'\gtrsim S^\alpha\ge R^{D\alpha}$, so we can take
$D\alpha\kappa_1>1+\zeta C_2$.
This bound also holds on translating the range by any of the
$O(R)$ offsets needed for the length $r$. It is uniform in each
real phase-energy pair, so no count over possible energies is needed.

Denote by $G$ the transfer from the chosen integer to the inward
end of the block of length $2l$. At the test energy $s$, the log
norm of the full transfer is at least $3lL(s)/2$, while that of
the opposite half is at most $lL(s)+o(l)$ by \eqref{jet:upper}.
Thus $\|G\|\ge e^{cl}$ by unimodularity. To prescribe Dirichlet
conditions simultaneously at the two test pairs we allow three
choices for each endpoint, namely the chosen integer and the
points one or two mesh steps farther out.

In fact, let $v_i$ be the unit Dirichlet vector $(0,1)^{\mathsf T}$
at the $i$th candidate transported to the chosen integer. For
$i\ne j$, the matrix $[v_i,v_j]$ has uniformly bounded inverse
since propagation over a signed distance $u$ gives a first
component $u/h+O_h(u^2)$. Consequently
\[
 e^{cl}\le\|G\|\le C_h\big(\|Gv_i\|+\|Gv_j\|\big).
\]
For each test pair, at most one candidate fails to give a gain
$c_h e^{cl}$ for a sufficiently small $c_h$. One choice therefore
works for both pairs. By variation of constants the transfer
derivatives cost $e^{O_h(l)}$. The gains persist with smaller
constants in both real windows since the perturbation is bounded
by $C e^{O_h(l)}(e^{-R^b}+\delta)=o(1)$, using $\zeta<b<a_3$
and the Lipschitz bound on $f$.

Here is a useful relative version of the endpoint estimate. At each
integer within $2R$ of a chosen end there is a site at distance at most
$4R$, still inside the interval, with Cauchy norm more than twice as
large, for every nontrivial Dirichlet solution at that end. Within
$2r+2$ of the end compare the bound $e^{O_h(r)}$ times the endpoint
norm with the gain $c_he^{cl}$ at the inward testing point. Farther
in, apply the splitting estimate \eqref{jet:split} to the good
$2r$ transfer. All points used as destinations can be integers.

Let $Y$ be the Cauchy vector of a normalized real eigenfunction
in one of the specified windows. Unit observability and bounded
unit propagation imply $\sup\|Y\|\le C_h$. Starting at an integer
$i$ outside the allowed zones, we apply the preceding endpoint
estimate near an end and the failure of the peak test elsewhere.
At each step the Cauchy norm more than doubles and the displacement
is at most $4R$. Since the interval contains finitely many integers,
the path must terminate in a zone. If $j$ steps are taken, then
$4Rj\ge\dist(i,\mathcal Z)$ and $\|Y(i)\|\le C_h 2^{-j}$. Hence
\begin{equation}\label{pr:confine}
 \|Y(i)\|\le C_h \exp(-c\,\dist(i,\mathcal Z)/R)
\end{equation}
at all integers in the interval, where $\mathcal Z$ is the union of
the allowed zones in that interval. Real points follow by bounded
unit propagation. This applies to the central cores and long boxes
at $t=0$ (with only the central zone) and to all intervals in
the moving window with their indicated zones. In particular the
modes have $1-o(1)$ of their squared norm in the union of the zones
enlarged to radius $2S^\gamma$. The squared tail is at most
$C_h M R e^{-c S^\gamma/R}$ by summing the geometric bounds.
The endpoint derivatives of normalized core modes are bounded by
$e^{-cK/R}$.

In a single zone any two eigenvalues in the tested window are
separated by at least $e^{-S^{2\gamma}}$. More generally if there
are $m_1\le M$ zones then an interval of that length in the tested
window contains at most $m_1$ modes. In fact, for two normalized
real eigenfunctions the Wronskian of the Cauchy vectors has modulus
at most $|E_1-E_2|/h$ by integration from the common Dirichlet end
and Cauchy--Schwarz. In each enlarged zone choose the largest Cauchy
norm of the modes under comparison. If it is below $e^{-S^{2\gamma}/3}$,
all restrictions there have negligible norm. Otherwise project each
Cauchy vector at that point onto the maximizing one, with coefficient
of absolute value at most one. For energy differences at most
$e^{-S^{2\gamma}}$ the errors are $O_h(e^{-2S^{2\gamma}/3})$.
Propagation across a zone, including the error due to the difference
of the energies, costs $e^{O_h(S^\gamma)}$. Consequently on each
enlarged zone the modes lie within $o(1)$ in $L^2$ of a subspace
of dimension at most one. Extending these subspaces by zero
and taking their sum, we obtain a projection $\Pi_{\mathcal Z}$
of rank at most $m_1$ onto the sum. If there were $m_1+1$
orthonormal modes $\phi_j$ in this energy interval, then by
\eqref{pr:confine} and Bessel's inequality we would have
\[
 m_1+1-o(1)\le\sum_{j=1}^{m_1+1}\|\Pi_{\mathcal Z}\phi_j\|_2^2
 \le\rank\Pi_{\mathcal Z}\le m_1,
\]
a contradiction. When there are no zones, the increasing path
already rules out an eigenfunction.

At the original phases the given polynomially bounded solutions are
$O(e^{-c K/R})$ at the central core ends and $O(e^{-c N/R})$
at the long ends, including unit strips. Indeed start at the
nearest integer and use the absence of peaks to follow increasing
paths until reaching the central zone or leaving twice the respective
radius. Since $R=o(K)$, all steps lie within $[-4N,4N]$ and their
starting sites are within $[-S^2,S^2]$. At least a constant times the radius
divided by $R$ steps are needed and the polynomial loss there is
absorbed. After smooth cutoff, the resulting quasimodes have norm
bounded below near zero. There are distinguished real eigenvalues
$F_a(0),\lambda_a(0)$ of the central and long intervals satisfying
\begin{equation}\label{pr:initial}
 |F_a(0)-E|\le e^{-cK/R},\qquad
 |\lambda_a(0)-E|\le e^{-cN/R}.
\end{equation}
They are unique in twice these error windows by the spacing just
proved.

\subsubsection{Complex continuation from the original phases}

We now work at a single typical $x$ simultaneously for all listed
parameters. For the branches distinguished in \eqref{pr:initial}
we will prove, with any fixed sufficiently large $C_6$,
\begin{equation}\label{pr:core}
 \begin{gathered}
 |F_0(t)-F_1(t)|\le e^{-c K/R},\qquad
 |F_a(t)-f(x+tu)|\le e^{-R^{a_4}/2}
 \qquad (|t|\le C_6\rho).
 \end{gathered}
\end{equation}
\begin{equation}\label{pr:long}
 |\lambda_0(t)-\lambda_1(t)|\le e^{-cN/R}
       \qquad (|t|\le N^{-C_7}).
\end{equation}
All branches in these inequalities are holomorphic and bounded on the
indicated disks. The central core eigenfunctions can be normalized
holomorphically by $\int\varphi^2=1$. Their Cauchy vectors there are
bounded by a constant and their two endpoint derivatives are at most
$e^{-c K/R}$. In \eqref{pr:core} the constant $C_6$ may be chosen as
large as any required fixed multiple of $C_0+1$.

Here are details of the phase exclusions giving these facts. For a scale
$L=K$ or $N$ consider all its possible endpoints, the prescribed
translations by $n\omega$ and the short labels $f$ at $x$. Each
family has complexity polynomial in $L$. Approximate the characteristic
functions and initial-data transfer entries at all mesh points by
real polynomials of degree $O(L^{P_1})$ on fixed overlapping complex
boxes, with errors $e^{-L^{P_1}}$ on a fixed smaller neighborhood.
Here $P_1\ge 8$ is fixed and may be increased. This follows by Taylor
expansion on fixed smaller polydisks from the bound $e^{O_h(L)}$.
Use a fixed energy disk, large enough as specified below. For
the Dirichlet solution $w$ with unit left Cauchy data $(0,1)$,
denote the terminal Cauchy data by $(\mathfrak d,r_{\mathfrak d})$.
At a real root of $\mathfrak d$ the identity from
\S\ref{sec:partners} gives
\[
       h r_{\mathfrak d}\partial_E\mathfrak d
          =\int w^2\ge c_h,\qquad
       |\partial_E\mathfrak d|\ge e^{-C_h L}.
\]
Thus the approximating characteristic polynomial $P$ has a simple
nearby real root within $e^{-L^{P_1}/2}$ by Taylor's formula and
Rouch\'e's theorem. At any such real pair, implicit
differentiation up to order two involves only bounded powers
of the inverse energy derivative and derivatives of the
characteristic function through order two. The latter and their
first derivatives cost at most $e^{C_hL}$ by Cauchy's estimate.
Hence for a real level $b_*$ and its approximant $\widetilde b_*$
we have
\begin{equation}\label{pr:approx}
 \max_{|\beta|\le2}
 |\partial^\beta(b_*-\widetilde b_*)|\le e^{-L^{P_1}/3}.
\end{equation}
This bound is uniform on the real charts, also for translated
intervals and requires no phase exclusion.

We claim that the polynomial roots just obtained extend to
complex phase balls of radius $L^{-C}$ outside a set of phase
measure $O(L^{-A_0})$ for any prescribed $A_0>0$. We use the
nonzero phase factors of $P$, leading coefficients and
discriminants of its irreducible energy factors, the pairwise
resultants of distinct factors and the evaluations at two
distinct fixed real energies below both the compact range and
$\min V-1$. The evaluations are nonzero polynomials since at
those energies the real solution grows from the left with
derivative at least $1/h$ by $w''=h^{-2}(V-E)w$.

For each polynomial $Q$ on this list and each of its nonzero
mixed derivatives apply the following estimate in each coordinate.
On almost every coordinate line $\partial_i Q/Q$ is a sum of
at most $\deg Q$ terms $(x_i-z_j)^{-1}$, counting multiplicities.
The set where $|\partial_i Q|>L^{C'}|Q|$ has length at most
$2(\deg Q)^2L^{-C'}$ on that line. Fubini's theorem and the
polynomial bounds on all degrees and counts give the stated loss
for $C'$ large enough. Excluding the real zero sets as well, we
obtain $|\partial^\beta Q(x)|\le L^{C'|\beta|}|Q(x)|$. Thus
for $|v|\le L^{-C'-2}$,
\[
  |Q(x+v)-Q(x)|\le |Q(x)|
       \big(\exp(\sqrt d L^{C'}|v|)-1\big)<|Q(x)|.
\]
The simple root stays simple since the leading coefficients,
discriminants and resultants do not vanish. It extends as a single-valued
holomorphic function on this simply connected ball, avoiding
the two fixed energies. On each complex line through $x$,
Schottky's theorem bounds the root on the concentric half-ball
by a constant depending only on the compact real energy range
and the omitted values. The energy disk used for approximation
can thus be fixed in advance with a margin. For horizontal
continuation alone we may also run the argument with $\psi$
fixed, factoring the specialized polynomials. The degree bounds
and the exceptional length are uniform in $\psi$.

On this branch the polynomial energy derivative is nonzero, bounded
above by $e^{C_h L}$ and bounded below at the center by $e^{-C_h L}$.
Harnack's inequality applied on each complex line to
$C_h'L-\log|P_E|$ gives a lower bound $e^{-C_h''L}$ on a smaller ball.
On circles of energy radius $e^{-L^{P_1}/3}$ about that branch, the linear term
dominates the Taylor remainder and the approximation error. Rouch\'e's
theorem gives a unique holomorphic simple true branch there. The
normalizing square $\int w^2=h r_{\mathfrak d}\partial_E\mathfrak d$ obeys
\[
                 e^{-C_h'''L}\le |h r_{\mathfrak d}\partial_E\mathfrak d|\le e^{C_h'''L}.
\]
Indeed $\partial_E\mathfrak d$ inherits the preceding lower bound up to a constant by
approximation and $|r_{\mathfrak d}|\ge e^{-C_h L}$ since the terminal vector
is $(0,r_{\mathfrak d})$ and the inverse transfer has norm at most $e^{C_h L}$.
The Wronskian identity holds also at complex parameters without
conjugation. Approximate this normalizing square by the corresponding polynomial
expression on the polynomial branch, choosing the square root positive
at the real center. The relative error is $O(e^{C_hL-L^{P_1}/3})$,
so the approximating square root also extends throughout the disk
and agrees in sign at the center. The resulting data are algebraic
functions of polynomial complexity, holomorphic on the smaller ball
and bounded by $e^{O_h(L)}$. Their errors and those of the energy
branches, in all derivatives through order $L^2$, are at most
$e^{-L^{P_1}/4}$ by Cauchy's formula, since derivatives
through these orders cost at most $\exp(O(L^2\log L))$ on an
inverse-power ball.

For the normalized components at each mesh point use
Lemma~\ref{jet:small}, with a fixed large initial threshold for the
uniform real bound. For the core endpoint derivatives take the
threshold $2e^{-c K/R}$ from \eqref{pr:confine}. For the differences
of the two eigenvalues use thresholds twice the initial errors in
\eqref{pr:initial} (increasing fixed factors as needed) and for the
comparison to $f$ use $3e^{-R^{a_4}}$. Iterate the test on all mixed
derivatives through order $L^2$ with multiplier $L^{C_8}$.
All counts and degrees are polynomial since differentiation of the square root adds a power of
the normalization to the denominator, with numerator degree at most
polynomial in the differentiation order and in the original degrees.
Equivalently one may use the implicit equations for the two roots and
the normalization, clear denominators and apply the monotone slicing
proof of Lemma~\ref{jet:small}. Taking $C_8$ sufficiently large
makes the losses summable over the mesh points, shifts and listed
scales. To estimate any one of these expressions, let $T_0$ be
its initial threshold. At a remaining phase the sum of its Taylor
terms through order $L^2$ is bounded in modulus by
\[
 T_0\sum_{j=0}^{L^2}\frac{(\sqrt d L^{C_8}|t|)^j}{j!}\le2T_0
 \qquad (|t|\le L^{-C_8-1}).
\]
Shrinking the previous disk of holomorphy by an additional factor
$L^{-1}$ if necessary, we bound the tail by
$e^{O_h(L)} L^{-L^2}$ using Cauchy's inequality. Thus the desired
estimates hold on disks of inverse polynomial radius. Bounded unit
propagation extends the Cauchy data estimates from the mesh to
the entire interval.

We verify that the radius at the core scale is independent of the
subsequent choice of arithmetic parameters.
For $L=K$ the endpoint count for a central core is $O_h(K^2)$ and
each prescribed list of size $R^{O(1)}$ has size at most $K$ for
large $R$ by taking $D$ sufficiently large after $\alpha$ and
the list exponents. In particular $R\le K$. The exclusions use
only the short templates and the central cores, with the prescribed
shifts and scales. They involve no remote centers or positions of
the other zones. Thus the preceding arguments at scale $K$ give
a radius $K^{-C_*}$ with $C_*$ independent of $\alpha,D$,
the bounds on $S$ and the list exponents. Indeed we first bound the list sizes by
$K$ and take a fixed power saving in $K$ in the exceptional
measure, summable since $R$ is dyadic and $K\ge R$. Taking
$\alpha C_*<1/2$ ensures
$C_6\rho=o(K^{-C_*})$. This proves \eqref{pr:core} and
\eqref{pr:long}. We also impose these short-label estimates
at scale $R$ alone, with arbitrarily large fixed polynomial
precision and complex phase radius $R^{-C}$. In particular $f$ has
polynomial bounds on its first two derivatives on a smaller ball. The choice of
$D$ allows $r_0\rho=o(R^{-C})$ since $\rho\le R^{-D(1-\xi)}$.
All exclusions so far are summable over dyadic $R$.

\subsubsection{A holomorphic reduction in a moving energy tube}

With $r_0,\tau,\sigma_*$ as in \eqref{pr:marked}, on either long
interval use the variables
\[
          x_a+tu,\qquad s=F_a(t)+\sigma_* w,\qquad
                 |t|\le C_6\rho,\quad |w|\le 2 .
\]
A fixed shrinkage of these radii is allowed. We prove a reduction
with all exceptional phase sets independent of the chosen labels and directions.

On each mesh cell the Dirichlet problem is uniformly invertible even
for complex parameters in a fixed neighborhood of the compact real
range. This follows by free Dirichlet comparison on a sufficiently
short cell and the Neumann series. Prescribe the two nodal values and
take the outward derivatives multiplied by $h^2$. Summing these
responses at interior nodes gives a holomorphic tridiagonal matrix
$A$ of size $O_h(N)$ with bounded norm and bounded energy derivative.
The off-diagonal entries are nonzero, by the Wronskian formula
$-h^2/y(b)$ for the cell solution with $y(a)=0$, $y'(a)=1$.
Matching derivatives is equivalent to $A$ annihilating the nodal
vector. A nonzero Dirichlet solution cannot vanish at all mesh
points. The inverse of $A$, when it exists, is the Green kernel
sampled at the interior nodes, as follows by solving with point
sources there.

For real phase and complex or real energy at spectral distance
$d_*>0$ we have
\begin{equation}\label{pr:inverse}
                       \|A^{-1}\|\le C_h(1+d_*^{-1}).
\end{equation}
Indeed let $\mathcal T$ denote evaluation at the interior mesh
points and $H$ the Dirichlet operator on the interval. By the
local trace inequality on disjoint cells and the form bounds on
$H+C_h$, we have $\|\mathcal T(H+C_h)^{-1/2}\|\le C'_h$ for $C_h$
sufficiently large. By the Green kernel representation, $A^{-1}$
is obtained by composing $\mathcal T(H+C_h)^{-1/2}$, the weighted
resolvent $(H+C_h)(H-s)^{-1}$ and the adjoint of the first map.
Since $s$ ranges in a fixed compact set,
\[
 \sup_{\lambda\in\operatorname{spec}H}
 \frac{|\lambda+C_h|}{|\lambda-s|}
 \le 1+\frac{|s+C_h|}{d_*}\le C'_h(1+d_*^{-1}).
\]
The spectral theorem proves \eqref{pr:inverse}. Removing finitely
many eigenprojections from the resolvent simply restricts the
supremum to the remaining spectrum.

\paragraph{Good rows.}
For each node more than $3r_0$ from the endpoints use its short
Dirichlet interval of radius $r_0$ and denote the corresponding
matrix by $A_i$. There are finitely many templates for fractional
offsets. Mark all other rows as bad. We show that after further
summable exclusions all but at most
\begin{equation}\label{pr:bad}
                        m\le S^{\epsilon+\xi} R^{C_9}
\end{equation}
rows have short inverses holomorphic and bounded by $e^{4\tau}$
throughout the indicated tube. The count will use all possible nodes
in $[-2N,2N]$, without summing over the long boundary choices.

First mark the nodes in \eqref{pr:marked}. By hypothesis
there are at most $R^{C_{\mathrm m}}$ of them on each side.
For each other interior row we must control the short inverse
as the center energy moves with the phase.

At an unmarked row put $D_i=\det A_i$ at the
real center and energy $f(x)$. By \eqref{pr:inverse},
\[
 |D_i|\ge e^{-C_h r_0(1+\tau)},\qquad
 |(\operatorname{adj} A_i)_{pq}|\le C_h e^\tau |D_i|.
\]
Approximate the short determinants and all their cofactors, as functions
of phase and energy on fixed complex boxes, by real polynomials of
degree $O_h(r_0^4)$ to error $e^{-2r_0^4}$. Their original norms
are at most $e^{C_h r_0}$ by the matrix norm bounds. For the short
label $f$ take an algebraic approximation with error $\le e^{-3r_0^4}$
on an inverse-power complex phase ball using the preceding construction.
Compose the polynomial determinants and cofactors with this algebraic
energy branch, translating the phase in the interval matrix by the
prescribed $an+k$ and using the appropriate mesh template. All these
compositions have polynomial complexity in $R$, also through
$r_0^6$ derivatives by implicit differentiation.

Use dyadic thresholds $U$ ranging from $e^{-r_0^3}$ to $e^{r_0^3}$
with fixed enlargements. Apply the real slicing estimate to the
composed determinants at threshold $U$ and to each cofactor at
threshold $e^{2\tau}U$, iterating over all mixed derivatives
through order $r_0^6$ with successive thresholds multiplied by
\[
                         M_0=(r_0^3\rho)^{-1}.
\]
Since $M_0^{-1}=r_0^3\rho$, the exceptional measure for a given
translate is bounded by $R^C\rho$, including the variation of
the energy with the base phase. If $m_{\rm exc}(x)$ counts rows
failing at least one test, then
\[
 \int m_{\rm exc}(x)\dd x\le C N R^C\rho
 \le R^C S^{\epsilon+\xi}.
\]
The count includes all short labels at the origin, before one of
them is selected. By Chebyshev's inequality we can make the
bound in \eqref{pr:bad} hold outside a summable sequence of phase
sets by taking $C_9$ sufficiently large before $D$, including
the polynomially many choices at each dyadic $R$. This absorbs
the $O_h(r_0)$ boundary rows and the nodes in \eqref{pr:marked}.
By Borel--Cantelli the bound holds eventually at almost every
$x$, simultaneously for all the listed choices, before $u$ or
the label is selected.

We verify the inverse bound at a remaining row. Take a dyadic
$U$ with $2|D_i|\le U\le4|D_i|$. Such a choice is possible since
$e^{-C_h r_0(1+\tau)}\le |D_i|\le e^{C_h r_0}$ and $\tau=o(r_0)$.
For the determinant or a cofactor let $T_0$ denote $U$ or
$e^{2\tau}U$, respectively. For $|t|\le C_6\rho$, the variation
of the Taylor polynomial through degree $r_0^6$ is bounded by
\[
  T_0\big(e^{\sqrt d M_0 C_6\rho}-1\big)=O(r_0^{-3})T_0.
 \]
The circle of radius $r_0\rho$ lies in the ball of the short
branch by the choice of $D$.
By its derivative bound the energy stays in the fixed boxes.
Cauchy's estimate therefore bounds the tail by
$e^{C_h r_0}(C_6/r_0)^{r_0^6}=o(|D_i|)$.
Including the approximation errors, the determinant at $f(x+tu)$
has modulus at least $|D_i|/2$ and each cofactor has modulus at
most $C e^{2\tau}|D_i|$. Hence the inverse norm is at most
$C_h r_0 e^{2\tau}\le e^{3\tau}$. By \eqref{pr:core} the change
of the matrix on replacing $f(x+tu)$ by $F_a(t)+\sigma_* w$ is
bounded by $C_h(e^{-R^{a_4}/2}+2e^{-10\tau})=o(e^{-3\tau})$.
The Neumann series proves the required bound $e^{4\tau}$.

\paragraph{Right inverse.}
Let $\mathcal G$ be the good row set and $\mathcal B$ its complement,
of size $m$. For each good row take the column of its short inverse
with source at that row, extended by zero to all long nodes.
We write $P$ for the rectangular matrix of these columns. For real
$t,w$ each column solves the homogeneous differential equation on
each side of its source. Its Cauchy vectors there have norm at most
$C_h e^{4\tau}$ by cell interpolation.
Take $l_0=\lfloor r_0^{\zeta_0}\rfloor$ with $0<\zeta_0<1$ and
$\zeta_0 C_0'<1$, where $C_0'$ is the exponent $C_0$ in
Corollary~\ref{ret:sharp}. We fix $P_2$ large enough that
$P_2\zeta_0>b'$, so $\tau+\log N=o(l_0)$ since
$\log N=O(R^{1/B})=o(\tau)$. There is a good
$2l_0$ block in the middle half of each side, at every one of the
real energies under consideration. By \eqref{jet:split} the Cauchy
data at its center are bounded by $e^{4\tau-c_h l_0}$ up to a fixed
factor. Retain only the part from a neighboring mesh point out to
the short endpoint, putting the rest equal to zero. In the short
matrix its residual has only a bounded number of entries of size
$O_h(e^{4\tau-c_h l_0})$. Applying the same short inverse once more
shows that the outermost nodal values are
$O_h(e^{8\tau-c_h l_0})$. Thus the error of each extended column
as a right inverse for its source is exponentially small in $l_0$.

To pass to complex parameters we apply the two-constants theorem
in each half disk, first in $t/\rho$ with $w$ real and then in $w$.
Each entry of the residual is holomorphic and bounded by
$C_h e^{4\tau}$ on the original bidisk. On fixed smaller half disks
the harmonic measure of the diameter is bounded below by a constant
$\theta>0$. Hence the logarithm of the modulus of each residual
entry is at most $-c_h\theta^2l_0+O_h(1+\tau)$. The original
$t/\rho$ radius may be taken sufficiently large and the final
$w$ radius decreased independently. Since $\tau+\log N=o(l_0)$,
we obtain $\|A_{\mathcal G}P-1\|\le e^{-c'_h l_0}<1/2$.
In particular $A_{\mathcal G}P$ is invertible and the matrices
\begin{equation}\label{pr:projection}
       \mathcal R=P(A_{\mathcal G}P)^{-1},\qquad
       \Pi=1-\mathcal R A_{\mathcal G}
\end{equation}
are holomorphic, with norms at most $\exp(C_h(\tau+\log N))$.
Here a row subscript means restriction to those rows.
We have $A_{\mathcal G}\mathcal R=1$ and $\Pi$ is a projection onto
$\ker A_{\mathcal G}$ of dimension $m$.

\subsubsection{Minor estimates and continuation outside small disks}

Fix $\rho_*=4(C_0+1)\rho$ and take the initial constant $C_6$ large
enough that the final bidisk contains $|z|=|t/\rho_*|\le5$,
$|w|\le c_*$ for some fixed $c_*>0$. From now on $z=t/\rho_*$.
For every injection $Q$ of $m$ coordinate columns into the long
node space put
\[
                  U_Q(z,w)=\det(A_{\mathcal B}\Pi Q).
\]
When both phases are used we write $U_{a,Q}$. Every physical
Dirichlet eigenvalue in the tube gives a zero of every $U_Q$ since
$A_{\mathcal B}$ then has a kernel on $\ker A_{\mathcal G}$.
The converse for an individual minor is not assumed.

We set $M_*=S^{\alpha/50}$ and $G_*=S^{\alpha/2}$.
Taking $D$ sufficiently large after $C_9$ in \eqref{pr:bad},
we have
\begin{equation}\label{pr:budget}
 \begin{gathered}
    m(\tau+\log N+S^{2\gamma})=o(M_*),\qquad
    S^{\alpha/2}=o(K/R),\\
    R\log N=o(S^{\min(\epsilon/2,\,3\alpha/10)}).
 \end{gathered}
\end{equation}
Indeed the first left hand side is bounded by
$C S^{\epsilon+\xi+2\gamma+(C_9+1)/D}$ since $\tau\le R$.
It suffices to require
\[
 \frac{C_9+1}{D}<\frac{\alpha}{50}-(\epsilon+\xi+2\gamma),
 \qquad \frac{1+1/B}{D}<\min(\epsilon/2,3\alpha/10).
\]
The second inequality also gives $1/D<\alpha/2$, as required
for $G_*=o(K/R)$.
In particular $U_Q$ and its first two $w$ derivatives are bounded
by $e^{C M_*}$ on fixed smaller tubes by the determinant norm bound
and Cauchy's inequality. We have uniformly
\begin{equation}\label{pr:small}
                       |U_Q(z,0)|\le e^{-cK/R}.
\end{equation}
In fact put the normalized analytic core mode at the mesh nodes and
extend by zero. Its nodal norm is bounded below by $c_h$, since
$\int\varphi^2=1$ implies $\int|\varphi|^2\ge1$ and cell interpolation
is bounded. Its residual under $A$ is confined to the two endpoint
nodes and is bounded by $C_h e^{-cK/R}$ from the derivative estimates.
By \eqref{pr:projection} the projected vector differs from it by at
most $e^{-c'K/R}$ and the remaining residual is still exponentially
small in $K/R$. In particular $m\ge1$. In an orthonormal basis of
$\ker A_{\mathcal G}$ the square matrix of $A_{\mathcal B}$ restricted
to this space has one singular value bounded by $e^{-c' K/R}$.
Factor $A_{\mathcal B}\Pi Q$ through this basis. The other factors
cost at most $e^{C M_*}$ by \eqref{pr:budget}, proving
\eqref{pr:small} with a smaller $c$.

For real $z$ and complex or real energy off the spectrum, write
$d_1\le\cdots\le d_m$ for the distances to the nearest long
eigenvalues with multiplicities. Then
\begin{equation}\label{pr:lower}
       \max_Q |U_Q|\ \ge\ (C_h N)^{-C m}
                        \prod_{i=1}^m\min(1,d_i).
\end{equation}
Indeed denote by $B_{\mathcal B}$ the columns of $A^{-1}$ with
sources in $\mathcal B$. Since $A_{\mathcal G}B_{\mathcal B}=0$,
we have $\Pi B_{\mathcal B}=B_{\mathcal B}$ and
$A_{\mathcal B}\Pi B_{\mathcal B}=1$. Subtracting the sampled
contributions of the $i-1$ nearest eigenprojections changes
$B_{\mathcal B}$ by a matrix of rank at most $i-1$. Thus, by
\eqref{pr:inverse}, its $i$th largest singular value is bounded
by $C_h(1+d_i^{-1})$. Orthogonal projection onto
$(\ker(A_{\mathcal B}\Pi))^\perp$ gives the minimal norm right inverse
and does not increase any singular value. Its singular values are
the reciprocals of the nonzero singular values of
$A_{\mathcal B}\Pi$ in reverse order. By Cauchy--Binet,
\[
 \sum_Q |U_Q|^2
 =\det\big((A_{\mathcal B}\Pi)(A_{\mathcal B}\Pi)^*\big)
 \ge C_h^{-2m}\prod_{i=1}^m\min(1,d_i)^2,
\]
with $C_h$ enlarged by a fixed factor. As there are at most
$(C_hN)^m$ minors, we obtain \eqref{pr:lower}.

Take $w_*=i\exp(-S^{\alpha/12})$ at $z=0$. By \eqref{pr:initial}
the distance to the distinguished long eigenvalue satisfies
\[
 \sigma_*|w_*|\le |F_a(0)+\sigma_*w_*-\lambda_a(0)|
     \le\sigma_*|w_*|+2e^{-cK/R}=o(e^{-S^{2\gamma}}).
\]
Thus this is the nearest eigenvalue by single-zone spacing. All
other distances are at least $e^{-S^{2\gamma}}/2$ since the tested
window also has a larger margin. By \eqref{pr:lower} and
\eqref{pr:budget} some minor has
$|U_Q(0,w_*)|\ge |w_*| e^{-C M_*}$. The constant term in
\eqref{pr:small} and the Taylor error $O(e^{C M_*}|w_*|^2)$ are
both negligible relative to this bound since
$M_*=o(S^{\alpha/12})$ and $S^{\alpha/12}=o(K/R)$. Hence
$|\partial_w U_Q(0,0)|\ge e^{-C'M_*}$. For each phase choose one
such $Q$ and denote the chosen minor by $U_a$. After multiplying
its $w$ derivative at $w=0$ by $e^{-C'' M_*}$, obtain holomorphic
functions $d_a^*(z)$ on $|z|\le4$ with
\[
      |d_a^*(z)|\le1,\qquad |d_a^*(0)|\ge e^{-C'''M_*}.
\]
No exceptional phase estimate was taken over the choices of $Q$.

Let $D_*=d_0^*d_1^*$. If $|D_*(z)|>e^{-G_*}$, then
$|d_a^*(z)|>e^{-G_*}$ for $a=0,1$. On $|w|=e^{-2G_*}$ we have
\begin{align*}
 |w\partial_w U_a(z,0)|&\ge e^{-3G_*},\\
 |U_a(z,w)-w\partial_w U_a(z,0)|
 &\le e^{-cK/R}+C e^{C M_*-4G_*}=o(e^{-3G_*}),
\end{align*}
by \eqref{pr:budget} and \eqref{pr:small}. Rouch\'e's theorem
implies that $U_a(z,\cdot)$ has a unique simple zero inside the
circle. By uniqueness the local branches agree on overlaps, so the
corresponding energies $\Lambda_a(z)$ are holomorphic and satisfy
\begin{equation}\label{pr:tracking}
            |\Lambda_a(z)-F_a(\rho_* z)|\le \sigma_* e^{-2G_*}.
\end{equation}
We need to check that these are eigenvalues of the long intervals.
By \eqref{pr:initial} and \eqref{pr:budget},
$|\lambda_a(0)-F_a(0)|\le2e^{-cK/R}<\sigma_*e^{-2G_*}$.
The true eigenvalue, being a zero of every minor, must therefore
equal $\Lambda_a(0)$. The same holds in a neighborhood of zero
by continuity and uniqueness in the circle. Let $\Omega$ denote
the component of $\{|z|<2,\ |D_*(z)|>e^{-G_*}\}$ containing zero.
The long characteristic determinant evaluated at $\Lambda_a(z)$
vanishes near zero and hence on $\Omega$ by the identity theorem.
Thus the use of a single minor introduces no spurious eigenvalue.

Jensen's formula in the radius-four disk bounds the number of zeros
of $D_*$ in the radius-three disk by $C M_*$. Divide by the Blaschke
factors for the zeros inside a circle of radius in $(5/2,3)$ avoiding
all zeros. The quotient has modulus at most one and modulus at least
$e^{-C M_*}$ at zero, so Harnack applied to minus its logarithm of
modulus bounds it below by $e^{-C' M_*}$ on $|z|\le2$. Each removed
factor has modulus at least a fixed multiple of the distance to its
zero there. Outside disks of radius $\exp(-S^{\alpha/8})$ around
these zeros, on $|z|\le2$ the loss in $\log|D_*|$ is at most
$CM_*(1+S^{\alpha/8})=O(S^{29\alpha/200})=o(S^{\alpha/5})$.
Thus
\[
                        |D_*(z)|\ge e^{-S^{\alpha/5}} .
\]
The total radii are at most $C M_* e^{-S^{\alpha/8}}$. Merge
intersecting closed disks into disks of the sum of their radii,
enlarging initially by a fixed factor so the final boundaries avoid
the original disks. No merged disk reaches zero. In fact the lower
bound at zero and Cauchy's derivative bound there put each zero
of $D_*$ at distance at least $c e^{-C M_*}$ from the origin,
whereas the total radii are $o(e^{-C M_*})$.
Every point of $|z|\le1$ outside these disks connects to zero in
$\Omega$, by replacing the obstructed portions of a straight segment
by boundary arcs. The detours cost at most a constant times the
total radii. We write $\mathcal D$ for the union of the enlarged disks.

It remains to propagate the sharper estimate \eqref{pr:long}
through $\Omega$. To control the boundary portions on which
$|D_*|=e^{-G_*}$ we consider the bounded holomorphic function
\[
 Z(z)=D_*(z)^{\lceil N/G_*\rceil}
             \big(\Lambda_0(z)-\Lambda_1(z)\big),\qquad z\in\Omega.
\]
Choose a radius $r_*\in[N^{-C_{10}},2N^{-C_{10}}]$ whose circle
avoids $\mathcal D$, with $C_{10}>C_7+2$. The total radii
are $o(N^{-C_{10}})$, so such a circle exists and the detours
from zero to it stay in $|z|\le 3N^{-C_{10}}$. In physical
coordinates this lies in $|t|\le N^{-C_7}$ as required by
\eqref{pr:long}. Thus uniqueness near zero and the identity theorem
give $\Lambda_a(z)=\lambda_a(\rho_*z)$ on that circle. We obtain
$|Z|\le e^{-cN/R}$ there. On the internal boundary of $\Omega$ the
upper limit of $|Z|$ is at most $C e^{-N}$ by the multiplier and
on the outer circle of radius two it is at most a constant. Apply
the maximum principle to $\log|Z|$ in the intersection with
$r_*<|z|<2$, using the harmonic majorant
\[
             \log C-\frac{cN}{R}
                   \frac{\log(2/|z|)}{\log(2/r_*)}
\]
with a sufficiently small $c>0$. The majorant applies on every
component cut out by the inner circle. Inside that circle the
maximum principle gives the constant bound $e^{-cN/R}$ for $|Z|$.
Since $\log(2/r_*)=O(\log N)$, for $|z|\le1$ outside $\mathcal D$
we obtain
\[
 \log|\Lambda_0(z)-\Lambda_1(z)|
 \le -\frac{c'N}{R\log N}+\lceil N/G_*\rceil S^{\alpha/5}.
\]
The second term is $O(NS^{-3\alpha/10})=o(N/(R\log N))$ by
\eqref{pr:budget}. Consequently
\begin{equation}\label{pr:match}
 |\Lambda_0(z)-\Lambda_1(z)|\le
        \exp\left(-\frac{cN}{R\log N}\right)
 \qquad (|z|\le1,\ z\notin\mathcal D).
\end{equation}
Both energies here are genuine eigenvalues of their respective complex
long problems. This completes the proof of
Lemma~\ref{pr:common}.\hfill$\square$

\subsubsection{The levels at the marked nodes}

We give an estimate for \eqref{pr:marked} valid before imposing
any bound on $\#\mathcal M_a(f)$. We allow the full range of $S$
in Lemma~\ref{pr:common}. For a marked node $i$ let $k=\lfloor i\rfloor$
and include the fractional offset $i-k$ in the template for the
interval of radius $r_0$. By integer translation the two phases
to compare are
\[
              X=x,\qquad Z=x+(an+k)\omega .
\]
Let $F,G$ be the algebraic approximants of $f$ and the witnessing
level of the second template in their own phase variables.
The polynomial degree bounds give chart complexities
$R^{O(1)}$ and by \eqref{pr:approx} we may take errors
$o(e^{-2\tau})$ through order two.

At almost every $x$, eventually for all marked nodes,
\begin{equation}\label{pr:markedjet}
 \max_{|\beta|\le2}
 |\partial^\beta F(X)-\partial^\beta G(Z)|
                   \le C N^8 e^{-\tau}.
\end{equation}
Indeed the difference $F(x)-G(x+(an+k)\omega)$ is at most
$2e^{-\tau}$ in modulus. Apply Lemma~\ref{jet:small} at this
threshold and then to its first derivatives at threshold
$2N^4 e^{-\tau}$, with multiplier $N^4$ both times. For each
listed pair $(n,S)$ summing the exceptional measures over
$|k|\le2N+2$, the finitely many offsets and the root charts
costs $O(R^C N^{-3})$. The exponent $C$ is independent of $D$.
Since $N\gtrsim R^{D(1+\epsilon)}$, this is summable over
the polynomial lists and dyadic $R$ for $D$ sufficiently large.
Borel--Cantelli proves \eqref{pr:markedjet}.

\begin{proof}[Proof of Proposition~\ref{pr:exclude}]
Take $u=e_1$. Since $\log S\asymp R^{1/B}$, we have $S\ge R^D$
eventually for every fixed $D$. We need only bound the number
of nodes in \eqref{pr:marked}. By \eqref{pr:markedjet} the
values and gradients agree to $e^{-\tau/2}$, since
$\log N=o(\tau)$. Both horizontal derivatives
have absolute value at least $1/(2C)$ by the hypothesis on $f'(x)$.
Both transverse gradients are $O(e^{-\tau/2})$ by the additional
hypothesis and the gradient comparisons. By Lemma~\ref{ret:chart},
the first coordinate differences of all such phase pairs are
covered by $R^{O(1)}$
intervals of radius at most $e^{-\tau/3}$. Here the two charts
are considered in independent phase variables before imposing the
translation, so this cover is common to all $k$. For fixed $a,n$
the differences corresponding to distinct $k$ are separated on
the circle by at least $c(5N)^{-A}$ by the Diophantine inequality.
This proves the count, including the finitely many mesh offsets.
Thus Lemma~\ref{pr:common} applies with a fixed $C_{\mathrm m}$.
\end{proof}

\subsubsection{A velocity estimate for a group of levels}

\begin{lemma}\label{pr:remote}
On a finite Dirichlet interval write $b_1<b_2<\cdots$ for the
eigenvalues at a real phase $y$ and $\varphi_p$ for corresponding
real normalized eigenfunctions. Let $W$ and $W_2$ denote multiplication
by the first and second derivatives of the potential along
$y+tu$ at $t=0$ for a real unit vector $u$. Primes on $b_p$
denote derivatives along this line. Then
\begin{equation}\label{pr:trace}
 2\sum_{p\le i<q}
 \frac{|\langle \varphi_p,W\varphi_q\rangle|^2}{b_q-b_p}
 =\sum_{p\le i}
 \left(\langle\varphi_p,W_2\varphi_p\rangle-b_p''\right).
\end{equation}
In particular if $p<q\le d_0$, $b_q-b_p\le 2e^{-R^{a_1}}$,
$d_0\le R^C$ and $|b_i''|\le R^C$ for all $i\le d_0$, then
\[
            |\langle\varphi_p,W\varphi_q\rangle|
                        \le R^{C'} e^{-R^{a_1}/2}.
\]
\end{lemma}
\begin{proof}
The Dirichlet eigenvalues are simple. Differentiating the
eigenvalue equation and the normalization of a real eigenfunction,
we have
\[
 \begin{gathered}
 b_p'=\langle\varphi_p,W\varphi_p\rangle,\qquad
 \langle\varphi_p,\partial_u\varphi_p\rangle=0,\\
 \langle\varphi_q,\partial_u\varphi_p\rangle
       =\frac{\langle\varphi_q,W\varphi_p\rangle}{b_p-b_q}
       \qquad(q\ne p).
 \end{gathered}
\]
Differentiating the first identity once more and expanding
$\partial_u\varphi_p$ in the orthonormal eigenbasis, we obtain
\[
 b_p''=\langle\varphi_p,W_2\varphi_p\rangle
 +2\sum_{q\ne p}
 \frac{|\langle\varphi_q,W\varphi_p\rangle|^2}{b_p-b_q}.
\]
The series converges absolutely since $b_p$ is isolated and the
sum of the numerators is at most $\|W\varphi_p\|_2^2$.
Summing over $p\le i$, the terms with $p,q\le i$ cancel in
pairs. This proves \eqref{pr:trace}. For $p<q\le d_0$, take
$i=p$ and retain just the $(p,q)$ term on the nonnegative left
side. It follows that
\[
 |\langle\varphi_p,W\varphi_q\rangle|^2
 \le \tfrac12(b_q-b_p)d_0(\|W_2\|+R^C)
 \le R^{2C'}e^{-R^{a_1}},
\]
which proves the desired estimate.
\end{proof}

\subsection{A common analytic energy for two clusters in one phase variable}
\label{sec:one-common}

We use a scalar phase increment. The argument applies when the two
families of velocities have only the central velocity in common.
We first give the precise finite-volume inputs, including those for
truncations. Use \eqref{pr:scales} and put
\begin{equation}\label{one:scales}
 \Delta=e^{-S^{\alpha/15}},\qquad r=e^{-S^{\alpha/10}},\qquad
 \mathcal P=\frac{N}{R\log N},\qquad \eta=e^{-S^{\alpha/3}} .
\end{equation}
In this subsection $z=t-t_*$ is the \emph{physical} complex phase increment
about a real encounter $t_*$. We write $\mathcal E$ for its energy.
We have $\log(1/\Delta)=o(\log(1/r))$, $\log(1/r)=o(\mathcal P)$
and $\eta=o(r^p)$ for every fixed $p>0$.
All limiting assertions concern a sequence of configurations with
$S\to\infty$. We use uniform constants for any fixed bound $M$ on
the number of cores per interval.

\subsubsection{Finite spectral clusters and their first derivatives}

For each $a=0,1$ let $H_a(z)$ be a long Dirichlet operator at
phase $x_a+(t_*+z)u$ with $u=1$. Each interval contains
at most $M$ disjoint cores $J_{a,i}$, one of which, $J_{a,0}$, is
the central core of radius comparable to $K$. The endpoints are
held fixed when the phase changes. The differences $H_a(z)-H_a(0)$
are bounded holomorphic multiplication operators of norm
$O_h(|z|)$ on a fixed small disk, uniformly in the interval lengths.
Use the following inputs at $z=0$.
\begin{enumerate}
\item Each core restriction has at most one eigenvalue in
$|s-\mathcal E|\le100\Delta$. Each normalized mode of a core there
has a smooth cutoff in that core, extended by zero, differing from
the mode in $L^2$ norm by at most $\eta$ and with residual at its
energy at most $\eta$.
\item For every real normalized mode of the long problem in this
window one can cut it off into the cores, losing $o(1)$ in $L^2$
norm and with residual at most $\eta$ on each core. More precisely
the mode differs in norm by $o(1)$ from the sum of its cutoff pieces,
each in the corresponding Dirichlet domain.
\end{enumerate}
For any truncated interval the same hypotheses refer to the cores
retained in it. We require them only on intervals to which the
argument is applied. They allow a common choice of the spectral
contour for all such truncations.

For example, the inputs follow from \eqref{pr:confine} and the
single-zone spacing argument when the only allowed peak zones are
of radius $S^\gamma$, each lies in the middle part of a separate
$K$-core and the end tests hold on the intervals in question.
In detail, the real energy window must be contained in the peak
testing window. On a core the one-zone spacing $e^{-S^{2\gamma}}$
exceeds $200\Delta$. The unit strips at the core ends are at distance
$\gtrsim K$ from all zones. The Cauchy data of both core and
long modes there are bounded by $e^{-cK/R}$ by the increasing
paths and the commutator with a fixed smooth cutoff in each strip
costs only a constant. The tails outside the cores have squared
norm $O_h(MR e^{-cK/R})$. These bounds suffice since
$S^{\alpha/3}=o(K/R)$.

\begin{lemma}\label{one:cluster}
Choose $b_*\in[10\Delta,20\Delta]$ at distance at least $c_M\Delta$
from all numbers $|E_{a,i}-\mathcal E|$, where $E_{a,i}$ range
over the core energies in the testing window. Call an index selected
if $|E_{a,i}-\mathcal E|<b_*$. We write $v_{a,i}$ for the real
derivative of the corresponding core level at $z=0$.
For each long interval, or any truncation with the stated inputs,
the spectral circle $|s-\mathcal E|=b_*$ encloses precisely as many
eigenvalues as there are selected cores in that interval, counting
multiplicities, throughout $|z|\le c'_M\Delta$. Its enclosed spectrum
is the spectrum of a holomorphic matrix $B_a(z)$ on the space of
the selected indices in that interval. In a suitable basis
\begin{equation}\label{one:linear}
 \begin{gathered}
 B_a(z)=\operatorname{diag}_{i}\ell_{a,i}(z)+\mathcal E_a(z),
 \qquad \ell_{a,i}(z)=E_{a,i}+zv_{a,i},\\
 \|\mathcal E_a(z)\|\le C_M(\eta/\Delta+|z|^2/\Delta^2)
 \qquad (|z|\le 5r).
 \end{gathered}
\end{equation}
In particular the error is $o(r)$. The basis vectors in the physical
space are $o(1)$ in $L^2$ norm from the corresponding normalized
core modes at $z=0$, extended by zero, uniformly on $|z|\le5r$.
\end{lemma}
\begin{proof}
We first count the eigenvalues at $z=0$. There are at most $2M$
numbers to avoid in choosing $b_*$. The intervals of radius
$c_M\Delta$ about these numbers have total length at most
$4Mc_M\Delta<10\Delta$ for $c_M$ sufficiently small, so the same
$b_*$ works for all the truncations.

Consider one of the intervals and let $p$ be its number of selected
cores. Cutting a real normalized mode in the testing window into the
cores, we obtain a vector of norm $1-o(1)$ with residual $O_M(\eta)$
for the direct sum of the core operators. The corresponding energy
is within $O_M(\eta)$ of the spectrum of this direct sum.
Since $\eta=o(\Delta)$ and levels outside the testing window are
at distance at least $80\Delta$ from the circle, the real spectrum
of the interval stays at distance at least $c_M\Delta/2$ from it.

Let $P(0)$ be the spectral projection onto the enclosed modes.
Projecting the cutoffs of the $p$ selected core modes by $P(0)$,
we lose at most $C_M\eta/\Delta$ in norm by the spectral theorem.
As the cutoffs are disjoint and have norm $1-o(1)$, their images
are independent. Conversely, if the range contained $p+1$
orthonormal eigenfunctions, cut each of them into the cores and
project the pieces onto the selected core modes. The component
discarded at this last step is $O_M(\eta/\Delta)$ by the core
spectral margin. Thus $p+1$ orthonormal vectors would be within
$o(1)$ of a fixed $p$-dimensional subspace, contradicting Bessel's
inequality. Hence $\rank P(0)=p$, including the case $p=0$.

The resolvent on the energy circle at zero has norm at most
$2/(c_M\Delta)$. The Neumann series gives a uniform bound
$C_M/\Delta$ on $|z|\le 2c'_M\Delta$ for a sufficiently small
constant $c'_M>0$. The Riesz projection $P(z)$ and $H_a(z)P(z)$
therefore have norms $O_M(1)$, by their contour integrals.
The range has constant dimension. At $z=0$ orthonormalize the
projected core cutoffs, obtaining a basis differing by
$O_M(\eta/\Delta)$ from the modes extended by zero. This follows
by applying the inverse square root of their Gram matrix, which
differs from the identity by $O_M(\eta/\Delta)$. In this basis
the restricted real operator differs from the core diagonal by
$O_M(\eta/\Delta)$ by the residual estimates and the bounded
spectrum on the range.

For the holomorphic identification put $X=\operatorname{Ran}P(0)$
and $U(z)=P(z)|_X$. We have $\|U(z)-U(0)\|\le C_M|z|/\Delta$,
by the resolvent identity. Decreasing $c'_M$ if needed, the map
$P(0)U(z):X\to X$ is invertible with bounded inverse. The matrix
in the moving frame is the restriction to $X$ of
\[
      B_a(z)=(P(0)U(z))^{-1}P(0)H_a(z)U(z).
\]
The matrix $B_a$ is bounded and holomorphic. Differentiating
$P(z)^2=P(z)$, we have $P(0)P'(0)P(0)=0$. Since $H_a(0)$
commutes with $P(0)$, both terms containing $U'(0)$ vanish in the
derivative of $B_a$. Hence
\[
 B_a'(0)=P(0)H_a'(0)|_X.
\]
The compression of the multiplication operator $H_a'(0)$ to the
original core modes is diagonal by disjointness of supports, with
entries $v_{a,i}$ by the Hellmann--Feynman formula. Passing to our
orthonormal basis changes this matrix by $O_M(\eta/\Delta)$.
Cauchy's inequality on the disk of radius $c'_M\Delta$ bounds the
remaining Taylor terms by $C_M|z|^2/\Delta^2$ for $|z|\le5r$.
This proves \eqref{one:linear}, since
$\eta/\Delta+r^2/\Delta^2=o(r)$. The physical basis differs from
the extended core modes by $O_M((\eta+r)/\Delta)=o(1)$, as desired.
\end{proof}

\subsubsection{A holomorphic simultaneous approximation}

\begin{proposition}\label{one:common}
Assume the inputs of Lemma~\ref{one:cluster} for both long intervals.
Suppose the two central cores are selected, their energies satisfy
$E_{a,0}=\mathcal E+o(r)$ while their velocities satisfy
$v_{0,0}-v_{1,0}=o(1)$. For any two distinct selected indices
$(a,i),(b,j)$ other than the pair of central indices assume
\begin{equation}\label{one:disjoint}
                         |v_{a,i}-v_{b,j}|\ge c>0 .
\end{equation}
This includes pairs on the same side. Suppose for some
$r_*\in[r,2r]$ and every $|z|=r_*$ the two long operators have
eigenvalues $\lambda_a(z)$ in the respective clusters of
Lemma~\ref{one:cluster} such that
\begin{equation}\label{one:outer}
                   |\lambda_0(z)-\lambda_1(z)|\le e^{-\kappa\mathcal P}
\end{equation}
for a fixed $\kappa>0$. They need not be labeled continuously on
the circle. There is a bounded holomorphic function $L$ on
$|z|\le 3r/4$, real for real $z$, such that
\begin{equation}\label{one:accuracy}
  \max_{a=0,1}\dist\!\left(L(z),\sigma(B_a(z))\right)
                  \le \exp\left(-c'_M\frac{N}{R\log N}\right).
\end{equation}
Here and below positive constants may depend on the fixed margins
and on $\kappa$.

There is a radius $r_c\in[r/3,r/2]$ such that
\begin{equation}\label{one:center}
     \max_{a=0,1}|L(z)-\ell_{a,0}(z)|=o(r)
                              \qquad (|z|\le r_c).
\end{equation}
On $|z|=r_c$ the root in \eqref{one:accuracy} on each side is simple
and unique. Each associated eigenfunction of the full long problem,
normalized in $L^2$, has squared $L^2$ mass $1-o(1)>1/2$ in the
central $K$-core, uniformly on that circle.
\end{proposition}

In applying \eqref{pr:match}, the comparison there is written in the
variable $t/\rho_*$. If $|t_*|\le\rho_*/2$, all circles about $t_*$
with physical radii in $[r,2r]$ stay in the comparison disk.
The deleted disks have total physical radii at most
$C\rho_* M_*e^{-S^{\alpha/8}}=o(r)$. Thus some such circle avoids
them. The genuine roots in \eqref{pr:tracking} are then inside the
energy contour in Lemma~\ref{one:cluster} whenever the central cores
at $t_*$ are the tracked branches with $E_{a,0}=\mathcal E+o(r)$.
Indeed the change of a tracked core energy over distance $2r$
is $o(\Delta)$ by the polynomial derivative bounds.
This supplies \eqref{one:outer} with its full exponential precision.

\begin{proof}
We first construct a meromorphic function which approximates one
root of each characteristic polynomial. The point is that the
pair in \eqref{one:outer} may vary from point to point. We shall
therefore use symmetric polynomials of the roots and then remove
the poles by Cauchy's formula.

\paragraph{Scale hierarchy guide.}
By \eqref{one:scales}, for any fixed $c>0$,
\[
 e^{-c\mathcal P}\ll\eta\ll r\ll\Delta\ll1,
\]
where consecutive ratios tend to zero. We have a cluster of width
$O(\Delta)$ and compare its roots at phase distance $O(r)$.
The cutoff error $\eta$ suffices for the first-order expansion,
whereas \eqref{one:outer} will be used to reach the accuracy
$e^{-c\mathcal P}$.

Let $P_a(s,z)=\det(sI-B_a(z))$, of degree $1\le m_a\le M$ in $s$.
By Lemma~\ref{one:cluster} the coefficients are bounded on
$|z|\le c'_M\Delta$ and are real for real $z$. We first consider
$z_b=ir_*$. For any pair in \eqref{one:disjoint},
\[
 |\operatorname{Im}(\ell_{a,i}(z_b)-\ell_{b,j}(z_b))|
 =r_*|v_{a,i}-v_{b,j}|\ge cr.
\]
In particular the diagonal entries in \eqref{one:linear} are
separated by at least $cr$ on each side. The norm of the perturbation in \eqref{one:linear}
is $o(r)$. By the resolvent bound for a diagonal matrix and
continuity of the ranks of the spectral projections, there is
exactly one simple root within $o(r)$ of each diagonal entry.
It follows that all differences of roots on opposite sides have
modulus at least $cr/2$ except possibly the central pair.

We write $\mu_i(z)$, $1\le i\le m_0$, for the unordered roots of
$P_0(\cdot,z)$ with multiplicity. Define
\[
 d_i=P_1(\mu_i,z),\qquad
 A(z)=\sum_i\prod_{k\ne i}d_k,\qquad
 B(z)=\sum_i\mu_i\prod_{k\ne i}d_k .
\]
An empty product is understood to be one. By symmetry in the
$\mu_i$, $A$ and $B$ are bounded holomorphic functions on the
whole coefficient disk. At $z_b$ let $i_0$ denote the central
index on the first side. By \eqref{one:outer} and the separation
just proved, $|d_{i_0}|\le C_M e^{-\kappa\mathcal P}$ while
$|d_i|\ge(cr/2)^{m_1}$ for $i\ne i_0$. Thus
\[
 |A(z_b)|\ge(cr/2)^{m_1(m_0-1)}-C_Me^{-\kappa\mathcal P}.
\]
Since $\log(1/r)=o(\mathcal P)$, we obtain
\begin{equation}\label{one:base}
                         |A(z_b)|\ge r^{C_M}.
\end{equation}
At every point of the outer circle, enumerate the first roots
so that one equals $\lambda_0$. Every nonzero summand of
$B-A\lambda_0$ then contains the small factor
$P_1(\lambda_0,z)$. Since $A$ is bounded,
\[
             |B-A\lambda_a|\le C_M e^{-\kappa\mathcal P},
                     \qquad a=0,1,\qquad |z|=r_* .
\]
Consider the cleared polynomials
\[
                  C_a(z)=A(z)^{m_a}P_a(B(z)/A(z),z),
\]
where the polynomial expansion is used also at zeros of $A$.
Indeed, if $\lambda_{a,j}$ are the roots of $P_a$ at a point of
the circle, we have $C_a=\prod_j(B-A\lambda_{a,j})$. One factor
is bounded by $C_Me^{-\kappa\mathcal P}$ and the others are
bounded uniformly. The maximum principle implies
\begin{equation}\label{one:clear}
             |C_a(z)|\le C_M e^{-\kappa\mathcal P}
                          \qquad (|z|\le r_*).
\end{equation}

We bound the losses due to the possible zeros of $A$.
Jensen's formula centered at $z_b$ on the disk of radius
$c'_M\Delta/2$ bounds their number in $|z-z_b|\le12r$, including
multiplicities, by
\[
           \frac{C_M(1+\log(1/r))}
                {\log(c'_M\Delta/(24r))}\le C'_M ,
\]
by \eqref{one:base}. The fixed bound here uses the different
exponents in \eqref{one:scales}. Choose a radius between $10r$
and $12r$ about $z_b$ avoiding the zeros and divide $A$ by the
Blaschke factors of the enclosed zeros. The quotient is zero-free
and bounded above in modulus by a constant. Its modulus at $z_b$
is at least $r^{C_M}$. Harnack's inequality on the smaller disk
$|z-z_b|\le6r$ gives a lower bound $r^{C''_M}$ for the quotient.
Each individual Blaschke factor there is bounded below in modulus
by a fixed constant times the distance to its zero divided by $r$.

Take $0<\theta<1$ sufficiently small in terms of $M,\kappa$ and the
last zero count and remove closed disks of radius
$\varepsilon_*=e^{-\theta\mathcal P}$ around the enclosed zeros.
Outside these disks and in $|z|\le r_*$ the lower modulus estimate gives
\[
       \log |A(z)|\ge -C_M\big(\log(1/r)+\theta\mathcal P\big).
\]
By \eqref{one:clear}, for $W=B/A$ one therefore has
\begin{equation}\label{one:quot}
       |P_a(W(z),z)|\le e^{-\kappa\mathcal P/2},
          \qquad a=0,1,
\end{equation}
provided $C_M M\theta<\kappa/4$ and $S$ is sufficiently large.
Since $P_a$ is monic, we have
\[
 \dist(W(z),\sigma(B_a(z)))^{m_a}
 \le |P_a(W(z),z)|\le e^{-\kappa\mathcal P/2}.
\]
In particular $W$ is bounded on this region and its distance
from either spectrum is at most $e^{-\kappa\mathcal P/(2M)}$.

To remove the poles, initially enlarge the deleted disks by a factor
two and merge intersecting disks using the sum of their radii.
The resulting disks are disjoint and have total radii
$O_M(\varepsilon_*)$. Their boundaries remain in the region of
\eqref{one:quot} whenever they are inside $|z|\le r_*$. Choose
$r_o\in[0.9r,0.95r]$ whose circle avoids the enlarged disks and put
\[
 L(z)=\frac1{2\pi i}\int_{|\zeta|=r_o}
                         \frac{W(\zeta)}{\zeta-z}\dd\zeta,
                        \qquad |z|<r_o .
\]
This is holomorphic and uniformly bounded on $|z|\le0.85r$. The
real symmetry of the coefficients gives
$L(\bar z)=\overline{L(z)}$. Choose a further circle with radius in
$[0.78r,0.82r]$ at distance at least $c_M r$ from every enlarged
disk. This is possible since their number is bounded.
Cauchy's formula on the perforated disk gives on this circle
\[
                       |L(z)-W(z)|\le C_M\varepsilon_*/r .
\]
In fact, the total length of the inner boundary circles is
$O_M(\varepsilon_*)$, $W$ is bounded on them and their distance
from $z$ is at least $c_M r$. Combining this estimate with
\eqref{one:quot} and the coefficient bounds, we have on the
chosen circle
\[
 |P_a(L(z),z)|\le e^{-\kappa\mathcal P/2}
     +C_M e^{-\theta\mathcal P}/r\le e^{-c_M\mathcal P}
\]
since $\log(1/r)=o(\mathcal P)$. The maximum principle extends
the bound to the whole interior. Applying the monic product
formula once more proves \eqref{one:accuracy}.

For the last assertion, use precisely the pairs of indices
in \eqref{one:disjoint}, excluding the central pair even if its
two slopes differ. Each corresponding line difference is affine
with a unique real zero. Delete from $[r/3,r/2]$ a
neighborhood of radius $c_M' r$ about the absolute value of
each such zero, including pairs within each side. Taking $c_M'$
small enough leaves a radius $r_c$. On $|z|=r_c$ the corresponding
line differences have modulus at least $c c_M' r$ by the reverse
triangle inequality. The two central lines differ by $o(r)$
throughout the disk. Thus \eqref{one:linear} again gives simple
roots at distance $o(r)$ from their respective lines on the
circle. By \eqref{one:accuracy} the only possible common choice
is the central pair. This proves \eqref{one:center} on the circle
and then in its interior by applying the maximum principle to
$L-\ell_{a,0}$ separately for each side.

Finally let $\lambda$ be the central root on $|z|=r_c$ and let
$w$ be a corresponding unit eigenvector of $B_a(z)$. For $i\ne0$,
\[
 (\lambda-\ell_{a,i}(z))w_i=(\mathcal E_a(z)w)_i,\qquad
 |\lambda-\ell_{a,i}(z)|\ge cc'_M r/2 .
\]
Hence $\sum_{i\ne0}|w_i|^2\le C_M\|\mathcal E_a(z)\|^2/r^2=o(1)$.
By Lemma~\ref{one:cluster} the physical basis is uniformly within
$o(1)$ of the extended orthonormal core modes. After normalization
in $L^2$ the corresponding eigenfunction therefore has squared
mass $1-o(1)$ on $J_{a,0}$. Here we use the ordinary absolute
square also at nonreal phases.
\end{proof}

\subsection{The one-sided boundary obstruction}
\label{sec:wall}
We use the scales $R,S,K,N,\alpha,\epsilon,\gamma,\delta$ of
\eqref{pr:scales} and take $R$ bounded by a fixed power of $\log S$.
In particular all fixed powers of $R$ are smaller than every positive
power of $S$ eventually. Take $\alpha<1/10$ and
$0<\gamma<\alpha/1000$. Take $\alpha$ small enough that the
discrepancy estimate of Corollary~\ref{ret:sharp} gives a good block of
radius $\lfloor S^{\alpha/14}\rfloor$ in any segment of length
$S^{1/3}/10$ for large $S$. This is possible by the discrepancy estimate
there with $S^{1/3}$ in place of the ambient length. Specifically,
impose $\alpha C_0/14<1/3$ with $C_0$ from the discrepancy bound
in Corollary~\ref{ret:sharp}.
Also $\log(1/\delta)=R^{a_3}=o(S^{\alpha/35})$. We set
\[
 r=\exp(-S^{\alpha/10}),\qquad \Delta=\exp(-S^{\alpha/15}).
\]
We record the argument for a long interval $[a,b]$ at phase parameter
$t_*+z$, where $z$ is the complex displacement and $t_*$ is a real
crossing as in \S\ref{sec:propagation}. We write $e_*$ for the
common real energy of a central and a remote core at $z=0$. We write
$F_{\rm lin}(z)=e_*+v_*z$ for the central tangent, with $v_*$ the
derivative of the central core level there. A subinterval called empty
below has no allowed peak zones in the real energy window
$|s-e_*|\le\delta$ at $z=0$.

\begin{lemma}\label{one:wall}
Suppose that the real peak and endpoint hypotheses giving
\eqref{pr:confine} hold at $z=0$ for this window, with at most a
fixed number of zones of radius $S^\gamma$ including the central zone.
All the other zones lie to its right, with centers in
$[S^{1/2}/2,J]$ separated by at least $S^{1/2}/2$, where
\[
             J\ge S,\qquad J=o(N/(R\log N)).
\]
Use disjoint cores with radii comparable to $K$ and the endpoint
tests of \S\ref{sec:propagation}. At $z=0$ the central level
and a level of one of the other cores both equal $e_*$. For the
levels of distinct cores within $100\Delta$ of $e_*$ the velocities
are separated by a fixed positive constant.

Suppose a function $L(z)$, holomorphic on a neighborhood of
$|z|\le r_b$ for some $r/3\le r_b\le r/2$, satisfies
\[
 |L(z)-F_{\rm lin}(z)|=o(r),\qquad
 \dist(L(z),\sigma(H^D_{[a,b]}(z)))\le e^{-P},
 \qquad P=c_*N/(R\log N)
\]
for some fixed $c_*>0$. Suppose also that on $|z|=r_b$ a corresponding
true eigenvalue within $e^{-P}$ has a normalized eigenfunction
with at least $1/2$ of its mass in the central core.
Then these hypotheses are incompatible for large $S$.
\end{lemma}

\begin{proof}
We shall find a complex phase at which $L(z)$ is an eigenvalue
of a right subinterval. Comparing the corresponding solution with
a solution satisfying the left boundary condition, we obtain a
contradiction on an interval containing no peak zone.

\paragraph{Scale hierarchy guide.}
Let $p_0=S^{\alpha/35}$ and $l_1=\lfloor S^{\alpha/14}\rfloor$.
Then
\[
 R\ll S^\gamma\ll p_0\ll l_1\ll K\ll S^{1/3}\ll S^{1/2},
\]
with consecutive ratios tending to zero. We cut on both sides of
the central zone at distances comparable to $p_0$. A good block
of radius $l_1$ in the first $S^{1/3}$ units to its right will
compensate for the loss $e^{O_h(p_0)}$ in propagating back across
the cuts. The other cores, of radius comparable to $K$, lie
beyond this block.

Choose $d_-<0<d_+$ with $2p_0\le|d_\pm|\le3p_0$, using the
endpoint tests of \S\ref{sec:propagation} towards $a$ and
$b$, respectively. The discrepancy argument applies since $p_0$
dominates every fixed power of $R$. The interval $[a,d_-]$
contains no zone. By the increasing path argument in the proof of
\eqref{pr:confine}, its Dirichlet spectrum at $z=0$ misses
$[e_*-\delta,e_*+\delta]$. The interval $[d_+,b]$ contains all
remote cores and no central zone.

First we show that at some $|z|<r_b$ the number $L(z)$ is an exact
Dirichlet eigenvalue of the right restriction. Apply the cluster
matrix construction in the proof of Lemma~\ref{one:cluster} to that
restriction alone, with its remote cores, centering the energy circle
at $e_*$. The central core is absent. Denote its selected real
core levels and derivatives by $e_i,v_i$. On the indicated phase disk
its cluster matrix equals
\[
                \operatorname{diag}(e_i+v_i z)+o(r).
\]
For each $i$ remove from $[r/6,r/4]$ a neighborhood of radius
$c_M r$ about $|(e_i-e_*)/(v_i-v_*)|$. Since $|v_i-v_*|\ge c_1$
and there are at most $M$ indices, a radius remains for small
$c_M$. On the corresponding circle
$|e_i+v_i z-F_{\rm lin}(z)|\ge c_1 c_M r$ for every $i$.
Thus the diagonal matrix minus $F_{\rm lin}(z)I$ has inverse
norm $O(1/r)$ there. The change in replacing it by the cluster
matrix minus $L(z)I$ is $o(r)$ in norm, so the straight line
homotopy stays invertible on the circle. At least one diagonal
factor vanishes at zero by hypothesis. Applying the argument
principle to the determinants, we obtain the desired intersection
inside the circle.

For each $|z|\le r_b$ take a long eigenvalue $\mu$ within $e^{-P}$
of $L(z)$ and a normalized eigenfunction $u$, using the choice
in the hypothesis on the boundary circle. We only need a pointwise
choice here. Let $\Pi_0$ denote the spectral projection of $H(0)$
onto $|s-e_*|\le2\Delta$. Since $|\mu-e_*|=O(r)$ and the change
of the potential is $O(r)$, we have
\[
 \|(1-\Pi_0)u\|_2
 \le (2\Delta)^{-1}\|(H(0)-e_*)u\|_2
 \le Cr/\Delta=o(1).
\]
By Lemma~\ref{one:cluster} the rank of $\Pi_0$ is bounded by $M$.
Each real orthonormal basis mode of its range is concentrated on
the doubled zones by \eqref{pr:confine}. Hence $u$ has squared
mass $1-o(1)$ there. Applying this argument to the right interval
at the intersection found above shows that its normalized
eigenfunction $v$ at $L(z)$ has squared mass $1-o(1)$ on the
doubled remote zones. We shall use the uniform $O_h(1)$ bound
on the Cauchy data of normalized solutions, valid also for these
complex parameters by unit observability.

On the left restriction, at every $|z|\le r_b$
and energy $w$ within $O(r)$ of $e_*$, there is a unique solution
with values zero at $a$ and one at $d_-$. Its Cauchy derivative
$B(z,w)$ at $d_-$ is holomorphic with
\[
                     |B|+|\partial_w B|\le C\delta^{-2}.
\]
Indeed the left Dirichlet inverse has norm at most $2/\delta$ by the
Neumann series from the real center. Lift the nonzero boundary datum
by a smooth function supported in the final unit strip and apply the
inverse to its residual. The equation bounds the $H^2$ norm and the
endpoint derivative. Differentiation in energy costs one more inverse
factor. Thus $u(d_-)\ne0$ and $hu'(d_-)=B(z,\mu)u(d_-)$.

Let $U(t,z)$ for spatial coordinate $t\ge d_-$ solve the equation
at $L(z)$ with data $(1,B(z,L(z)))$ at $d_-$. Its phase dependence
is holomorphic. The functions $U$ and $u/u(d_-)$ both start with value one. Their initial Cauchy derivatives satisfy
\[
      |B(z,\mu)-B(z,L(z))|\le C\delta^{-2}e^{-P}.
\]
Up to distance $2S^{1/3}$ the difference in Cauchy
vectors between $U$ and $u/u(d_-)$ is $\le e^{-P/2}$, by the
preceding estimates and variation of constants. More explicitly,
on a segment of length $D_1=2S^{1/3}$ the two normalized initial
vectors have norm at most $C\delta^{-2}$ and the difference after
propagation is bounded by
\[
        C_h(1+D_1)\delta^{-2} e^{C_hD_1-P}\le e^{-P/2}.
\]
Here we used $S\le J=o(P)$ and $\log(1/\delta)=o(p_0)$.
On $|z|=r_b$ the mass condition and concentration on the doubled
zones imply a positive lower bound on the mass in
$[-2S^\gamma,2S^\gamma]$. Propagating from $d_-$ to this interval,
we obtain
\[
 c\le\int_{-2S^\gamma}^{2S^\gamma}|u(t)|^2\dd t
 \le C_h S^\gamma e^{C_hp_0}\delta^{-4}|u(d_-)|^2 .
\]
Thus $|u(d_-)|\ge e^{-Cp_0}$. The comparison with $u/u(d_-)$
bounds the Cauchy data of $U$ on the phase circle uniformly in
$d_-\le t\le S^{1/3}$. Applying the maximum principle to $U$
and $h\partial_t U$ for each fixed $t$, we obtain
\begin{equation}\label{wall:bounded}
 \sup_{d_-\le t\le S^{1/3}}
       \|(U(t,z),h\partial_t U(t,z))\|\le e^{C'p_0}.
\end{equation}

At the intersection parameter compare $u$ with the normalized
right Dirichlet eigenfunction $v$. Integrating the Wronskian
from $b$ to $d_+$ without conjugation and using $v(d_+)=0$,
we obtain
\[
 |u(d_+)\, hv'(d_+)|\le h^{-1}|\mu-L(z)|\,
                \|u\|_{L^2([d_+,b])}\|v\|_{L^2([d_+,b])}\le C_h e^{-P}.
\]
The doubled zones have total length $O_M(S^\gamma)$ and lie
within distance $O(J)$ of both cuts. By concentration, the
Cauchy norm of each mode is at least $c_M S^{-\gamma/2}$ at
some point in this union. Propagating back to $d_+$ for $v$ and
to $d_-$ for $u$, we obtain $|hv'(d_+)|\ge e^{-CJ}$ and
$|u(d_-)|\ge e^{-CJ}$, using the bound on $B$ for the latter.
Dividing by these two factors and using $J=o(P)$, we have
\[
 |U(d_+,z)|\le e^{-P/2}+C_h e^{-P+2C J}\le e^{-P/3}.
\]

Choose a further endpoint $b_1\in[S^{1/3}/2, 3S^{1/3}/4]$ with the
same real inward tests as for $b$, so $[d_+,b_1]$ is empty. There
is an integer center inside this interval, at distance at least
$S^{1/3}/10$ from its ends, with a good transfer at radius
$l_1$ at phase increment $z=0$ and energy $e_*$, by
Corollary~\ref{ret:sharp} and $\alpha C_0/14<1/3$.
The variation of the transfer and both halves at the complex
parameters is $O_h(r e^{C_h l_1})=o(1)$ since
$l_1=o(\log(1/r))$. By \eqref{jet:split} and
\eqref{wall:bounded} the Cauchy norm of $U$ at the center is
bounded by $C_h e^{C'p_0-c_h l_1}\le e^{-c l_1}$, as $p_0=o(l_1)$.
The same holds on a unit strip with a smaller $c$.
Multiply $U$ by a cutoff equal
to one to the left of the strip and zero to its right. Subtract a
unit-strip lift of its value at $d_+$ to obtain Dirichlet data at
both ends. The residual norm is $\le e^{-c' l_1}$. Since the real
spectrum on this empty interval misses the window, its complex
Dirichlet inverse costs at most $2/\delta$. This bounds the norm
of $U$ on the unit interval to the right of $d_+$ by $e^{-c''l_1}$.
Unit observability bounds its Cauchy data there by the same quantity
up to a constant. Propagation back to $d_-$ costs only $e^{O(p_0)}$.
The resulting bound
$1\le C_h\delta^{-1} e^{C_hp_0-c_h l_1}=o(1)$ contradicts
$U(d_-,z)=1$.
\end{proof}

\section{Localization for parallel velocities}\label{part:8}

In this section we combine the coincidence ordering of Section~\ref{part:6} with the cluster propagation and boundary obstruction of Section~\ref{part:7}. We first select an admissible encounter in the active phase coordinate (Proposition~\ref{one:encounter}) and then conclude pure point spectrum with Lyapunov Cauchy-data decay on the parallel-velocity stratum (Theorem~\ref{thm:one-fixed}).

\subsection{Choosing the encounter in the active phase}
\label{sec:one-cross}

Let $U_{\parallel}$ denote the measurable set of energies in $U$
at which the conditional velocities are supported on the first
coordinate axis, with the almost-everywhere conclusions of the
preceding sections. Work on a compact subinterval of $U$, restricting
the energy to $U_{\parallel}$ there. In this subsection the phase and
the frequency are
\[
               x=(\sigma,\psi),\qquad \omega=(\Omega,\eta').
\]
The notation $x+t$ for scalar $t$ means $(\sigma+t,\psi)$.
Primes on phase-dependent levels mean horizontal derivatives.
When $d=1$ the auxiliary torus is a point.

Fix a joint sample $(x,E)$ on this stratum. We may impose the
phase-only exclusions by the bounded phase marginal and all the
exclusions in $(E,\psi)$ by absolute continuity on this stratum.
Use the first component of $v_x$ as the scalar velocity $v_f$ at
the sample. It belongs to a finite set of nonzero real velocities
containing both signs. Use countable bounds on their absolute values
and the reciprocals of their absolute values and pairwise differences
for distinct velocities. We make only countably many fixed choices
of growth tests, lists, derivative orders and numerical bounds.
All exponents subject to strict inequalities can be chosen rational.
Choose $B_0$ sufficiently large for \eqref{mov:anchor} and Theorem~\ref{table:main}, including all the velocities at this energy. At each large dyadic $R$ denote the horizontal representatives of
Theorem~\ref{table:main} by $c_i=z_i=\theta_i(E)$, their inverse functions by $\theta_i$ and their
velocities by $v_i$. Their number is bounded by a fixed $M$.
In the arithmetic assertions of \S\ref{sec:one-order} use
frequency $\Omega$, initial scalar phase $\sigma$, positions $c_i$
and speeds $v_f,v_i$. In particular
\[
       p=n\Omega-\lfloor n\Omega+1/2\rfloor,\qquad
       z_i^\tau=c_i-\sigma-\tau p,\qquad s_i=1/v_i-1/v_f,
       \qquad \tau=0,1 .
\]

\paragraph{Order of the choices.}
Take a small $\eta>0$ with $\eta<\min(1/2,1/C_0)$, where $C_0$
is the length exponent of Corollary~\ref{ret:sharp}. Here $\eta$
is an exponent for spatial distances, distinct from the small error
in \eqref{one:scales}. Choose $\alpha>0$ sufficiently small for
\eqref{pr:match} and Lemma~\ref{one:wall}, then
$0<\gamma<\alpha/1000$ and $0<\delta_0<\eta/3$.
Choose the degree and height bounds $q_0,D$ from
Lemma~\ref{one:ord-inc} uniformly for $0<\xi<1/4$.
Indeed $1-\xi/2>7/8$ there. Use these choices to fix
$\delta_1,H$ in Theorem~\ref{one:order}, then $m_0,H'$ in
Lemma~\ref{one:ord-inc}, still uniformly because $1-\xi>3/4$.
In Proposition~\ref{mov:main} use the accuracy exponent
$H_1=H'+10$, take $m>\max(3H_1+10,m_0+2)$ and use at least
this derivative order in the table and the short marks.
Take $a>0$ sufficiently small for that proposition and small
enough that the inverse derivative bounds for the transported
marks through order $m$ are at most $S^{1/4}$. Indeed any fixed
order of implicit differentiation only changes $S^{C_m a}$
to $S^{C'_m a}$ when the first derivative is bounded away from zero.
Now choose $0<\xi<\min(\alpha/1000,a/32)$ and
$\epsilon_0>0$ sufficiently small for Lemma~\ref{one:ord-inc},
with
\[
           \xi+\epsilon_0<a/8,\qquad
           \epsilon_0+\xi+2\gamma<\alpha/200 .
\]
Take $0<a_0<a_1<a_3<a_4<1$ below the cut and thin-fiber
exponents, with $a_4$ also below the exponents for accuracy and
endpoint decay of the short marks, including $a_4<b_{\rm tr}$ where $b_{\rm tr}$ is the exponent in \eqref{uniform:mark}. Use a sufficiently small $b>0$
with $b<a_0$ in the static assertion and \eqref{pr:scales}.
Finally take $B$ large enough for all the earlier estimates,
in particular so that $1/B$ is strictly below $b/4$ and every
fixed exponent of the stretched exponential errors used below.
Then $R^C=o(S^c)$ and $e^{-R^{b/2}}=o(S^{-C})$ for every fixed
$c,C>0$ on the scales in use.

\paragraph{Starting at a distant peak.}
Take a real polynomially bounded solution at the sample with
$\|Y(0)\|=1$ and use fixed integer bounds as in
\eqref{jet:growth}. Consider large integers $n$ of either sign for
which
\begin{equation}\label{one:initial}
 \max_{|k|\le |n|^\eta,\ k\in\Z}\|Y(n+k)\|\le 2\|Y(n)\| .
\end{equation}
Let $R$ be the first dyadic integer with $R\ge(4\log|n|)^B$.
Thus $R\asymp(\log|n|)^B$ and $T\ge |n|^4$ in
\eqref{cmp:scales}. We consider the two phases
\[
               x_\tau=x+\tau n\omega
                     =(\sigma+\tau p,\psi+\tau n\eta')
                     \pmod{\Z^d},\qquad \tau=0,1 .
\]
Since $R=o(|n|^\eta)$, the translated solution normalized at $n$
passes $S_R^{2,0}$ by \eqref{one:initial}. At the origin we have
the fixed polynomial test. By \eqref{jet:tail}, the first
derivative of the tracking selection at $x$ tends to $v_f\ne0$
and its transverse derivatives are bounded by $\delta_R$ for large
$R$, taking $b$ below the exponent in \eqref{jet:tail}. Applying
Theorem~\ref{cmp:main} with $E'=E$ and $j=n$, we see that
$n\in\mathcal P_T$. This is the prescribed polynomial list of
shifts needed in \S\ref{sec:propagation}.

Let $f$ be the true short mark at $x$ and write $f(u)$ for its
value at $(u,\psi)$. We have
\[
 |f(\sigma)-E|\le e^{-R^{a_4}},\qquad
                   f'(\sigma)=v_f+O(e^{-R^{a_4}}),
\]
by Lemma~\ref{lem:marks} and \eqref{jet:tail}, taking $a_4$
smaller than both error exponents at the outset. The same bounds
imply $|\nabla_\psi f(x)|\le e^{-R^{a_4}}$. Since $v_f\ne0$ and
$\|f\|_{C^m}\le R^C$ on a neighborhood of inverse polynomial
radius, $|f'|$ remains bounded away from zero on a smaller such
neighborhood. Hence the horizontal inverse $\theta_f$ satisfies
\[
 \|\theta_f\|_{C^{m_0}}\le R^C\quad (|s-E|\le R^{-C}),
 \qquad \theta_f(E)=\sigma+O(e^{-R^{a_4}})
\]
in a local lift.

By Lemma~\ref{static:table} applied at the original sample,
$\|\sigma-u_0\|_\T\le e^{-R^{b/2}}$ for some
$u_0=c_i+l\Omega$, $|l|\le R$. Given $E,R$, the $O(MR)$ possible
values of $u_0$ are fixed before the choice of $\psi$. Furthermore,
for each $n\in\mathcal P_T$ satisfying the prescribed relation
between $n$ and $R$, the number of scales in \eqref{one:ord-scale}
is $O(\log |n|)$ since $q_{i+2}\ge2q_i$. Thus we can apply
Proposition~\ref{mov:main} simultaneously to all these choices
with shifts $0,n$, using a sufficiently large fixed multiple of
the phase and energy radii there. We include every interval with
integer endpoints in $[-R^4,R^4]$ and all the fixed tests, in
particular $(2,0)$.

Since the velocities have both signs, at least one $v_i$ differs
from $v_f$. Applying Theorem~\ref{one:order}, we obtain $S$ and
an endpoint $(g,\tau_*)$ with $v_g\ne v_f$. Let
\[
 \rho=S^{-1+\xi},\qquad N_0=S^{1+\epsilon_0},\qquad
 \delta=e^{-R^{a_3}}.
\]
\paragraph{Scale hierarchy guide.}
By \eqref{one:ord-scale} and $\delta_0<\eta/3$,
\[
 R\ll S^\gamma\ll S\ll N_0\ll S^2\ll |n|^\eta,\qquad
 \delta\ll \rho\ll R^{-1},
\]
with successive ratios tending to zero. We test at length $R$,
select a site of order $S$ and group the possible sites up to
$N_0$ in zones of radius $S^\gamma$. The original exclusion up
to $S^2$ fits inside the range of \eqref{one:initial}. The
encounter is reached by a displacement $O(\rho)$ and the peak
tests there will be used in a window of width $O(\delta)$.

We claim that on either side there is no peak at the original phase for
$S^\gamma\le |k|\le S^2$ and $|s-E|\le e^{-R^b}$, with the peak
test of Proposition~\ref{pr:exclude}. Indeed the static table
applies at $x_\tau+k\omega$, since $|\tau n+k|\le
\exp(R^{1/B})$ for large $R$. It gives some $i$ and integer
$|l|\le R$ with
\[
 \|\sigma+\tau p+(k-l)\Omega-c_i\|_{\T}
                 \le e^{-R^{b/2}}<S^{-H}.
\]
Since $S^\gamma/4<|k-l|\le 2S^2$, this contradicts
\eqref{one:ord-static}.

\paragraph{Availability of a short mark at a candidate site.}
We first transport $c_g$ to a fixed target auxiliary phase
$y=\psi'$. Recall that in the proof of Theorem~\ref{table:main}
the representative was chosen at a centered root satisfying
\eqref{uniform:root}. We use the second choice
$\psi_k=\psi'-k\eta'$ in Proposition~\ref{uniform:main}. Returning
to site coordinates, we obtain a Dirichlet mode at energy $E$
on $[-k,R-k]$ with the endpoint bound \eqref{uniform:mark}.
By \eqref{uniform:transport}, its horizontal coordinate differs
from $c_g$ modulo one by at most $2e^{-R^{b_1}}$, where $b_1$ is
as in Proposition~\ref{uniform:main}.

Denote by $\widehat\theta_g$ its horizontal inverse. We can compare
the source to the translated interval at the target with zero shift,
as in the last part of the proof of Theorem~\ref{table:main}.
Thus \eqref{table:links} and the construction of $\theta_g$ imply,
in compatible lifts,
\[
 \max_{0\le j\le m-1}
 |\widehat\theta_g^{(j)}(E)-\theta_g^{(j)}(E)|
 \le C_m e^{-R^{b/2}}.
\]
Here we take $b$ sufficiently small that the excluded set of
targets has measure at most $e^{-R^{b/2}}$ for each fixed source.
When $d=1$ the auxiliary torus is a point and the same assertion
holds there.

We also need a phase neighborhood at the target. At scale $S$ remove
a set of pairs $(u,y)$ of measure at most $R^C S^{-a}$ so that on
the horizontal interval of radius $S^{-3a}$ about $u$ the ordered
levels of all these intervals have derivatives of orders two to $m$
bounded by $S^{2ma}$. The second derivatives may be bounded by
$S^{2a}$. This follows by the successive derivative exclusions in
Proposition~\ref{mov:main}. On the same interval we require that
small endpoint data in \eqref{uniform:mark} persist, allowing the
exponent of the conclusion to decrease but remaining strictly
above $a_4$. In fact, for each normalized mode approximate the
squared endpoint derivatives by algebraic functions as for
Lemma~\ref{lem:marks}. Take an intermediate exponential threshold
and remove the horizontal $2S^{-3a}$ neighborhoods of the boundaries
of the corresponding sublevel sets and charts. There are at most
$R^C$ boundary points on each horizontal fiber by semialgebraic
decomposition, so this costs $R^C S^{-3a}$. The errors of the
approximants are smaller than either threshold.

To impose these bounds at the roots we take the image of the
exceptional set under $(u,y)\mapsto(b_*(u,y),y)$ for every
listed label $b_*$. By the horizontal Lipschitz estimate the
union of the images has measure at most $R^C S^{-a}$. Hence
the measure of energies with auxiliary exceptions exceeding
$S^{-a/2}$ is at most $R^C S^{-a/2}$, summable even after the
polynomial union over scales. It follows that for a.e.\ $E$
and every sufficiently large admissible scale all roots at $E$
have the required regularity outside a set of $y$ of measure at
most $S^{-a/2}$.

For a transported root the horizontal derivative is bounded away
from zero by the inverse comparison at $E$. Its variation on
the interval of radius $S^{-3a}$ is at most $S^{2a}S^{-3a}=o(1)$.
As $\rho=o(S^{-3a})$, the inverse exists on $|s-E|\le C\rho$
for any fixed $C$ and large $S$. Its derivative of order $m$ is
bounded by $S^{1/4}$ by the choice of $a$. The endpoint bounds
hold throughout this interval of energies. By bounded propagation
on the two end strips of width one, the cutoff has norm $1-o(1)$
and residual at most $e^{-R^{a_4}}$ after normalization.

The exceptional measure $S^{-a/2}$ does not allow a summation over
all $j\in(S,2S]$. We restrict the summation to those satisfying
\[
 \|u_0+(\tau_* n+j)\Omega-c_g\|_\T\le2\rho.
\]
For each $u_0,n,g,\tau_*$ this set is independent of $\psi$.
In a block of $q=S^{1-\xi/2}$ consecutive integers the translated
orbit differs from a grid by at most $1/q$ at each point. Hence
the number of candidates is bounded by
\[
 C(1+S/q)(1+q\rho)=C(1+S^{\xi/2})^2\le C' S^\xi.
\]
For each candidate the map
$\psi\mapsto\psi+(\tau_*n+j)\eta'$ preserves Haar measure.
The resulting loss over all the polynomial lists is bounded by
$R^C S^\xi(S^{-a/2}+Ce^{-R^{b/2}})$, which is summable since
$\xi<a/32$ and $Bb/2>1$. We can thus use the transported marks
at all candidate sites simultaneously.

\begin{proposition}\label{one:encounter}
For all sufficiently large scales as above there are an integer
$S<j\le 2S$, a real $|t_0|\le C\rho$ and a short marked level
at $x_{\tau_*}+j\omega+t_0$ equal to $f(\sigma+t_0)$.
Its normalized mode has a smooth cutoff supported within $O(R)$
of $j$ with residual at most $e^{-R^{a_4}}$ after normalization.

For $\tau=0,1$, $|t-t_0|\le\delta$ and $|s-f(\sigma+t)|\le4\delta$,
consider all peaks at $x_\tau+t+k\omega$ of energy $s$,
$|k|\le N_0$. Assign their velocities by
Proposition~\ref{mov:main}. Those of velocity $v_f$ have
$|k|\le S^\gamma$. Each other velocity occurs on at most one side
$\tau$ and its sites, if present, lie in a single zone of radius
$S^\gamma$. Their integer coordinates $k$ are positive on side
$\tau_*$ and negative on the opposite side. The centers of distinct
zones are separated by at least $S^{1/2}$, including from zero.
The zone for $v_g$ is centered at $j$ on side $\tau_*$, whether
or not a peak was found there. On each side for each velocity the
possible sites are covered by at most $M$ integer intervals of radius
$2R$. These conclusions are simultaneous over the moving phases
and energies.
\end{proposition}
\begin{proof}
We first choose $j$ using the inverses in the table. We then
correct the energy so that the corresponding short mark crosses
$f$ at the actual auxiliary phase of site $j$. In compatible lifts
about $\sigma,c_i$, let
\[
       U_*(s)=\theta_g(s)-\theta_f(s)-\tau_* p,\qquad
       W_i^\tau(s)=\theta_i(s)-\theta_f(s)-\tau p .
\]
By the bounds on the inverse derivatives through order $m_0$,
we have $\|U_*\|_{C^{m_0}}+\|W_i^\tau\|_{C^{m_0}}\le R^C$ on a
neighborhood of $E$ of inverse polynomial radius. Moreover,
$U_*'(E)=s_g+O(e^{-R^{b/2}})$ with $s_g\ne0$. Thus on a smaller
neighborhood $|U_*'|\ge |s_g|/2$. Since
$U_*(E)=z_g^{\tau_*}+O(e^{-R^{b/2}})$ and $\rho=o(R^{-C})$
for any fixed $C$, the image contains the interval
$I=[z-\rho/2,z+\rho/2]$, $z=z_g^{\tau_*}$, in its interior.
We define
\[
                      F_i^\tau=W_i^\tau\circ U_*^{-1}
\]
on a neighborhood of $I$. In fact $|U_*^{-1}(z)-E|\le C e^{-R^{b/2}}$.
Using $W_i^\tau(E)=z_i^\tau+O(e^{-R^{b/2}})$ and
$(F_i^\tau)'=( (W_i^\tau)'/U_*')\circ U_*^{-1}$, we obtain
\[
 |F_i^\tau(z)-z_i^\tau|+
 |(F_i^\tau)'(z)-s_i/s_g|
 \le R^C e^{-R^{b/2}}\le S^{-H-1}.
\]
Also $\|F_i^\tau\|_{C^{m_0}(I)}\le R^C\le S^{\epsilon_0}$.
Thus \eqref{one:ord-input} holds for a family independent of
the auxiliary coordinate of the proposed site.

Apply Lemma~\ref{one:ord-inc} to all the $F_i^\tau$ with
$\epsilon=\epsilon_0$. Among the $\gtrsim S^\xi$ distinct
integers furnished by the lemma, choose one with $j>S$ and
let $J=(j,l')$ be its lift with $PJ=j\Omega-l'\in I$. Define
$s_j=U_*^{-1}(PJ)$ and $t_j=\theta_f(s_j)-\sigma$. Since
$U_*'$ and $f'$ are bounded away from zero, we have
$|s_j-E|+|t_j|=O(\rho)$ and
\[
              \sigma+\tau_*p+t_j+j\Omega
                   =\theta_g(s_j)\pmod1 .
\]

\paragraph{Adjusting the crossing to the actual auxiliary phase.}
Since $|PJ-z|\le\rho/2$ and $\|u_0-\sigma\|_\T=o(\rho)$,
the retained $j$ is in the preceding candidate list. Use the
transported inverse $\widehat\theta_g$ at
$y=\psi+(\tau_* n+j)\eta'$, in coordinates centered at site $j$.
Taylor's formula therefore gives
\[
        |\widehat\theta_g(s_j)-\theta_g(s_j)|
          \le C_m e^{-R^{b/2}}+C_m(S^{1/4}+R^C)(C\rho)^m
          \le S^{-H_1}.
\]
Here $S^{1/4}\rho^m=o(S^{-H_1})$ by $m>3H_1+10$ and the choice of
$\xi$. By the second derivative estimates,
$\widehat\theta_g'-\theta_f'=s_g+o(1)$ on $|s-E|\le C\rho$.
Taking $C$ large enough that $s_j$ has a margin of at least $\rho$
in this interval and using $s_g\ne0$, the intermediate value
theorem gives a solution of
$\widehat\theta_g(s_0)-\theta_f(s_0)-\tau_*p=PJ$ with
\[
       |s_0-s_j|\le C S^{-H_1},\qquad
       t_0=\theta_f(s_0)-\sigma,\qquad
       |t_0-t_j|\le R^C S^{-H_1}.
\]
By definition, $f(\sigma+t_0)=s_0$ and the transported mark at
$x_{\tau_*}+j\omega+t_0$ also has value $s_0$. Its cutoff has the
required residual by the endpoint estimates. We now center the
moving window at this corrected crossing.

For a peak in the stated window, the Lipschitz estimate for $f$
and the bounds for $s_0,t_0$ imply
\[
 |s-s_j|\le4\delta+C|t-t_0|+|s_0-s_j|
 \le C'(\delta+S^{-H_1}).
\]
Since $\|u_0-\sigma\|_\T=o(\rho)$ and $|t_0|=O(\rho)$, we may
apply Proposition~\ref{mov:main} at the shift $\tau n+k$.
Returning from $s,t$ to $s_j,t_j$ and using the derivative bound
on $\theta_i$, we obtain an index $i$ and an integer $|l|\le R$
such that
\[
 \|\sigma+\tau p+t_j+k\Omega-\theta_i(s_j)-l\Omega\|_\T
                    \le R^C(\delta+S^{-H_1}).
\]
The velocity assigned is $v_i$. Thus for some integer $l''$ the
vector $K'=(k-l,l'')$ obeys
\[
   |PK'-F_i^\tau(PJ)|\le R^C(\delta+S^{-H_1})<S^{-H'}.
\]
Here we used $H_1=H'+10$ and $R^C=S^{o(1)}$. Since
$|k-l|\le N_0+R<4S^{1+\epsilon_0}$, Lemma~\ref{one:ord-inc}
implies $K'=LJ+b$ for a certificate from $(g,\tau_*)$ to $(i,\tau)$.
In particular $|k-(LJ+b)_0|\le R<S^{\gamma/2}$.
The uniqueness in the proof of Theorem~\ref{one:order} shows
that for a fixed $(i,\tau)$ all such $k$ lie in one interval of
radius $2R$, uniformly in the moving window. There are at most
$M$ representatives on each side.

Finally \eqref{one:ord-realization} and \eqref{one:ord-sign}
give the side and sign of the sites of each noncentral velocity.
The sites of any one velocity have diameter less than $S^\gamma$,
whereas sites with different velocities are separated by
$S^{1-\gamma}$. We may therefore center each zone at one of its
sites. For $v_f$ we take the center zero and for $v_g$ the center
$j$, using the identity certificate at $(g,\tau_*)$ even when
there is no peak there. This proves all the assertions.
\end{proof}

\subsection{Localization on the parallel-velocity stratum}
\label{sec:one-finish}
\begin{theorem}\label{thm:one-fixed}
At almost every phase the operator has pure point spectral type on
$U_{\parallel}$ and every nonzero eigenfunction with energy there
satisfies the two limits of the main theorem.
\end{theorem}
\begin{proof}
We first prove that a real polynomially bounded solution at a
retained sample, normalized by $\|Y(0)\|=1$, cannot satisfy
\eqref{one:initial} at arbitrarily large distances. Otherwise,
take a sequence of such $n$ with $|n|\to\infty$ and apply
Proposition~\ref{one:encounter} with the choices in
\S\ref{sec:one-cross}. We shall use the separation of the
velocities to construct the function $L$ in Lemma~\ref{one:wall}
on the side $\tau_*$ of the encounter.

\paragraph{Long intervals.}
We choose the length of the long intervals so that all
zones they meet lie well inside them. Take $2M+3$ equally spaced
exponents $\epsilon$ in $[\epsilon_0/3,2\epsilon_0/3]$ and let
$c_0>0$ be smaller than one third of their spacing. The bands
$[S^{1+\epsilon-c_0},S^{1+\epsilon+c_0}]$ are pairwise disjoint.
Since each side has at most $M$ noncentral zones, there is a band
containing none of the absolute values of their centers. For the
corresponding $\epsilon$ let
\[
 N=\lfloor S^{1+\epsilon}/4\rfloor,\qquad J=S^{1+\epsilon-c_0}.
\]
We have $2N<N_0$, $J/S\to\infty$ and
\[
 \frac{JR\log N}{N}\le C S^{-c_0}R\log N=o(1).
\]
Thus the designated zone at $j$ is included and every zone meeting
$[-2N,2N]$ has its center in $[-J,J]$, since
$2N+S^\gamma<S^{1+\epsilon+c_0}$. There are only polynomially
many prescribed $n,S$ at each $R$ and a fixed number of exponents.
The phase exclusions in \S\ref{sec:propagation} apply
simultaneously to all these choices.

We verify the hypotheses of Proposition~\ref{pr:exclude} in
\S\ref{sec:propagation}. At
$t=0$ the required growth bounds at the two initial phases hold
through $4N$, since $4N\le |n|^{\delta_0(1+\epsilon)}\le|n|^\eta$.
For the second phase we used \eqref{one:initial}. The static
exclusion proved in \S\ref{sec:one-cross} leaves only the
central zone on each side. By the choice of the short mark,
\[
 |f(\sigma)-E|+|\nabla_\psi f(x)|\le 2e^{-R^{a_4}},
 \qquad f'(\sigma)=v_f+o(1),\qquad v_f\ne0,
\]
where each of the first two errors is at most $e^{-R^{a_4}}$.
In the moving window Proposition~\ref{one:encounter} places the
peaks in at most $M+1$ zones per side, with centers in
$[-J,J]\subset[-N/4,N/4]$ and separations at least $S^{1/2}$.

We can therefore choose the long intervals and disjoint $K$-cores
of Proposition~\ref{pr:exclude}. The endpoint tests hold on the
long intervals and central cores at $t=0$ and on all intervals in
the moving window. We obtain \eqref{pr:confine} on each of these
intervals, the single-zone spacing $e^{-S^{2\gamma}}$ on each
core and the comparisons \eqref{pr:initial}, \eqref{pr:core},
\eqref{pr:long} and \eqref{pr:match}.

\paragraph{Velocities of the true core modes.}
In the moving window, every real core level $G(t)$ of a remote zone
assigned velocity $v_i$ satisfies
\begin{equation}\label{one:speed}
                             G'(t)=v_i+o(1).
\end{equation}
To prove \eqref{one:speed} we compare the normalized core
eigenfunction with modes on much shorter intervals and use the
partial trace identity of Lemma~\ref{pr:remote}. Consider its
actual peak sites, namely the integer sites where this solution
satisfies the peak test. Omit sites within $2R$ of the endpoints.
The proof of \eqref{pr:confine}, using the endpoint steps there,
applies with the set of actual peak sites in place of the zones.
In particular the set is nonempty. By
Proposition~\ref{one:encounter} it is covered by at most $M$
intervals of radius $2R$.

Take the connected components of the union of the intervals of
radius $4R^2$ about all these sites. Each has integer endpoints,
length $O_M(R^2)$ and lies in the interior of the core. The
endpoints are at distance at least $4R^2$ from every actual peak.
Thus by the geometric tails in \eqref{pr:confine}, cutting the mode
into these components loses $o(1)$ in norm and the residual on
each component is at most $e^{-cR}$. On each component we choose
one of its actual peaks as the origin.

Project each piece onto the component levels within $e^{-R^{a_1}}$
of $G(t)$, losing $o(1)$ again. At the chosen actual peak the
witness energy is $G(t)$, which differs from $E$ by $O(\rho)$.
The component is one of the templates within $[-R^4,R^4]$ at this
peak. Proposition~\ref{mov:main} gives derivatives $v_i+o(1)$ for
all retained levels since $a_0<a_1$. It also bounds the second
derivatives of all lower labels by $S^{2a}$, regardless of how far
their energies are below $E$. In the partial trace identity
\eqref{pr:trace} keep just the term for a fixed pair of retained
indices $p<q$, taking the cut at $p$. The right side is at most
$R^C(1+S^{2a})$ by the label count and this second derivative bound.
Thus each off-diagonal entry between these modes of multiplication
by the horizontal derivative of the potential has modulus at most
\[
                       R^C S^a e^{-R^{a_1}/2}.
\]
The number of retained modes is at most $R^C$, so the norm of the
off-diagonal part is bounded by
$R^{C'}S^a e^{-R^{a_1}/2}=o(1)$ since $Ba_1>1$.
The diagonal entries are $v_i+o(1)$ by the Hellmann--Feynman
formula. Denote by $\Phi$ the normalized core mode, by $\Phi_j$
the projected pieces and by $W$ the horizontal derivative of the
potential. Since the pieces have disjoint supports,
$\|\Phi-\sum_j\Phi_j\|_2=o(1)$ and $W$ is bounded, we obtain
\[
 G'(t)=\langle\Phi,W\Phi\rangle
 =\sum_j\langle\Phi_j,W\Phi_j\rangle+o(1)
 =v_i\sum_j\|\Phi_j\|_2^2+o(1)=v_i+o(1).
\]
This proves \eqref{one:speed}.

\paragraph{An actual encounter and the boundary contradiction.}
The central core velocities are $v_f+o(1)$ on
$|t-t_0|\le c_1\delta$ by \eqref{pr:core} and the Cauchy estimate
on a disk of radius comparable to $\rho$.
Indeed $e^{-R^{a_4}/2}/\rho=o(1)$ and
$f'(\sigma+t)=f'(\sigma)+O(R^C\rho)$ on the real interval by
Lemma~\ref{lem:marks}. At $t_0$ the transported
short mark in Proposition~\ref{one:encounter} gives a normalized
quasimode of the remote core at $j$ on side $\tau_*$, with residual
at most $e^{-R^{a_4}}$. Its support fits inside the core since
$R=o(K)$. Thus an ordered level
$G(t_0)$ there differs from $f(\sigma+t_0)$ by $O(e^{-R^{a_4}})$.
For $|t-t_0|\le c_1\delta$ the Lipschitz bounds on both $G$ and
$f$ keep $G(t)$ in the moving window if $c_1$ is sufficiently
small. By \eqref{one:speed}, \eqref{pr:core} and the central velocity estimate,
\[
 (G-F_{\tau_*})'(t)=v_g-v_f+o(1),\qquad
 |(G-F_{\tau_*})(t_0)|=O(e^{-R^{a_4}/2})=o(\delta).
\]
Since $v_g\ne v_f$, the difference changes sign on this interval.
Hence for some $|t_*-t_0|=o(\delta)$ we have
\[
                 e_*=G(t_*)=F_{\tau_*}(t_*).
\]
Since $|t_*-t_0|=o(\delta)$ and
$|e_*-f(\sigma+t_*)|\le e^{-R^{a_4}/2}=o(\delta)$ by
\eqref{pr:core}, the interval $|s-e_*|\le\delta$ lies in the
moving window at $t_*$. We take $\mathcal E=e_*$ in
\S\ref{sec:one-common}. In particular
$100\Delta=o(\delta)$ and $200\Delta<e^{-S^{2\gamma}}$.
Thus the core spacing and \eqref{pr:confine} verify the inputs
of Lemma~\ref{one:cluster} on the two long intervals. On the
right truncation in Lemma~\ref{one:wall} we use the endpoint
test at the real pair $(t_*,e_*)$ and the same estimates on
the retained remote cores.

By Proposition~\ref{one:encounter} every noncentral velocity occurs
on at most one side and belongs to a single zone. Hence
\eqref{one:speed} and the fixed separation of distinct velocities
give \eqref{one:disjoint} for all pairs other than the central
pair, including pairs on the same side. For the central pair
\eqref{pr:core} gives an energy difference $O(e^{-cK/R})=o(r)$
and the two derivatives differ by $o(1)$.

We now use \eqref{pr:match} in physical phase coordinates. Since
$|t_*|\le\rho_*/2$ and the exceptional disks have total physical
radii at most $C\rho_*S^{\alpha/50}e^{-S^{\alpha/8}}=o(r)$, we
can choose a circle about $t_*$ of radius in $[r,2r]$ avoiding
all of them. By \eqref{pr:tracking} the two eigenvalues lie in the
clusters, as verified after Proposition~\ref{one:common}. Thus
\eqref{one:outer} holds with $\mathcal P=N/(R\log N)$.

Applying Proposition~\ref{one:common} with $z=t-t_*$, we obtain
a holomorphic $L$ satisfying \eqref{one:accuracy} on $|z|\le r_c$
and $L(z)=e_*+F_{\tau_*}'(t_*)z+o(r)$ there by
\eqref{one:center}. On $|z|=r_c$ the corresponding eigenfunction
has mass greater than $1/2$ in the central core. By Proposition~\ref{one:encounter}, every noncentral zone on side
$\tau_*$ is to the right. The core at $j$ meets the
central energy at $t_*$ and $S\le J=o(\mathcal P)$. We can
therefore apply Lemma~\ref{one:wall} with $r_b=r_c$, which is a
contradiction. This rules out \eqref{one:initial} for all sufficiently
large $|n|$.

\paragraph{Decay and the spectral projection.}
We have proved that for $\nu$-almost every sample on this stratum each real polynomially
bounded solution satisfies
\begin{equation}\label{end:peak}
  \max_{|k|\le |n|^\eta,\ k\in\Z}\|Y(n+k)\|>2\|Y(n)\|
                  \quad (|n|\text{ sufficiently large}).
\end{equation}
We give the deduction of the exact decay rate from
\eqref{end:peak} in a form which will also be used for the other
strata. Fix $0<\chi<1$ and let $j\in\Z$, $J=|j|$ and
$l=\lfloor J^\eta\rfloor$. We use Corollary~\ref{ret:sharp}
and the uniform estimate \eqref{jet:upper} at the fixed energy
$E$. Starting at $j$, we follow a path
until it leaves
\[
 I_j=[j-(1-\chi)J,j+(1-\chi)J].
\]
At a good site take the step of length $l$ in \eqref{goodstep}.
At any other site use \eqref{end:peak}, which applies throughout
$I_j$ for large $J$ since $|n|\ge\chi J$ there. The latter steps
have length at most $(2J)^\eta$. As the norm increases strictly,
no site occurs twice and the path leaves $I_j$ in finitely many
steps.

Since $\eta C_0<1$, we have $\#(I_j\cap\Z)\ge l^{C_0}$ for large
$J$. By Corollary~\ref{ret:sharp} the number of bad steps is at
most $C Jl^{-2}$, so their total length is $O(J/l)=o(J)$.
If $m$ denotes the number of good steps and $j_*$ the exit site,
then $ml\ge(1-\chi)J-o(J)$ and $|j_*|\le3J$. Iterating
\eqref{goodstep} and using the polynomial bound at $j_*$, we obtain
\[
 \log\|Y(j)\|
 \le \log\|Y(j_*)\|-ml\big(L(E)-C l^{-\sigma}\big)
 \le O(\log J)-\big((1-\chi)J-o(J)\big)\big(L(E)-C l^{-\sigma}\big).
\]
Dividing by $J$ and letting $J\to\infty$ yields
\[
 \limsup_{|j|\to\infty} |j|^{-1}\log\|Y(j)\|
                              \le -(1-\chi)L(E).
\]
Letting $\chi\downarrow0$ gives the required upper bound. On the
other hand, unimodularity and \eqref{jet:upper} imply
\[
 \|Y(0)\|\le \exp\big(JL(E)+C J^{1-\sigma}\big)\|Y(j)\|
\]
for either sign of $j$. This proves the reverse bound. Bounded
propagation over a unit interval gives the same limits at real times.

Finally we disintegrate in the phase. For a.e.\ $x$ the local trace
measure on $U_{\parallel}$ is carried by energies admitting a
nonzero real exponentially decaying solution. Such a solution
belongs to $H^2(\R)$ by the equation and hence is an eigenfunction.
The corresponding eigenvalues form a countable set by separability.
By the local trace domination in \S\ref{sec:partners} the
spectral projection on its complement in $U_{\parallel}$ vanishes.
For any two square-integrable solutions at the same energy the
Cauchy data tend to zero at infinity by unit observability. Their
constant Wronskian is therefore zero. Thus every complex
eigenfunction at one of these energies is a scalar multiple of
the real solution and satisfies both limits.

Taking a countable exhaustion by compact windows proves the
theorem. In dimension one the conditional velocities lie on the
first axis automatically. The omitted $\rho$-null set has zero
local trace measure, hence zero spectral projection, for a.e.\
phase. Thus the conclusion applies throughout the window.
\end{proof}

\paragraph{Conclusion for rank one.}
Apply Theorem~\ref{thm:one-fixed} in each of the countably many
systems supplied by Theorem~\ref{parallel:main}. By
\S\ref{parallel:change}, the exceptional phase sets pull
back to null sets and the decay rates are multiplied by
$\alpha_0$, so both rates in the original coordinates equal
$L(E)$. Any omitted $\rho$-null set has zero spectral projection
for a.e.\ phase by the local trace argument. Since the positive
Lyapunov exponent region is open by Proposition~\ref{ldt}, we may
cover it by countably many interiors of compact windows. Taking
the intersection of the full-measure phase sets over all windows
and changes of coordinates proves the conclusion on the original
rank-one set. We next treat the case of a nonsingular bordered
Hessian for $d\ge2$ in Theorem~\ref{cur:thm:fixed}.

\section{Curvature and the counting of near returns}\label{part:9}

We next turn to the full-rank regime in dimension $d\ge2$, where the bordered Hessian of the formal jet is nonsingular. In this section we formulate the full-rank localization theorem (Theorem~\ref{cur:thm:fixed}), construct transverse partners via absolute continuity of velocity directions (Proposition~\ref{cur:pr:partner}) and prove two-directional counting bounds for near returns (Theorem~\ref{cur:cmp:main} and Proposition~\ref{cur:cmp:first}).

\subsection{Localization with a nonsingular bordered Hessian}
\label{cur:sec:curvature}

Let $d\ge2$. We use the original phase coordinates of
\S\ref{sec:transfer} and the interval $U$ and measures of
\S\ref{sec:partners}. Every phase derivative below is taken in
these coordinates. For a sample with jet $F_{x,E}$ write
\begin{equation}\label{cur:jet:border}
 B_x(E)=
 \begin{pmatrix}
  \mathcal H_x& v_x\\ v_x^{\mathsf T}&0
 \end{pmatrix},
 \qquad
 \mathcal H_x=D^2F_{x,E}(0),\qquad v_x=\nabla F_{x,E}(0).
\end{equation}
We write $\mathcal A$ for the set of $(x,E)\in\mathcal X\times U$
admitting a polynomially bounded solution and satisfying
$\det B_x(E)\ne0$. We take $\mathcal X$ Borel in Theorem~\ref{jet:main}.
The solution condition is Borel by compactness for each pair of integer
growth bounds and the tracking selections give Borel jets on this
domain. We use a Borel version of the disintegration.

\begin{theorem}\label{cur:thm:fixed}
Suppose $\mathcal B\subset U$ is Borel and
\begin{equation}\label{cur:hypothesis}
  \nu_E\{x:(x,E)\in\mathcal A\}=1
       \qquad \text{for $\rho$-almost every }E\in\mathcal B .
\end{equation}
At Haar-almost every phase $x$, the restriction of $H_{h,x,\omega}$ to
$\operatorname{Ran}P_x(\mathcal B)$ has pure point spectral type.
Every eigenfunction $y$ of energy $E\in\mathcal B$ satisfies
\begin{equation}\label{cur:rate}
 \lim_{|t|\to\infty}\frac{1}{|t|}
         \log\|(y(t),hy'(t))\|=-L(E).
\end{equation}
One full-measure set of phases suffices for all Borel subsets of
$\{E\in U:\nu_E(\mathcal A_E)=1\}$, where
$\mathcal A_E=\{x:(x,E)\in\mathcal A\}$.
\end{theorem}

In proving Theorem~\ref{cur:thm:fixed} we use the
nondegeneracy of $B_x(E)$ in two ways. First we prove that the
joint distribution of the energy and the direction of the velocity
on $\mathcal A$ is absolutely continuous. Together with the
vanishing of the mean velocity, this allows us to choose a second
sample at the same energy satisfying the transversality conditions
below.

On the other hand, if $v_x\cdot w=0$ and $\mathcal H_x w=0$,
then $(w,0)\in\ker B_x(E)$. Thus the least singular value of
the matrix with rows $v_x^{\mathsf T}$ followed by $\mathcal H_x$
is positive. By \eqref{jet:tail} we also obtain a positive lower
bound for the corresponding matrices of the tracking selections
at all sufficiently large dyadic scales. We fix the lower bound
by a countable decomposition. Comparing the selections and their
derivatives, we shall bound the number of possible positions of
the distant peaks. In making this comparison we test nearby
energies on the whole of $\mathcal I$, without imposing any
condition on their limiting jets.

Finally we choose a crossing of two short Dirichlet levels and
use the arithmetic properties of the orbit to control the other
peaks near the crossing. The presence of a distant peak would
force two long Dirichlet levels to remain close while the ordered
index changes at only one of the two phases. Throughout the
argument we obtain the required good blocks from estimates in
the full phase space by Corollary~\ref{ret:sharp}.

\subsubsection{Directions and transverse partners}

For $(x,E)\in\mathcal A$ define $a_x\in\R^d$ by
\[
               v_x\cdot a_x=1,\qquad \mathcal H_xa_x\in\R v_x.
\]
In fact, $a_x$ is obtained by solving the invertible bordered
system $B_x(E)(a_x^{\mathsf T},\alpha)^{\mathsf T}=(0,1)^{\mathsf T}$.
For $w\perp v_x$ we have
$a_x\cdot\mathcal H_x w=w\cdot\mathcal H_x a_x=0$.
Since $\mathcal H_x$ is injective on $v_x^\perp$, it maps
$v_x^\perp$ isomorphically onto $a_x^\perp$.

\begin{proposition}\label{cur:pr:partner}
The image of $\nu|_{\mathcal A}$ under
$(x,E)\mapsto(E,v_x/|v_x|)$ is absolutely continuous with respect to
Lebesgue measure times surface measure. Under \eqref{cur:hypothesis},
for $\nu$-almost every $(x,E)$ with $E\in\mathcal B$ a set of
positive $\nu_E$-measure of $y\in\mathcal A_E$ satisfies
\begin{equation}\label{cur:transverse-pair}
 v_x, v_y\ \text{linearly independent},\qquad
 (v_y-v_x)\cdot a_x\ne0,\qquad (v_y-v_x)\cdot a_y\ne0 .
\end{equation}
\end{proposition}

\begin{proof}
We prove the first assertion also for a projection $\pi$ onto
the first $q$ coordinates, $2\le q\le d$. In this case replace
$v_x$ by $\pi v_x$ in the direction map and use the set where
the corresponding $q$-dimensional border is nonsingular.
The proposition corresponds to $q=d$.

Let $\psi$ be a chart on $\mathbb S^{q-1}$ and put
$G(E,v)=(E,\psi(p/|p|))$, $p=\pi v$. Along a branch with
gradient $v$ and Hessian $H$, differentiation in the first
$q$ coordinates gives
\[
 D(E,v,H)w=
 \left(p\cdot w,\ D\psi_{p/|p|}
 \frac{(I-pp^{\mathsf T}/|p|^2)\pi H\pi^{\mathsf T}w}{|p|}\right).
\]
Hence $Dw=0$ if and only if $p\cdot w=0$ and
$\pi H\pi^{\mathsf T}w=\alpha p$ for some $\alpha$. This is
precisely the kernel equation for $(w,-\alpha)$ in the bordered
system. In particular $D$ is invertible on the indicated set.

Let $0\le c(E,v,H)\le1$ be smooth with compact support in the
open set where $E\in U$, $p/|p|$ belongs to the chart and $D$
is invertible. We extend $G$ smoothly with bounded derivatives,
keeping its values in a neighborhood of the projection of
$\operatorname{supp}c$ onto the $(E,v)$ variables. For the
Dirichlet problem on $[-N,N]$ with $N$ dyadic, let $M_i$ be the
central cell masses of \S\ref{sec:center} and let
$Z_i=(\lambda_i,v_i,D^2\lambda_i)$. We have the weak convergence
\[
 \xi_N=\int_{\T^d}\sum_i M_i(x)c(Z_i(x))
                   \delta_{G(\lambda_i(x),v_i(x))}\dd x
 \ \longrightarrow\ G_*\big(c(E,v_x,\mathcal H_x)\nu\big)
\]
with $G$ on the right evaluated at $(E,v_x)$. In fact the
weighted growth estimate at the beginning of the proof of
Lemma~\ref{one:local} applies to the central cell. In the
comparison with the tracking selections in
\S\ref{sec:partners} we may discard the exceptional samples
for both orders of differentiation before taking any subsequence.
Consequently every weak limit identifies the first two derivatives
simultaneously.

In order to pass to the limit in total variation we first estimate
the distributional derivatives of $\xi_N$. For a smooth test
function $\phi$, by the chain rule we have on $\operatorname{supp}c$
\[
 c\,(\partial_j\phi)(G)
     =\sum_{l=1}^q c\,[D(E,v,H)^{-1}]_{lj}\,
                       \partial_{x_l}(\phi(G)).
\]
We multiply by $M_i$ and integrate by parts in the first $q$
coordinates (keeping the other coordinates fixed) and then
integrate over the latter. Since $c[D^{-1}]_{lj}$ extends
smoothly by zero, in
addition to \eqref{center:variation} it suffices to show that
\[
 \sum_i\int_{\{Z_i\in\operatorname{supp}c\}}
                      |D^3\lambda_i(x)|\dd x\le C N^C .
\]
To see this, approximate each entry of $D^2\lambda_i$, together
with its first derivatives, by the ordered algebraic expressions
of \S\ref{sec:partners} up to $O(e^{-N^2})$. On almost
every coordinate line the approximant has polynomially many
intervals of monotonicity. On each such interval the integral
of its absolute derivative over the preimage of a fixed bounded
range is at most the length of the range. Integrating in the
other coordinates and summing over the relevant indices proves
the desired estimate. Thus $\|\partial_j\xi_N\|_{\rm TV}\le CN^C$
for $1\le j\le q$. As in Lemma~\ref{one:local}, for a smooth
probability mollifier $\theta_r$ of radius $r$ on $\R^q$ we obtain
\[
          \|\xi_N-\theta_r*\xi_N\|_{\rm TV}\le C r N^C
\]
and, on letting $r\to0$ for fixed $N$, the absolute continuity
of $\xi_N$.

We next compare $\xi_N$ with $\xi_{2N}$. As in
\eqref{partner:trace}, let $\eta=e^{-N^\gamma}$ and denote by
$D_{M,x}(s)$ the smoothed cell traces for $M=N,2N$. Choose
$J\Subset U$ containing the energy support of $c$ in its interior.
As in the proof of Lemma~\ref{one:local}, discarding the terms
with $|s-\lambda_i|>\sqrt\eta$ costs $O(\eta^{3/2}+\eta^3)$
after integration on $J$, uniformly in $x$. We claim that
outside a phase set of measure $O(N^C\eta^{1/16})$, whenever
two terms in the union of the two sums are retained at the
same $(x,s)$, we have $|Z_i-Z_j|\le\eta^{1/3}$. Indeed the
corresponding algebraic roots differ by at most $3\sqrt\eta$.
Apply Lemma~\ref{jet:small} first to all root differences at this
threshold and then to the first derivatives of these differences
at threshold $3\eta^{1/2-1/16}$, taking the multiplier
$\eta^{-1/16}$ both times. The error through second order is
bounded by $C(\eta^{1/2-2/16}+e^{-N^2})=o(\eta^{1/3})$.
This proves the claim simultaneously for all $s$.
Now multiply each summand of $D_{M,x}(s)$ by
$\Phi_i=c(Z_i)\theta_r(\cdot-G(\lambda_i,v_i))$.
Since $\|\nabla\theta_r\|_1\le C/r$, for any two retained
terms at a good phase we have
\[
      \|\Phi_i-\Phi_j\|_1\le C(1+r^{-1})\eta^{1/3}.
\]
At each $(x,s)$ subtract from all the factors $\Phi_i$ the
same function, namely the first retained factor from the union
of the two sums, or zero if both sums are empty. Its $L^1$ norm
is at most one. By the first inequality of \eqref{partner:trace}
its contribution to the difference is $O(\eta)$ up to the
discarded tails. By the second inequality, the contribution of
the exceptional phases is $O(N^C\eta^{1/16})$ and the remaining
error is $O((1+r^{-1})\eta^{1/3})$. Integrating over $s\in J$
and $x$ recovers $\theta_r*\xi_M$ up to the discarded tails
and an error $O(\eta^3)$ due to the energy margin. Consequently
\[
 \|\xi_N-\xi_{2N}\|_{\rm TV}
 \le C\big(rN^C+\eta+N^C\eta^{1/16}
                     +\eta^{1/3}(1+r^{-1})\big).
\]
Taking $r=\eta^{1/6}$, we see that the right hand side is
summable over dyadic $N$. Hence the weak limit is also the limit
in total variation and is absolutely continuous. The invertible
region is covered by countably many charts and cutoffs positive
on smaller sets. We may thus restrict the limiting measure to
any Borel subset of this region.

Take $q=d$. By \eqref{cur:hypothesis} the energy marginal over
$\mathcal B$ is $w(E)\dd E$ there. Dividing the joint density
by $w(E)$ where $0<w(E)<\infty$, we obtain absolute continuity
of the direction law for $\rho$-a.e.\ $E\in\mathcal B$.
Fix such an $E$ and write $\sigma$ for the law of $v_x$ under
$\mu=\nu_E$. By Proposition~\ref{pr:partner} the mean velocity
is zero. We need only the consequence that no plane
$P(a)=\{w:a\cdot w=1\}$ has full $\sigma$-measure.
The radial projection is Lipschitz on each
compact annulus. Hence every affine subspace of dimension at
most $d-2$ is $\sigma$-null. Also, for each fixed nonzero $v_x$,
the directions parallel to $v_x$ form a set of surface measure
zero, since $d\ge2$.

Since
$v_x\in P(a_x)$, it remains to find $y$ such that
$v_y\notin P(a_x)$ and $v_x\notin P(a_y)$. We distinguish
two cases.

Suppose first that $\sigma(P(a_x))>0$. Any two distinct planes
of this form have $\sigma$-null intersection. Thus only countably
many of them have positive measure. Fix one such plane $P$.
We have $\sigma(P)<1$. For every $y$ with
$v_y\notin P$, we have $P(a_y)\ne P$ and hence
$\sigma(P\cap P(a_y))=0$. By Fubini, for $\mu$-a.e.\ $x$
with $P(a_x)=P$, we have $v_x\notin P(a_y)$ for almost every
$y$ with $v_y\notin P$.

Suppose next that $\sigma(P(a_x))=0$. Then $v_y\notin P(a_x)$
for almost every $y$. If $w\in P(a_y)$ for almost every $y$,
continuity implies $a\cdot w=1$ for every $a$ in the support
of the law of $a_y$. The support contains two distinct points,
since otherwise $\sigma$ would be supported on a single
$P(a)$. Thus all such $w$ lie in the intersection of two
distinct planes, a $\sigma$-null set. It follows that for almost
every $x$ in this case the set of $y$ for which
$v_x\notin P(a_y)$ has positive measure. Combining the two
cases with the assertion about parallel directions proves
\eqref{cur:transverse-pair}.
\end{proof}

\subsection{Displacements of pairs of energy selections}\label{cur:sec:returns}

For the semialgebraic constructions use the complexity convention
and the fixed-dimensional decomposition bounds of
\S\ref{sec:transfer}. The next lemma uses a map formed from
a selection and its first derivatives. The second derivatives control
the error when the two input phases vary together.

\begin{lemma}\label{cur:ret:chart}
Let $f,g$ be real analytic semialgebraic functions on open subsets
of a bounded cube in $\R^d$, of graph complexity at most $D\ge 2$.
For a fixed selector of $d$ components out of $d+1$, let $U_f$ and
$U_g$ consist of these components of $(f,\nabla f)$ and
$(g,\nabla g)$, respectively. Let $\mathcal D$ consist of pairs
$(x,z)$ satisfying
\begin{align*}
 |U_f(x)-U_g(z)|+\|DU_f(x)-DU_g(z)\|&\le\epsilon,\\
 \|DU_g(z)^{-1}\|&\le K .
\end{align*}
The second inequality requires invertibility. Then the differences
$z-x$ are covered by $C D^C$ balls of radius $CKD^C\epsilon$.
\end{lemma}
\begin{proof}
We prove the estimate for the first $q$ coordinates,
$1\le q\le d$, writing $\pi$ for their projection and
$D_A,D_B$ for the two blocks of derivatives. Take $q$ selected
rows, use $D_A$ in the hypotheses and add
$\|D_BU_f(x)\|+\|D_BU_g(z)\|$ to the first left hand side.
We estimate $\pi(z-x)$. For $q=d$ this is the stated lemma.

Fix $i\le q$. The projection onto $s=z_i-x_i$ consists of
$O(D^C)$ intervals and points by elimination. On the
interior of each interval we choose a semialgebraic section
$(x(s),z(s))$ of complexity at most $CD^C$. Indeed we may
choose the coordinates successively. In each bounded nonempty
fiber we take the infimum if it is attained and otherwise the
midpoint of the first interval adjacent to the infimum. This
requires only a bounded number of quantifications in fixed
dimension.

Let $w(s)=U_f(x(s))-U_g(z(s))$. Subdividing further into
$O(D^C)$ points and open intervals, we may assume on each open
interval $I$ that $x,z,w$ have smooth monotone coordinates.
Denote the last $d-q$ coordinates of $x,z$ by $x_B,z_B$.
Differentiating, we obtain
\[
 D_AU_g(z)\pi(z'-x')
 =(D_AU_f(x)-D_AU_g(z))\pi x'
 +D_BU_f(x)x_B'-D_BU_g(z)z_B'-w'.
\]
Since $z_i'-x_i'=1$, we have
\[
 |I|\le K\int_I\big(\epsilon(|x'|+|z'|)+|w'|\big)\dd s
 \le CK\epsilon
\]
by monotonicity, boundedness of the cube and $|w|\le\epsilon$.
Taking products of the $q$ coordinate covers proves the result.
\end{proof}

\subsection{Counting near returns in both directions}
\label{cur:cmp:section}

Fix $h,\omega$ and $\mathcal I$ as in Theorem~\ref{jet:main}.
We allow a finite list $\mathcal F$ of pairs $(P,p)$ with $P\ge1$
and $p\ge0$ integers, including $(2,0)$ if desired. A test at length
$r$ means one of the sets $S_r^{P,p}$ of \S\ref{jet:section}.
The same proof works with $p=0$ since the exponent of the summable
weight after inserting the growth bound is still $-2$. Recall that
a solution with $\|Y(0)\|=1$ and $\|Y(k)\|\le P(1+|k|)^p$ for
$|k|\le r$ passes the test. Conversely, by~\eqref{jet:rough}, a
point of the test admits a solution on this range with the enlarged
bounds $5P,p+1$. A selection tracking a point $(u,F)$ of a test
is the left endpoint of the component of its energy fiber at $u$
containing $F$. We use the ordered analytic branches off the
exceptional sets of \S\ref{jet:section}.

For an energy selection $f$ write
\[
 U_f=(f,\nabla f),\qquad
 s_f(u)=\min_{|w|=1}|DU_f(u)w|.
\]
The derivative matrix has $d$ columns and $d+1$ rows. We use a fixed
number $\kappa>0$ as a lower bound on $s_f$ at the input phase.

We keep this bound throughout the counting theorem. It will be
available eventually for a fixed marked solution by \eqref{cur:jet:border}
and \eqref{jet:tail}, with $\kappa$ chosen from $\{1/m:m\in\N\}$.

Fix $\zeta$ as in the proof of Lemma~\ref{jet:thin}.
On the good cuts at length $r$ the
Cauchy data of the solutions in \eqref{jet:rough} are bounded
by $e^{-c r^\zeta}$ for large $r$. Take $0<a<\zeta$
small enough that all energy fibers for the fixed tests and
their fixed enlargements have length at most $e^{-r^a}$ and
the Cauchy data at the cuts are also $O(e^{-r^a})$.
We impose
\begin{equation}\label{cur:cmp:powers}
 \begin{gathered}
 0<b<\min(a,1/2),\qquad Bb>2,\qquad
 B',B''\ge B,\\
 \min(B',B'')\min\{\zeta/4,a-b,b/2\}>2.
 \end{gathered}
\end{equation}
For $D>0$ put $d_D(r)=2^{\lceil D\log_2\log r\rceil}$ for $r$
sufficiently large. At large dyadic $R$ let
\begin{equation}\label{cur:cmp:scales}
 T=\lceil\exp(R^{1/B})\rceil,\qquad
 L=d_{B'}(R),\qquad \ell=d_{B''}(L),\qquad \delta_R=e^{-R^b}.
\end{equation}
In this subsection $L$ denotes a length.

Call $(x,j)$ admissible if $j\in\Z$, $|j|\le T$ and, with
$y=x+j\omega$, there are tests from $\mathcal F$ such that
\begin{equation}\label{cur:cmp:admissible}
 (x,E)\in S_R^{P,p},\qquad (y,E')\in S_R^{P',p'},\qquad
 |E-E'|\le\delta_R,\qquad s_f(x)\ge\kappa,
\end{equation}
where $f$ tracks the first energy. Include in this definition the
requirement that the input selection is defined on its open branch
domain. Both energies and both tests may depend on $j$. The definition
does not require the two solutions to be translates of each other.

\begin{theorem}\label{cur:cmp:main}
There exist sets $X_R\subset\T^d$ with
$\sum_{R\ {\rm dyadic}}\mes(\T^d\setminus X_R)<\infty$ and
deterministic lists $\mathcal P_T\subset[-T,T]\cap\Z$ of cardinality
at most $R^C$ with the following properties. For $x\in X_R$, all
admissible shifts belong to $\mathcal P_T$. For every witnessing
pair in~\eqref{cur:cmp:admissible}, the selection $g$ tracking the second
energy is defined on its open branch domain and
\begin{equation}\label{cur:cmp:jet}
 |f(x)-g(y)|+|\nabla f(x)-\nabla g(y)|
       +\|D^2f(x)-D^2g(y)\|\le e^{-R^b/2}.
\end{equation}
The numbers of distinct shifts satisfy
\begin{equation}\label{cur:cmp:degree}
 \begin{aligned}
 \sup_{x\in X_R}\#\{j:(x,j)\text{ is admissible}\}
                  &\le \ell^C,\\
 \sup_{y\in\T^d}\#\{j:x=y-j\omega\in X_R,\
                     (x,j)\text{ is admissible}\}&\le \ell^C .
 \end{aligned}
\end{equation}
Here and below each exponent $C$ is fixed independently of $R$.
The second bound allows different energies at the same output
phase for different preimages. The deterministic list is the larger
list of size $R^C$. The sets counted in~\eqref{cur:cmp:degree} may depend
on the phase.
\end{theorem}

\subsubsection{The first exclusions and the deterministic list}

\paragraph{Scale hierarchy guide.}
By \eqref{cur:cmp:powers} and \eqref{cur:cmp:scales} we have
$1\ll\ell\ll L\ll R\ll T$, where the ratio of any two
successive quantities tends to zero. We test the solutions at
length $R$ for all shifts up to $T$. At length $L$ we first
prove \eqref{cur:cmp:degree} with $L^C$ in place of $\ell^C$,
outside a set of measure $O(R^{-K})$ for any fixed $K>0$.
The estimate for the number of preimages will allow us to repeat
the argument at lengths $L,\ell$ at both endpoints of each return.

We record the quantitative consequences of
Lemma~\ref{jet:small} used below. For $R^{O(1)}$ fixed translations
and any of the tests at lengths $r\le R$, $r$ dyadic, the number of
root descriptions, their degrees and the degrees after differentiating
through order $r+1$ are polynomial in $R$. Translations are performed
on finitely many lifted pieces. For differences $D$ of two branches
at fixed translates, with both lengths at least $q$, the proof
of~\eqref{jet:threshold} gives
\begin{equation}\label{cur:cmp:threshold}
 |D|\le t_0\quad\Longrightarrow\quad
 |\partial^\alpha D|\le R^{M|\alpha|}t_0\quad (|\alpha|\le q)
\end{equation}
outside a set of measure at most $C R^{C-M}$, including all such
pairs. The threshold $t_0>0$ may be chosen separately for each
comparison. Indeed, apply the lemma to the derivatives of order $i<q$
with threshold $R^{Mi}t_0$ and multiplier $R^M$ and use induction.
The polynomial exponent in the measure bound is independent of the
thresholds and $M$. The same argument and the polynomial neighborhood
estimate in the proof of~\eqref{jet:ball} give, for every selection
at length $R$, persistence as a selection on the ball of radius
$R^{-C_1}$ about each tested phase and the estimates
\begin{equation}\label{cur:cmp:ball}
 |\partial^\alpha f|\le C R^{C_1|\alpha|}\quad (|\alpha|\le R)
 \quad\text{throughout that ball}.
\end{equation}
The loss is $O(R^{-K})$ by taking the multiplier exponent and then
$C_1$ sufficiently large. All exceptional phase zero sets are removed
as well.

We first prove \eqref{cur:cmp:jet}. For the two tracking
selections in \eqref{cur:cmp:admissible} we have
$|f(x)-g(y)|\le\delta_R+2e^{-R^a}\le3\delta_R$.
Applying Lemma~\ref{jet:small} successively to their difference
and its first derivatives with multiplier $T^4$, we lose at most
$CR^CT^{-3}$ in measure after summing over $|j|\le T$. Since
$8\log T=o(R^b)$, the difference through order two is bounded
by $CT^8\delta_R\le e^{-R^b/2}$. In particular
$s_g(y)\ge\kappa/2$.

In order to apply Lemma~\ref{cur:ret:chart}, let $DU_f(x)=QA$
where the $d$ columns of $Q$ are orthonormal. By Cauchy--Binet
the sum of the squares of the maximal minors of $Q$ equals one.
Consequently some $d$ rows form a matrix with determinant of
modulus at least $1/\sqrt{d+1}$. Its singular values are at most
one, so the least is at least $1/\sqrt{d+1}$. Since $|Aw|\ge
\kappa|w|$, the corresponding submatrix of $DU_f(x)$ has least
singular value at least $\kappa/\sqrt{d+1}$. By
\eqref{cur:cmp:jet} the same rows of $DU_g(y)$ form a matrix
with inverse norm at most $2\sqrt{d+1}/\kappa$.

We now apply Lemma~\ref{cur:ret:chart} to all pairs of
\emph{unshifted} branches and all choices of $d$ rows at length
$R$, taking the inverse norm bound to be $R$ for large $R$.
Reducing modulo the lattice, we cover the displacements $j\omega$
by $R^{O(1)}$ deterministic balls of radius at most $e^{-R^b/3}$.
For distinct $i,j$ with $|i|,|j|\le T$ we have by \eqref{fm:dc}
\[
 \|(i-j)\omega_1\|_{\T}\ge c(2T)^{-A}>2e^{-R^b/3}.
\]
Thus each ball accounts for at most one integer. Denote by
$\mathcal P_T$ the resulting list together with its negatives
and zero. This list is independent of the phases and of the
witnessing energies. Let
\[
 \mathcal D=\mathcal P_T+\mathcal P_T+\mathcal P_T .
\]
Its cardinality is polynomial in $R$. For each input $x$, call the
phases $x+q\omega$ with $q\in\mathcal D$ the phases tested from $x$.
The following conditions will all be imposed at these phases.
For shorter tests choose a single pair $(P_+,p_+)$ with
$P_+\ge 5P$, $p_+\ge p+1$ for every $(P,p)\in\mathcal F$.
We may increase $P_+$ by a fixed amount specified later. We write
$S_L^+=S_L^{P_+,p_+}$. Every point of a length $R$ test
passes $S_L^+$ by \eqref{jet:rough}.

\begin{enumerate}
\item Require~\eqref{cur:cmp:ball} at all tested phases. For every two
$R$ selections at any tested phases $u_i,u_j$ whose values differ
by at most $5\delta_R$, require
\begin{equation}\label{cur:cmp:high}
 |\partial^\alpha f_i(u_i)-\partial^\alpha f_j(u_j)|
 \le 5\delta_R R^{M|\alpha|}\quad (|\alpha|\le R).
\end{equation}
\item For two $S_L^+$ selections at any tested phases, or an $R$
selection and an $S_L^+$ selection there, require that value difference
$\le5e^{-L^a}$ implies all derivative differences through order
$\lfloor L^b\rfloor$ are $\le e^{-L^a/2}$. Require this also between
an $S_L^+$ selection at a tested phase $u$ and an $S_L^+$
selection at $u+k\omega$, $|k|\le R$. These requirements follow
from~\eqref{cur:cmp:threshold} since $L^b\log R=o(L^a)$.
\item Let $p_{ij}$ denote a shortest lift of $(i-j)\omega$ for
distinct $i,j\in\mathcal P_T$. For every $R$ selection with
$s_f(u)\ge\kappa/4$ at a tested phase require
\begin{equation}\label{cur:cmp:dir}
 |\nabla f(u)\cdot w|\ge R^{-C_2},
 \qquad w=p_{ij}/|p_{ij}|.
\end{equation}
In fact, if this fails then $|D^2f(u)w|\ge\kappa/8$ for large $R$.
Apply Lemma~\ref{jet:small} to $\nabla f\cdot w$ with threshold
$R^{-C_2}$ and multiplier $\kappa R^{C_2}/(16\sqrt d)$, since one
coordinate derivative must exceed the resulting bound. This argument
allows any further prescribed list of polynomially many directions.
\end{enumerate}
All these exclusions cost $O(R^{-K})$ in total by increasing the
fixed powers, since their counts and degrees are polynomial in $R$.
Denote the retained input set by $X_R^{(1)}$. Its construction makes
all the preceding assertions simultaneous at the phases tested from
one retained input. No translation invariance of $X_R^{(1)}$ is
assumed.

\subsubsection{Separated energies at a tested phase}

For a tested phase $u$ define $\mathcal E_R(u)$ to consist of all
energies in the tests from $\mathcal F$ at length $R$ for which
the tracking branch satisfies $s_f(u)\ge\kappa/4$. We need a bound on the number of separated energies in this
restricted set, simultaneously at the prescribed translates.

\begin{lemma}\label{cur:cmp:energy}
If $u$ is tested from $x\in X_R^{(1)}$, then $\mathcal E_R(u)$ is
covered by at most $L^C$ intervals of diameter $\delta_R$.
\end{lemma}

\begin{proof}
Fix $F\in\mathcal E_R(u)$. Cut off the solution of
\eqref{jet:rough} at the two good sites in the proof of
Lemma~\ref{jet:thin}. Extend by zero to $J=[-R,R]$ and
normalize in $L^2$. The normalization costs a bounded factor
by the unit initial condition. The resulting $w_F$ satisfies
\begin{equation}\label{cur:cmp:resid}
 \|(H_J^{\rm D}(u)-F)w_F\|_2\le C e^{-R^a}.
\end{equation}
The two cuts may depend on $F$. Since $L$ is a fixed power of
$\log R$ up to a bounded factor, propagation from either cut
through $L+4$ costs at most $e^{O(L)}$. Thus the total squared
mass within $L+3$ of the cuts is $o(1)$.

We write $m_k=\int_k^{k+1}|w_F(t)|^2\dd t$ after extension by
zero. Outside these end cells keep the $k$ with $m_k>0$ and
\begin{equation}\label{cur:cmp:weighted}
 \sum_{|t|\le L,\ t\in\Z}(1+|t|)^{-2}m_{k+t}\le P_1^2 m_k,
 \qquad P_1=10.
\end{equation}
The retained cells carry squared mass at least
$1-3/P_1^2-o(1)$, since summing the left side over all $k$
gives at most $\sum_{t\in\Z}(1+|t|)^{-2}<3$.
On these cells and their translates through $L$ the cutoff
is a constant multiple of the solution. Compactness and
uniqueness for unit Cauchy data give
\[
 \|Y(k+t)\|/\|Y(k)\|\le C_0\sqrt{m_{k+t}/m_k}
          \le C_0P_1(1+|t|),\qquad |t|\le L,\ t\in\Z .
\]
Choose $P_+\ge C_0P_1$ and $p_+\ge1$. Thus
$(u+k\omega,F)$ and $(u,F)$ both pass $S_L^+$.

We claim that the union $A_R$ of the retained cells for
all $F$ has length at most $L^C$. The selection tracking $F$
at $u$ at length $L$ has least singular value at least
$\kappa/8$ by the $R,L$ comparison. The two $L$ selections
differ by at most $2e^{-L^a}$ in value and hence by at most
$e^{-L^a/2}$ through order two. Applying Lemma~\ref{cur:ret:chart}
to the unshifted $L$ families with the previous row choice,
we cover the displacements $k\omega$ by $L^C$ balls of radius
$e^{-L^a/3}$. Since $L^a\gg\log R$, each ball determines at
most one $|k|\le R$ by \eqref{fm:dc}. This proves the claim.

It remains to count the energies. For a maximal
$\delta_R/4$-separated subset of $\mathcal E_R(u)$, denote by
$\Pi_F$ the Dirichlet spectral projection onto the interval of
radius $\delta_R/12$ about $F$. By \eqref{cur:cmp:resid},
\[
 \|(1-\Pi_F)w_F\|_2\le 12C e^{-R^a}/\delta_R=o(1),
\]
since $b<a$. The windows are disjoint. Thus the normalized
projections $\varphi_F$ are orthonormal and each has squared
mass at least $1/2$ on $A_R$. Every unit vector in their span
has bounded Dirichlet form and hence, by extension by zero and
the one-dimensional Sobolev inequality, sup norm at most $C_h$.
Taking the supremum over unit linear combinations at each point
we obtain $\sum_F|\varphi_F(t)|^2\le C_h^2$. Integration over
$A_R$ bounds the cardinality by $2C_h^2|A_R|\le L^C$.
Maximality now proves the covering assertion.
\end{proof}

\subsubsection{Comparing many shifts on one phase ball}

We next show how to separate the energies at one phase. The
distance between two displacements may be much smaller than the
radius of the ball containing them. For this reason we first
translate the two arguments by the \emph{same} amount. Let
\[
 b_1=b/2,\qquad r_L=e^{-L^{b_1}}.
\]
By~\eqref{cur:cmp:powers}, $L^{b_1}\gg\log R$.
For any pair satisfying~\eqref{cur:cmp:high} and $|t|\le3r_L$,
\begin{equation}\label{cur:cmp:translate}
 |f_i(u_i+t)-f_j(u_j+t)|\le C\delta_R .
\end{equation}
In fact, expand to degree $q-1$ with
$q=\lceil24 R^b/L^{b_1}\rceil\le R$. By~\eqref{cur:cmp:high} the
polynomial difference is at most
$5\delta_R\exp(\sqrt d R^M|t|)$. By~\eqref{cur:cmp:ball} each remainder
is bounded by
\[
 C(\sqrt d R^{C_1}|t|)^q\le C e^{-q L^{b_1}/2}.
\]
The translations lie inside the balls of persistence. This proves
\eqref{cur:cmp:translate}.

Let $u$ and $u_j=u+\varepsilon j\omega$ be tested from a single
$x_0\in X_R^{(1)}$, with $\varepsilon\in\{1,-1\}$ fixed and the
$j$ distinct elements of $\mathcal P_T$. Suppose there are witnesses
\begin{equation}\label{cur:cmp:list}
 (u,F_j),\quad (u_j,F'_j),\qquad |F_j-F'_j|\le\delta_R,
\end{equation}
in the $R$ tests, with both tracking branches having smallest
singular value at least $\kappa/2$ at their respective phases.
We write $f_j$ for the latter branch at $u_j$. The energies $F_j$
can be different for every $j$. Divide the list according to a
cover of $\mathcal E_R(u)$ by intervals of diameter $\delta_R$,
assigning each $F_j$ to one interval. In the same group,
\[
 |f_i(u_i)-f_j(u_j)|\le3\delta_R+2e^{-R^a}
 \le5\delta_R ,
\]
so~\eqref{cur:cmp:high} and~\eqref{cur:cmp:translate} apply.

Within such a group take any nonempty sublist whose displacements
$\varepsilon j\omega$ lie in a ball of radius $r_L$. Choose
$u_*=u_{j_*}$ from the sublist. The selections $f_j$ persist to
$u_*$ by~\eqref{cur:cmp:ball}. There $s_{f_j}(u_*)\ge\kappa/4$,
since the change of $DU_{f_j}$ is $O(R^{3C_1}r_L)=o(1)$.
For distinct indices $i,j$ write $p$ for the short lift of
$u_i-u_j$. Thus $p=\varepsilon p_{ij}$ and
\[
 2r_L\ge |p|\ge c(2T)^{-A}.
\]
Applying~\eqref{cur:cmp:translate} at the short lift of $t=u_*-u_j$
gives
\begin{equation}\label{cur:cmp:shift}
 |f_i(u_*+p)-f_j(u_*)|\le C\delta_R .
\end{equation}
Every point between $u_*$ and $u_*+p$ is within $4r_L$ of $u_i$
in the common lift. There the directional derivative of $f_i$ along
$p/|p|$ differs from its value at $u_i$ by at most
$C R^{2C_1} r_L<R^{-C_2}/2$. It has constant sign and absolute value
at least $R^{-C_2}/2$ by~\eqref{cur:cmp:dir}. Integration along this
specific segment and~\eqref{cur:cmp:shift} yield
\begin{equation}\label{cur:cmp:sep}
 \begin{aligned}
 |f_i(u_*)-f_j(u_*)|
 &\ge \tfrac12 R^{-C_2}|p|-C\delta_R\\
 &\ge \tfrac14 c R^{-C_2}(2T)^{-A}>\delta_R .
 \end{aligned}
\end{equation}
Here we used $Bb>2$ to absorb $C\delta_R$. The point of
\eqref{cur:cmp:shift} is that the error stays of order
$\delta_R$ even for $|p|\ll r_L$, whereas an error of order
$R^{2C_1}r_L^2$ could exceed $|p|$. By persistence and the
bound $s_{f_j}(u_*)\ge\kappa/4$, all the values $f_j(u_*)$
belong to $\mathcal E_R(u_*)$.

\begin{proposition}\label{cur:cmp:first}
For $X_R^{(1)}$ the two bounds in~\eqref{cur:cmp:degree} hold with
$L^C$ on their right sides. The exceptional measure is $O(R^{-K})$
for any prescribed fixed $K$, with the construction and constants
allowed to depend on $K$.
\end{proposition}

\begin{proof}
We claim first that every list in \eqref{cur:cmp:list} has at
most $L^C$ members. Indeed the $S_L^+$ selections tracking
$F_j,F'_j$ differ by at most $2e^{-L^a}+\delta_R$ in value.
The length comparisons imply that their least singular values
are at least $\kappa/4$ and their derivatives through order two
differ by at most $e^{-L^a/2}$. Applying Lemma~\ref{cur:ret:chart}
to the unshifted $S_L^+$ families, we cover the displacements
$\varepsilon j\omega$ by $L^C$ deterministic balls of radius
$e^{-L^a/3}<r_L$, including their reflections.

By Lemma~\ref{cur:cmp:energy} at $u$ there are at most $L^C$
groups of base energies. In a fixed group and a fixed ball,
\eqref{cur:cmp:sep} separates the values at a single phase $u_*$.
Applying Lemma~\ref{cur:cmp:energy} again at $u_*$ bounds the
number of these values by $L^C$. This proves the claim.

For the forward count take $u=x_0=x$ and $\varepsilon=1$, selecting
one witness per admissible shift. The rank at the output follows from
\eqref{cur:cmp:jet}. For the reverse count fix any phase $y$ with an
admissible preimage and choose one, $x_0=y-j_0\omega\in X_R^{(1)}$.
Every other admissible preimage $x_j=y-j\omega\in X_R^{(1)}$ gives
$j\in\mathcal P_T$ and the rank bound at $y$ for its own witnessing
energy, by the initial comparison based at $x_j$. All these phases
are tested from the one input $x_0$, since
\[
 y=x_0+j_0\omega,\qquad x_j=x_0+(j_0-j)\omega.
\]
Thus we may take $u=y$, $\varepsilon=-1$ and interchange the
witnesses in each pair of \eqref{cur:cmp:list}. The claim applies
even though the energy at $y$ can vary with $j$. This proves
the second estimate uniformly in $y$.
\end{proof}

\subsubsection{Estimates at both endpoints at the shorter lengths}

Fix the construction in Proposition~\ref{cur:cmp:first} with $K=3$
and write $C_3$ for its degree exponent. If $Z_R$ is a Borel
set of phases, then
\begin{equation}\label{cur:cmp:pull}
 \begin{split}
 \mes\{x\in X_R^{(1)}:\ &x\in Z_R\ \text{or some admissible }
                    j\text{ has }x+j\omega\in Z_R\}\\
 &\le (1+L^{C_3})\mes Z_R .
 \end{split}
\end{equation}
Indeed let $A_j$ be the set of $x\in X_R^{(1)}$ for which
$(x,j)$ is admissible. By the algebraic descriptions and
projection in the energy variables these sets are measurable.
By translation invariance and Proposition~\ref{cur:cmp:first},
\[
 \sum_{j\in\mathcal P_T}\int_{A_j}\mathbf1_{Z_R}(x+j\omega)\dd x
 =\int_{Z_R}\sum_{j\in\mathcal P_T}\mathbf1_{A_j}(y-j\omega)\dd y
 \le L^{C_3}\mes Z_R.
\]
Adding the contribution from $x\in Z_R$ proves \eqref{cur:cmp:pull}.

Apply Proposition~\ref{cur:cmp:first} with $R,L$ replaced by $L,\ell$,
with $B''$ in place of $B'$ and the same $B,b$. Use the family
consisting of the test $S_L^+$, with rank threshold $\kappa/8$.
The allowed integer range now contains $[-R,R]$ since
$\lceil\exp(L^{1/B})\rceil\ge R$. In this application the shorter
test $S_\ell^{++}$ has fixed parameters at least $5P_+,p_++1$.
In the direction requirement~\eqref{cur:cmp:dir} at $L$ include the
directions of the nonzero short differences of the centers of the
deterministic $L^C$ displacement balls of radius $e^{-L^a/3}$
in the proof of Proposition~\ref{cur:cmp:first} at the original
lengths. There are at most $L^{O(1)}$ such directions. They are
fixed before forming the additional exceptional set.

More generally one may include at this stage any fixed polynomial
number in $L$ of extra individual phase tests of the form
\eqref{cur:cmp:threshold} for the shorter families, including
translations by $k\omega$, $|k|\le L^{C_4}$ for a prescribed
$C_4$. Their bad set costs $O(L^{-K'})$ for any fixed $K'$
by choosing the multiplier as a sufficiently large power of $L$.
Here this statement concerns the tests at a single phase and its
prescribed translates. There is no union at this cost over all
shifts from $\mathcal P_T$.

Let $Z_R$ include the exceptional set for the application at $L,\ell$
and all the indicated extra tests, with $K'>C_3+3$. Remove the
inputs in~\eqref{cur:cmp:pull} from $X_R^{(1)}$ to obtain $X_R$.
The losses are summable, since $R=2^n$ gives $L\asymp n^{B'}$.
In particular the estimates just described hold at every $x\in X_R$
and at every actual output phase of such an $x$. We call these
phases endpoints. Each endpoint is also tested from some
$x_0\in X_R^{(1)}$. The argument below chooses representatives
from the actual endpoints only.

At an endpoint $u$, Lemma~\ref{cur:cmp:energy} at lengths $L,\ell$
shows that the set
\begin{equation}\label{cur:cmp:shortenergy}
 \{F:(u,F)\in S_L^+,\ s_g(u)\ge\kappa/4
               \text{ for the tracking selection }g\}
\end{equation}
has a cover by at most $\ell^C$ intervals of diameter $e^{-L^b}$.
Indeed its required lower bound exceeds the one in that lemma for
the new threshold $\kappa/8$. Also the forward count in
Proposition~\ref{cur:cmp:first} at these lengths is at most $\ell^C$,
simultaneously for all witnessing energies.

\subsubsection{A smaller common set carrying the mass}

\begin{lemma}\label{cur:cmp:mass}
At every endpoint $u$ the set $\mathcal E_R(u)$ is covered by
at most $\ell^C$ intervals of diameter $\delta_R$.
\end{lemma}

\begin{proof}
Use the cutoffs and the cells retained by
\eqref{cur:cmp:weighted} in Lemma~\ref{cur:cmp:energy}.
Each retained $k$ gives a pair $(u,F),(u+k\omega,F)$ in
$S_L^+$ with input rank at least $\kappa/8$. Hence the forward
bound of Proposition~\ref{cur:cmp:first} at lengths $L,\ell$
limits the union over \emph{all} $F$ to $\ell^C$ cells,
since $u$ is an endpoint and the witnesses may vary with $k$.
The projection and point evaluation estimate of
Lemma~\ref{cur:cmp:energy} on this smaller union proves the result.
\end{proof}

\subsubsection{The final count}

\begin{proof}[Proof of Theorem~\ref{cur:cmp:main}]
It remains to prove \eqref{cur:cmp:degree}. We consider the two
lists \eqref{cur:cmp:list} used in Proposition~\ref{cur:cmp:first}
with the inputs restricted to $X_R$. In either case $u$ and all
the $u_j$ are endpoints. In the reverse count a single input
$x_0$ still suffices to test all the $u_j$. We shall first use the
$\ell$ selections to cover the displacements, then the $L$
selections to refine the covering and finally the original $R$
selections to estimate the multiplicity in each ball.

Use Lemma~\ref{cur:cmp:mass} to form at most $\ell^C$ base energy groups
of diameter $\delta_R$. Fix one such group. For its phases $u_j$
let $g_j$ be the $S_L^+$ selection tracking $F'_j$. For any $i,j$
in the group, the $R$ labels $f_i,f_j$ satisfy~\eqref{cur:cmp:high}.
Each label agrees at its phase with the corresponding $L$ label
through order $\lfloor L^b\rfloor$ to $e^{-L^a/2}$ by the $R,L$
comparisons. Thus
\begin{equation}\label{cur:cmp:midjet}
 |\partial^\alpha g_i(u_i)-\partial^\alpha g_j(u_j)|
     \le3e^{-L^a/2}\qquad (|\alpha|\le\lfloor L^b\rfloor).
\end{equation}
Here $5\delta_R R^{M L^b}\le e^{-L^a/2}$ since $L$ is a fixed
power of $\log R$ up to a bounded factor. The same conclusion
holds between the $L$ labels at $u,u_j$ tracking $F_j,F'_j$ for
each pair in~\eqref{cur:cmp:list}.

At each endpoint separately, the tracking $L$ and $\ell$ selections
for the same witness agree to $e^{-\ell^a/2}$ through order two by
the $L,\ell$ comparisons. The shorter test applies by the enlarged
growth bounds. By the triangle inequality the $\ell$ selections at
$u,u_j$ for each pair agree to $3e^{-\ell^a/2}$ through order two
and have smallest singular values at least $\kappa/4$. Applying
Lemma~\ref{cur:ret:chart} to the unshifted shorter family gives a
cover of all displacements $\varepsilon j\omega$ by at most
$\ell^C$ balls of radius $e^{-\ell^a/3}$. We also retain the
deterministic cover by $L^C$ balls of radius $e^{-L^a/3}$.
The two covers are used for different purposes.

Fix a ball of radius $e^{-\ell^a/3}$ and choose a maximal subset of
its listed displacements separated by $r_L=e^{-L^{b_1}}$. If it
is nonempty, choose one of its phases $u_*$ as representative.
The corresponding $g_j$ persist at $u_*$ as selections of $S_L^+$
by the ball estimates at $L$. There $s_{g_j}(u_*)\ge\kappa/4$ since
at the original phases the bound was $\kappa/2-o(1)$ and
the variation of the matrices on the indicated ball is $o(1)$
by the third derivative bound and $\ell^a\gg\log L$.

For two different members of this subset let $p$ be the short
lift of $u_i-u_j$. We have $|p|\ge r_L$. A difference of centers
of the deterministic balls of radius $e^{-L^a/3}$ approximates $p$
with error at most $2e^{-L^a/3}$ in the short lift. The centers are
distinct since $r_L>2e^{-L^a/3}$. Their normalized difference
approximates $p/|p|$ with error $O(e^{-L^a/3}/r_L)$, smaller than
every inverse power of $L$. The extra directions imposed at $L$,
together with the gradient bound there, yield
\[
 |\nabla g_i(u_i)\cdot(p/|p|)|\ge \tfrac12 L^{-C_5}
\]
for some fixed $C_5$. On the segment from $u_*$ to $u_*+p$ the
same inequality holds with factor $1/4$ and constant sign, by
the bound on the second derivative.

For $t=u_*-u_j$ in the common lift, $|t|\le2e^{-\ell^a/3}$.
Taylor expansion at $u_i,u_j$ with $q=\lfloor L^b\rfloor$ and
\eqref{cur:cmp:midjet} gives
\[
 \begin{aligned}
 |g_i(u_*+p)-g_j(u_*)|
 &\le 3e^{-L^a/2}\exp(\sqrt d|t|)
       +C(C L^{C_6}|t|)^q\\
 &=o(e^{-L^b}),
 \end{aligned}
\]
where for large $L$ the last term in the first line is at most
$C\exp(-q\ell^a/4)$ by $\ell^a\gg\log L$. Integrating the
directional derivative from $u_*$ to $u_*+p$, we obtain
\[
 |g_i(u_*)-g_j(u_*)|
      \ge \tfrac14 L^{-C_5}r_L-o(e^{-L^b})>e^{-L^b}.
\]
These values belong to~\eqref{cur:cmp:shortenergy}. Its covering
bound limits the separated subset to $\ell^C$ members.
By maximality we have covered the listed displacements in this
ball by at most $\ell^C$ balls of radius $r_L$.

Finally choose an endpoint in each nonempty ball of radius $r_L$.
By \eqref{cur:cmp:sep} the original $R$ selections at this
endpoint are separated by more than $\delta_R$. Hence by
Lemma~\ref{cur:cmp:mass} each ball contains at most $\ell^C$
shifts. Multiplying the bounds for the base energy groups, the
two coverings and this last multiplicity proves both inequalities
in \eqref{cur:cmp:degree}. Since $C_3$ was fixed before choosing
$K'>C_3+3$, the additional loss in \eqref{cur:cmp:pull} is
$O(L^{C_3-K'})$, summable over dyadic $R$.
\end{proof}

For later use take the countable intersection of the Borel--Cantelli
conclusions of Theorem~\ref{cur:cmp:main} for all fixed integer test
families and $\kappa=1/m$, $m\ge1$. At a phase in this intersection
and in $\mathcal X$ let $(x,E)\in\mathcal A$ have a real solution
of growth \eqref{jet:growth}. The derivative matrix of the
tracking branch at $x$ converges to
$\left(\begin{smallmatrix}v_x^{\mathsf T}\\\mathcal H_x\end{smallmatrix}\right)$,
so some such $\kappa$
works for that branch at every large dyadic $R$. Consequently the
count holds for all shifts witnessed by this fixed input, with
arbitrary second energies as in \eqref{cur:cmp:admissible}. The starting
scale may depend on the sample. No uniform lower bound over the
other energies at $x$ is required.

\paragraph{Dirichlet marks.}
For the fixed tests of this subsection we use Lemma~\ref{lem:marks}
with $m=3$. It gives the Hessian comparison at the test point
and a $C^3$ bound on the marked ball, without a curvature
assumption. For $O(R^{C_{\rm list}})$ prescribed translates
take $C_0>A_0+C_{\rm list}$ to keep the total phase loss
$O(R^{-A_0})$.

\section{Transverse crossings and arithmetic rigidity}\label{part:10}

Using the near-return counts of Section~\ref{part:9}, we analyze transverse crossings of local energy branches at a fixed Diophantine frequency. We prove a crossing count along thinned record scales (Theorem~\ref{cur:thm:hits}), establish arithmetic rigidity for incidences between orbit segments and construct deterministic lists transporting transverse encounters to marked phases (Theorem~\ref{cur:thm:incidence}).

\subsection{Counting transverse crossings at one fixed frequency}
\label{cur:sec:hits}
In this subsection $\rho$ is a tolerance in the crossing
test. For $y\in\R^d$ put
$\|y\|_{\T^d}=\min_{m\in\Z^d}|y-m|_\infty$.
Enumerate by $1=q_1<q_2<\cdots$ the successive strict record denominators
for $\|j\omega\|_{\mathbb T^d}$ ($j\in\mathbb N$) and set
\[
 \delta_n=\|q_n\omega\|_{\mathbb T^d},\qquad S=q_{n+1}-1.
\]
The records are infinite, by simultaneous Dirichlet approximation and \eqref{fm:dc}.
The following assertions hold for all sufficiently large record scales $S$.

\begin{lemma}\label{cur:lem:riesz}
For any $0<\kappa<2/(2A+3)$,
\begin{equation}\label{cur:record:2}
 \min_{1\le j\le S}\|j\omega\|_{\mathbb T^d}
      =\delta_n\ge S^{-1+\kappa}.
\end{equation}
Fix $\tau>0$ and $0<\kappa'<\min(\kappa,\tau/(2A+2))$. Uniformly in
$0<u\le S^{-\tau}$,
\begin{equation}\label{cur:record:3}
 \#\{j\in\mathbb Z:0<|j|\le S,\ \|j\omega\|_{\mathbb T^d}\le u\}
       \le C_d S u S^{-\kappa'}.
\end{equation}
Consequently
\begin{equation}\label{cur:record:4}
 \sum_{\substack{0<|j|\le S\\\|j\omega\|_{\mathbb T^d}\le S^{-\tau}}}
 \frac1{\|j\omega\|_{\mathbb T^d}}\le C_d S^{1-\kappa'}(1+\log S).
\end{equation}
All thresholds may depend on $d,c,A,\kappa,\kappa',\tau$.
These estimates are along the stated record scales. Consecutive record scales
are polynomially related. Indeed the coordinate case of \eqref{fm:dc} gives
$\delta_n\ge c q_n^{-A}$, while Dirichlet approximation up to $S$ gives
$\delta_n\le C_d S^{-1/d}$. Thus $S\le C q_n^{dA}$.
One may pass to an at least geometrically increasing subsequence and
retain a fixed power upper bound by choosing the first next scale
that is at least twice the previous one.

\end{lemma}
\begin{proof}

We first obtain a lower bound on the error of two distinct
rational approximations. Let $(j_i,m_i)\in\Z\times\Z^d$,
$i=1,2$, with $j_i\ne0$ and $m_1/j_1\ne m_2/j_2$. Denote
\[
 \ell=j_2m_1-j_1m_2,\quad L=|\ell|_\infty,\quad
 g=\gcd(|j_1|,|j_2|).
\]
Since $\ell\ne0$ and $g$ divides each entry of $\ell$, we have
$1\le g\le L$. Using a nonzero coordinate of $\ell$ and one
other coordinate, we can choose $0\ne b\in\Z^d$ such that
$b\cdot\ell=0$ and $|b|_\infty\le L$. Here we use $d\ge2$.
The common value of $b\cdot m_i/j_i$ has reduced denominator
dividing both $j_1$ and $j_2$. In particular $gb\cdot m_i/j_i$
is an integer. Applying \eqref{fm:dc} to $gb$, we obtain
\begin{equation}\label{cur:record:5}
 c L^{-2A}
 \le \|gb\cdot\omega\|_{\mathbb T}
 \le d L^2\, |j_i\omega-m_i|_\infty/|j_i|.
\end{equation}
For the two successive records use their nearest integer vectors.
If the two rational vectors agreed, the second approximation
error would equal $q_{n+1}\delta_n/q_n>\delta_n$, contradicting
the definition of the records. Hence we can apply
\eqref{cur:record:5}. Since $L\le(q_{n+1}+q_n)\delta_n\le
3S\delta_n$ for large $S$, using the larger denominator we get
\[
 \frac{c}{d}\le L^{2A+2}\frac{\delta_n}{q_{n+1}}
       \le 3^{2A+2} S^{2A+1}\delta_n^{2A+3}.
\]
This proves the stronger lower bound
$\delta_n\ge c_* S^{-1+2/(2A+3)}$ and hence \eqref{cur:record:2}.

\paragraph{Successive minima in the return box.}

Consider the symmetric convex body
\[
 B=\{(s,y)\in\mathbb R\times\mathbb R^d:
                  |s|\le S,\ |s\omega-y|_\infty\le u\}.
\]
For large $S$, $u<1/2$, so every nonzero integer point in $B$
has nonzero first coordinate and the count in \eqref{cur:record:3} equals
$\#(B\cap\mathbb Z^{d+1})-1$.
Let $r$ be the rank of these integer points. The case $r=0$ is immediate.
Otherwise choose independent integer vectors $v_i=(j_i,m_i)\in\lambda_i B$
realizing the first $r$ successive minima
$\lambda_1\le\cdots\le\lambda_r\le1$. We recall the count
\begin{equation}\label{cur:record:6}
 \#(B\cap\mathbb Z^{d+1})\le C_d(\lambda_1\cdots\lambda_r)^{-1}.
\end{equation}
To see this, let $W$ be the span of the integer points in
$B$, $K=B\cap W$, $\Gamma=W\cap\Z^{d+1}$ and
$\Gamma_0=\sum_i\Z v_i$. In a fixed coset of $\Gamma_0$ in
$\Gamma$, translate the half-open parallelepiped
$\{\sum_i t_i v_i:0\le t_i<1\}$ by the points of $K$ in that
coset. The translates are disjoint and contained in $(r+1)K$.
Thus the number of points in the coset is at most
$(r+1)^r\operatorname{vol}_r(K)/\operatorname{covol}(\Gamma_0)$.
Multiplying by $[\Gamma:\Gamma_0]=\operatorname{covol}(\Gamma_0)/
\operatorname{covol}(\Gamma)$ and applying Minkowski's second
theorem to $K$ and $\Gamma$, whose successive minima are the
$\lambda_i$, proves \eqref{cur:record:6}.

If $r=1$, then \eqref{cur:record:2} gives $\lambda_1 u\ge\delta_n\ge S^{-1+\kappa}$.
If $r=2$, apply \eqref{cur:record:5} to $v_1,v_2$.
Here
\[
 1\le L\le 2 S u\lambda_1\lambda_2,\qquad
 c/d\le L^{2A+2}u.
\]
Thus $Su\lambda_1\lambda_2\ge c_*S^{\tau/(2A+2)}$.
For $r\ge3$ one can choose a nonzero $r$-rowed minor of the integer
matrix with rows $v_i$ including the first column. That column is
nonzero, hence extends to a basis of the column space by other columns.
Subtract the corresponding multiples $\omega_k$ of the first column from
all other selected columns. The determinant does not change and its
expansion gives
\[
 1\le r!\,S u^{r-1}\lambda_1\cdots\lambda_r.
\]
Combining the three cases with \eqref{cur:record:6}, we obtain
\[
 \#(B\cap\Z^{d+1})\le C Su
 \begin{cases}
 S^{-\kappa},&r=1,\\
 S^{-\tau/(2A+2)},&r=2,\\
 u^{r-2},&r\ge3 .
 \end{cases}
\]
Since $\kappa'<\min(\kappa,\tau/(2A+2))$ and $u\le S^{-\tau}$,
this proves \eqref{cur:record:3} for sufficiently large $S$.
By \eqref{cur:record:2} only $O(1+\log S)$ dyadic intervals
$(u/2,u]\subset(0,S^{-\tau}]$ are needed. On each of them
\eqref{cur:record:3} bounds the sum of the reciprocals by
$(2/u)C_d SuS^{-\kappa'}$. This proves \eqref{cur:record:4}.
\end{proof}

\begin{theorem}\label{cur:thm:hits}
Use the geometrically thinned record scales in Lemma~\ref{cur:lem:riesz} with $S\ge R^{D_0}$ for $D_0$ sufficiently large. Fix $0<\xi<1$ and put $\rho=S^{-1+\xi}$. Polynomial bounds in $R$ can have fixed exponents, determined before $D_0$.
On two small convex patches in lifted phase coordinates take functions $f,g$ of $C^3$ norm at most $R^C$. We write
\[
 D(x,z)=g(x+z)-f(x),\qquad n(x,z)=\nabla_x D(x,z).
\]
On the patches assume $|\nabla g|,|n|$ bounded below by a fixed positive constant and
\[
 \begin{pmatrix}D^2g(x+z)&n(x,z)\\ \nabla g(x+z)^{\mathsf T}&0\end{pmatrix}
\]
with bounded inverse. Use patches of diameters at most a sufficiently small inverse power of $R$ depending on these bounds. Choose smooth cutoffs $0\le\alpha,\beta\le1$ compactly supported there with $C^2$ norms at most a fixed power of $R$ together with a smooth nonnegative function $\chi$ supported on $(-1,1)$ of integral one. Extend by zero and periodically in the indicated variables. We set
\[
 K(x,z)=\alpha(x)\beta(x+z)\rho^{-1}\chi(D(x,z)/\rho),
 \qquad H(x)=\int K(x,z)\dd z .
\]
For any $S$ consecutive integers $J$ there is an estimate with $c_*>0$,
\[
 \int \left|S^{-1}\sum_{j\in J}K(x,j\omega)-H(x)\right|^2\dd x
                        \le R^C S^{-c_*}.
\]
\end{theorem}

\begin{proof}
We give the proof also for functions
$f=f_0\circ\pi$, $g=g_0\circ\pi$, where $\pi$ retains the first
$q$ coordinates, $2\le q\le d$. In this case use the gradient
and inverse bounds for $f_0,g_0$ in dimension $q$ and the record
scales of $\Omega=\pi\omega$. The cutoffs and the orbit remain
in dimension $d$. Taking $q=d$ gives the theorem.

Let $\mu_J=S^{-1}\sum_{j\in J}\delta_{j\omega}$. Expanding
the square, we are led to estimate the discrepancy for
\[
 I(z,z')=\int K(x,z)K(x,z')\dd x,\qquad
 G(z)=\int H(x)K(x,z)\dd x .
\]
Indeed the integral in the theorem equals
\[
 \iint I(z,z')\dd\mu_J(z)\dd\mu_J(z')
       -2\int G(z)\dd\mu_J(z)+\int H(x)^2\dd x,
\]
which vanishes with Haar measure in place of $\mu_J$.
Changing one coordinate of $y=x+z$ to $g(y)$ in the integral
defining $H$, we have $\|H\|_{C^1}\le R^C$ by translation of
the energy variable by $f(x)$. Likewise $\|G\|_{C^1}\le R^C$
by changing one $x$ coordinate to $D(x,z)$. In both changes
we can fix a coordinate among the first $q$ by the gradient
bounds and the small diameters of the patches.

We write $u_*=\|\pi(z'-z)\|_{\T^q}$. We claim that
\[
 I(z,z')\le R^C\min(\rho^{-1},u_*^{-1}).
\]
Changing one coordinate to $D(x,z)$ and estimating the other
bump by its supremum proves the first bound. On the common
support let $w$ be the difference of the first $q$ coordinates
of the lifts of $x+z'$ and $x+z$ in the target patch. Thus
$|w|_\infty=u_*$. The first bound suffices if $|w|<R^{C'}\rho$,
on increasing $C$. Otherwise, writing $y=\pi(x+z)$ and
$n_A=\pi\nabla_xD(x,z)$ for the active normal, we have
$|\nabla g_0(y)\cdot w|\le 2\rho+R^C|w|^2$.
Choose $b$ so that $D^2g_0(y)w+b\,n_A$ is orthogonal to
$n_A$. By the assumed inverse bound,
\[
 c|w|\le |D^2g_0(y)w+b\,n_A|+|\nabla g_0(y)\cdot w|.
\]
For $C'$ large and the patches sufficiently small, the last
term is at most $c|w|/4$. Replacing $D^2g_0(y)w$ by
$\pi\nabla_x(D(x,z')-D(x,z))$ costs $O(R^C|w|^2)\le c|w|/4$.
Thus the projection of this gradient onto $n_A^\perp$ has norm
at least $c|w|/2$. After permuting two active coordinates to
the first positions, the Jacobian of the map
\[
 x\longmapsto (D(x,z),(D(x,z')-D(x,z))/|w|,x_3,\ldots,x_d)
\]
is bounded away from zero at the chosen point. The derivative
of this map varies by at most $R^C$ times the patch diameter,
by the integral formula for the difference quotient. Comparing
with its linearization on the convex intersection of the
enlarged patches proves injectivity and an inverse derivative
bound $R^C$. The first two new coordinates range over intervals
of lengths $O(\rho)$ and $O(\rho/|w|)$ on the common support.
Multiplication by $O(\rho^{-2})$ proves the claim.

Let $0<\tau<1-\xi$. For $u_*\ge S^{-\tau}$ we have
$|w|\ge R^{C'}\rho$ provided that $D_0$ is sufficiently large.
Using $D(x,z)$ and $D(x,z')$ as the first two coordinates, we
obtain a $C^1$ bound $R^C S^{C_d\tau}$ for $I$ in this region.
Indeed the inverse derivative is bounded by $R^C/|w|$ and
differentiating the Jacobian and the cutoffs costs only a fixed
number of such factors. Both normalized bumps depend only on
the new integration variables. The same minor works in a
neighborhood of the given pair and the compact supports allow
extension by zero.

We now apply \eqref{fm:box}. Both $\mu_J$ and
$\mu_J\otimes\mu_J$ have box discrepancy $O(S^{-c_1})$ for
some $c_1>0$. Subdividing into cubes of side comparable to
$S^{-\alpha_0}$, $\alpha_0=c_1/(2d+1)$, we bound the
integration error for a Lipschitz function by $CS^{-\alpha_0}$
times its Lipschitz norm including the supremum. This applies
to $G$ and to $I$ multiplied by a smooth cutoff in
$\pi(z'-z)$ vanishing for $u_*\le S^{-\tau}$ and equal to
one for $u_*\ge 2S^{-\tau}$.
Choosing $\tau$ sufficiently small, we obtain an error at most
$R^C S^{-\alpha_0/2}$.

It remains to consider $u_*\le 2S^{-\tau}$. For Haar measure
we have the bound $CR^C\int_0^{2S^{-\tau}}r^{q-2}\dd r
\le CR^C S^{-(q-1)\tau}$. For $\mu_J\otimes\mu_J$ the diagonal
contributes at most $R^C/(S\rho)=R^C S^{-\xi}$. Since each
nonzero difference $k$ occurs at most $S$ times, by
\eqref{cur:record:4} for $\Omega$ with exponent $\tau/2$ the remaining
contribution is at most
\[
 \frac{R^C}{S}
 \sum_{\substack{0<|k|\le S\\
          \|k\Omega\|_{\T^q}\le S^{-\tau/2}}}
               \frac1{\|k\Omega\|_{\T^q}}
 \le C R^C S^{-\kappa'}(1+\log S).
\]
Combining the estimates with the expansion of the square
completes the proof.
\end{proof}

\subsection{Arithmetic rigidity of incidences between orbit segments}
\label{cur:sec:inc-rigidity}
We show that sufficiently many accurate incidences on a small cube force
the corresponding integer vectors to obey an affine relation. The smooth
map defining the incidence may depend on the scale. In this subsection only,
we use the following local notation. We write $D=d+1$ and
\[
 \nu=(1,\omega),\quad P(t,m)=t\omega-m,\quad \iota z=(0,-z).
\]
Thus $(t,m)=t\nu+\iota P(t,m)$. By \eqref{fm:dc},
\begin{equation}\label{cur:inc:dc}
 |r\cdot\nu|\ge c'(1+|r|)^{-A},\qquad
 |Pr|\ge c'(1+|r|)^{-A}\qquad (0\ne r\in\Z^D).
\end{equation}
For the second bound use a single frequency coordinate when $r_0\ne0$.

\begin{lemma}\label{cur:lem:inc-rigidity}
Fix a constant $C_0>1$ and choose a small exponent
$0<a<1/(4(A+d+1))$. Let $B$ be a cube of side $S^{-a}$ in a fixed bounded
region of $\R^d$. There is an exponent $B_0>1$ depending just on
$d,A,a$ with the following property. For every sufficiently large fixed $T>B_0$
there exist integers $m,H$ and, for sufficiently small fixed
$\epsilon,\eta>0$, the following assertion holds for all large $S$.

Let $F$ be a real $C^m$ map on a neighborhood of $B$ into $\R^d$
with $C^m$ norm at most $S^\eta$ there. Suppose there are at least
$S^{1-ad-\epsilon}$ different integer vectors $r=(k,n)$ with
\begin{equation}\label{cur:inc:ar1}
|k|\le C_0 S,\quad Pr\in B,\quad
 |Ps-F(Pr)|\le S^{-H},\quad s=(j,l)\in\Z^D,\quad |j|\le C_0 S.
\end{equation}
Then all such pairs in the cube obey a single rational affine relation
$s=Lr+b$. We set $M=PL\iota$. On the cube,
\begin{equation}\label{cur:inc:ar2}
\|DF-M\|+\|D^2F\|\le S^{-T}.
\end{equation}
Each of $L,I-L$ is zero or invertible. In the latter cases $M,I-M$,
respectively, are invertible with inverse norm at most $S^{B_0}$.
In particular $M=I$ forces $L=I$, so the integer difference $j-k$ is constant
on the whole graph in the cube. All thresholds and the derivative order are
uniform over the maps and cubes in the fixed bounded region.

\end{lemma}
\begin{proof}
We first interpolate the integer values $s$ on a small part of
the cube. The Diophantine condition allows us to bound the
degree of the interpolating polynomial independently of the
precision $T$ and to recover all the incidences in the cube.
We then show that degree at least two is impossible by comparing
the resultant of the highest homogeneous part before and after
rescaling.

\emph{Lattice coordinates.}
Let $A_S(t\nu+\iota z)=S t\nu+S^{-a}\iota z$. The centered body
$K=\{r: |r_0|\le S,\ |Pr|_\infty\le S^{-a}\}$ is the image under $A_S$
of a fixed box. We write $\lambda_i$ for its successive minima and let $V_*$
be the integral matrix with independent minimizing columns $v_i$.
There exists $b_0>0$ depending only on $d,A,a$ such that
\begin{equation}\label{cur:inc:ar3}
\begin{gathered}\lambda_D\le S^{-b_0},\qquad \lambda_1\ge c_1/S,\qquad
 1\le|\det V_*|\le C_1,\\
 |(V_*^{-1}r)_i|\le C_1\lambda_i^{-1}\max(|r_0|/S,S^a|Pr|_\infty).\end{gathered}
\end{equation}
We first estimate the gauge of the polar body on a nonzero
integral covector $(p,b)$. If $b\ne0$, by \eqref{fm:dc},
\[
 S|p+b\cdot\omega|+S^{-a}|b|_1
 \ge c S|b|^{-A}+S^{-a}|b|_1
 \gtrsim S^{(1-aA)/(1+A)}.
\]
The last estimate follows by considering $|b|$ above and below
$S^{(1+a)/(1+A)}$. For $b=0$ the gauge is at least $S$.
Each pair of complementary minima of the body and its polar
has product at least one by integrality. The product of all
these pairs is bounded above by Minkowski's second theorem,
since $K$ is a linear image of a fixed box. Hence we can take
any $0<b_0<(1-aA)/(1+A)$ in the first estimate. The bound on
$\lambda_1$ follows from the integer first coordinate, or from
$|Pr|\ge1$ for a nonzero integer vector with first coordinate
zero.

By Minkowski's second theorem again,
$\prod_i\lambda_i\asymp S^{-1+ad}$. The columns of
$A_S^{-1}V_*\operatorname{diag}(\lambda_i^{-1})$ are bounded
and the modulus of its determinant is
$S^{-1+ad}|\det V_*|/\prod_i\lambda_i\asymp|\det V_*|$.
Since $|\det V_*|\ge1$ by integrality, this determinant is
bounded away from zero. The matrix and its inverse are therefore
bounded. This proves the last two assertions of \eqref{cur:inc:ar3}.

\emph{Short interpolation and elimination of high degrees.}
Fix $q_0$ so that $(a+b_0)(q_0+1)>A+4$. All polynomial degrees after
the next interpolation will be at most $q_0$, independently of $T$.
Use an intermediate precision $T_1$ as large as necessary in terms of
$T,d,A,q_0$. Take an integer $m_0>q_0+2$ with $a(m_0-2)>2T_1+10$,
then $m$ large compared with $(T_1+m_0)/(a+b_0)$ and $H$ sufficiently
large compared with $T_1+m_0+m$. Finally take $\epsilon,\eta$ small
compared with constants depending on these fixed choices.

By the determinant bound in \eqref{cur:inc:ar3}, some coset of
$V_*\Z^D$ contains a fixed fraction of the points in
\eqref{cur:inc:ar1}. Applying the last estimate of
\eqref{cur:inc:ar3} to differences, we see that in lattice
coordinates these points belong to a box with side lengths
$O(1/\lambda_i)$. Let $\gamma=2\epsilon<b_0$. Since
$\lambda_D\le S^{-b_0}$, the number of boxes of side $S^\gamma$
needed to cover this box is at most
\[
 C\prod_{i=1}^D(S^\gamma\lambda_i)^{-1}
       \le C S^{1-ad-D\gamma}.
\]
Thus one box contains at least $c_2 S^{D\gamma-\epsilon}$
points of \eqref{cur:inc:ar1}. Fix one of them, say $r_*$;
let $u_*=Pr_*$.
For the others we have $r=r_*+V_*z$ with $z\in\Z^D$,
$|z|\le C S^\gamma$ and
$|Pr-u_*|\le C S^{-a-b_0+\gamma}$.

There is a subset of these points determining a square invertible
interpolation problem for polynomials in $z$ of total
degree $<m$. Otherwise a nonzero polynomial of degree $<m$ would vanish
on them all, contradicting the elementary grid bound $O_m(S^{(D-1)\gamma})$
obtained by induction in the variables. Interpolate the integer values $s$
on this subset, obtaining a rational vector polynomial $\widetilde Q(z)$.
The interpolation matrix has integer entries and nonzero determinant.
The determinant and all cofactors are bounded by $S^{C_m\gamma}$ for
large $S$. Thus the common denominator is at most $S^{C_m\gamma}$ and
coefficient sizes are at most $S^{1+\eta+C_m\gamma}$, increasing $C_m$
when needed.

We write $J$ for the Taylor polynomial of degree $m-1$ of $F$ at $u_*$.
Every coefficient of the polynomial
\[
                 P\widetilde Q(z)-J(u_*+PV_*z)
\]
is bounded by
\begin{equation}\label{cur:inc:ar4}
C S^{C_m\gamma}\big(S^{-H}+ C_m S^{\eta-(a+b_0-\gamma)m}\big)
      \le S^{-4T_1-5m_0}.
\end{equation}
Indeed for fixed $T_1,m_0$ we first take $m$ and $H$ large
and then $\gamma,\eta$ sufficiently small. For $|\alpha|>q_0$
we have, by \eqref{cur:inc:ar4} and the bound on $PV_*$,
\[
 |P\widetilde Q_\alpha|
 \le C_m S^{\eta-(a+b_0)|\alpha|}+S^{-4T_1-5m_0}.
\]
On the other hand, if $\widetilde Q_\alpha\ne0$ and $D_*$ is
the common denominator, then by \eqref{cur:inc:dc}
\[
 |P\widetilde Q_\alpha|\ge
 c'D_*^{-1}(1+D_*|\widetilde Q_\alpha|)^{-A}
 \ge c S^{-A-O_{m,A}(\eta+\gamma)} .
\]
This contradicts $(a+b_0)(q_0+1)>A+4$. Hence
$\deg\widetilde Q\le q_0$.

We set $Q(r)=\widetilde Q(V_*^{-1}(r-r_*))$. This rational polynomial of degree
at most $q_0$ has a common denominator at most $S^{C_m'\gamma}$ since
$|\det V_*|$ is bounded. Its coefficients in the standard coordinates have
size at most $S^{B_1}$ with $B_1=10(q_0+1)$ by \eqref{cur:inc:ar3}.
At $r_*$ every derivative through order $m_0$ of $PQ-F\circ P$ has size
$\le S^{-3T_1-2m_0}$ by \eqref{cur:inc:ar4} and $\|V_*^{-1}\|\le C S^{1+a}$.
Expand each derivative of order $i\le2$ at $r_*$ through total
order $m_0-1-i$. On $|r_0|\le C_0 S,\ Pr\in B$ the sum of the
polynomial error and Taylor remainder is bounded by
\[
 C_{m_0} S^{m_0} S^{-3T_1-2m_0}
       +C_{m_0} S^{\eta-a(m_0-i)}\le S^{-2T_1}.
\]
For the remainder only the projected distance $O(S^{-a})$ enters, since
$Q$ has smaller degree. This proves
\begin{equation}\label{cur:inc:ar5}
\sup_{|r_0|\le C_0 S,\ Pr\in B}
       \max_{0\le i\le2}\|D^i(PQ-F\circ P)(r)\|\le S^{-2T_1}.
\end{equation}
We now recover all the integer values. By \eqref{cur:inc:ar1}
and \eqref{cur:inc:ar5},
$|P(s-Q(r))|\le S^{-H}+S^{-2T_1}$. On clearing the common
denominator $D_*\le S^{C'_m\gamma}$, the vector
$D_*(s-Q(r))$ is integral of norm at most $S^{B_1+q_0+2}$
since $|r|=O(S)$ and $\gamma$ is sufficiently small.
If it were nonzero, \eqref{cur:inc:dc} would imply
\[
 c S^{-A(B_1+q_0+2)}
 \le S^{C'_m\gamma}(S^{-H}+S^{-2T_1}),
\]
which is impossible for our choice of $T_1,H,\gamma$.
Hence $s=Q(r)$ at every point of \eqref{cur:inc:ar1}.

\emph{Quantitative control after anisotropic rescaling.}
Let $u_c$ be the center of $B$, $r_c=\iota u_c$ and $s_c=\iota F(u_c)$.
The polynomial
\[
       \mathcal Q(w)= A_S^{-1}\big(Q(r_c+A_S w)-s_c\big)
\]
has degree at most $q_0$. At every normalized point
$w=A_S^{-1}(r-r_c)$ from \eqref{cur:inc:ar1} we have
$|\mathcal Q(w)|\le CS^\eta$, by $|j|\le C_0 S$ and the mean
value estimate for $F$. At the normalized points in the chosen
coset take the half-open cells spanned by the columns of
$A_S^{-1}V_*$. They are disjoint, each of volume
$S^{-1+ad}|\det V_*|$. As there are at least
$c S^{1-ad-\epsilon}$ of them, their union has volume
$\gtrsim S^{-\epsilon}$. By \eqref{cur:inc:ar3} the cells
have diameter $O(S^{-b_0})$ and lie in a fixed larger ball.
By equivalence of norms for polynomials of bounded degree,
$|\mathcal Q|\le C(S^\eta+S^{-b_0}\|\mathcal Q\|_\infty)$
on the union, with the supremum taken over this ball.

For a polynomial $p$ of degree at most $q_0$ on a fixed ball
and a measurable subset $U$ of volume at least $t$, we have
$\|p\|_\infty\le C t^{-q_0}\sup_U|p|$. Indeed by polar integration
some ray from a point of maximum meets $U$ in a set of length
at least $ct$. Interpolation at $q_0+1$ points of this set
separated by $\gtrsim t$ proves the estimate. Applying it to
each component of $\mathcal Q$ gives
\[
 \|\mathcal Q\|_\infty
 \le C S^{q_0\epsilon}(S^\eta+S^{-b_0}\|\mathcal Q\|_\infty).
\]
Since $q_0\epsilon<b_0/2$, absorbing the last term yields
\begin{equation}\label{cur:inc:ar6}
\|\mathcal Q\|_\infty\le C S^{\eta+q_0\epsilon}.
\end{equation}

\emph{The top tensor and a rational obstruction.}
Suppose $Q$ has degree $q\ge1$ and let $U$ denote its top symmetric
$q$-linear tensor, with $U(r,\ldots,r)$ the highest homogeneous part.
By the derivative estimates at $r_*$ through order $m_0$,
\[
 |P U(\nu,e_{i_2},\ldots,e_{i_q})|\le C S^{-2T_1}.
\]
Here $e_i$ denote the standard basis vectors.
Each rational contraction $L_I=U(\cdot,e_{i_2},\ldots,e_{i_q})$
has entries and a common denominator bounded by $S^{B_1+2}$
and $L_I\nu$ is within $O(S^{-2T_1})$ of the line $\R\nu$.
These facts force the $L_I$ to commute, to be diagonalizable over
$\C$ and to be invertible whenever nonzero, for $T_1$ large
depending only on $d,A,q_0$.

We give the details. Let $L$ be a rational matrix whose entries
and common denominator are bounded by $S^{H_0}$. If
$|L\nu|\le S^{-C}$ with $C>C_{d,A}(H_0+1)$ sufficiently large,
then $L=0$ by applying \eqref{cur:inc:dc} to each row after
clearing denominators. Writing $L_I\nu=\lambda_I\nu+e_I$,
we have
\[
 [L_I,L_J]\nu=(L_I-\lambda_I I_D)e_J
                         -(L_J-\lambda_J I_D)e_I
                =O(S^{-2T_1+B_1+2}),
\]
where $I_D$ denotes the identity matrix. The preceding observation
therefore implies that all the $L_I$ commute.

Suppose next that $L$ is singular and
$L\nu=\lambda\nu+O(S^{-C})$. By minors we can choose a nonzero
integer vector $b$ with $b^{\mathsf T}L=0$ and
$|b|\le C_d S^{C_dH_0}$. Then
$|\lambda|\,|b\cdot\nu|\le C_d |b|S^{-C}$, so by
\eqref{cur:inc:dc} we have
$|\lambda|\le S^{-C+O_{d,A}(H_0+1)}$. Applying the row estimate
once more proves $L=0$ for $C$ sufficiently large.

Finally let $p$ be the squarefree part of the characteristic
polynomial of $L_I$. Its coefficients have rational heights at
most $S^{O_d(B_1+1)}$ by the Euclidean algorithm of bounded
length. Since the characteristic polynomial divides $p^D$,
$p(L_I)$ is nilpotent. Also
$p(L_I)\nu=p(\lambda_I)\nu+O(S^{-2T_1+O_d(B_1+1)})$.
The singular matrix argument gives $p(L_I)=0$, proving
diagonalizability. Only finitely many rational operations of
bounded degree are used, independently of $m$.

Suppose $q\ge2$ and choose a common eigenbasis of the $L_I$
over $\C$. By multilinearity, fixing any $q-1$ arguments of
$U$ gives a diagonal map in this basis. Thus the value on a
tuple of basis vectors belongs to the line of the first vector
and, by symmetry, to the line of each of the others. All mixed
values therefore vanish. If $U(e,\ldots,e)=0$ for some basis
vector $e$, then every contraction would annihilate $e$, contrary
to the invertibility of a nonzero contraction. Thus every pure
diagonal value is nonzero. Hence $U(z,\ldots,z)$
has no nonzero complex zero. Clearing the common denominator of
$Q$, we conclude that the homogeneous resultant has modulus at
least $c_{d,q} S^{-Dq^{D-1} C'_m\gamma}$.

Here we use the classical homogeneous resultant theorem for $D$ forms of common degree $q$
in $D$ variables. It has integer coefficients, degree $q^{D-1}$ per form
and characterizes nonzero common complex zeros by its vanishing.
Changing the variables by $A$ multiplies it by $(\det A)^{q^D}$ and
applying $B$ to the vector of forms multiplies it by
$(\det B)^{q^{D-1}}$. The exponents also follow by the transformation
character on invertible matrices, evaluated on scalar matrices.
The top part of $\mathcal Q$ is $A_S^{-1}U(A_S w,\ldots,A_S w)$.
Its resultant is therefore the original one multiplied by
\[
                S^{(1-ad)(q-1)q^{D-1}} .
\]
By \eqref{cur:inc:ar6} and equivalence of norms on polynomials
of bounded degree, the absolute value of the new resultant is
at most $CS^{Dq^{D-1}(\eta+q_0\epsilon)}$. Combining the upper
and lower bounds and taking $q^{D-1}$-th roots, we obtain
\[
 S^{(1-ad)(q-1)}\le
 C S^{D(\eta+q_0\epsilon+C'_m\gamma)} .
\]
Since $\gamma=2\epsilon$ and $1-ad>0$, this is impossible for
$q\ge2$ once $\epsilon,\eta$ are sufficiently small. Hence $Q$
is affine.

We write $Q(r)=Lr+b$. The zero or invertible alternative for $L,I-L$
follows from the rational argument, applied also to $I-L$.
The case of constant $Q$ is immediate.
In the coordinates $(r_0,Pr)$ the lower-left block of $L$ has size
$O(S^{-2T_1})$ and its lower-right block is $M=PL\iota$.
If $L$ is invertible its determinant has a power lower bound by its
rational height, so expansion in the first column gives
$|\det M|\ge S^{-O_D(B_1+1)}$. The inverse bound follows by minors
and the same argument applies to $I-L$. The exponent $B_0$
can therefore be chosen in terms of $d,A,a$ alone. In particular,
if $M=I$ the alternative for $I-L$ forces $L=I$, so $s-r=b$
throughout the cube. Finally $P\iota=I$. Evaluating the first
and second derivatives in \eqref{cur:inc:ar5} on vectors of the
form $\iota z$ proves \eqref{cur:inc:ar2}.
\end{proof}

\subsection{Transverse encounters and transport to the marked phases}
\label{cur:sec:incidence}

We assume $d\ge2$ and \eqref{fm:dc}. We will select a crossing of two
local energy levels. A third level at a remote position can pass very
close to the crossing. We show that every such local peak gives an
incidence at one of the two original marked phases, with an integer
offset from a fixed short list. The energy comparison at that original
phase will be exponentially accurate in a power of the short length.

\subsubsection{Scales and inputs}

Use large dyadic $R$, $T=\lceil\exp(R^{1/B})\rceil$ and a nonzero integer
$n$ with $|n|\le T^{1/3}$ and $R\asymp(\log|n|)^B$.
For each $R$ the allowed $n$ and the target indices $m$ are from
deterministic lists of cardinality $R^{O(1)}$. The displacement argument
at the end of this subsection explains how to use these lists for successive
marked phases. We set $y_m=y+m\omega$. Work at record scales $S$ of
Theorem~\ref{cur:thm:hits} satisfying
\begin{equation}\label{cur:inc:scales}
 R^D\le S\le |n|^{\delta_0},\qquad
 \rho=S^{-1+\xi},\qquad N_0=S^{1+\epsilon},
 \qquad J=[S+1,2S]\cap\Z .
\end{equation}
Here $\rho$ again denotes the crossing tolerance. The exponents
$0<\delta_0<1$, $0<\xi<1$ are fixed, $\epsilon>0$ is sufficiently
small and $D$ is sufficiently large. There are polynomially many such
scales per $R$. Even before geometric thinning the simultaneous strict
record denominators in a dyadic shell $[L,2L)$ are bounded in number
in terms of $d$. Their errors are at most the smallest error up to $L$
and their pairwise distances on the torus are at least that number,
by taking differences of denominators and using the record property.

Choose fixed exponents
\begin{equation}\label{cur:inc:powers}
  1/B<b<a_0<a_1<a_3<a_4<1,\qquad \delta=e^{-R^{a_3}} ,
\end{equation}
with $a_4$ below the exponents in the short marked-level approximation
and in Lemma~\ref{jet:thin}, decreasing those upper exponents slightly
if necessary. In particular the cutoff at the good centers in its
proof has error $o(e^{-R^{a_4}})$.
Throughout the subsection $R^C$ denotes a fixed power of $R$, with exponent
allowed to change. At the end we specify the order of all choices.

The marks are true ordered Dirichlet levels $f$ at $x$ and $g$ at $y_m$.
Use intervals of length comparable to $R$, with endpoints at distance
$O(R)$ from zero, from deterministic families of polynomial cardinality.
The branches are in a fixed compact energy range and have $C^3$ norms
$\le R^C$ on balls of radius $R^{-C}$ about their marks. Assume
\begin{equation}\label{cur:inc:init}
                      |f(x)-g(y_m)|\le e^{-R^b}.
\end{equation}
We write $\alpha=\nabla f(X)$, $\beta=\nabla g(Z)$, $N=\beta-\alpha$,
$H_f=D^2f(X)$, $H_g=D^2g(Z)$, first at $X=x$, $Z=y_m$.
Assume $\alpha,\beta$ are linearly independent and that
\begin{equation}\label{cur:inc:trans}
 \begin{pmatrix}H_f&\alpha\\ \alpha^{\mathsf T}&0\end{pmatrix},\
 \begin{pmatrix}H_g&\beta\\ \beta^{\mathsf T}&0\end{pmatrix},\
 \begin{pmatrix}H_f&N\\ \alpha^{\mathsf T}&0\end{pmatrix},\
 \begin{pmatrix}H_g&N\\ \beta^{\mathsf T}&0\end{pmatrix}
\end{equation}
are invertible. Use uniform blocks with fixed positive lower bounds
on $|\alpha\wedge\beta|$ and on the least singular values in
\eqref{cur:inc:trans}. Choose a unit direction $u$ with $|N\cdot u|\ge c_0>0$.
One of the coordinate axes suffices. We allow a polynomial-size
deterministic list of directions with this property. The bounds below
are uniform over the unit directions subject to this inequality.
The phase exclusions are simultaneous on each prescribed list.
No lower bound on either $\alpha\cdot u$ or $\beta\cdot u$ is used.
Shrink to smaller inverse-power balls as needed to preserve the bounds
with fixed margins. The gradients of all true Dirichlet levels under
consideration are bounded by $\|\nabla_x V\|_\infty$ by the min-max
principle. The relevant energies and perturbations are taken in the
working interval $\mathcal I$ for the tests $S_R^{P,p}$.
Only the two marked branches require \eqref{cur:inc:trans}. In particular,
the third level below may be associated with a phase or energy of
arbitrary jet rank.

Call $(z,E')$ an $R$-peak if there is a real solution at phase $z$
and energy $E'$ with $\|Y(0)\|=1$ and $\|Y(i)\|\le2$ for all integers
$|i|\le R$, in the Cauchy normalization of \S\ref{sec:transfer}.
Thus $(z,E')\in S_R^{2,0}$.

\begin{theorem}\label{cur:thm:incidence}
With the preceding assumptions, there exist deterministic integer lists
$\mathcal K_R,\mathcal L_R$ of cardinality at most $R^{C_1}$.
For any sufficiently large fixed $C_2$, take $D$ sufficiently large.
After separate exceptional sets of phases $x$ and $y$ of summable measure
over dyadic $R$, the following holds simultaneously for the indicated
choices. At least $S^\xi/R^C$ indices $j\in J$ admit real crossings
\begin{equation}\label{cur:inc:hit}
 x'=x+t_0u,\quad |t_0|\le C\rho,\quad
 y'=x'+j\omega,\quad \dist(y',y_m)\le R^{-C_2},\quad f(x')=g(y').
\end{equation}
At each selected crossing take any $q\in\{0,n\}$, integer $|k|\le N_0$
and real $|t-t_0|\le\delta$. If
\begin{equation}\label{cur:inc:peak}
        (x+tu+(q+k)\omega,E')\text{ is an }R\text{-peak},\qquad
                       |E'-f(x+tu)|\le4\delta ,
\end{equation}
then at least one of the following alternatives holds for some
energy $w$ allowed to depend on the peak.
\begin{align}
 k&\in\mathcal K_R,\quad
  (x+(q+k)\omega,w)\in S_R^{2,0},\quad
               |w-f(x)|\le2e^{-R^{a_0}},                              \label{cur:inc:staticx}\\
 k-j&\in\mathcal L_R,\quad
  (y_m+(q+k-j)\omega,w)\in S_R^{2,0},\quad
               |w-g(y_m)|\le2e^{-R^{a_0}}.                            \label{cur:inc:staticy}
\end{align}
The list exponent $C_1$ is independent of $C_2,D$. One can use any
sufficiently small $\epsilon>0$ with the upper bound independent
of $\xi$.
\end{theorem}

\begin{proof}
The main difficulty is to make the lists of offsets independent of
the two marked phases. To this end we associate a third Dirichlet
level to each peak and derive a tangency condition at the crossing.
Solving for the target shift, we shall apply
Lemma~\ref{cur:lem:inc-rigidity} on small cubes. We then use the
transverse derivatives to obtain a single list for all the cubes.
Finally we estimate the number of discarded crossings and transfer
the finite growth test back to the original phases.

\paragraph{Scale hierarchy guide.}
We have $1\ll R\ll S\ll N_0$, with the successive ratios tending
to zero. The short intervals have length comparable to $R$,
the target indices belong to $[S+1,2S]$ and the extra peaks are
tested up to $N_0$. Since $\log S=O(R^{1/B})$ and $1/B<a_0$,
for every fixed $M>0$ we have
\[
 e^{-R^{a_4}}=o(\delta),\qquad
 \delta=o(e^{-R^{a_1}}),\qquad e^{-R^{a_0}}=o(S^{-M}).
\]

\subsubsection*{Algebraic tools and the third label}
We use the fixed-dimensional semialgebraic complexity bounds of
\S\ref{sec:transfer}. In this proof a polynomial bound on complexity
always means $R^{O(1)}$ and is independent of the real coefficients of
the polynomials. In particular it is unaffected by a translation through
a phase such as $n\omega$.

Suppose that \eqref{cur:inc:peak} holds. We first replace the
peak by a true Dirichlet level. By the good cuts in the proof
of Lemma~\ref{jet:thin} the solution is small at both ends of
an interval with integer endpoints in $[-R,R]$. After cutoff it
has residual $o(e^{-R^{a_4}})$ and its norm is bounded from
below by observability on the initial unit interval. Thus this
interval has a Dirichlet eigenvalue within $e^{-R^{a_4}}$ of
$E'$. We include all such intervals in the family for the third
label. Denote the ordered eigenvalue by $r$, absorbing $q\omega$
in its phase argument. By the Lipschitz bounds on $r,f$ and
$|t-t_0|\le\delta$, at the exact crossing we have
\begin{equation}\label{cur:inc:rsmall}
                   |r(x'+k\omega)-f(x')|\le e^{-R^{a_1}} .
\end{equation}
Indeed the left hand side of \eqref{cur:inc:rsmall} is bounded by
$e^{-R^{a_4}}+(4+2\|\nabla_x V\|_\infty)\delta=o(e^{-R^{a_1}})$.
We shall use the peak test itself only at the phase in
\eqref{cur:inc:peak}.

In the classification argument replace $f,g,r$ on fixed overlapping
bounded lifts by real algebraic approximations to accuracy $e^{-R^3}$
including the first three derivatives. We recall why this can be done
even at atypical phases of $r$. Approximate each Dirichlet determinant
with initial unit Dirichlet data by polynomials to error $e^{-R^5}$
on fixed complex boxes, with degrees $O(R^5)$, using the transfer bound
$e^{CR}$. At any real root the Wronskian identity gives an energy
derivative of modulus at least $e^{-CR}$, by initial unit-interval
observability and the upper bound on the final derivative. The second
derivative is at most $e^{CR}$. Rouch\'e on a circle of radius
$e^{-R^4}$ gives one nearby simple real root. Fixed-order derivatives
agree to the stated precision by implicit differentiation.
For clarity, the ordered approximating roots through the needed indices
can be used on entire lifted boxes. Include in the approximation a fixed
larger energy interval extending below $\min V-1$ and above a further
true root beyond the working range. Free comparison gives such a uniform
enlargement. To exclude spurious intervening real polynomial roots,
let $w$ denote the initial Dirichlet solution at a real energy $s$ on
an interval $[a,b]$ of length at least one and let $D=w(b)$.
With a fixed smooth cutoff $\varphi$ supported in the last half-unit
and equal to one at $b$, the trial vector $w-D\varphi$ is Dirichlet.
Its norm is bounded below by observability on the first half-unit
and its residual at $s$ is at most $C_h|D|$ uniformly on the
enlarged compact real energy range. The spectral theorem gives
\[
 |D|\ge c_h\dist\big(s,\sigma(H^{\rm D}_{[a,b]})\big).
\]
Thus away from the circles of radius $e^{-R^4}$ the determinant
has modulus at least $c_h e^{-R^4}$, which dominates the error of
the polynomial approximation. Ordering the approximating roots
from below $\min V-1$ and applying cylindrical decomposition, we
obtain polynomial graph complexity. We can equivalently work
on the individual simple branch charts, using overlapping boxes
at artificial faces.

Temporarily use $f,g,r$ for the algebraic branches. The crossing with
the same transverse coordinates exists within $O(e^{-R^3})$ in the
$u$ direction, by the lower bound on $|N\cdot u|$. Inequality
\eqref{cur:inc:rsmall} for it holds with an additional factor two.
Use lifted coordinates $X=s+\tau u$ with $s\in u^\perp$ and
$\tau\in\R$. The shifts $p=j\omega$ and $v=k\omega$ are lifted in the
original lattice coordinates, with boundedly many relevant translates.
At a crossing set $Z=X+p$ and
\[
                g(Z)=f(X),\qquad c=\nabla r(X+v).
\]
The symbol $c$ here denotes a vector. Subscripts $u$ and $\perp$ on
vectors denote the scalar component in direction $u$ and orthogonal
projection to $u^\perp$, respectively.

\subsubsection*{Tangency, the two orientations and exceptional curvatures}

For a polynomial-size family of smooth semialgebraic branches $h$ of
polynomial complexity on bounded charts, the measure where some branch
satisfies
\[
                  |h|\le l,\qquad |\partial_i h|>Ml
\]
is at most $R^C/M$. This follows by the slicing argument of
Lemma~\ref{jet:small}. On every generic coordinate line there are
polynomially many monotonicity intervals in total and the variation
on the indicated value range is at most $2l$ per interval.
Implicit branches with nonzero Jacobian have the same property by local
smoothness and fixed-dimensional decomposition. In particular the
estimate applies to the local implicit derivatives even at an artificial
boundary of one of the partitions.

For a large fixed exponent $K$ to be specified below consider the
crossing graph $\tau=\tau_j(s)$, with
\[
                  D_s\tau_j=-N_\perp^{\mathsf T}/N_u .
\]
On this graph we have
\[
 D_s\big(r(X+v)-f(X)\big)
  = (c-\alpha)_\perp^{\mathsf T}
          -(c-\alpha)_u N_\perp^{\mathsf T}/N_u .
\]
Apply the slicing estimate with threshold $2e^{-R^{a_1}}$ and
multiplier $S^{16}$. Summing over $O(SN_0)$ pairs $(j,k)$
and the $R^{O(1)}$ labels, we discard an $s$ set of measure
at most $R^C S^{-10}$. At every remaining observation we have
\begin{equation}\label{cur:inc:tangent}
           c-\alpha=\lambda N+O(S^{-K}),\qquad
           \lambda=(c-\alpha)_u/N_u .
\end{equation}
Indeed $e^{-R^{a_1}}$ beats every fixed negative power of $S$.
In particular $|\lambda|\le C$ and $|c|\gtrsim1$, the latter by the
distance of the line through $\alpha,\beta$ from zero. At least one
of $|\lambda|,|1-\lambda|$ is at least $1/2$. We use the order
$(f,g)$ in the first case. In the other case interchange $f,g$,
using the substitutions
\begin{equation}\label{cur:inc:reverse}
     \widetilde X=X+p,\quad \widetilde p=-p,\quad
     \widetilde v=v-p,\quad \widetilde s=s+p_\perp .
\end{equation}
Under \eqref{cur:inc:reverse} the integer pair becomes
$(-j,k-j)$ and $\widetilde X+\widetilde v=X+v$. The new
coefficient is $(c_u-\beta_u)/(\alpha_u-\beta_u)=1-\lambda$.
For each fixed $j$ the change from $s$ to $\widetilde s$ is
a translation, with boundedly many choices of lifts on a pair of
small patches. Thus we may sum the exceptional counts after
integration in the transverse coordinates in either order.
Henceforth we use the notation for the chosen order, so that
$|\lambda|\ge1/2$, $|c_u-\alpha_u|\gtrsim1$ and both indices
have magnitude at most $3N_0$.

We give two exclusions that allow for a very large Hessian of the
third label. For estimates on fixed patches use convex patches with
slightly larger domains, shrinking their diameters by inverse powers
of $R$ as necessary. A polynomial family of such patches covering the
marks and target levels will be specified at the counting step.

First, outside an $s$ set of measure $\le R^C S^{-10}$ the times of
crossings on the same pair of small patches at distinct indices are
separated by $S^{-C_3}$ for some fixed $C_3$. Indeed if
$|\tau_j-\tau_{j'}|\le S^{-C_3}$ the slicing estimate with multiplier
$S^{16}$ gives the same smallness for first derivatives up to $S^{16}$
outside that exceptional set, summing over all index pairs.
Both target energies and both source gradients differ by
$O(R^C S^{-C_3})$. The map
\begin{equation}\label{cur:inc:normalmap}
 Z\longmapsto
 \left(g(Z),\frac{(\nabla g(Z)-\alpha)_\perp}
                         {(\nabla g(Z)-\alpha)_u}\right)
\end{equation}
with fixed $\alpha$ has bounded inverse derivative by the last matrix
of \eqref{cur:inc:trans}. Indeed its derivative acting on $w$ gives
$\beta^{\mathsf T}w$ and the projection of $H_gw$ along $N$ onto
$u^\perp$, divided by $N_u$. It has a uniform inverse Lipschitz bound
on sufficiently small patches by comparison to the derivative at the
center. Hence the two target points are at distance
$O(R^C S^{-C_3+16})$. This contradicts \eqref{fm:dc} applied to one
coordinate of $(j-j')\omega$ for large $C_3$ and then $D$.
The argument applies to the reversed patches by the third matrix in
\eqref{cur:inc:trans}.

We now fix a retained $s$ and $v$. By semialgebraic decomposition
the set of $\tau$ satisfying
\[
 |r(s+\tau u+v)-f(s+\tau u)|\le 2e^{-R^{a_1}},
       \qquad |c_u-\alpha_u|\ge c_1>0
\]
is a union of $R^{O(1)}$ points and intervals. On each interval
the derivative of the difference has constant sign and modulus
at least $c_1$. Its length is therefore at most
$4c_1^{-1}e^{-R^{a_1}}<S^{-C_3}$, so it contains at most one
of the crossing times. In particular there are at most $R^C$
possible $j$ for fixed $s,v$.

Second, let $Z_{\rm bad}$ consist of points $z$ with
$\|D^2r(z)\|>S$, enlarged by a distance $S^{-2}$, including the same
neighborhood of artificial chart boundaries. Its volume is
$\le R^C/S$ by the slicing estimate on the bounded first derivatives
and the polynomial zero-set grid bound preceding \eqref{fm:sliding}.
We use here and below the consequence of that grid bound that the
$l$-neighborhood of the boundary of a bounded semialgebraic set of
polynomial complexity has measure $\le R^C l$.

Discard observations for which $X+v\in Z_{\rm bad}$. They lie in a
controlled family of sets of $v$ whose volume \emph{integrated in $s$}
is at most $R^C/S$. To see this choose any rotated coordinate $i$
with $|\alpha_i|\gtrsim1$ on the patch. It need not be $u$.
With $z=X+v$ and $X_{\widehat i}$ denoting the other coordinates,
solve $f(X)=r(z)$ for $X_i$, changing $X_i$ at the approximate root
by $O(e^{-R^{a_1}})$ within an enlarged patch. The map
\[
       (z,X_{\widehat i})\longmapsto
       (s,v)=(\operatorname{proj}_{u^\perp} X,z-X)
\]
between spaces of dimension $2d-1$ has bounded derivative on these
implicit charts by the gradient bounds. Its image with $z\in Z_{\rm bad}$
has volume at most $R^C/S$ by the area formula. Its
$O(e^{-R^{a_1}})$ enlargement has the same bound by the boundary estimate.
All descriptions have polynomial complexity. This proves the integrated
volume assertion without any division by $\alpha_u$ or $\beta_u$.

For each fixed $s$ a bounded semialgebraic set of volume $V_s$ in
the $v$-coordinates, of polynomial complexity, contains at most
\begin{equation}\label{cur:inc:disc}
                 C N_0(V_s+R^C N_0^{-c_2})
\end{equation}
orbit points $v=k\omega$, $|k|\le3N_0$, for a constant $c_2>0$
depending only on $d,A$. Cover it by grid cubes of side comparable to
$N_0^{-\sigma}$ and use the boundary estimate and \eqref{fm:box} on each
cube with $d\sigma<1/(A+d+1)$. Use boundedly many translates for lifts.
Combining \eqref{cur:inc:disc} with $\int V_s\dd s\le R^C/S$
and the multiplicity bound at fixed $s,v$, we bound the integrated
number of discarded hits by
\[
 R^C(N_0/S+N_0^{1-c_2})
 = R^C(S^\epsilon+S^{(1+\epsilon)(1-c_2)})
 \le R^C S^{1-c_3}
\]
for some $c_3>0$ and sufficiently small $\epsilon$. The exceptional
$s$ sets contribute at most $R^C S^{-9}$ since there are at most
$S$ target indices per patch pair.

\subsubsection*{Solving for the target shift}

For a retained observation we first keep $s,v$ fixed and solve
$r(X+v)=f(X)$ for $\tau$. At the original point the error is
at most $2e^{-R^{a_1}}$ and the derivative in $\tau$ is
$c_u-\alpha_u$, bounded away from zero. The variation of this
derivative within distance $S^{-2}$ is bounded by
$C(S+R^C)S^{-2}=o(1)$ by the exclusion of $Z_{\rm bad}$ and
the choice of $D$. Hence a change of $O(e^{-R^{a_1}})$ in
$\tau$ suffices. Still denoting the resulting point by
$X=s+\tau u$, we retain \eqref{cur:inc:tangent}, since the
gradients change by $O((S+R^C)e^{-R^{a_1}})=o(S^{-K})$.
We next solve the following system for $U$.
\begin{equation}\label{cur:inc:solve}
  g(X+U)=f(X),\qquad
  \frac{(\nabla g(X+U)-\alpha)_\perp}{(\nabla g(X+U)-\alpha)_u}
               =\frac{(c-\alpha)_\perp}{(c-\alpha)_u},
  \quad \alpha=\nabla f(X),\quad c=\nabla r(X+v).
\end{equation}
At $U=p$ the error in the first equality is $O(e^{-R^{a_1}})$.
In the second equality the error is $O(S^{-K})$ by
\eqref{cur:inc:tangent} and the lower bounds on the denominators.
By \eqref{cur:inc:normalmap} and the polynomial $C^3$ bound
on $g$, the quantitative inverse function theorem applies on a
ball of inverse-power radius in the range. Working inside the
margins of the enlarged patches, we obtain a solution
$U=F(s,v)$ with $|F(s,v)-p|\le R^C S^{-K}$.

The derivative in $\tau$ in the first implicit equation and
the Jacobian in $U$ in \eqref{cur:inc:solve} are nonzero.
Thus the graphs are analytic in $(s,v)$ and the points of
each fiber are isolated. By fixed-dimensional decomposition
their number and graph complexity are polynomial in $R$. No
orbit indices occur in the defining equations. They enter only
when evaluating $p,v$ at the orbit points. On each graph the
second equation of \eqref{cur:inc:solve} implies
\begin{equation}\label{cur:inc:exact}
 c=(1-\lambda)\alpha+\lambda\beta,\qquad
 \beta=\nabla g(X+F(s,v)),\qquad
 \lambda=\frac{(c-\alpha)_u}{(\beta-\alpha)_u},
\end{equation}
with $|\lambda|\gtrsim1$ at the observed points.

\subsubsection*{Rigidity on the implicit graphs}

We now specify the arithmetic exponents. Choose the small cube exponent
$a$ in Lemma~\ref{cur:lem:inc-rigidity} and apply that lemma at scale
$N_0$. Use precision $T_*>10(B_0+A+2)$ in place of its $T$, where
$B_0$ is its inverse exponent. Denote its derivative order by $m_*$,
its input precision by $H_*$ and its density and derivative exponents
by $\epsilon_*,\eta_*>0$, respectively. Take $H_*>A+2$ and
$K>10(T_*+H_*+20)$ in \eqref{cur:inc:tangent}. All these choices are
independent of $\xi$.

We use cylindrical decomposition with $s$ first and $v$ second,
so that the counts of discarded indices are measurable in $s$.
For fixed $s$, decompose the graphs $F(s,\cdot)$ on bounded lifts
into analytic branches over open cells and lower-dimensional
boundary pieces. We discard cubes of side $N_0^{-a}$ meeting cell
boundaries or points where the $C^{m_*}$ bounds on some branch
exceed $N_0^{\eta_*}$.

Indeed $F$ is bounded on these lifts. Apply the slicing estimate
successively to derivatives of orders $0,\ldots,m_*-1$, starting
with this bound and multiplying the threshold by
$N_0^{\eta_*/(2m_*)}$ at each step. Including a neighborhood of
radius $C_d N_0^{-a}$ of the bad set and the cell boundaries,
we obtain a set of measure at most
$R^C(N_0^{-\eta_*/(2m_*)}+N_0^{-a})$. The complexity of this
neighborhood is polynomial in $R$ independently of the number
of grid cubes. Applying \eqref{cur:inc:disc} to the neighborhood
and using the multiplicity bound for each input, we lose at most
\[
 R^C N_0\big(N_0^{-\eta_*/(2m_*)}+N_0^{-a}+N_0^{-c_2}\big)
                     \le R^C S^{1-c_4}
\]
hits for some $c_4>0$ if $\epsilon$ is sufficiently small.
Each retained cube in a graph domain has a neighborhood with
the derivative bounds of Lemma~\ref{cur:lem:inc-rigidity}.

For each remaining branch and cube we have incidences
\[
                 |F(s,v)-p|\le N_0^{-H_*}.
\]
The integer input and output coordinates in Lemma~\ref{cur:lem:inc-rigidity}
are $k,j$, or $k-j,-j$ in the reversed order. The other integer coordinates
are the lattice vectors used for the lifts. A given input admits at most
one such output by \eqref{fm:dc}. Summing over all cubes and graphs
with fewer than $N_0^{1-ad-\epsilon_*}$ inputs gives at most
\[
      R^C N_0^{ad}N_0^{1-ad-\epsilon_*}\le R^C S^{1-c_5}
\]
hits for some $c_5>0$ and sufficiently small $\epsilon$.
Here we count indices, disregarding repeated witnesses for a fixed pair
and branch. For the remaining graphs the lemma gives a matrix $M$ with
\begin{equation}\label{cur:inc:aff}
                 \|F_v-M\|+\|F_{vv}\|\le N_0^{-T_*}
\end{equation}
on the cube, where subscripts denote derivatives with respect to $v$.

We claim that $M=I$. To see where the curvature enters, we
differentiate the identities $r(X+v)=f(X)=g(X+F(s,v))$ with
respect to $v$ at fixed $s$. We obtain
\[
 (c-\alpha)^{\mathsf T} X_v+c^{\mathsf T}=0,\qquad
 (\beta-\alpha)^{\mathsf T} X_v+\beta^{\mathsf T} F_v=0.
\]
By \eqref{cur:inc:exact} this gives
\begin{equation}\label{cur:inc:normal}
       c=\lambda F_v^{\mathsf T}\beta,\qquad
       (I-F_v)^{\mathsf T}\beta=(1-\lambda^{-1})\alpha .
\end{equation}
Since $|c|\gtrsim1$ and $|\lambda|\le C$ at the observed point,
\eqref{cur:inc:normal} and \eqref{cur:inc:aff} imply $M\ne0$.
Suppose that $M\ne I$. By Lemma~\ref{cur:lem:inc-rigidity}
both $M$ and $I-M$ have inverse norm at most $N_0^{B_0}$.
Since $N_0^{B_0-T_*}=o(1)$, the inverse norms of $F_v$ and
$I-F_v$ are at most $2N_0^{B_0}$.

Take a unit vector $w\perp c$, which is possible since $d\ge2$.
As $X_vw\in\R u$ and $|c_u-\alpha_u|\gtrsim1$, the first
differentiated identity implies $X_vw=0$. Consequently
\[
 D_w\alpha=0,\qquad D_w\beta=H_g F_vw,\qquad
 \beta^{\mathsf T} F_vw=0.
\]
Differentiation of the second equality of \eqref{cur:inc:normal}
along $w$ now gives
\[
 (I-F_v)^{\mathsf T}H_g F_vw
  =(D_w F_v)^{\mathsf T}\beta+\lambda^{-2}(D_w\lambda)\alpha.
\]
Projecting onto $\alpha^\perp$ eliminates the term involving
$D_w\lambda$. By \eqref{cur:inc:aff} we obtain
\[
       \dist((I-F_v)^{\mathsf T}H_g F_vw,\R\alpha)
                                  \le C N_0^{-T_*}.
\]
As $(I-F_v)^{\mathsf T}\beta$ is nonzero and parallel to $\alpha$,
this gives
$\dist(H_g F_vw,\R\beta)\le C N_0^{-T_*+B_0}$.
The bordered inverse bound in \eqref{cur:inc:trans} and
$\beta^{\mathsf T} F_vw=0$ imply
$|F_vw|\le C N_0^{-T_*+B_0}$. This contradicts the lower bound
$\frac12N_0^{-B_0}$. Hence $M=I$.

\subsubsection*{Lists independent of the transverse coordinates}

So far the integer difference is constant on each cube for fixed
$s$. To obtain a list independent of $s$ we also need an estimate
for $D_s F$. For each of the $O(SN_0)$ pairs $(j,k)$ we apply
the slicing estimate in $s$ to the components of $F(s,v)-p$,
keeping the orbit points fixed. At an observation
$|F(s,v)-p|\le R^C S^{-K}$. Taking the multiplier $S^{16}$, we
conclude from the choice of $K$ that outside an $s$ set
of measure $R^C S^{-10}$ in total the $s$ derivatives there have norm
$\le N_0^{-T_*}$. The estimate applies to the implicit local branches
because the two Jacobians are nonsingular. Thus by \eqref{cur:inc:aff}
with $M=I$, the displacement
\[
                       \Psi=F(s,v)-v
\]
satisfies $\|D_{s,v}\Psi\|\le C N_0^{-T_*}$, with the \emph{full}
derivative in its parameters, at every retained observation.

For each original family of algebraic labels consider the bounded
semialgebraic set of all solutions $(s,v,X,U)$ of the implicit systems
above, requiring the nonzero Jacobians and
$\|D_{s,v}\Psi\|\le C N_0^{-T_*}$ by implicit differentiation.
Use the global phase charts and all their simple ordered labels,
without any fine grid or orbit points. The description has complexity
polynomial in $R$, independent of the fine patch sizes. Its displacement
image is covered by $R^C$ balls of radius $R^C N_0^{-T_*}$.
To verify this, as in Lemma~\ref{cur:ret:chart}, project to one coordinate
$h$ of $U-v$. On each interval of the projection select bounded witnesses
semialgebraically, subdividing into a polynomial number of smooth pieces
on which all coordinates are monotone. Along such a piece the local
implicit equations give
\[
              1\le C N_0^{-T_*}\big(|s'(h)|+|v'(h)|\big).
\]
Integration proves the interval-length bound, since coordinates are
bounded and monotone on each piece. Isolated points need no estimate.
Take products of the coordinate covers in fixed dimension.

The original displacement $p-v$ differs from this image by at most
$R^C S^{-K}$. In the original order it represents $(j-k)\omega$
and in the reversed order it represents $-k\omega$ by
\eqref{cur:inc:reverse}. Each ball with this error added admits at most
one integer of size $O(N_0)$ by \eqref{fm:dc}, enlarging $D$ as needed.
This constructs lists $\mathcal L_R$ of $k-j$ in the original order
and $\mathcal K_R$ of $k$ in the reversed order. Take the union over
the allowed scales, deterministic labels, directions and shifts.
Their sizes are bounded by $R^{C_1}$ with $C_1$ independent of the
fine grids, $C_2$ and $D$. Numerical coefficients in the implicit
equations and derivative thresholds do not contribute to the degree.

\subsubsection*{Counting the crossings}

We detail how the exclusions in transverse coordinates apply to the
initial phase. Work on slightly enlarged convex patches with derivative
bounds, angle bounds and inverse bounds as above. By \eqref{cur:inc:init}
and the lower bound on $|\beta|$, a point of the level $g=f(x)$ is
within $O(e^{-R^b})$ of $y_m$. Use an inverse-power grid of source
and target patches with inner margins and diameters sufficiently small
to ensure \eqref{cur:inc:hit} and the inverse Lipschitz estimates. The
target patches have diameter at most $\frac14 R^{-C_2}$.
One can enumerate all charts by the grid centers, endpoint choices
and ordered energy indices. Keep every pair satisfying the needed
bounds on the enlarged domains. There are $R^C$ choices here with
exponent allowed to depend on $C_2$. This grid is used only in the
counting estimates. In particular it was not used in constructing
the two integer lists.

We apply Theorem~\ref{cur:thm:hits} with cutoffs equal to one
on the inner patches and with target support inside the prescribed
margin. On the source phases under consideration the continuous
mean is at least $R^{-C}$, by solving for one coordinate of $g$
on the target patch. By Chebyshev's inequality the discrete mean
is at least half as large outside a set of measure $R^C S^{-c_6}$
for some $c_6>0$. Each summand is bounded by $C/\rho$. Hence
at least $S\rho/R^C=S^\xi/R^C$ indices $j$ satisfy
$|g(x+j\omega)-f(x)|\le\rho$ on the target patch. Since
$|N_u|$ is bounded from below, moving a distance $O(\rho)$ in
the $u$ direction gives the exact crossing \eqref{cur:inc:hit}.
The algebraic crossing lies on the same line at distance
$O(e^{-R^3})$.

Integrate the number of discarded indices over $x$. For each $s,j$
a crossing in a patch can contribute only on an interval of the initial
$u$ coordinate of length $O(\rho)$, since $|t_0|\le C\rho$.
There are at most polynomially many intervals accounting for all
branches and patches. For the reversed order sum over $j$ and change
$s$ by the translation in \eqref{cur:inc:reverse} separately in each
integral. The bounds above on discarded counts therefore give
\[
       \int_{\T^d}\#\{\text{discarded hits at }x\}\dd x
                           \le R^C\rho S^{1-c_7}
\]
for some $c_7>0$. Here an index is discarded if it has any exceptional
nuisance label or index pair, so the bound controls all the possibilities
in \eqref{cur:inc:peak} simultaneously. Markov's inequality costs
$R^C S^{-c_8}$ measure in $x$ to retain at least half the initial
lower bound. This uses $\rho S=S^\xi$ and $D$ sufficiently large.
At every retained crossing every extra level satisfying
\eqref{cur:inc:rsmall} consequently has one of the asserted integer offsets.

\subsubsection*{Transport with the finite growth test}

Return now to the true Dirichlet labels. The power-scale displacement
of the marked phase in \eqref{cur:inc:hit} is much larger than the desired
energy error. We use semialgebraic membership to transfer that error.

Let $a_2=(a_1+a_0)/2$. For every $\ell$ on the appropriate deterministic
list, every $q$ and each original algebraic approximation $p_*$ to a
source or target label, form the static phase set
\begin{equation}\label{cur:inc:staticset}
 \left\{Z:\ \exists w,\quad
  (Z+(q+\ell)\omega,w)\in S_R^{2,0},\quad
                           |w-p_*(Z)|\le e^{-R^{a_2}}\right\}.
\end{equation}
Include the domain of the ordered approximating root and its chart
faces. These sets have polynomial complexity by the definition of
$S_R^{2,0}$ and fixed-dimensional projection. Their number and degrees
do not depend on the fine phase grids. The total measure of the
$3R^{-C_2}$-neighborhoods of their boundaries, including chart boundaries,
is at most $R^{C_9-C_2}$, with $C_9$ independent of $C_2,D$.
Remove these neighborhoods at $x$ and at $y_m$, translating the latter
back to $y$ for all prescribed $m$. These are separate phase exclusions.

We verify the two alternatives separately. In the original order
let $\ell=k-j$ and $Z=x+tu+j\omega$. Then
$Z+(q+\ell)\omega=x+tu+(q+k)\omega$ and, by
$f(x')=g(y')$,
\[
 |E'-g(Z)|\le
 4\delta+|f(x+tu)-f(x')|+|g(y')-g(Z)|\le C\delta .
\]
In the reversed order let $\ell=k$ and $Z=x+tu$. The peak
phase is again $Z+(q+\ell)\omega$ and
$|E'-f(Z)|\le4\delta$. Since $C\delta+O(e^{-R^3})\le
e^{-R^{a_2}}$, the witness $E'$ proves membership of $Z$ in
\eqref{cur:inc:staticset} in either case.

By \eqref{cur:inc:hit} and $C\rho\ll R^{-C_2}$, the distance
from $Z$ to the corresponding original phase $y_m$ or $x$
is at most $2R^{-C_2}$. The segment joining the two phases
cannot meet the boundary of \eqref{cur:inc:staticset}. Hence
the original phase belongs to this set, possibly with a different
witness $w$. Returning to the true root costs $O(e^{-R^3})$,
so the error is at most $2e^{-R^{a_0}}$. This proves
\eqref{cur:inc:staticy} or \eqref{cur:inc:staticx}, respectively.
The test in \eqref{cur:inc:staticset} ranges over $w\in\mathcal I$.
Restricting its quantified witness to the possibly irregular Borel set
$\mathcal B$ would invalidate the complexity argument. Only existence
of a witness in $\mathcal I$ enters \eqref{cur:cmp:admissible}. No
derivative or continuation of a selection of $S_R^{2,0}$ is used in
this passage.

\subsubsection*{Parameter order}

Fix the polynomial families of allowed short marks, targets, directions
and large displacements. Choose the exponents in \eqref{cur:inc:powers}
and take $B$ sufficiently large. Choose the arithmetic cube exponent,
then the arithmetic precision and resulting derivative order and then
the slicing precision $K$. In \eqref{cur:inc:disc} and the exclusions for
implicit graphs the savings before using $N_0=S^{1+\epsilon}$ depend
only on $A,d$ and the arithmetic exponents. More explicitly one can take
\[
 0<\epsilon<
 \tfrac14\min\{1,c_2,a,\eta_* /(2m_*),\epsilon_*\}.
\]
If $\delta_0(1+\epsilon)<1$ is needed for iteration, impose this
also. None of these restrictions uses $\xi$. The global integer lists
and static sets now have fixed polynomial complexity exponents.
Choose $C_2$ sufficiently large to make their boundary exclusions,
including the polynomial translates by $m\omega$, summable over dyadic
$R$. Choose the fine phase grids next and $D$ last. It may depend
on $\xi$. All estimates $R^C S^{-c'}$ with $c'>0$ in the proof are
then summable, including the polynomially many scales and deterministic
choices. This proves the theorem.
\end{proof}

\subsubsection{Successive marked targets}

We explain why iteration need not increase the number of exceptional sets.
Fix a base marked sample $(y,E)$ with a tracking selection of $S_R^{P,p}$
whose value and gradient map has derivative of least singular value
bounded below. Fix analogous bounds at $x$ if needed. One can take
countably many blocks of such bounds at the end. Consider all integers
$m$ satisfying
\begin{equation}\label{cur:inc:m}
 |m|\le T,\qquad
 (y+m\omega,w_m)\in S_R^{2,0},\qquad |w_m-E|\le e^{-R^b}.
\end{equation}
The original test at $(y,E)$ and the shifted test in
\eqref{cur:inc:m} satisfy \eqref{cur:cmp:admissible}.
By the first comparison in the proof of Theorem~\ref{cur:cmp:main},
after a summable exclusion in $y$, all these $m$ belong to a deterministic list
$\mathcal M_R$ of size $R^{O(1)}$ and the two jets satisfy
\eqref{cur:cmp:jet}. Indeed that comparison only requires
$\log T=o(R^b)$ and a thin-fiber exponent larger than $b$.
Applying it with the two initial tests at $x$ and
$x+n\omega$ likewise gives the initial list of $n$.

Apply all phase exclusions for true short marked levels at the prescribed
translates $y+m\omega$ with $m\in\mathcal M_R$. Their polynomial
multiplicity can be absorbed by increasing the powers in the phase
exclusions. The point in \eqref{cur:inc:m} supplies the real growth test
\eqref{jet:rough} through $R$, so the short marked level can be chosen
at $y_m$ with error $\le e^{-R^{a_4}}$ relative to $w_m$ and with the
compared jet through order two. In particular the uniform margins in
\eqref{cur:inc:trans} persist for this level. Include zero as an initial
index, using the original test there if it has different growth bounds.

If \eqref{cur:inc:staticy} gives the next target, let
$m'=m+q+k-j$ and take its witness $w_{m'}$. Then
\begin{equation}\label{cur:inc:iterate}
                 |w_{m'}-w_m|\le 2 e^{-R^{a_0}}+e^{-R^{a_4}} .
\end{equation}
At the source the same estimate holds with its original marked
value. If $m_0=0$ and the initial error is $O(e^{-R^{a_0}})$,
then after $i\le R^{C'}$ steps, for any fixed $C'$, we have
\[
 |w_{m_i}-E|\le C(i+1)e^{-R^{a_0}}=o(e^{-R^b}),\qquad
 |m_i|\le i\big(|n|+O(|n|^{\delta_0(1+\epsilon)})\big)\le T ,
\]
where we used $\delta_0(1+\epsilon)<1$ and $|n|\le T^{1/3}$.
Thus every new target has already been included in the list
associated with \eqref{cur:inc:m}. In particular, whenever
\eqref{cur:inc:staticy} with $q=n$ is forced at successive
steps, the increments have the sign of $n$ and modulus at least
$|n|/2$. There cannot be more than $|\mathcal M_R|$ such
consecutive steps. We shall need to force this alternative,
since the classification alone allows both.

\section{Propagation and localization in the transverse case}\label{part:11}

In this section we complete the proof of Theorem~\ref{cur:thm:fixed} in the full-rank regime. We first rule out a distant peak at a transverse encounter by propagating a central eigenvalue across real disks to obtain an index contradiction (Proposition~\ref{cur:pr:exclude}) and then deduce exclusion of distant peaks and spectral localization (Proposition~\ref{cur:pair-sample}).

\subsection{Propagation of the central eigenvalue through a transverse encounter}
\label{cur:sec:propagation}

We give a finite-volume exclusion. The frequency and $h$ are fixed as in
\S\ref{sec:transfer}. All real energies used below lie in a
fixed compact subinterval of the interior of the positive-exponent
window. Constants can depend on that subinterval, on the fixed growth
and rank bounds and on $h$. The Cauchy vector is $(y,hy')^\top$.
We continue to use $\rho$ for the crossing tolerance. The only
explicit rank bound in the finite-volume argument is at the short
source label in item 2 below. In particular the endpoints and the
short intervals used to construct a right inverse are chosen by
uniform full-window estimates.

Let $R$ be dyadic, $T=\lceil\exp(R^{1/B})\rceil$ and let $n$ be a
nonzero integer of either sign with $|n|\le T^{1/3}$ and
$R\asymp(\log |n|)^B$. Use the scales
\begin{equation}\label{cur:pr:scales}
 \begin{gathered}
 R^D\le S\le |n|^{\delta_0},\qquad \rho=S^{-1+\xi},\qquad
 N=\lfloor S^{1+\epsilon}/4\rfloor,\qquad K=\lfloor S^\alpha\rfloor,\\
 1/B<b<a_1<a_3<a_4<1,\qquad \delta=\exp(-R^{a_3}).
 \end{gathered}
\end{equation}
The lists of $n,S$ at a fixed $R$ are prescribed before choosing the
phases, with $R^{O(1)}$ possibilities. Geometrically thinned record
scales satisfy this counting condition. The short Dirichlet templates
below also come from prescribed lists of polynomial size in $R$, with
lengths comparable to $R$ and endpoints $O(R)$ in local coordinates. All polynomial
list bounds have fixed exponents. For the full measure assertions it
suffices to take $\alpha>0$ small, then
$\epsilon+\xi+2\gamma<\alpha/200$ (with all three exponents positive)
and finally $D$ sufficiently large. The proof gives the order of the
remaining choices. In particular one may further decrease these small
exponents and increase $D$.

For a real unit direction $u\in\R^d$ write
$x_a=x+an\omega$ for $a=0,1$ and use the phase $x_a+t u$ on the
corresponding long interval. A peak at an integer $k$ for an energy $s$
means that a real solution at that phase and energy has Cauchy norm one
at $k$ and norm at most two at all $k+l$, $l\in\Z$, $|l|\le R$.
This is a local test on a solution without imposed endpoint data.

\begin{proposition}\label{cur:pr:exclude}
For almost every $x$, the following configuration is impossible for
all sufficiently large $R$, simultaneously for the prescribed lists.
All uniformity constants in the hypotheses may be fixed first and
then exhausted countably.
\begin{enumerate}
\item At both $x_a$ there are real solutions at one energy $E$ satisfying
\eqref{jet:growth} up to $|k|\le4N$, with the same fixed bounds.
At $t=0$, in the energy window $|s-E|\le e^{-R^b}$, neither phase
has a peak with $S^\gamma\le |k|\le S^2$.
\item Let $f,g$ be ordered short Dirichlet eigenvalues in local phase
coordinates. At $x$ suppose
\[
 |f(x)-E|\le e^{-R^{a_4}},\qquad
 \left\|D(f,\nabla f)(x)\right\|\le C,\qquad
 \inf_{|w|=1}|D(f,\nabla f)(x)w|\ge 1/C .
\]
There are $S<j\le2S$ integral and $|t_0|\le C_0\rho$ with
\[
 x'=x+t_0u,\qquad y'=x'+j\omega,\qquad f(x')=g(y'),\qquad
 |u\cdot(\nabla g(y')-\nabla f(x'))|\ge 1/C .
\]
The normalized short mode for $g(y')$, translated by $j$ and cut off
in its two unit end strips, is a quasimode with norm bounded below
by $1/C$ and residual at most $e^{-R^{a_4}}$. In particular, uniform
short-mode cutoff estimates in a phase neighborhood suffice.
\item For $|t-t_0|\le\delta$, $|s-f(x+tu)|\le4\delta$, every peak
with $|k|\le S^{1+\epsilon}$ lies in $|k|\le S^\gamma$ or, only for $a=0$,
in $|k-j|\le S^\gamma$.
\item We use the following transverse velocity input. In a Dirichlet
core of radius comparable to $K$ about $j$ chosen by the endpoint
tests of Lemma~\ref{pr:common}, every eigenvalue $G(t)$ in the preceding moving window satisfies
\begin{equation}\label{cur:pr:velocity}
              |G'(t)-u\cdot\nabla g(y')|\le 1/(4C).
\end{equation}
A sufficient form of this input, proved below, is that the possible
remote peaks are in $j+\mathcal L_R$, with $\mathcal L_R$ a prescribed
list of polynomial size in $R$ and that $y'$ belongs to the short-label
neighborhood specified in Lemma~\ref{cur:pr:remote}. These lists may depend
on the prescribed scales.
\end{enumerate}
\end{proposition}

\paragraph{Scale hierarchy guide.}
For the choices in \eqref{cur:pr:scales} we have
$R\ll S^\gamma\ll K\ll S\ll N$, where consecutive ratios tend to
zero for $D$ large. We test for peaks at length $R$ and confine
the modes to zones of radius $S^\gamma$. The cores have radii
comparable to $K$, the two zones are separated by a distance
comparable to $S$ and the long intervals have length comparable
to $N$.

\subsubsection{A sufficient short-label test for the remote velocity}

\begin{lemma}\label{cur:pr:remote}
Suppose all remote peaks in the moving window are in
$j+\mathcal L_R$, with the lists as in Proposition~\ref{cur:pr:exclude}.
There are exceptional sets of measure $O(R^{-A_0})$ on the target
phase torus (with $A_0$ any prescribed fixed constant) and a fixed
$C_3$, such that \eqref{cur:pr:velocity} holds whenever $y'$ is within
$R^{-C_3}$ of a point outside the exceptional set.
\end{lemma}
\begin{proof}
Choose the remote core by the endpoint tests in the proof
of Lemma~\ref{pr:common}. The relative growth at its two ends
and the absence of peaks off the prescribed list suffice for
the confinement estimate. To obtain the velocity bound we must
also control the off-diagonal matrix elements when several
short levels are close to $G$. Let $\varphi$ be a normalized
eigenfunction for $G$.

Retain the offsets $|\ell|\le S^\gamma$ in the prescribed list
and let $J$ run over the connected components of the union of
the intervals of radius $4R^2$ about $j+\ell$. The endpoints are
integers and each length is at most $8R^2\#\mathcal L_R$.
Taking $D$ large, these components lie in the remote core.
If the list is empty the increasing path argument precludes
any mode. Otherwise \eqref{pr:confine} holds with the set of
listed centers in place of $\mathcal Z$. Cutting $\varphi$ off
in the end strips of the components, we obtain disjointly
supported functions $w_J$ satisfying
\[
 \left\|\varphi-\sum_J w_J\right\|=o(1),\qquad
 \|(H^D_J-G)w_J\|\le e^{-cR}.
\]
The omitted squared tails are bounded by a polynomial in $R$ times
$e^{-cR}$. All these component problems can be considered at the
common phase $Y=y'+(t-t_0)u$, incorporating the integer translate
$\ell\omega$ in their coefficients and using coordinates about
one list entry in each component. The templates have polynomial
size and number in $R$, even when the individual translates are large.

For their ordered eigenvalues $b_i(Y)$ in a compact enlargement,
including all lower modes, require throughout $|Y-y'|\le R^{-C_3}$
the bounds
\begin{equation}\label{cur:pr:remote-test}
 \|D^2 b_i(Y)\|\le R^{C_4},\qquad
 |b_i(Y)-g(Y)|\le e^{-R^{a_1}}
  \ \Longrightarrow\
 |\nabla b_i(Y)-\nabla g(Y)|\le e^{-R^{a_1}/2}.
\end{equation}
Require the same Hessian bound on $g$. Since the lengths of
all component problems and the target template are bounded by a
power of $R$, we may use \eqref{pr:approx} with a sufficiently
large degree to obtain errors through order two below $e^{-R^P}$
for any prescribed fixed $P$. Denote the algebraic approximants
by tildes. Cover the violations by the two semialgebraic sets
\[
 \begin{gathered}
 \|D^2\widetilde b_i\|>R^{C_4}/2
   \quad\text{or}\quad \|D^2\widetilde g\|>R^{C_4}/2,\\
 |\widetilde b_i-\widetilde g|\le 2 e^{-R^{a_1}},\qquad
 |\nabla\widetilde b_i-\nabla\widetilde g|>e^{-R^{a_1}/2}/2
 \end{gathered}
\]
where the two rows specify separate exclusions. For the first row
restrict to approximants with first derivatives bounded by
$1+\|\nabla V\|_\infty$, which includes all the tracked roots.
This follows from min--max and the approximation errors.
Apply Lemma~\ref{jet:small} to these bounded first derivatives
with multiplier $c R^{C_4}$ and to the differences in the second
row with threshold $2e^{-R^{a_1}}$ and multiplier $e^{R^{a_1}/3}$.
Since $2e^{-2R^{a_1}/3}<e^{-R^{a_1}/2}/2$, the two sets together
have measure $O(R^{-A_0-2})$ for $C_4$ large. Their complexity is
polynomial by fixed-dimensional elimination. The boundaries of
these covers and all chart boundaries have
$2R^{-C_3}$ neighborhoods of measure $O(R^{-A_0})$ by the grid
estimate preceding \eqref{fm:sliding}, with $C_3$ chosen last.
Remove the covering sets and these neighborhoods. If $y'$ is
within $R^{-C_3}$ of a remaining point, the ball of radius
$R^{-C_3}$ about $y'$ misses every violation. All constants are
uniform over the translation coefficients.

Choose $a_1<a'<a_3$. For each $J$ project $w_J$ onto the
span of the eigenfunctions with $|b_i-G|\le e^{-R^{a'}}$.
The discarded norm is at most $e^{-cR+R^{a'}}$ per piece.
For each retained level, by the min-max Lipschitz bounds,
$f(x')=g(y')$ and $|t-t_0|\le\delta$, we have
\[
 |b_i(Y)-g(Y)|\le e^{-R^{a'}}+4\delta
                   +2\|\nabla_x V\|_\infty\delta\le e^{-R^{a_1}}.
\]
Hence the premise of \eqref{cur:pr:remote-test} holds.
Denote by $W$ the derivative of the potential in the direction
$u$. By the first derivative formula and \eqref{cur:pr:remote-test},
the diagonal entries of $W$ differ from $\partial_u g(y')$
by at most $e^{-R^{a_1}/2}+R^{C_4}\delta$.
For two distinct retained indices in the same component the
gap is at most $2e^{-R^{a'}}$. Since \eqref{cur:pr:remote-test}
bounds the second derivatives of all the lower levels, applying
Lemma~\ref{pr:remote} along $y'+su$ with $a'$ in place of $a_1$
bounds each off-diagonal entry by $R^{C_5}e^{-R^{a'}/2}$.
The dimension is polynomial in $R$, so the compression of $W$
differs from $\partial_u g(y')$ times the identity by $o(1)$
in operator norm. The different components have disjoint supports
and the sum of the discarded norms is $o(1)$. Consequently
\[
 G'(t)=\langle\varphi,W\varphi\rangle
        =\partial_u g(y')+o(1),
\]
which proves \eqref{cur:pr:velocity}.
\end{proof}

\subsubsection{Propagation up to the encounter}

\paragraph{Proof of Proposition~\ref{cur:pr:exclude}.}
Suppose the configuration occurs. We first apply
Lemma~\ref{pr:common} to continue the central levels along
$x_a+tu$. We then show that the long level on side $0$ selected
by comparison with side $1$ has constant index near $t_0$.
The crossing with a level of the remote core will force this
index to change.

Take on side $0$ the zones about $0,j$ and on side $1$ just
the zone about zero. Since $S<j\le2S=o(N)$ and
$2N\le S^{1+\epsilon}$, item 3 gives precisely the required
confinement of the peaks, with the prescribed separation and
interior margins. The growth bounds and the single-zone
hypothesis at the original phases follow from item 1.
Item 2 gives $|f(x)-E|\le e^{-R^{a_4}}$. It thus remains to
verify, for the nodes in \eqref{pr:marked},
\begin{equation}\label{cur:pr:bad}
             \#\mathcal M_a(f)\le R^{C_{\mathrm m}}\qquad (a=0,1)
\end{equation}
with a fixed $C_{\mathrm m}$ independent of $D$.
Recall that $r_0=\lceil R^{P_2}\rceil$, $\tau=R^{b'}$ with
$1/B<b'<b$ and $P_2$ is fixed before $D$.

For any marked node $i$ we apply \eqref{pr:markedjet} with
$k=\lfloor i\rfloor$. Thus the values, gradients and Hessians
of the approximants $F,G$ at $X=x$ and $Z=x+(an+k)\omega$
differ by $O(N^8 e^{-\tau})$. The exceptional measures are
summable for large $D$ since \eqref{cur:pr:scales} gives
$S\ge R^D$ and the lists have fixed polynomial size.
By item 2 some $d$ rows of $D(f,\nabla f)(x)$ form a matrix
with uniformly bounded inverse, by Cauchy--Binet and the norm
bound. Select the same components of $(F,\nabla F)$ and
$(G,\nabla G)$. Since $\log N=O(R^{1/B})=o(\tau)$, the selected
derivative at $Z$ still has bounded inverse and the differences
of values and derivatives are at most $e^{-\tau/2}$. Apply
Lemma~\ref{cur:ret:chart} in the independent variables $X,Z$
to the two untranslated charts. The possible $Z-X$ are covered
modulo $\Z^d$ by $R^{O(1)}$ balls of radius at most $e^{-\tau/3}$.
For fixed $a,n$ the first coordinates for distinct $k$ are
separated by $c(5N)^{-A}>2e^{-\tau/3}$ by \eqref{fm:dc}.
This proves \eqref{cur:pr:bad}, including all the mesh offsets.

We can now choose $D$ as in Lemma~\ref{pr:common}. In particular
$R\le S^{1/D}$ absorbs the factor $R^{C_9}$ in \eqref{pr:bad}
in the estimate \eqref{pr:budget}. We obtain the endpoint tests,
\eqref{pr:confine}, the distinguished branches in
\eqref{pr:initial}--\eqref{pr:long} and the minors $U_{a,Q}$
with \eqref{pr:small} and \eqref{pr:lower}. The exclusions in
the lemma were made before choosing $u$, $j$ or the cuts.
In the notation
\[
 \rho_*=4(C_0+1)\rho,\quad z=t/\rho_*,\quad
 \sigma_*=e^{-10\tau},\quad M_*=S^{\alpha/50},\quad G_*=S^{\alpha/2},
\]
the lemma gives actual long eigenvalues $\Lambda_a(z)$ for
$|z|\le1$ off a union $\mathcal D$ of closed disks of total
radii at most $CM_*e^{-S^{\alpha/8}}$. They satisfy
\begin{align}
 |\Lambda_a(z)-F_a(\rho_* z)|&\le \sigma_* e^{-2G_*},
       \label{cur:pr:tracking}\\
 |\Lambda_0(z)-\Lambda_1(z)|&\le
          \exp\left(-\frac{cN}{R\log N}\right).
       \label{cur:pr:match}
\end{align}

Let $\Delta=\exp(-S^{\alpha/15})$. Taking $D>15/\alpha$
ensures $R=o(S^{\alpha/15})$, hence $\Delta=o(\delta)$
and $\Delta=o(\sigma_*)$. As $4\Delta<e^{-S^{2\gamma}}$, the
spacing assertion of Lemma~\ref{pr:common} gives at most two
modes in any interval of length $4\Delta$ in the moving window
on side $0$ and at most one on side $1$.

We also need the spacing $e^{-C_2 S}$ between any two levels
of the first long interval in the moving window. Suppose their
gap were smaller.
On the convex hull of the enlarged zones of radii $2S^\gamma$
choose the largest Cauchy norm of the two normalized modes.
It exceeds $e^{-C_2 S/3}$ by \eqref{pr:confine}, since the hull
has length $O(S)$ and contains $1-o(1)$ of the squared norm.
At this point the Wronskian bound in the proof of
Lemma~\ref{pr:common} gives a projection error
$O_h(e^{-2C_2 S/3})$ onto the maximizing vector, with coefficient
of modulus at most one. Propagating over the hull costs $e^{CS}$
including the change of energy. For $C_2>3C$ the restrictions
of the two modes to this hull are therefore within $o(1)$ in
$L^2$ of a single line. By \eqref{pr:confine} this contradicts
orthogonality.

\subsubsection{Filling the disks at real points and the index contradiction}

Fix a small constant $c_0>0$ and write
$I_0=[t_0-c_0\delta,t_0+c_0\delta]$. At each real $t\in I_0$ the
shifted central core mode at $F_1(t)$ is a quasimode in its long
interval with residual $\le e^{-cK/R}$ and norm bounded below. To
see this, cut it off smoothly in its two end strips of length one.
The endpoint derivatives and bounded propagation give the asserted
residual. The energy lies within $o(\delta)$ of $f(x+tu)$ by
\eqref{pr:core}. The shifted long spectrum therefore has a unique
eigenvalue $\mu(t)$ within $2\Delta$ of $F_1(t)$, by the single-zone
spacing. It obeys
\begin{equation}\label{cur:pr:mu}
                  |\mu(t)-F_1(t)|\le e^{-cK/R}.
\end{equation}
These choices form a continuous real branch by uniqueness and
simplicity. We claim uniformly on $I_0$ that
\begin{equation}\label{cur:pr:real}
       \dist\big(\mu(t),\sigma(H^D_{\mathrm{long},0}(t))\big)
                           \le e^{-S^{1+\epsilon/2}},
\end{equation}
where the subscript $0$ refers to the first long interval.

Indeed fix \emph{any} real $t$ in this interval, with $z_0=t/\rho_*$.
Take a circle about $z_0$ of radius between
$e^{-S^{\alpha/10}}$ and $2e^{-S^{\alpha/10}}$ avoiding $\mathcal D$.
Such a radius exists by the total radii estimate. Since
$\log S=O(R^{1/B})=o(R^{a_3})$, we have $\delta=o(\rho)$,
so $|z_0|<1/3$ and the disk lies in $|z|\le1$. The change
of the shifted operator in this
disk is a bounded perturbation of norm
$O_h(\rho_*e^{-S^{\alpha/10}})=o(\Delta)$.
On the energy circle of radius $\Delta$ around $\mu(t)$ the
self-adjoint resolvent at the center costs at most $2/\Delta$.
The Neumann series and the Riesz projection therefore give a unique
holomorphic eigenvalue $\widetilde\mu(z)$ inside this energy circle
throughout the disk. On the boundary it coincides with $\Lambda_1$
by \eqref{cur:pr:tracking}, \eqref{cur:pr:mu} and the polynomial derivative
bounds for $F_1$. Indeed the change in $F_1$ costs at most
$C e^{-S^{\alpha/10}}$ by Cauchy's estimate in the $z$ variable,
so $|\Lambda_1(z)-\mu(t)|=o(\Delta)$ there. The argument
\[
                w(z)=\frac{\widetilde\mu(z)-F_0(\rho_*z)}{\sigma_*}
\]
stays in the fixed smaller tube throughout the disk. Its numerator
is $O(\Delta)+O(e^{-cK/R})$ by the perturbation bound and
\eqref{pr:core} and $\Delta=o(\sigma_*)$ by the scale choices.
On the circle every $U_{0,Q}$ vanishes at the argument
corresponding to the true eigenvalue $\Lambda_0$. Since
$\widetilde\mu=\Lambda_1$ there, by \eqref{cur:pr:match} we have
\[
 |U_{0,Q}(z,w(z))|
 \le \sigma_*^{-1}e^{CM_*}\exp\left(-\frac{cN}{R\log N}\right)
 \le \exp\left(-\frac{c'N}{R\log N}\right).
\]
By the maximum principle the same estimate holds at $z_0$ for
every $Q$. If $\mu(t)$ is already in the first spectrum there
is nothing to prove. Otherwise let $d_1$ be its distance to
this spectrum and apply \eqref{pr:lower}. At most two
distances in \eqref{pr:lower}
are below $\Delta$ by the two-zone estimate. Thus the product
there is bounded below by $\min(1,d_1)^2\Delta^m$, also for
$m=1$. Taking logarithms we obtain
\[
 2\log\min(1,d_1)
 \le -\frac{c'N}{R\log N}+Cm\log(C_h N)+m S^{\alpha/15}.
\]
By \eqref{pr:budget} we have $m\le M_*$ and
$M_*S^{\alpha/15}=S^{13\alpha/150}=o(S)$. Since
$S^{1+\epsilon/2}=o(N/(R\log N))$ by the same estimate,
this proves \eqref{cur:pr:real} uniformly in the real center
$t$, without further phase exclusions.

By the two-zone spacing $e^{-C_2 S}$, \eqref{cur:pr:real} selects a
unique eigenvalue of the first long interval. Its ordered index is
locally constant by continuity of the spectra and the strip margin,
hence constant throughout $I_0$. Also, by \eqref{pr:core} and
\eqref{cur:pr:mu}, this chosen eigenvalue differs from $F_0(t)$ by at
most $e^{-cK/R}$ after decreasing $c$.

It remains to produce a crossing on the scale of the small spacing
window. Use the remote core centered at $j$. At $t_0$ the assumed
short quasimode produces an actual eigenvalue $G(t_0)$ of this core
within $C e^{-R^{a_4}}$ of $f(x')$. Follow its ordered eigenvalue
on $I_0$. By the min-max Lipschitz bound it stays within $2\delta$
of $f(x+tu)$ on $I_0$ if $c_0$ was chosen small enough.
By \eqref{pr:core}, Cauchy's estimate on a smaller disk and the
short-label polynomial derivative bounds,
\[
     F_0'(t)=u\cdot\nabla f(x')+o(1),\qquad t\in I_0 .
\]
Indeed the error is bounded by
$C e^{-R^{a_4}/2}/\rho+R^C\delta=o(1)$. By item 2 and
\eqref{cur:pr:velocity}, $G'-F_0'$ has the sign of
$u\cdot(\nabla g(y')-\nabla f(x'))$ and modulus at least
$1/(2C)$ on $I_0$. Since $|G(t_0)-F_0(t_0)|=o(\delta)$, the
intermediate value theorem gives $t_*=t_0+o(\delta)$ in the
middle half of $I_0$ with $G(t_*)=F_0(t_*)$.

Let $\Delta_*=\exp(-S^{\alpha/10})$ and consider
$[t_*-\Delta_*,t_*+\Delta_*]\subset I_0$. Throughout this interval
$|G-F_0|\le C_h\Delta_*=o(\Delta)$ and at its two ends the signs
are opposite and the magnitudes at least $c\Delta_*$. Both core
eigenfunctions give disjointly supported normalized quasimodes for
the first long interval with residuals $\le e^{-c K/R}$ by
\eqref{pr:confine} and the core endpoint estimates. Project them
onto the moving window $|s-F_0(t)|<\Delta$. The discarded norms
are at most $2e^{-cK/R}/\Delta=o(1)$, so this projection has rank
at least two. There are at most two modes even in the closed
window of twice this radius. Thus the two indices in the open
window are consecutive and fixed throughout the interval, by
continuity and the empty bordering strips. At each end, the two
quasimode energies are separated by $\ge c\Delta_*\gg e^{-cK/R}$.
The spectral theorem places one eigenvalue within $e^{-c K/R}$
of each energy, reducing $c$ if necessary. Hence the index selected
by \eqref{cur:pr:real}, which stays within $e^{-cK/R}$ of $F_0(t)$,
is the lower of the two at one end and the upper at the other.
This contradicts the constancy just proved and completes the proof
of Proposition~\ref{cur:pr:exclude}.\hfill$\square$

\subsection{Exclusion of distant peaks and spectral localization}
\label{cur:sec:finish}

\begin{proposition}\label{cur:pair-sample}
There exists a full Haar measure set $\mathcal X_*\subset\mathcal X$
with the following property. Suppose $x,y\in\mathcal X_*$, $E\in U$
admits polynomially bounded solutions at both phases,
$(x,E),(y,E)\in\mathcal A$ and \eqref{cur:transverse-pair} holds.
Then every nonzero real polynomially bounded solution at $(x,E)$
satisfies \eqref{cur:rate}.
\end{proposition}

\begin{proof}
Work on a countable compact exhaustion of $U$ with a positive
interior margin for all energy comparisons.
Choose $0<\eta<\min(1/2,1/C_0)$ with $C_0$ from
Corollary~\ref{ret:sharp}. We prove that the solution at $x$ satisfies
\begin{equation}\label{cur:end:peak}
  \max_{|k|\le |n|^\eta,\ k\in\Z}\|Y(n+k)\|>2\|Y(n)\|
       \qquad (|n|\ \text{sufficiently large}).
\end{equation}

Take $\mathcal X_*$ to be the intersection of $\mathcal X$ with
the full phase sets given by all the summable exclusions used below,
including those for the second mark. The exclusions in
Theorem~\ref{cur:thm:incidence} are separate for the two original phases.
Thus no null set in the product of the phase tori needs to be
avoided. We intersect only countably many sets, taking integer
growth parameters, rational rank and angle margins and a fixed
choice of the remaining scale parameters for each block of bounds.
We may take Borel full-measure subsets throughout. Normalize the
solutions at $x,y$, enlarging $P,p$ to cover both and to include $P\ge2$.

Suppose \eqref{cur:end:peak} fails for arbitrarily large $|n|$.
We choose \eqref{cur:inc:powers} with $a_4<\min(a_*,a,1/2)$,
where $a_*$ is from Lemma~\ref{lem:marks} and $a$ is the
thin-fiber exponent in \eqref{cur:cmp:powers}. Decrease $a_4$
for the good cuts in Theorem~\ref{cur:thm:incidence} and take
$B,B',B''$ sufficiently large in \eqref{cur:cmp:powers}.
For each such $n$ let $R$ be the first dyadic integer at least
$(4\log|n|)^B$, so that $T=\lceil\exp(R^{1/B})\rceil\ge |n|^4$.
By \eqref{cur:jet:border} and \eqref{jet:tail} we can apply
Theorem~\ref{cur:cmp:main} to the two fixed growth tests and
the test with bounds $(2,0)$. For $z=x,y$ use the original
test tracking $E$ as the first witness in
\eqref{cur:cmp:admissible} and let
\[
 C_z=\{0\}\cup\{i\in\Z: |i|\le T,\ \exists w,\ (z+i\omega,w)\in S_R^{2,0},\
                                   |w-E|\le e^{-R^b}\}.
\]
By \eqref{cur:cmp:degree} both sets have cardinality at most
$L_*=\lceil(\log\log R)^C\rceil$ and lie in prescribed lists
of size $R^C$. We have $n\in C_x$ since $R<|n|^\eta$.
Use these lists for $n,m$ in Theorem~\ref{cur:thm:incidence}.
Lemma~\ref{lem:marks} applies at all their translates after
summable exclusions.

Choose $\alpha$ as in Proposition~\ref{cur:pr:exclude}, then
$\gamma,\epsilon,\xi>0$ with $\epsilon+\xi+2\gamma<\alpha/200$
and $\epsilon$ small enough for Theorem~\ref{cur:thm:incidence}.
Take $0<\delta_0<\eta/(1+\epsilon)$.

Recall that the exponent for $\mathcal L_R$ is independent of
$C_2,D$. Also there are only polynomially many record scales
in $R$ by geometric thinning and $\log|n|\asymp R^{1/B}$. We
can therefore take $A_0$ in Lemma~\ref{cur:pr:remote} at least
two larger than the exponent for the total number of prescribed
translates, offset lists and retained scales. The measure lost
in applying this lemma simultaneously at all the $y+m\omega$
is then summable over dyadic $R$. Finally take $C_2>C_3+1$
sufficiently large for the incidence theorem and $D$ large enough
for all the preceding estimates.

\paragraph{Choice of the annulus.}
We give the argument for any geometrically thinned sequence
of records with a fixed power upper bound on the next scale.
By Lemma~\ref{cur:lem:riesz} this applies to $\omega$ and
also to a projection onto at least two coordinates.
We can choose $R^D\le S\le |n|^{\delta_0}$ among these scales with
\begin{equation}\label{cur:end:annuli}
       |i-i'|\notin [S^\gamma,S^2]\qquad(i,i'\in C_z,\ z=x,y).
\end{equation}
Indeed choose the first retained scale at least $R^D$ and,
after choosing $S$, take the first retained scale greater than
$S^{3/\gamma}$. By Lemma~\ref{cur:lem:riesz} the first choice
is at most $R^{C'}$ and each new choice at most $S^{C'}$ for
some fixed $C'>1$. Thus the $i$th choice satisfies
$\log S_i\le(C')^i\log R$. Since $\log|n|\asymp R^{1/B}$, at least
$c\log R$ choices lie in the prescribed range. The corresponding
annuli are disjoint and the two sets of differences together can
occupy at most $2L_*^2=o(\log R)$ of them.

Fix such an $S$. Since $4N\le S^{1+\epsilon}\le|n|^\eta$,
the original solution at $x$ and its translate normalized at $n$
satisfy the required bounds through $4N$. At either phase
$x+q\omega$, $q=0,n$, a peak at $|k|\le S^2$ within $e^{-R^b}$
of $E$ implies $q+k\in C_x$, since $|q+k|\le|n|+S^2\le T$.
As $q\in C_x$, \eqref{cur:end:annuli} implies $|k|<S^\gamma$.
This verifies item 1 of Proposition~\ref{cur:pr:exclude}.

\paragraph{Successive targets.}
Start with $m=0$, $w_0=E$. Mark $x,y$ by Lemma~\ref{lem:marks}
and use the test $(2,0)$ at each subsequent $(y_m,w_m)$,
$y_m=y+m\omega$. We first verify that we can choose a crossing
\eqref{cur:inc:hit} with alternatives
\eqref{cur:inc:staticx}--\eqref{cur:inc:staticy} at every step.

In fact, through $L_*+1$ steps, \eqref{cur:inc:iterate} and
the bounds following it give $|w_m-E|=o(e^{-R^b})$ and
$|m|\le T$. Thus $m\in C_y$ and \eqref{cur:inc:init} holds.
By \eqref{cur:cmp:jet}, \eqref{jet:tail} and Lemma~\ref{lem:marks},
the first two derivatives at the marks converge uniformly to
the corresponding jets at $x,y$. At these limiting jets the
first two matrices of \eqref{cur:inc:trans} are invertible by
hypothesis. For $z=x,y$, $\mathcal H_z(v_z^\perp)=a_z^\perp$
does not contain $v_y-v_x$ by \eqref{cur:transverse-pair}.
This proves invertibility of the last two matrices. Hence all
four inverse bounds persist, as does a fixed lower bound for
the relative slope along a suitable coordinate axis. The $C^3$
bounds and the choice of $C_2,D$ preserve these margins on the
marked balls used for the crossings. This proves our assertion
by Theorem~\ref{cur:thm:incidence}.

We now use only the two alternatives and \eqref{cur:end:annuli}.
If some peak in \eqref{cur:inc:peak} with $q=n$ satisfies
\eqref{cur:inc:staticy}, we take the corresponding witness for
the next target $m'=m+n+k-j$. Since $|k-j|\le S^{1+\epsilon}
+2S=o(|n|)$, the increments have the sign of $n$ and modulus
at least $|n|/2$. All targets are distinct members of $C_y$.
Hence before reaching $L_*+1$ targets we obtain a crossing for
which every peak with $q=n$ satisfies \eqref{cur:inc:staticx}.

For either $q$, \eqref{cur:inc:staticx} implies $q+k\in C_x$,
so $|k|<S^\gamma$ by \eqref{cur:end:annuli}. For $q=0$ the
remaining alternative \eqref{cur:inc:staticy} implies
$m+k-j\in C_y$ by the same error estimate \eqref{cur:inc:iterate}.
Since $m\in C_y$ and $|k-j|\le S^{1+\epsilon}+2S<S^2$, it
follows that $|k-j|<S^\gamma$ with $k-j\in\mathcal L_R$.
This proves item 3. The list of remote offsets and the target
neighborhood yield item 4 by Lemma~\ref{cur:pr:remote}.
Item 2 follows from Lemma~\ref{lem:marks} at $x,y_m$, including
the cutoff estimate since the marked ball contains $y'$.
This contradicts Proposition~\ref{cur:pr:exclude} and proves
\eqref{cur:end:peak}.

Finally, the argument following \eqref{end:peak} applies to
\eqref{cur:end:peak}. Indeed for $J=|j|$ and
$l=\lfloor J^\eta\rfloor$ the total length of the bad steps
is at most $CJl^{-2}(2J)^\eta=o(J)$ by $\eta C_0<1$ and
Corollary~\ref{ret:sharp}. Thus the good steps give the upper
rate $-(1-\chi)L(E)$ for each $0<\chi<1$. Letting $\chi\downarrow0$
and using \eqref{jet:upper} for the inverse transfer proves
\eqref{cur:rate}, first at integers and then by bounded unit
propagation at all real times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cur:thm:fixed}]
Here $\rho$ denotes the spectral marginal. Let
\[
 \mathcal B_*=\{E\in U:\nu_E(\mathcal A_E)=1\},
\]
a Borel set for the chosen disintegration. We first prove the
assertion on $\mathcal B_*$.

Since the phase marginal of $\nu$ is dominated by a constant
times Haar measure, $\nu_E(\mathcal X_*)=1$ for $\rho$-a.e.\
$E$. At such energies in $\mathcal B_*$ the set
$\mathcal X_*\cap\mathcal A_E$ has full conditional measure.
By Proposition~\ref{cur:pr:partner}, for $\nu$-a.e.\ $(x,E)$
with $E\in\mathcal B_*$, a positive $\nu_E$-measure set of
$y$ in this intersection satisfies \eqref{cur:transverse-pair}.
The condition of positive measure is Borel, since it is expressed
by integrating the indicator of the partner conditions in $y$
against $\nu_E$. Applying Proposition~\ref{cur:pair-sample} at
such a pair proves \eqref{cur:rate} at $(x,E)$.

Disintegrating now in phase, we conclude that for almost every
$x$ the local spectral measure on $\mathcal B_*$ is carried by
energies admitting a nonzero solution with the decay
\eqref{cur:rate}. Since $L(E)>0$, the solution and its first
derivative belong to $L^2(\R)$ and the equation implies that
its second derivative does also. Hence these energies are
eigenvalues and are countable by separability. By
\S\ref{sec:partners} every spectral measure at $x$ is
dominated in the sense of absolute continuity by the local
trace. In particular every eigenvalue in $\mathcal B_*$ has
positive local trace. Its eigenspace is one-dimensional, since
the Cauchy vectors of square-integrable solutions tend to zero
at infinity by local observability and their Wronskian is
constant. Thus every eigenfunction has the asserted rate.

This proves the conclusion simultaneously for all Borel subsets
of $\mathcal B_*$. For a given $\mathcal B$ satisfying
\eqref{cur:hypothesis}, $\rho(\mathcal B\setminus\mathcal B_*)=0$.
By \S\ref{sec:partners} the spectral projection of this
difference vanishes for almost every phase. This completes the
proof of Theorem~\ref{cur:thm:fixed}.
\end{proof}

\section{Curvature in the active phase coordinates}
\label{rul:sec}

We now address the intermediate-rank regime where the active space $V_x$ is a fixed coordinate subspace $\R^q\times\{0\}^{d-q}$. In this section we prove Theorem~\ref{rul:theorem}, showing that the restricted bordered Hessian in the active coordinates is nonsingular almost surely.

Use the jets and the measures of \S\S\ref{jet:section} and
\ref{sec:partners}. We write $V_x$ for the linear span of the vectors
$\nabla\partial^\alpha F_{x,E}(0)$, over all multiindices $\alpha$.
We use the convention that $\alpha=0$ is included.
\begin{theorem}\label{rul:theorem}
Fix $1\le q\le d$ and let $\pi$ be projection onto the first
$q$ phase coordinates. For $\nu$-almost every $(x,E)$ such that
$V_x=\R^q\times\{0\}^{d-q}$,
\[
       \det\begin{pmatrix}D^2_{\rm act}F_{x,E}(0)&\pi v_x\\
                    (\pi v_x)^{\mathsf T}&0\end{pmatrix}\ne0 .
\]
The Hessian uses the first $q$ coordinates, called active below.
This includes $q=d$.
\end{theorem}

We first recall a consequence of \eqref{jet:tail}. Denote by
$\nu_0$ a common thin-fiber exponent for the fixed growth tests,
including the peak test. Let $P$ be a polynomial with rational
coefficients in finitely many derivatives of the jet $F$. At
almost every phase we have
\[
 P((\partial^\alpha F(0))_\alpha)=0
 \quad\Longrightarrow\quad
 P((\partial^\alpha F(X))_\alpha)=0\quad\text{in }\R[[X]] .
\]
Indeed for a tracking selection at dyadic length $K$ the left
hand equality and \eqref{jet:tail} imply that the corresponding
polynomial in its derivatives has modulus at most
$e^{-K^{\nu_0/2}}$ at the sample for all sufficiently large $K$.
Applying Lemma~\ref{jet:small} successively with polynomial
multipliers through any fixed order, the derivatives of this
polynomial tend to zero there outside summable phase exceptions.
Passing to the limit by \eqref{jet:tail} proves the assertion.
Only countably many polynomials and orders are involved. By
clearing denominators the same argument applies to rational
expressions whose denominators are units in the formal series ring.

We also use the slicing proof of Lemma~\ref{jet:small} for fixed
derivative orders on regular implicit semialgebraic charts. For
a polynomial bound on their graph complexity, with a fixed total
number of variables, their derivatives have polynomial complexity
by implicit differentiation and elimination. On a generic coordinate
line decompose into regular ordered branches and intervals of
monotonicity by fixed-dimensional cylindrical decomposition.
The number of intervals is polynomial, uniformly in the
coefficients. The variation on the value range $[-s,s]$ is at
most $2s$ on each interval. Hence the same bound, polynomial
complexity times $1/M$, holds for $|f|\le s$ and
$|\partial_j f|>Ms$. This use allows all local regular inverses
over a given point. The fibers of the regular part consist of
isolated points and have polynomial cardinality. Artificial chart
boundaries in the base variables can be discarded as null sets.

Let $U_m(f)=(\partial^\alpha f)_{|\alpha|\le m}$. By the
definition of $V_x$, every derivative involving any of the last
$d-q$ coordinates vanishes and $D_{\rm act}U_m(F)$ has full
column rank for some finite $m$. We call the last $d-q$
coordinates auxiliary. If $q=1$, the determinant in
Theorem~\ref{rul:theorem} equals $-|\pi v_x|^2\ne0$ by
\eqref{jet:velocity}. Suppose henceforth that $q\ge2$.

We shall show that degeneracy of the bordered Hessian produces
a direction along which the formal energy is constant. The
direction may vary with the sample. We therefore transport the
jets along the corresponding lines before comparing the energies
at a common phase.

\subsection*{An affine direction and transport of the jet}

Suppose the theorem fails on a set of positive measure. Work on a
compact interior energy window in $U$, with fixed growth bounds, fixed
$m$ for which $D_{\rm act}U_m$ has full column rank and a fixed lower bound
on its least singular value. Take coordinates $(x_i,x')$ with
$|(v_x)_i|$ bounded below. Use bounded lifts. All the restrictions to
positive measure here and below can be made by countable choices.
Suppose the active bordered rank is $p+2$, where $0\le p<q-1$.
In the next construction work first in the active coordinates,
writing $x$ for the active phase and $x'$ for its coordinates other than $i$.
For a formal jet $F$ at such a sample, use actual base coordinates
for its formal neighborhood and solve
\[
             F(h(s,z),z)=s,\qquad z=x' .
\]
Here the first coordinate displayed is $i$. We claim that
$h_{zz}$ has rank $p$ both at the base point and over the formal
fraction field. Indeed use the tangent columns $e_j+h_j e_i$,
$j\ne i$, followed by $e_i$ and the border column as a basis.
Differentiating $F(h(s,z),z)=s$ twice in $z$ shows that the
tangential block of the bordered form equals $-F_i h_{zz}$.
The last two columns and rows form the block
\[
 \begin{pmatrix} F_{ii}&F_i\\F_i&0\end{pmatrix}
\]
whose determinant is $-F_i^2$, a unit. Since the first diagonal
entry of its inverse is zero and the tangent columns pair to
zero with the border column, the Schur complement is still
$-F_i h_{zz}$. This proves the rank assertion at the base point.
The larger minors of the original bordered form vanish formally
by polynomial closure, while a nonzero minor at the base point
remains a unit. This proves the claim.

We write $z=(a,c)$ with $a$ of dimension $p$, choosing a principal
invertible block $h_{aa}$ at the base point. Such a block exists
for a symmetric matrix of rank $p$, by the coefficient of order
$p$ in the characteristic polynomial. The empty block is allowed.
We set $w=h_a$ and solve for $a=a(s,w,c)$. Then
\[
 J(s,w,c)=h(s,a,c)-w\cdot a,\qquad
 J_{cc}=h_{cc}-h_{ca}h_{aa}^{-1}h_{ac}=0,\qquad J_w=-a .
\]
In particular $J$ is affine in $c$. Since $a=-J_w$, the same
is true of $a$ and hence of the phase parametrization
\[
             Z(s,w,c)=(J+w\cdot a,a,c)
\]
with coefficients in the formal series ring in $s,w$.
Let $e$ be the first coordinate vector of the nonempty $c$
block and denote by $u$ the column $Z_c e$ expressed in phase
coordinates. By implicit differentiation $u$ is a fixed rational
expression in the first two derivatives of $F$. Its chosen $c$
component is one. Moreover $h_z=(w,J_c)$ is independent of $c$
in these coordinates. Replacing $c$ by $c+te$ leaves $s,w$
and $Z_c e$ unchanged and replaces $Z$ by $Z+t u$. Thus
\begin{equation}\label{rul:formal}
       F(X+t u(X))=F(X),\qquad
       u(X+t u(X))=u(X)
\end{equation}
as formal identities at $t=0$. In particular $F$ is constant on
the whole formal line through the sample.

We next explain how to use \eqref{rul:formal} for real $t$
away from zero. Denote by $\Phi_t$ the map $X\mapsto X+t u(X)$
and let $A(t)=I+t Du(x)$, $D(t)=\det A(t)$. For $D(t)\ne0$
define the formal germ $F^t$ at $x+t u(x)$ by composing $F$
with the formal inverse of $\Phi_t$ at $x$. Each fixed-order
derivative of $F^t$ is rational in $t$ and the jet entries,
with denominators coming from the original chart and powers of
$D(t)$. At $t=0$ their formal expansions agree with the Taylor
translation in \eqref{rul:formal}.

In differentiating $F^t$ with respect to $t$ we keep the
\emph{output} phase fixed. In input coordinates we have
\[
 (\partial_t F^t)(\Phi_t(X))
 =-\nabla F(X)^{\mathsf T}(I+t Du(X))^{-1}u(X)
 =-\nabla F(X)^{\mathsf T}u(X)=0,
\]
since differentiation of \eqref{rul:formal} at $t=0$ gives
$Du\,u=0$ and $\nabla F^{\mathsf T}u=0$. Thus all phase
derivatives of this partial derivative vanish as well.
The normal is parallel to the original one since the ratios
$h_z=(w,J_c)$ are independent of $c$. Centering the affine
parametrization at $c+te$ recovers the same column $u(x)$
from $F^t$ and transport by $-t$ recovers $F$.

Indeed the determinant of the derivative of the parametrization
changes by the factor $D(t)$, so the first $1+p$ components
still have invertible derivative in $(s,w)$ at fixed $c$. We
also require that $\det a_w$ at $c+te$ and the normal-coordinate
derivative for the graph be nonzero. Both are nonzero at $t=0$.
By rationality the identities extend to every real $t$ for
which the formulas are defined.

Restore all $d$ variables. Extend $u$ by zero in the last
$d-q$ components. For an actual tracking selection use the same
rational formula in the active derivatives with the auxiliary
coordinates as parameters. Thus the phase map fixes the auxiliary
coordinates and its full determinant equals its active determinant.
The full formal transport still involves no auxiliary derivatives.

For use below collect in $\mathcal D$ a finite list of polynomial
denominators in $t$, including $D(t)$, the numerators of the
nonzero chart minors just used and the determinants for the
inverse transport. Normalize each to equal one at $t=0$.
On a block of positive measure all degrees are fixed, leading
coefficients are bounded away from zero, coefficients are bounded
and all original rational formulas have fixed margins. These
restrictions use only finitely many derivatives. With
$Q=\log R$, $1\le T\le Q$, outside a set of $t\in[0,2T+2]$ of
length $O(Q^{-10})$ we have
\begin{equation}\label{rul:regular}
         |D_*(t)|\ge Q^{-C}\qquad(D_*\in\mathcal D) .
\end{equation}
Indeed remove intervals of radius $Q^{-11}$ around the real parts
of all roots and use factorization. All $t\in[T,2T]$ satisfy the
bounds with a fixed positive lower bound once $T\to\infty$.

Throughout this proof $Q^C$ denotes a fixed power, allowed to
increase from line to line. At the regular times all jet formulas
and their needed derivatives have polynomial bounds in $Q$.
We verify in particular that the least singular value of
$D_{\rm act}U_{m+2}(F^t)$ is at least $Q^{-C}$. The rational
formula for $u$ involves derivatives through order two. Hence
inverse transport recovers $U_m(F)$ from $U_{m+2}(F^t)$.
Differentiating this identity at fixed $t$ along any active unit
vector $w$ gives
\[
 c\le |D_{\rm act}U_m(F)w|
     \le Q^C|D_{\rm act}U_{m+2}(F^t)A(t)w| .
\]
Since $A(t)$ is invertible with $\|A(t)\|\le Q^C$, the claim
follows. Only finitely many jet entries are needed and we may
restrict to a positive-measure block on which their bounds are
uniform. By \eqref{jet:tail} the corresponding identities through
any fixed order hold for tracking selections at fixed positive
powers of $Q$ up to stretched exponentially small errors. The
loss of any fixed power of $Q$ is absorbed by decreasing the
exponent in the error.

\subsection*{Local peaks on a moving line}

\paragraph{Scale hierarchy guide.}
For dyadic $R$ and $Q=\log R$ choose
\[
 T=Q^{1/3},\qquad K=2^{\lceil B\log_2 Q\rceil},
 \qquad r=\exp(-K^\sigma).
\]
Thus $1\ll T\ll K\ll R$ with consecutive ratios tending to zero.
We move along the line for times up to $2T$, test for local
peaks at length $K$ and compare them with the Dirichlet problem
of length $R$. The radius $r$ will be used for averaging in
phase. Choose $\sigma>0$ smaller than $\nu_0/4$ and well below
the exponents in \eqref{jet:tail}, Lemma~\ref{jet:thin} and its
cutoff argument. We then take $B$ sufficiently large that
$B\sigma>10$ and $K^{-c}=o(Q^{-2})$ for the error exponent in
\eqref{goodstep}. Powers $Q^C$ in the counting estimates may
depend on $B$.
Let $f$ be the tracking selection at $K$, let $u_f$ be the rational
field constructed from $f$ and put
\[
        X_t=x+t u_f(x),\qquad
        f^t(X_t)=f(x).
\]
At regular times the second equation denotes the local inverse
transport, including its dependence on $t$. At a sample on our block,
$|X_t-x-t u(x)|\le r^{100}$ for all the times used, eventually.
The same accuracy holds for the fixed-order jet comparisons in
the preceding paragraph at regular times.

A $K$-peak at site $j$ for phase $x+t u(x)$ and energy $E$ means
the existence of a real solution with Cauchy norm one at $j$ and
norm at most two within $K$ integer steps on either side.
We claim that there is a list $\mathcal P_R\subset[-2R,2R]$ of
at most $Q^C$ integers, independent of the sample and of $t$,
which contains every such $j$ in this range at all retained times.
The retained times include all integers in $[T,2T]$ and omit
length $O(Q^{-9})$ in $[0,2T+2]$ at each of the samples under
consideration, eventually almost surely. We also obtain the
following persistence assertion. Each such peak gives a selection
$g$ of $S_K^{2,0}$ at $X_t+j\omega$ satisfying
\begin{equation}\label{rul:persist}
  |g(Y+j\omega)-f^t(Y)|\le r^{20}
       \qquad (|Y-X_t|\le r Q^{C_1}) .
\end{equation}
Here $C_1$ can be any fixed exponent. The selection continues to
pass its test on this ball.

To prove the claim, for each fixed $t$ use the maps
$x\mapsto X_t$ over all source labels on their regular domains.
We require the determinant of the map to be at least $Q^{-C}$
in modulus, with a margin allowed in \eqref{rul:regular}.
Restrict the maps to a fixed bound on $|u_f|$ large enough for
the chosen block and impose the original chart denominator margins relaxed by a factor two. These maps have complexity $Q^C$ and multiplicity
$Q^C$ on bounded lifts by the isolated regular fiber bound. Their images require
at most $Q^C$ unit lift boxes. Consequently a phase exception of
measure $v$ at a translated output has preimage measure at most
$Q^C v$. The selection bounds and boundary exclusions in the proof
of \eqref{jet:ball} therefore give persistence and derivative bounds
through any fixed order on balls of radius $R^{-C}$, with derivative
cost $R^C$, at every $X_t+j\omega$, $|j|\le2R$, off a set of
input phases of measure $O(R^{-5})$. Use sufficiently large powers
of $R$ in those exclusions. The same bounds hold for the source
and its inverse charts by the quantitative inverse theorem.
All fixed orders here may be chosen larger than $m+30$.
Thus the true peak, at an output within $r^{100}$ of this tested
output, supplies a label $g$ with
$|g(X_t+j\omega)-f^t(X_t)|\le r^{80}$, by the thin fibers and the
derivative bounds. To compare derivatives, apply
Lemma~\ref{jet:small} at fixed $t$ in output coordinates to the
differences $g(Y+j\omega)-f^t(Y)$ through order $m+25$,
starting at threshold $r^{80}$ with multipliers $R^C$.
The inverse charts are regular semialgebraic branches of complexity
$Q^C$ by their defining equations. Pull back the exceptions as above.
Outside another phase set of measure $O(R^{-5})$ the derivatives
at $X_t$ differ by at most $r^{60}$ since $K^\sigma\gg\log R$.
On $|Y-X_t|\le r Q^{C_1}$, Taylor expansion through order $22$
bounds the difference in \eqref{rul:persist} by
$Cr^{60}+CR^C(r Q^{C_1})^{23}\le r^{20}$.
Summing the exceptional measures over integer times costs at
most $C(T+1)R^{-5}$. Integrating first over real times and using
Chebyshev's inequality, the phases with more than $Q^{-9}$
exceptional time have measure at most $CQ^9(T+1)R^{-5}$.
These bounds are summable over dyadic $R$. By the bounded
phase marginal and \eqref{rul:regular} we obtain the asserted
time exclusions.

It remains to make the list independent of $t$. Consider the
unshifted pairs $(Y,Z)$ of the inverse source and the target
labels, allowing $t$ as a further variable. For the vector $U$
choose any $q$ components of $U_{m+2}$ giving inverse norm at most
$Q^C$ for $D_{\rm act} U(f^t)$ at the observation. Such a choice is
available by the rank estimate. Impose
\[
 |U(f^t)(Y)-U(g)(Z)|+\|D_Y U(f^t)(Y)-D_Z U(g)(Z)\|
       +|\partial_t U(f^t)(Y)|\le r^{40}.
\]
Also impose
\[
  \|D_{\rm aux}U(g)(Z)\|\le r^{40},\qquad
  \|(D_{\rm act} U(g)(Z))^{-1}\|\le Q^{C'} .
\]
The partial derivative in $t$ is small by the formal computation
and all observations qualify. These sets have complexity $Q^C$.
Project to one coordinate of $\pi(Z-Y)$ and select bounded
witnesses on each open interval of the projection. There are
polynomially many such intervals and point components by
fixed-dimensional semialgebraic decomposition. Witnesses may be
chosen with polynomial complexity by successive selection of a
point in each coordinate fiber, choosing the lower endpoint if
attained or the midpoint of the first open interval otherwise.
Let $s$ denote the projected coordinate and
$b=U(f^t)(Y)-U(g)(Z)$. Subdivide into smooth pieces on which
every witness coordinate and every component of $b$ is monotone.
On each piece, differentiation gives
\[
 \begin{aligned}
 D_{\rm act}U(g)(Z)\pi(Z_s-Y_s)
   &=(D_Y U(f^t)(Y)-D_Z U(g)(Z))Y_s\\
   &\quad+\partial_t U(f^t)(Y)t_s-b_s\\
   &\quad-D_{\rm aux}U(g)(Z)(Z_s-Y_s)_{\rm aux}.
 \end{aligned}
\]
Since $|\pi(Z_s-Y_s)|\ge1$, increasing $C'$ if necessary we have
\[
  1\le Q^{C'}\{r^{40}(|Y_s|+|Z_s|+|t_s|)+|b_s|\}.
\]
Integration, using the polynomial bounds on the coordinate ranges
and $|b|\le r^{40}$, gives a cover by $Q^C$ balls of radius
$r^{30}$ for the active displacement after taking products.
The Diophantine condition on one active coordinate gives at most
one integer of size $2R$
per ball modulo the lattice. This proves the claim.

\subsection*{Extending a short interval of slow growth}

We record explicitly the one-variable estimate used for the
extension. Let $I$ be a transfer interval of integer length $n$
and use phases $x+t u(x)$, keeping $x$, $E$ and the vector $u(x)$
fixed. Normalize the logarithm of the norm by $n$ and subtract
$L(E)$, obtaining a subharmonic function $U(t)$. For real $t$,
$U\le Cn^{-c}$ by \eqref{jet:upper}. On a fixed strip its upper
bound is constant by bounded complex propagation, since $u$ is
uniformly bounded. The strip maximum principle on the two sides
of the real axis therefore gives
\begin{equation}\label{rul:upper}
              U(t)\le C(n^{-c}+|\operatorname{Im}t|).
\end{equation}
The principle on an infinite strip follows, for instance, by
subtracting a small positive multiple of a positive harmonic
function growing at both real ends on a slightly smaller strip.

Suppose $U\le-c_0$ on a measurable subset of length $l>0$ of
$[t_*-h,t_*+h]$, with $c_0>0$ fixed, $h$ small. On the disk of
radius $8h$ about $t_*$ put $M=C(n^{-c}+8h)$, an upper bound.
Then for $|t-t_*|\le 2h$,
\begin{equation}\label{rul:prop}
             U(t)\le M-\frac{c_1}{1+\log(4h/l)} .
\end{equation}
Choose a compact subset $A$ of the indicated set with
$|A|\ge l/2$ and let
\[
 \mathcal V(t)=\frac1{|A|}\int_A\log\frac{6h}{|t-s|}\dd s.
\]
This potential is continuous and harmonic off $A$. On the outer
circle $|t-s|\ge7h$ and hence $\mathcal V\le0$, whereas on the
smaller disk $\mathcal V\ge\log2$. Integrating the logarithmic
singularity over an interval of length $|A|$ centered at
$\operatorname{Re}t$, we obtain
$\mathcal V(t)\le1+\log(12h/|A|)\le C(1+\log(4h/l))$.
Thus $U-M+c_0\mathcal V/(C(1+\log(4h/l)))$ is nonpositive on
$A$ and on the outer circle. The maximum principle on the
complement of $A$ proves \eqref{rul:prop}.

Here is the amplification at a shorter scale. Use integer intervals
of length $n\ge R^{9/10}$ contained in $[-R,R]$. Suppose at a
retained real time that $U(t)\le-d_0$ with
$d_0\ge c_2/Q$ for a fixed $c_2>0$. Let
$S=\lfloor n Q^{-H}\rfloor$, where $H$ is sufficiently large in
terms of the list bound $\#\mathcal P_R\le Q^{C_2}$. There is a
center $j\in\mathcal P_R$ in the interval with a solution of norm
one there and norm at most two at all integer distances at most $S$.
Suppose to the contrary that no such center exists. Starting
with arbitrary real unit data at an integer nearest the midpoint,
increase the Cauchy norm until reaching an inner end strip of
width $S+1$. At a good site we take a step of length $K$ with
gain $\exp(K(L(E)-O(K^{-c})))$ by \eqref{goodstep}. At a bad
site without a $K$-peak we take a step of length at most $K$
with gain greater than two. At a remaining site the $K$-peak
belongs to the list and our supposition allows a step of length
at most $S$ with gain greater than two.

Since no site is visited twice, by Corollary~\ref{ret:sharp}
the steps of the second type have total length $O(n/K)$ and
those of the third type have total length at most $SQ^{C_2}$.
Thus the good steps have total length at least
$n/2-O(S+1+n/K+SQ^{C_2})$. Propagation to the nearer endpoint
costs at most $e^{C(S+1)}$. Denoting by $A_-,A_+$ the transfers
from the chosen integer to the two endpoints, we obtain
\[
 A_-^{\mathsf T}A_-+A_+^{\mathsf T}A_+
     \ge \exp\{n(L(E)-o(1/Q))\}\operatorname{Id}_2
\]
for $B$ sufficiently large and $H>C_2+3$. Since
$\det A_\pm=1$, as in Proposition~\ref{shadow:line} we have
\[
 \det(A_-^{\mathsf T}A_-+A_+^{\mathsf T}A_+)
     = 2+\|A_+ A_-^{-1}\|_{\rm HS}^2
     \le 2+2e^{2n(L(E)-d_0)}.
\]
This contradicts $d_0\ge c_2/Q$. We have thus obtained the
required center $j$. On $[j-S,j+S]$ the bounded data and the
uniform upper bounds for both halves imply $U(t)\le-c_0$ for
a fixed $c_0>0$ by \eqref{jet:split}, after decreasing $c_0$
if necessary.

Begin with $[-n_0,n_0]$, $n_0=\lfloor R/20\rfloor$.
On a real interval $0\le t\le R^{-C_3}$ we have $U(t)\le-c_0$.
For this initial assertion take the tracking selection at a much
larger dyadic length $M\asymp R^{C_4}$. The line identity
\eqref{rul:formal}, \eqref{jet:tail} and Taylor's theorem with
order $\lfloor M^{\nu_0/2}\rfloor$ on the ball in \eqref{jet:ball}
give a value within $e^{-M^{\nu_0/3}}$ of $E$ on that line out to
$M^{-C_5}$, exactly as in \eqref{jet:flat} for one direction.
Choose $C_4\nu_0/3>2$, then $C_3$ large. The growth test at that
value gives polynomial endpoint bounds up to $n_0$,
unchanged up to $o(1)$ on replacing the energy by $E$ by the ODE
estimate $e^{CR-M^{\nu_0/3}}$. Splitting the full transfer proves
the assertion.

Apply \eqref{rul:prop} first with $t_*=0$ and $h=c_3/Q$,
taking $c_3>0$ sufficiently small depending on $C_3$ and the
uniform constants. We get a deficit at least $c_4/Q$ on $[0,h]$.
At every retained time there the amplification just proved gives
a shorter interval of length $2S$ with deficit at least $c_0$.
Some one center works on a measurable subset of length at least
$c_5 Q^{-1-C_2}$ by the time exclusion and pigeonholing. Now apply
\eqref{rul:prop} to this new interval with
$h_1=c_6/\log Q$ in place of $h$, again taking $c_6$ small enough.
We get a deficit at least $c_7/\log Q$ on $[0,2h_1]$. From each
successive time interval $[a,a+h_1]$ of this size of deficit,
amplify and pigeonhole there, then apply \eqref{rul:prop} centered
at $a+h_1$ to obtain the same lower bound for the deficit on
$[a+h_1,a+2h_1]$ for the new transfer. The lengths retained for
pigeonholing exceed $c_5 Q^{-1-C_2}$ throughout and the omitted
time set is always the same. Choose $c_2$ small enough for both
deficit bounds.

To reach $2T$ we need $O(T\log Q)$ steps. Since each step
decreases the logarithm of the length by at most $O(\log Q)$,
the total loss is $O(T(\log Q)^2)=o(\log R)$. In particular
the procedure cannot reach a length below $R^{9/10}$ before
reaching time $2T$. Each new center lies in the preceding
interval and the new half-length is at most $Q^{-H}$ times
the preceding length, so the sum of the successive extensions
is $O(R Q^{-H})$. All the intervals stay in $[-R/5,R/5]$.
Applying the preceding argument at each integer $t\in[T,2T]$,
which is retained, we conclude that for some $|j|\le R/5$ there
is a $K$-peak at phase $x+t u(x)$ and energy $E$ satisfying
\eqref{rul:persist}. This holds at almost every sample on the
block for all sufficiently large dyadic $R$.

\subsection*{Averaging over the full output phase}

At every large $R$ retain samples satisfying the preceding
conclusions and the tracking and ball estimates at scales used
below, losing $o(1)$ mass. We specify further restrictions below
which also cost $o(1)$ mass. All phase measures on our compact
window are dominated by a constant times Haar measure.

Let $k\in[R/3,2R/3]\cap\Z$ and $t\in[T,2T]\cap\Z$. At a retained
sample let $y$ range in the ball of radius $r$ about
$X_t-k\omega$ modulo one in $\T^d$. In the corresponding lifts put
\[
          Y=y+k\omega\pmod{\Z^d},\qquad |Y-X_t|\le r,
          \qquad H(y)=f^t(Y).
\]
The time, source label and lift choices are included in the
notation $H$. All assignments are measurable by choosing ordered
labels and the local inverse in the ball of uniqueness supplied by
the inverse theorem. Ties in assigning a nearest eigenvalue are
settled by the smaller ordered index. All fixed derivatives of the source and inverse
charts on the indicated balls cost at most $Q^C$, by persistence
of the source on inverse powers of $K$, the fixed derivative
estimates there and \eqref{rul:regular}. By \eqref{rul:persist}
the point $Y+j\omega$ passes the growth test at an energy within
$r^{20}$ of $H(y)$ for some $|j|\le R/5$. The cutoffs of
Lemma~\ref{jet:thin} at length $K$ fit in the interior of $[0,R]$
about $j+k$. They give
\begin{equation}\label{rul:thick}
 \dist\big(H(y),\operatorname{spec} H^{\rm D}_{[0,R]}(y)\big)
                    \le r^{15}.
\end{equation}
Here $\sigma$ was taken smaller than the cutoff exponent.

We next compare any two predictions assigned to the same
eigenvalue. By \eqref{rul:thick}, their values at $y$ differ
by at most $2r^{15}$. All the regular inverse charts are included
by taking their defining equations with nonzero Jacobian and
decomposing into ordered regular branches. The number and the
complexities of the graphs, including all translations, are
polynomial in $R$. We can therefore apply the slicing estimate
successively to their pairwise differences at initial threshold
$2r^{15}$ with multiplier $R^{C'}$. For $C'$ sufficiently
large the exceptional volume is $O(R^{-4})$. At a remaining
$y$ the derivatives through order $m+5$ differ by at most
$2r^{15}R^{C'(m+5)}\le r^{12}$, since $K^\sigma\gg\log R$.
These are precisely the transported phase derivatives at the
corresponding points $Y$.

We write $\widehat x$ for the inverse image of $Y$ under the local
source map. We will need the recovery of $u_f(\widehat x)$ from
the transported jet at $Y$ to better accuracy than $r$. At $X_t$
the recovery identity, its derivatives through order three and
the other fixed-order identities from \eqref{rul:formal} hold to
accuracy $r^{100}$ by \eqref{jet:tail}. Since the discrepancies
have derivatives through order four bounded by $Q^C$ throughout
the ball, Taylor's theorem gives error $O(Q^C r^4)$ at $Y$.
We conclude for two observations assigned to the same eigenvalue
that the two recovered directions agree to $r^3$.
At the original sample points the transported jets agree through
order $m+4$ to $Q^C r$ by the derivative bounds. In particular
their original directions differ by $O(Q^C r)$ and their original
normals are parallel up to $O(Q^C r)$ after normalization and
choice of sign. If $t$ is the same, the original jets agree through
order $m+2$ to $Q^C r$ by inverse transport.

Give an observation $(x,E,k,t)$ at $y$ weight
\begin{equation}\label{rul:weight}
                 r^{-d}|\det(I+t Du_f(x))|\,\dd\nu(x,E).
\end{equation}
Here we restrict to $|Y-X_t|\le r$ and sum over $k,t$.
Integrating first in $y$, each ball has measure $|B(0,1)|r^d$
and the determinant is bounded from below on $[T,2T]$. Thus the
total mass before excluding $y$ is at least $cRT$.

We claim that the excluded $y$ cost $o(RT)$. Indeed fix $k,t$
and a source label. The integral over samples using this label
is bounded by the integral of the same nonnegative function
against the full phase marginal, which is dominated by Haar
measure up to a constant. By the area formula applied to
$x\mapsto X_t$, the factor $|\det(I+tDu_f(x))|$ cancels the
Jacobian of the inverse. The regular fiber multiplicity and the
number of labels are bounded by $Q^C$. Hence, summing over labels,
the density at $y$ for fixed $k,t$ is bounded by
$C Q^C r^{-d}|B(0,r)|\le Q^{C'}$. The total loss is therefore
at most $C RT Q^{C'}R^{-4}=o(RT)$.

We record a sharper estimate at an individual allowed $y$. Among
observations assigned to one eigenvalue and having the same $k,t$
and lift $Y$, the total weight is at most a constant independent
of $R$. Indeed the inverse centers $\widehat x=Y-t u_f(\widehat x)$
agree to $O(Tr^3)$ by the preceding recovery. The inverse derivative
matrices at $Y$ also agree up to $Q^C r$, since the formal inverse
transport is determined by the transported derivatives and the
Taylor errors at $Y$ have this bound. For clarity, the inverse map
is formally $Y\mapsto Y-t u_{f^t}(Y)$ and the derivatives of this
formula at $X_t$ are valid up to $r^{100}$. The matrix at one
chosen inverse center (denoted by $A_*^{-1}$) and its inverse
are bounded by $Q^C$. Taylor expansion of the inverse charts at
$Y$ now puts every original phase in the single ellipsoid
\[
                  \widehat x_*+ A_*^{-1} B(0,2r).
\]
Indeed the errors before applying $A_*$ are $O(Q^C r^2)$.
The determinant in \eqref{rul:weight} is at most $2|\det A_*|$
by the same estimates and the determinant margin. By the bounded
phase marginal, the weight of all these observations is at most
\[
 C r^{-d}|\det A_*|\,|A_*^{-1}B(0,2r)|\le C' .
\]
In particular the bound is independent of the number of source
labels with nearly equal values.

\subsection*{Comparing observations assigned to a single eigenvalue}

For any two such observations the active displacement
$\pi(Y_2-Y_1)$ belongs to a cover of $Q^C$ balls of radius $r^4$
independent of the samples, $k$ and $y$. In fact use the
displacement argument following \eqref{rul:persist} with the
two transported labels and times fixed from the $O(T)$ integer
choices. The first-order comparisons of the chosen components
hold at $Y_1,Y_2$ with error $r^{12}$ by the output exclusion.
The auxiliary derivatives there need a little attention. At
$X_t$ they are $O(r^{100})$ through every required fixed order.
Taylor expansion to order six on $|Y-X_t|\le r$ with derivative
cost $Q^C$ gives auxiliary errors below $r^6$. Thus the same
monotone selection and integration argument gives the asserted
cover, using threshold $r^6$ instead of $r^{40}$ and allowing
for polynomial factors. These covers use bounded phase lifts
of size $O(1+T)$, with no orbit indices in their definitions.

Consequently all possible vectors
\begin{equation}\label{rul:disp}
     p_{12}=\pi(Y_2-Y_1)=
          (k_2-k_1)\pi\omega-l,\qquad l\in\Z^q
\end{equation}
belong to one deterministic list with at most $Q^C$ entries.
Indeed each small ball allows at most one difference of integers
in the indicated range by the Diophantine condition and a unique
integer lift in that ball. If $p_{12}\ne0$, we have
$|p_{12}|\ge cR^{-A}$ with a fixed constant $c>0$.

For all unit directions $e'$ of nonzero vectors on that list,
require at the original samples that
\begin{equation}\label{rul:angle}
                   |\pi v_x\cdot e'|\ge Q^{-C_7}.
\end{equation}
This costs a summable phase exception over dyadic $R$. Indeed
apply Lemma~\ref{jet:small} to
$e'\cdot\nabla_{\rm act} f$ through order $m$ with a sufficiently
large power of $Q$ as multiplier, with initial threshold
$2Q^{-C_7}$. The counts and degrees, including the deterministic
list, are polynomial in $Q$. Choosing $C_7$ large after the
multiplier would force $D_{\rm act}U_m(F)e'$ to be small if the
inequality failed, a contradiction to the uniform lower bound.
We use the same letter $Q$ for $\log R$ throughout, so inverse
powers of arbitrarily large exponent are summable along these
dyadic scales.

Partition the observations by the original phase in cubes of side
$Q^{-\delta}$ on fixed lifts (with $0<d\delta<1/12$) and by their
original tracking selection $f_L$ at dyadic length
$L\asymp Q^\eta$, $\eta>0$ sufficiently small. There are at most
$Q^{d\delta} L^{C_8}$ groups up to a constant. Here $C_8$ is
fixed by the growth tests. Choose $\eta C_8<1/12$.
For two samples in one group the segment between their original
phases $x,z$ is in the ball of persistence of the same short
label with the derivative bounds of \eqref{jet:ball}. We take
$\eta$ small enough for this and the further fixed bounds below.
We write $F_x,F_z$ for their two limiting jets at their respective
energies, which may differ. The energies themselves differ by at
most $Q^C r$ by the common assignment, \eqref{jet:tail} and the
inverse chart bounds.

We next show that all observations in one group assigned to the
same eigenvalue have the same time. For this purpose we first
prove that for any fixed $M$ and sufficiently small $\eta$
depending on $M$,
\begin{equation}\label{rul:tangent}
              |v_x\cdot(z-x)|\le Q^{-M}.
\end{equation}
For this step use the local inverse graph of $f_L$ in coordinate
$i$ and the same partial Legendre coordinates $(s,w,c)$ as at
the start of the proof, adjoining the auxiliary coordinates $b$
unchanged. Thus $s=f_L$, $w$ is the selected block of level
slopes, $c$ consists of the remaining active coordinates apart
from $i$ and the selected block and $b$ consists of the auxiliary
coordinates. The needed inverses exist because $|(v_x)_i|$ and
the least singular value of the chosen $h_{aa}$ are bounded below
on the block. In particular $w$ consists of ratios of phase
derivatives with common denominator $\partial_i f_L$, with the
appropriate minus sign. The two samples have $s,w$ agreeing up
to $e^{-L^{c_8}}$ for some $c_8>0$, by the parallel normal
comparison, the energy comparison and \eqref{jet:tail}.
Here the sign of a normalized normal does not affect the ratios.

Choose an integer $N$ with $N\delta>2M+10$. On phase and
parameter balls of radius $L^{-C_N}$ all these maps and inverses
exist with derivatives through order $N+1$ bounded by $L^{C_N}$,
increasing $C_N$ if necessary. Indeed this follows by shrinking
the ball of \eqref{jet:ball}, comparison of the first derivatives
to their invertible values at the sample and implicit
differentiation. Take $\eta$ sufficiently small that
$L^{2C_N}\le Q^{\delta/4}$ and that the two points belong to
these same inverse charts. In the inverse parametrization at
the first sample every derivative of positive order in $(c,b)$
alone, after taking the scalar product with $v_x$, is at most
$e^{-L^{c_9}}$ through order $N$ for some $c_9>0$. In fact the
active part of the formal parametrization is affine in $c$ and independent of $b$, the auxiliary coordinates equal $b$ and
its first columns in these variables are tangent to the level.
By \eqref{jet:tail} and implicit differentiation through the
fixed order $N$, the same scalar products for the finite
selection are at most $e^{-L^{c_9}}$. Taylor expansion in
$(c,b)$, followed by the comparison in $(s,w)$, gives
\[
 |v_x\cdot(z-x)|\le C_N L^{C_N}\left(
 e^{-L^{c_8}}+e^{-L^{c_9}}+Q^{-(N+1)\delta}\right)
 \le Q^{-M},
\]
by $N\delta>2M+10$ and $L^{2C_N}\le Q^{\delta/4}$. This proves
\eqref{rul:tangent}.

Apply this with $M>C_7+4$. The directions $u_f(x)$ and $u_f(z)$
at the two original points agree to $O(Q^C r)$ and the first
is perpendicular to $v_x$ up to $r^{100}$. Therefore
\[
       |\pi v_x\cdot p_{12}|\le Q^{-M}+O(Q^C r)
\]
by the definition of $Y_1,Y_2$. If $p_{12}\ne0$, dividing by
the lower bound in \eqref{rul:angle} gives
$|p_{12}|\le Q^{C_7-M}+O(Q^Cr)=o(1)$. On the other hand the
chosen active component of each direction field is identically
one. In this component $p_{12}$ equals $t_2-t_1+O(Q^{-\delta})$.
Thus $|t_2-t_1|=o(1)$ also when $p_{12}=0$. Since the times
are integers, $t_1=t_2$. It follows that
\begin{equation}\label{rul:same}
       \pi(z-x)=p_{12}+O(Q^C r),\qquad
       |U_{m+2}(F_x)-U_{m+2}(F_z)|\le Q^C r ,
\end{equation}
where the jets in the second expression are evaluated at their
own origins. The second estimate uses inverse transport at the
common time.

It follows that for some $a_0>0$,
\begin{equation}\label{rul:short}
                  |\pi(z-x)|\le e^{-Q^{a_0}} .
\end{equation}
To check this, let $x^\dagger$ have the active coordinates of $x$
and the auxiliary coordinates of $z$. On the segment from $x$ to
$x^\dagger$ Taylor expansion of $U_m(f_L)$ at $x$ through order
$\lfloor L^{\nu_0/2}/2\rfloor$ gives
$|U_m(f_L)(x^\dagger)-U_m(f_L)(x)|\le e^{-L^{c_{10}}}$ for some
$c_{10}>0$. Every positive-order coefficient in the expansion
is small by \eqref{jet:tail}, because its limiting derivative
contains an auxiliary index. The remainder bound follows from
\eqref{jet:ball} and $L^C Q^{-\delta}\le Q^{-\delta/2}$ for
the derivative exponent there, by decreasing $\eta$.
The active derivative matrix of $U_m(f_L)$ is bounded below at
$x$ and differs from this matrix by $o(1)$ throughout the small
phase cube, by fixed-order bounds. Comparison to this linear
map on the segment from $x^\dagger$ to $z$ gives a lower bound
$c|\pi(z-x)|$ for the corresponding change of $U_m(f_L)$.
Equation~\eqref{rul:same} and \eqref{jet:tail} give
\eqref{rul:short}, decreasing the exponent.

\subsection*{Adjusting the active coordinates}

Fix one observation in a group and denote its phase and energy
by $x_*,E_*$. For each observation $i$ (including the reference) in that group
write $x_i,E_i,f_i$ for its original phase, energy and $K$-label.
The index $i$ here numbers observations. Let $d_i$ have active
coordinates $\pi(x_*-x_i)$ and auxiliary coordinates zero and put
\[
                z_i=x_i+d_i,\qquad e_i=f_i(z_i).
\]
These values belong to their growth tests by \eqref{rul:short}
and persistence. Uniformly,
\begin{equation}\label{rul:adjusted}
             |e_i-E_*|\le e^{-Q^{a_0}/2}.
\end{equation}
This follows from the energy comparison and the derivative bounds
at $K$. We claim that for observations with different $k$,
\begin{equation}\label{rul:sep}
                  |e_i-e_j|\ge R^{-A-1}.
\end{equation}

For this comparison we need higher derivatives of the two labels.
The full phase difference $x_j-x_i$ equals
$(k_j-k_i)\omega$ modulo the lattice to within $Q^C r$ by the
common time and the direction comparison. By \eqref{rul:disp}
the possible integers $k_j-k_i$ are in a deterministic list of
polynomial size in $Q$. At the exact translate of $x_i$ the
second label still persists and the values differ by at most
$r^{1/2}$. On the source phases impose the small-value derivative
estimate for every pair of $K$-labels at these translates with
this initial threshold and multiplier $Q^{C_{11}}$, successively
through order $N_1=\lceil Q^2\rceil$. The degrees and number of
the derivatives are polynomial in $K$ as in the proof of
\eqref{jet:ball}. Thus a sufficiently large fixed multiplier
exponent gives summable phase losses over dyadic $R$. The condition
$B\sigma>10$ implies $N_1\log Q=o(K^\sigma)$. Moving back from
the exact translate to the other sample with \eqref{jet:ball},
the derivative differences through order $N_1$ are at most
$r^{1/4}$. In these steps the phase exclusions are taken at each
original sample, independently of the other samples, before
performing the count.

By Taylor expansion at $x_i,x_j$ with the same offset $d_j$,
\[
          |f_i(x_i+d_j)-f_j(x_j+d_j)|\le r^{1/5}+e^{-Q^2}.
\]
Indeed the derivative differences give the first bound and the
two remainders cost at most $C(Q^C e^{-Q^{a_0}})^{N_1}$.
Now $d_i-d_j$ has active coordinates $p_{ij}+O(Q^C r)$
in the order of \eqref{rul:same}. For distinct $k$ its length
is at least $cR^{-A}/2$. Its unit direction differs from the
corresponding listed direction by at most $O(R^A Q^C r)$.
On the short segment between $x_i+d_i$ and $x_i+d_j$ the derivative
of $f_i$ in this direction has constant sign and modulus at least
$Q^{-C_7}/2$ by \eqref{rul:angle}, \eqref{jet:tail},
\eqref{rul:short} and the second derivative bounds on the
$K$-ball. Integrating and using the Taylor comparison, we obtain
\[
 |e_i-e_j|\ge \tfrac{c}{4}Q^{-C_7}R^{-A}
                  -r^{1/5}-e^{-Q^2}\ge R^{-A-1},
\]
since $Q=\log R$ and $K^\sigma\gg Q^2$. This proves
\eqref{rul:sep}.

We next produce transfer deficits at the \emph{common} phase $x_*$.
Let $n=\lfloor Q^3\rfloor$. The vector $z_i-x_*$ is purely
auxiliary and has length at most $C Q^{-\delta}$. In a ball of
radius $K^{-C_{12}}$ about $x_i$, with $C_{12}$ sufficiently large,
the values of $f_i$ at any two points with the same active
coordinates differ by at most $e^{-K^{c_{12}}}$ for a fixed
$c_{12}>\sigma$. Indeed expand about $x_i$ to order
$\lfloor K^{\nu_0/2}/2\rfloor$. All Taylor monomials carrying an
auxiliary variable have small derivatives by \eqref{jet:tail}.
The remainders have the asserted bound by \eqref{jet:ball}.
One can take $c_{12}=\nu_0/4$ by having chosen $\sigma<\nu_0/4$.
The point $z_i$ lies in the concentric half ball by
\eqref{rul:short}. On the line from $z_i$ toward $x_*$, out to
distance $K^{-C_{12}}/2$, the tracking solutions at these values
therefore have polynomial endpoint bounds at $\pm n$ even after
changing their energy to $e_i$, since $n\ll K^{c_{12}}$.
By splitting we have a fixed positive deficit for the transfer
on $[-n,n]$ along this short segment. When $z_i=x_*$ this already
suffices. Otherwise apply \eqref{rul:prop} with a unit direction
and $h=c_{13}/\log Q$ centered at $z_i$. Since the seed length
is at least a fixed inverse power of $Q$, a sufficiently small
$c_{13}>0$ gives
\begin{equation}\label{rul:second}
        (2n)^{-1}\log\|M_{[-n,n]}(x_*,e_i)\|
                     \le L(e_i)-c_{14}/\log Q .
\end{equation}
Here $|z_i-x_*|=o(1/\log Q)$ and all energies remain in the
fixed enlarged positive window.

\subsection*{A common set of cells for the adjusted energies}

We include the counting argument at this shorter scale since only
the active derivatives have full rank. We set $l$ equal to the first
dyadic integer above $(\log Q)^{B_1}$, with $B_1$ sufficiently
large. The following phase estimates can be imposed off a set of
measure $o(1)$ for each $R$. They are imposed on all original
samples, so in particular at whichever phase $x_*$ is used as a
reference. No summability in $R$ is required for the present
averaging argument.

At $x_*$ use the tracking $l$-label $f_*$ for $E_*$.
For every $|j|\le 2n$ compare all such input labels to all
$S_l^{2,0}$ selections at $x_*+j\omega$. By Lemma~\ref{jet:small}
with large polynomial multipliers in $Q$, a value agreement to
$e^{-l^{a_1}}$ implies agreement through order $m+1$ to
$e^{-l^{a_1}/2}$, off $o(1)$ phase measure. Here $a_1>0$ is
smaller than the common thin-fiber and tail exponents and
$B_1a_1>2$. The initial threshold holds at every site admitting
an $l$-peak at any $e_i$, by \eqref{rul:adjusted} and the
thin-fiber estimates. The active rank bound for $U_m(f_*)$
holds there at the source and the source auxiliary derivatives
of $U_m(f_*)$ are at most $e^{-l^{a_1}}$ by \eqref{jet:tail}.
The translated labels inherit these bounds with a fixed loss in
rank margin and an error at most $2e^{-l^{a_1}/2}$ in the
auxiliary derivatives. Apply the projected displacement argument
following \eqref{rul:persist} to the two unshifted $l$-families
with no time parameter. All possible active displacements are
covered by $l^C$ balls of radius $e^{-l^{a_1}/3}$. Each ball
allows at most one integer $|j|\le2n$ by the Diophantine condition.
Thus a common set $\mathcal C$ of at most $(\log Q)^{C_{15}}$
sites contains all those peaks for all the adjusted energies.

Choose $S=\lfloor n/(\log Q)^{C_{15}+5}\rfloor$.
The amplification proof applied to \eqref{rul:second}, with
$l$ as the short length and $\mathcal C$ as the list, produces
a site $j_i\in\mathcal C\cap[-n,n]$ with real data of norm one
there and bounded by two out to integer distance $S$ at $e_i$.
Here $B_1$ is also taken large enough that the losses from
Corollary~\ref{ret:sharp} and \eqref{goodstep} are $o(1/\log Q)$.
For each such solution, at every $|k-j_i|\le 3S/4$ one has
\begin{equation}\label{rul:local}
   \|Y(k)\|\le 2\exp\left(-\frac{\log 2}{l}
            \min\{\dist(k,\mathcal C), S/5\}\right).
\end{equation}
Indeed increase by a factor greater than two in at most $l$
steps at every point outside $\mathcal C$, stopping at the
list or at the inner end strips of width $l$. The resulting
number of increases has the indicated lower bound.

Choose a cut in each of the two distance ranges $[S/2,3S/4]$
about $j_i$ at distance at least
$S/(100(1+\#\mathcal C))$ from $\mathcal C$. By \eqref{rul:local}
the unit-strip cutoff errors are at most $e^{-Q^2}$, since $S/l$ divided by the list
size exceeds $Q^{5/2}$ eventually. Cut off the solution in
these strips and regard it as a vector for the common Dirichlet
problem at $x_*$ on $[-2n,2n]$. Its norm is bounded below by
unit observability. After normalization it has residual at most
$C e^{-Q^2}$ and squared mass $1-o(1)$ on the common union of
cells with initial index within $l^2+2$ of $\mathcal C$.
The mass statement follows by summing \eqref{rul:local} and using
bounded unit propagation, since $l\gg\log n$. This union has
length at most $(\log Q)^C$.

Choose one observation for each distinct $k$. By \eqref{rul:sep}
the spectral intervals of radius $R^{-A-1}/3$ about the
corresponding adjusted energies are disjoint. Projection onto
these intervals changes the normalized cutoffs in norm by at most
$CR^{A+1}e^{-Q^2}=o(1)$. Thus their normalized projections
$\varphi_k$ are orthonormal and each has squared mass at least
$1/2$ on the common union, say $A_{\mathcal C}$. As in the
proof of Lemma~\ref{cur:cmp:energy}, the form bound on their
span and the one-dimensional Sobolev inequality after zero
extension imply $\sum_k|\varphi_k(t)|^2\le C_h^2$. Consequently
\[
 \tfrac12\#\{k\}\le\int_{A_{\mathcal C}}\sum_k
            |\varphi_k(t)|^2\dd t
 \le C_h^2 |A_{\mathcal C}|\le(\log Q)^C .
\]

The integer time is fixed within the group. For a given $k$ the
lift $Y$ is also unique there, since the original points are
$o(1)$ apart and their directions agree up to $O(Q^C r)$.
The constant weight bound after \eqref{rul:weight} therefore
bounds the weight in this group by $(\log Q)^C$. There are
$O(R)$ eigenvalues in the enlarged energy window and at most
$C Q^{d\delta}L^{C_8}$ groups per eigenvalue. Thus the weight
at each allowed $y$ is at most
\[
                C R Q^{d\delta}L^{C_8}(\log Q)^C=o(RT).
\]
Indeed $d\delta+\eta C_8<1/6$ while $T=Q^{1/3}$. All the
additional restrictions in this count were imposed on the
original samples before averaging and removed only $o(1)$
mass. Integrating the upper bound in $y$ therefore contradicts
the lower bound $cRT$. This completes the proof of
Theorem~\ref{rul:theorem}.

\section{Integer directions of a flat energy series}\label{ws:sec}

Allow $W_x$ of \S\ref{pair:sec} to depend on the sample.
Every coefficient of the formal gradient belongs to $V_x=W_x^\perp$.
Thus $F_{x,E}$ is formally independent of $W_x$.
We set $\beta=(1,\omega)$, $P(j,l)=j\omega-l$ as before.
We obtain integer directions approximating $W_x$ at selected
scales. We give a sufficient condition for these directions to
generate one fixed rational subspace of space-time. The argument
will not assume this condition in the approximation result.

\subsection{Two simultaneous separations}
We write $\Pi$ for orthogonal projection onto $V=W^\perp$, where
$\dim W=b<d$. Use $Q=2^i$, $R=2^Q$. Fix $0<\theta<1/20$,
$a>0$, $D>1$. Call a scale admissible for $W$ if the following
hold for every $n=(j,l)\in\Z^{d+1}\setminus\{0\}$, with $C_0$ chosen below.
\begin{align}
 |n|\le R^2,\quad |\Pi Pn|\le e^{-Q^{C_0}}
      &\ \Longrightarrow\ |Pn|>e^{-Q^\theta},
                                      \label{ws:long}\\
 |n|\le Q^D,\quad |\Pi Pn|\le e^{-(\log Q)^2}
      &\ \Longrightarrow\ |Pn|>Q^{-a}. \label{ws:short}
\end{align}
For suitable $C_0$ and an integer $M>1$, every sufficiently large
$i$ has an admissible scale among
$Q,Q^M,\dots,Q^{M^{2d}}$, uniformly in $W$.

We first show that if $n_1,\ldots,n_s\in\Z^{d+1}$ are
linearly independent, $s\le d$ and $|n_i|\le H$, then
\begin{equation}\label{ws:wedge}
              |Pn_1\wedge\cdots\wedge Pn_s|\ge c' H^{-dA}.
\end{equation}
Indeed choose $s$ rows on which the columns $n_1,\ldots,n_s$
have a nonzero minor. Adjoin another row and the column $\beta$.
Expanding in the last column, the resulting determinant is a
nonzero integral linear form on $\beta$ of height at most $CH^d$.
By \eqref{fm:dc} its modulus is at least $c'H^{-dA}$. Subtracting
from each $n_i$ its first coordinate times $\beta$ replaces it
by $(0,-Pn_i)$, proving \eqref{ws:wedge}. On the span of the
$n_i$ the product of the singular values of $P$ is the quotient
of the two wedge norms. Thus the least singular value is at least
$c'H^{-d(A+1)}$, since the other singular values are at most
$\|P\|$.

Choose $M$ with $M\theta>2$ and $Ma>2Dd(A+1)$. If all $2d+1$
scales failed, the same implication would fail at $b+1$ of them.
For successive such scales $Q',Q''$ we have $Q''\ge(Q')^M$.
The corresponding upper bound on the new projection is
$e^{-(Q'')^\theta}$ in the long test and $(Q'')^{-a}$ in the
short test. In either case it is smaller than the preceding
least singular value bound, with $H=2^{2Q'}$ and $H=(Q')^D$,
respectively. Since a nonzero integer vector has length at least
one, each new vector is independent of its predecessors.

On the other hand all $b+1$ projections have norm at most one.
Expanding their wedge about the $b$-dimensional space $W$ gives
an upper bound $C e^{-Q^{C_0}}$ in the long test and
$C e^{-(\log Q)^2}$ in the short test. By \eqref{ws:wedge}
the respective lower bounds are $\exp(-C Q^{M^{2d}})$ and
$\exp(-C D M^{2d}\log Q)$ for sufficiently large $Q$.
Choosing $C_0>2M^{2d}$ gives a contradiction in both cases.

\subsection{Local coordinates and projected displacements}
Restrict to fixed growth bounds, compact windows and
$b=\dim W_x>0$. Choose a finite list of derivatives
$U(F)=(\partial^{\alpha_i}F)_{1\le i\le d-b}$ whose gradient rows
form a basis of $V_x$, with fixed bounds on the entries and
on the inverse of a chosen square minor. These are countable
choices. Let $B_x:\R^b\to W_x$ describe the kernel of this
row matrix, using the remaining coordinates as free coordinates.
Thus the corresponding rows of $B_x$ form the identity. Both
$B_x$ and $\Pi_x$ are rational functions of the gradient rows
with denominators bounded away from zero. In the formal series
ring these rows are obtained from their values at zero by left
multiplication by an invertible matrix of series. Indeed each
coefficient belongs to the same $V_x$ and the constant matrix
of this change of basis is the identity. Hence the formal kernel
and orthogonal projection are constant. For a tracking selection
$f$ denote the corresponding expressions by $B_f,\Pi_f$.
By \eqref{jet:tail} their values and derivatives through every
fixed order agree at the sample with those of the constant
matrices up to stretched exponentially small errors.

Here is a projected displacement estimate. Use charts
of polynomial complexity in $K$ for $f,g$ in independent
variables $X,Z$ in bounded lifts. Impose
\[
 |U(f)(X)-U(g)(Z)|+\|DU(f)(X)-DU(g)(Z)\|
                 +\|D\Pi_f(X)\|\le\epsilon
\]
and the stated bounds on the rows and minor with a factor two
margin. Then $\Pi_f(X)(Z-X)$ is covered by $K^C$ balls of radius
$K^C\epsilon$, independently of the observations. To prove this
we project onto one coordinate of $\Pi_f(X)(Z-X)$ and use a
semialgebraic section on each interval of the projection as in
the proof following \eqref{rul:persist}. Taking this coordinate
as parameter, denote $w=U(f)(X)-U(g)(Z)$. Since
\[
 DU(f)(X)(\dot Z-\dot X)
      =(DU(f)(X)-DU(g)(Z))\dot Z-\dot w
\]
and $DU(f)(X)$ is bounded below on the range of $\Pi_f(X)$,
we obtain by differentiating the projected coordinate
\[
 1\le C\big(\epsilon|\dot X|+|\Pi_f(\dot Z-\dot X)|\big)
      \le C'\big(\epsilon(|\dot X|+|\dot Z|)+|\dot w|\big).
\]
The coordinate ranges are bounded and $|w|\le\epsilon$.
Integrating over the monotonicity intervals and taking products
proves the covering assertion. If $U(f),\Pi_f$ also depend on
parameters with partial derivatives bounded by $\epsilon$, the
same proof adds $\epsilon$ times the total variations of these
parameters inside the integrated bound. Lifts of polynomial size
incur only a polynomial loss.

\subsection{The scale choices}
Fix $\delta=1/4$, $T=\lfloor Q^\delta\rfloor$, $a>0$ with
$(5d+5)a<\delta/2$ and $0<\theta<\min(a/20,1/20)$.
We write $\eta=e^{-Q^2}$ and choose a small fixed $\zeta>0$ as
in Proposition~\ref{shadow:line}. Use a common exponent $\nu_0>0$
for \eqref{jet:tail}, Lemma~\ref{jet:thin} and the good-cut
residual estimates there, decreasing it for the fixed test
enlargements below. Choose $S$ a sufficiently large fixed power
of $Q$ for the following implication. A normalized deficit
$L(E)-(2S)^{-1}\log\|M_{[-S,S]}\|\ge Q^{-4\theta}$
gives a unit vector supported in $[-S,S]$ with residual
$\le\eta^4$ for the Dirichlet problem. Indeed the path proof of
Proposition~\ref{shadow:line} without a peak of radius
$\lfloor S^\zeta\rfloor$ bounds the deficit by
$O(S^{-c})$ for a fixed $c>0$, by \eqref{goodstep} and the
bounds on the length of the bad steps and endpoint strips.
A peak so obtained admits the interior cutoff of
Lemma~\ref{jet:thin}. It suffices to take $S^{-c}=o(Q^{-4\theta})$
and $S^{\zeta\nu_0}\gg Q^2$. Choose $C_1>20$ with $Q^{C_1}\gg S^2$
and put $\lambda=e^{-Q^{C_1}}$. Next choose $N$, a fixed power
of $Q$, large enough that a transfer deficit of a fixed positive
fraction on $[-N,N]$ gives a peak inside this interval of radius
$N^\zeta$ and this peak gives a unit vector with residual
$\le\lambda^4$ supported there. Use the same path argument and cutoff.
Choose dyadic $K_1$ comparable to a sufficiently large power of $Q$
that $K_1^{\nu_0/4}\gg N+Q^{2C_1}$. Now take $D$ so
large that $Q^D\gg(N+S+T)^2$ and choose $M,C_0$ in the arithmetic
lemma. Round length powers up to dyadic lengths. Finally take $K$
of order $Q^B$ with $B$ sufficiently large relative to all the
preceding constants. Take a fixed $C_3$ greater than ten times
$C_0+C_1+D$ and the power defining $K_1$, then $C_2>10C_3$,
before choosing $B$.

\begin{theorem}\label{ws:main}
On each of the countably many sample sets specified above, at
$\nu$-almost every sample $(x,E)$ the following holds at every
sufficiently large scale $Q=2^i$ admissible for $W_x$.
There are $b=\dim W_x$ independent vectors $n_j\in\Z^{d+1}$
with
\begin{equation}\label{ws:approx}
           |n_j|\le R^2,\qquad
           |\Pi_x Pn_j|\le \exp(-Q^{7/5}),\qquad R=2^Q .
\end{equation}
In particular, at almost every such sample for which every
sufficiently large dyadic $Q$ is admissible,
\begin{equation}\label{ws:rational}
 W_x=P H_x,\qquad
 H_x=\operatorname{span}_{\R}\{n\in\Z^{d+1}:Pn\in W_x\},
 \qquad \dim H_x=b .
\end{equation}
The assertion for $b=0$ holds without assumptions on the scales.
\end{theorem}
Admissibility infinitely often follows from the arithmetic argument
above. It does not by itself give the consecutive scales required
in the last assertion.

\subsection{Transport and comparison at the output phase}

\paragraph{Scale hierarchy guide.}
With the choices above we have $1\ll T\ll S\ll N\ll K_1\ll
K\ll R$, where each ratio of successive quantities tends to
zero. The integer parameters range up to $T$. We use lengths
$S,N$ to construct quasimodes with errors $\eta^4,\lambda^4$,
respectively, $K_1$ to compare the adjusted energies and $K$ to
transport the jets. The common output interval has length $R$.

We first show that at every sufficiently large admissible scale
for $W_x$ and for each $u\in[1,T]^b\cap\Z^b$ there is a peak
of radius $K$ at some $|j|\le R/5$ for phase $x+B_xu$ and
energy $E$. Moreover, for any prescribed $C_2$ we can take $B$
large enough so that the tracking label at the peak agrees with
$F_{x,E}$ through order $Q^{C_2}$ up to $e^{-Q^{C_2}}$. Fixed
orders suffice to produce the peak. We need the higher orders
when comparing the labels at integer parameters. Both assertions
are understood eventually at almost every sample of the indicated
set.

We follow the proof of \eqref{rul:prop} and the argument after
it, taking direction $B_xu/T$ and $0\le t\le T$. Let $f=f_K$
and $X=x+tB_f(x)u/T$. We first compare this map at the sample
with translation by $tB_xu/T$. In an orthonormal basis adapted
to $V_x\oplus W_x$ we may write $DU(f)=(A_1,A_2)$, where
$A_1$ is invertible with bounded inverse. Every derivative of
$A_2$ through order $2Q^{C_2}$ is at most $Ce^{-K^{\nu_0}/2}$
by \eqref{jet:tail}, since $DU(F_{x,E})$ annihilates $W_x$
coefficientwise. The kernel is the graph of $-A_1^{-1}A_2$.
Derivatives of the inverse matrices, changes of basis of the kernel
and composition with the inverse transport through order $q$
cost at most $\exp(C q^3\log K)$ for $q\le 2Q^{C_2}$.
For example use normalized Taylor coefficients, solving successively
for the coefficients at each total degree by the fixed inverse
linear part. In products the sum of degrees is at most $q$ and
the number of ordered monomials at a step is $\le(Cq)^{Cq}$.
Equivalently the truncated input polynomials have bounded
coefficients of order $j$ by $K^{C(j+1)}$ from \eqref{jet:ball}
and admit analytic inverse maps on balls of inverse-power radii,
by contraction and the uniform linear bound. The same product
estimate applies to the difference with the constant translation.
Since $Q^{3C_2}\log K=o(K^{\nu_0})$ for $B$ sufficiently
large, these losses are absorbed in the initial accuracy.
Consequently the derivative of the transformation is exponentially
close to the identity and the inverse transport of $f$ at $X$
has the jet of $F_{x,E}$ up to the asserted error.

At fixed $t$ compare $f(x)$ to all peak labels at $X+j\omega$,
$|j|\le R$. The chart exclusions in the proof of
\eqref{rul:persist} apply, with the present Jacobian bounded below
by $1/2$. Use the derivative slicing on the differences with
multipliers $R^C$, through order $2Q^{C_2}$, at an initial
threshold $e^{-K^{\nu_0}/4}$ after decreasing $\nu_0$ if necessary.
The change from $B_x$ to $B_f(x)$ at a peak is harmless by
persistence on balls of radius $R^{-C}$ with bounds $R^{Cj}$
on derivatives of order $j$. Such bounds follow from the same
successive tests as in \eqref{jet:ball}, using multipliers $R^C$.
The descriptions retain polynomial complexity even through
these orders. The initial graphs have a fixed number of variables
and the rational implicit differentiation formulas increase degrees
by at most a polynomial in the order, as for Lemma~\ref{jet:small}.
One may differentiate directly in $x$, in the fixed two root
variables for $f$ and the peak label and then undo the linear
part of the transport. Thus the asserted accuracy follows after
summing $O(R^{-5})$ phase losses, including the integer $u$.
For the real times omit length at most $Q^{-8}$ by Fubini and
Chebyshev, as in the proof of \eqref{rul:persist}. The actual
endpoint $t=T$ is tested separately.

We claim that for fixed $x,u$ there are at most
$\exp(C Q^\theta)$ possible sites over all retained times.
Indeed we apply the projected displacement estimate to the two
unshifted families. For the actual peak the displacement in bounded lifts is
$Pn+B_x t u/T$ for $n=(j,l)$ with $|Pn|\le C(1+T)$.
Replacing $B_x$ by $B_f(x)$ changes the displacement by at
most $Ce^{-Q^{C_2}}$. The second summand $B_xtu/T$ is
annihilated by $\Pi_x$. The replacement
of $\Pi_f$ by $\Pi_x$ costs at most
$C(1+T)e^{-Q^{C_2}}$. Choosing $C_2>C_0+2$, we cover $\Pi_x Pn$
by $Q^C$ balls of radius at most $e^{-2Q^{C_0}}$. For any two
different vectors in one ball their difference has norm at most
$R^2$ and projected image of norm at most $e^{-Q^{C_0}}$.
By \eqref{ws:long} the corresponding $Pn$ are separated by
$e^{-Q^\theta}$. Packing in a ball of radius $C(1+T)$ gives
the bound $Q^C(C(1+T)e^{Q^\theta})^d\le\exp(C'Q^\theta)$.

We now repeat the amplification following \eqref{rul:prop} with
half-length $\lfloor n e^{-C''Q^\theta}\rfloor$, where
$C''>C'+2$. The total length lost at the listed peaks is then
at most $ne^{-2Q^\theta}=o(n/Q)$. After the first extension to
time $c/Q$, a single center works on a set of length at least
$e^{-C'''Q^\theta}$ by the preceding count. Hence
\eqref{rul:prop} permits a time step $h_1=c'Q^{-\theta}$ with
deficit $c''Q^{-\theta}$ for small positive constants $c',c''$.
There are $O(TQ^\theta)$ steps, each costing $O(Q^\theta)$ in
the logarithm of the interval length. Since
$\delta+2\theta<1$, the total cost $O(TQ^{2\theta})$ is $o(Q)$.
The endpoint $t=T$ was retained separately, proving the claim
about transport.

\paragraph{Persistence at the transported peaks.}
The bound on the number of possible sites can be made independent
of the sample on the admissible set. Partition the original phases
into cubes of side $K^{-C}$ for a sufficiently large fixed $C$
and by their choice of $K$-label. The total number of pieces is
polynomial in $Q$. Use the samples satisfying \eqref{jet:tail}
and \eqref{jet:ball} at this scale. In one such piece the
projections $\Pi_x$ differ by at most $e^{-Q^{C_2}/2}$.
Indeed expand the rows of $DU(f)$ at one point to order
$\lfloor K^{\nu_0/3}\rfloor$ along the segment to the second.
Their components on the first kernel have all these derivatives
bounded by $C e^{-K^{\nu_0}/2}$, using \eqref{jet:tail}.
The remainder is bounded by
$(K^{C'-C})^{\lfloor K^{\nu_0/3}\rfloor}$ after increasing $C'$,
by \eqref{jet:ball}. The rows at the second point have the
fixed rank margin, proving the assertion by the matrix formulas
for orthogonal projection. The source labels persist throughout
the cubes by the choice of $C$.

In each nonempty piece containing admissible samples fix one
such sample and use its projection in the preceding displacement
cover. This costs at most $O((1+T)e^{-Q^{C_2}/2})$ in the radius.
The same packing by \eqref{ws:long} applies to this representative.
Taking the union gives a deterministic list of at most
$\exp(C Q^\theta)$ sites over all the pieces. The cover used
only the unshifted labels, the sample restrictions just specified
and arithmetic admissibility. Thus it may be fixed before any
exceptional sets in the next paragraph.

At the endpoint $t=T$ use the improved list to impose the
following conditions on the labels $g$ at $X+j\omega$ for all
$u$ and all listed $j$. We set
\[
                     h_0=\exp(-Q^{3\theta}).
\]
The labels persist throughout a ball of radius $10h_0$ and obey
\begin{equation}\label{ws:gball}
      |\partial^\alpha g|\le C\exp(Q^{2\theta}|\alpha|),
                          \qquad |\alpha|\le K ,
\end{equation}
there. Indeed we apply the proof of \eqref{jet:ball} with
multiplier $\exp(Q^{2\theta})$ and neighborhood radius $10h_0$.
For each translate the boundary and derivative exclusions cost
at most $K^C(10h_0+e^{-Q^{2\theta}})$. Pulling back by
$x\mapsto X$ on the regular charts and summing over $u$ and
the improved list, the total cost is at most
\[
 Q^C\exp(CQ^\theta)(10e^{-Q^{3\theta}}+e^{-Q^{2\theta}}),
\]
summable over $Q=2^i$. The improvement of the list precedes
this use of the stronger persistence estimate.

\paragraph{Averaging the outputs.}
At each $Q$ use those admissible samples for which the conclusion
\eqref{ws:approx} fails. Call this set, after imposing the phase
conditions of the proof, $\mathcal A_Q$. The conditions will all
be eventual at almost every sample, or have summable exceptions.
Choose a tracking label at each scale by the fixed ordered
convention and a peak site by the first eligible integer. These
are measurable choices. We set $r=\lambda^{1/4}$. Use all
\[
  2R/5\le k\le3R/5,\quad k\in\Z,\qquad
  u\in[1,T]^b\cap\Z^b,\qquad Y_0=x+B_f(x)u-k\omega\pmod{\Z^d}.
\]
For each such choice allow $Y$ to range over the ball of radius
$r$ about $Y_0$, with weight
$r^{-d}\dd Y\,\dd\nu(x,E)$. Before any output exclusions the
total weight is at least $cRT^b\nu(\mathcal A_Q)$.
At fixed $Y$ let $z=z(Y)$ be the inverse near $x$ of the same
map, with $Y$ in place of $Y_0$. The inverse exists throughout
the ball and $|z-x|\le2r$, since the derivative at $x$ is close to
the identity and on a ball of inverse-power radius its variation
is arbitrarily small by \eqref{jet:ball}. Whenever we use lifts,
take $z$ close to the original lifted $x$. In particular
\begin{equation}\label{ws:lift}
                z+B_f(z)u=Y+k\omega\pmod{\Z^d}.
\end{equation}
At the output point $Y$ the peak label at site $k+j$ of
$[0,R]$ is evaluated at $Z=Y+(k+j)\omega$. It still passes
its test by \eqref{ws:gball}. We retain $E$ as the original
sample energy and $B_x,\Pi_x,W_x$ always refer to that sample.

We detail the estimates on these nearby points. Any derivative
identity through order $Q^{C_2}$ at $x$ or at the peak, with
errors $e^{-Q^{C_2}}$, can be evaluated at the displaced points
by Taylor expansion. In particular, at $z$ the values of
$B_f,\Pi_f$ agree with $B_x,\Pi_x$ to within
$e^{-Q^{C_3}}$ and their positive-order derivatives through
$Q^{C_3}$ are bounded by this error. For this assertion expand
the gradient rows as in the projection comparison, now to order
$\lfloor Q^{2C_3}\rfloor$ with displacement $O(r)$, including
derivatives of the rows through order $2Q^{C_3}$. The remainders
are negligible even with the fixed-order matrix inversions
and their derivative costs $\exp(CQ^{3C_3}\log K)$, by first
using the higher available precision $e^{-Q^{C_2}}$ and, if
needed, expanding instead to order $\lfloor Q^{5C_3}\rfloor$.
In the inverse map $Y\mapsto z(Y)$ the derivative thus equals
the identity up to $e^{-Q^{C_3}/2}$ and higher derivatives
through order $2Q^4$ are at most this error, by the same inverse
series formulas. The analogous assertion for fixed derivatives
of $f$ itself is an error $O(Q^C r)$ relative to their values
at $x$, which suffices for the first comparison.

For clarity we record also the estimates involving the shorter
tracking label $f_1$ at $K_1$. At $z$,
\begin{equation}\label{ws:near}
  |\partial^\alpha f_1(z)-\partial^\alpha f(z)|
       +|\partial^\alpha f_1(z)-\partial^\alpha g(Z)|
                     \le\lambda^3 ,\qquad |\alpha|\le 2Q^4 .
\end{equation}
Indeed at the original centers the corresponding derivatives
agree through order $\lfloor Q^{2C_1}\rfloor$ to
$e^{-Q^{2C_1}}$ by \eqref{jet:tail}, the choice of $K_1$ and
the peak comparison. By \eqref{ws:lift} the two changes of
argument $z-x$ and $Y-Y_0$ differ by at most $e^{-Q^{C_3}/2}$.
We expand through order $p=\lfloor Q^{C_1}\rfloor$. For example,
by \eqref{ws:gball} the logarithm of the Taylor remainder for
the peak label is bounded above by
\[
 O\big((p+2Q^4)(1+Q^{2\theta})\big)
                        -(p+1)Q^{C_1}/4 \le -Q^{2C_1}/5
\]
for large $Q$. The bounds for the source labels are smaller.
The cost of replacing the change of argument in the Taylor
polynomials is absorbed by $e^{-Q^{C_3}/2}$ since $C_3>10C_1$.
Combining these estimates proves \eqref{ws:near}. We also have
$|f_1(z)-E|\le Q^C r$ by the first derivative bound. Here we
compare jets at the respective displaced points, allowing the
jets to vary in directions transverse to the kernel.

At fixed $Y$ divide the original energies into half-open bins
of length $\eta$. For any two inputs in one bin the jets of the
two $K_1$-labels at their respective $z$ points agree through
order $Q^{1/3}$ to $e^{-Q^2/2}$. To see this compare the two
transported $f$ values on the regular inverse charts in $Y$
at threshold $3\eta$, which applies because $Q^C r=o(\eta)$.
Use Lemma~\ref{jet:small} successively with multiplier $R^C$,
including the polynomial number in $R$ of possible pairs.
The loss $R^{C Q^{1/3}}$ is absorbed by $\eta^{-1/4}$.
The estimates for the inverse maps and \eqref{ws:near} identify
the required derivatives. The same comparison holds for the
original limiting jet entries of each of the fixed orders used
in $U,DU$ with bound $2e^{-Q^2/2}$, by Taylor variation and
\eqref{jet:tail}. All output exclusions here and below have
volume $O(R^{-5})$ after increasing the multipliers. They cost
at most $O(R^{-4}RT^b)$ in integrated weight. Indeed the weight
density for a fixed $k,u$ is bounded by $Q^C$ by changing
variables from $x$ to $Y_0$ on regular charts and integrating
over the $r$-ball. The derivative determinant is at least $1/2$
on the retained pieces and the number of branches and regular
fiber multiplicity are polynomial in $Q$. The bounded phase
marginal of $\nu$ suffices, as in \eqref{rul:weight}.

\subsection{A bound at the shorter scale}

At fixed allowed $Y$ consider one energy bin with original samples
$(x_i,E_i)$, inverse points $z_i$ and indices $(k_i,u_i)$. Here
$i$ denotes a source index. Group by a grid of mesh $Q^{-2a}$
in the original phase and by the selection of a shorter length $L_0$
of order $Q^\gamma$. Take $\gamma>0$ sufficiently small that
there are $\le Q^a$ short labels and their persistence balls in
\eqref{jet:ball} contain the grid boxes with a margin. The
constants in these bounds are fixed before choosing $\gamma$.
All corresponding inverse points remain on the short charts by
$|x_i-z_i|\le2r$. Use common lifts and, in one group, let $z_*$
be any one inverse point. We set $W_i=W_{x_i}$, $B_i=B_{x_i}$,
$\Pi_i=\Pi_{x_i}$ and
\[
                    q_i=\Pi_i(z_*-z_i).
\]
For some $c>0$,
\begin{equation}\label{ws:small}
                            |q_i|\le e^{-Q^c}.
\end{equation}
Let $f_{\rm sh}$ be the common short label at length $L_0$.
Observe that
$\Pi_i(z_*-x_i)=\Pi_i(z_i+q_i-x_i)$. Since the formal series
$U(F_{x_i,E_i})$ depends only on the projected variables,
its Taylor polynomials have the same values at these two
arguments. Expanding $U(f_{\rm sh})$ at $x_i$ to order
$p_0=\lfloor L_0^{\nu_0/4}\rfloor$, we therefore have
\[
 |U(f_{\rm sh})(z_*)-U(f_{\rm sh})(z_i+q_i)|
 \le C e^{-L_0^{\nu_0}/2}+C(CL_0^C Q^{-2a})^{p_0}
 \le e^{-Q^c}
\]
for some $c>0$, by \eqref{jet:tail} and \eqref{jet:ball} with
$\gamma$ sufficiently small. The values at $z_*$ and $z_i$
also agree to this accuracy by the comparison of the original
jets and $|z_i-x_i|\le2r$. On the segment from $z_i$ to
$z_i+q_i$ the derivative differs by $o(1)$ from its value at
$x_i$, which is bounded below on $V_{x_i}$. Since $q_i\in V_{x_i}$,
the change along this segment has norm at least $c'|q_i|$.
Combining the two estimates proves \eqref{ws:small} after
decreasing $c$.

Let $f_i$ denote the tracking selection of length $K_1$ at $x_i$
and introduce the adjusted energies
\begin{equation}\label{ws:adjust}
                     s_i=f_i(z_i+q_i).
\end{equation}
Their differences from the original bin are at most $e^{-Q^{c'}}$
for some $c'>0$ by the polynomial derivative bound.
At phase $z_*$ each $s_i$ admits a normalized quasimode with
residual $\le\lambda^4$ in the Dirichlet problem on $[-N,N]$.
Indeed the segment from $z_i+q_i$ to $z_*$ is parallel to $W_i$.
On an initial interval of length $K_1^{-C}$ on the same line
the selection differs from $s_i$ by at most $e^{-K_1^{\nu_0/3}}$,
by Taylor expansion at $x_i$ as for \eqref{ws:small}, using
order $\lfloor K_1^{\nu_0/2}/2\rfloor$. Since
$e^{CN-K_1^{\nu_0/3}}=o(1)$, we may replace the energy by $s_i$
in the growth test up to distance $N$ at a cost of $o(1)$ in
the endpoint data. By \eqref{jet:split} the length $2N$
transfer has a fixed normalized deficit on this initial interval.
If $z_i+q_i=z_*$ we are done.

Otherwise we apply the logarithmic potential argument of
\eqref{rul:prop} with outer radius $Q^{-a/2}$ and inner radius
$C Q^{-a}$. The inner disk contains the point corresponding to
$z_*$ since the distance to it is $O(Q^{-2a})$. On this disk
the averaged logarithm is at least $(a/2)\log Q-O(1)$, while
it is bounded above everywhere by $O(\log K_1)$ since the
initial interval has length $K_1^{-C}$. Their quotient is
bounded below by a positive constant as $K_1$ is comparable to
a fixed power of $Q$. The upper error in \eqref{rul:upper} is
$o(1)$. Thus the deficit at $z_*$ is bounded below uniformly
and the choice of $N$ yields the desired quasimode.

We claim that the adjusted energies are covered by
$Q^{da+o(1)}$ intervals of radius $\lambda$.
Choose a maximal $\lambda$-separated subset and the preceding
quasimodes. At each selected energy the mode was obtained by
cutoff of a solution bounded by two through distance $N^\zeta$
from a peak. Take a length $l$ of order $(\log Q)^{B'}$ with
$B'$ sufficiently large. For each mode at least $9/10$ of its
squared mass is in cells with a test of length $l$ with common
fixed bounds, by the following weighted-cell argument. First discard the $l+3$ end cells
at either cut. The norm of the solution there is exponentially
small in a positive power of $N$ by the good cut and bounded
propagation over $O(l)$ and the normalization denominator is
bounded below. If $m_j$ denotes squared cell mass, discarding also
cells with $\sum_{|t|\le l}(1+|t|)^{-2}m_{j+t}>100m_j$ loses
at most $3/100$ of the mass. Unit observability gives the test
on the remaining cells of positive mass.

At the reference phase $x_*$ the original sample passes its own
length-$l$ test. At every retained site $j$ the corresponding
test passes at $z_*+j\omega$. Require persistence of all $l$-labels
on balls of radius $Q^{-C}$ about $x_*+j\omega$, with derivatives
of fixed order bounded by $Q^C$, for every $|j|\le 2N$. This follows
by the exclusions of \eqref{jet:ball} with sufficiently large
power multipliers in $Q$, with summable losses over $Q=2^i$.
Thus comparing at $x_*$ and $x_*+j\omega$ costs an extra
$O(Q^C r)$ in the values. The energies differ by $\le e^{-Q^{c'}}$
up to constants. Hence the labels agree within $e^{-(\log Q)^4}$
by making $B'$ large. Slicing at that
threshold, with sufficiently large polynomial multipliers in $Q$,
gives agreement through the fixed orders needed for $U,DU$ to
$e^{-(\log Q)^4/2}$. This is simultaneous over $|j|\le 2N$
outside summable phase exceptions at the reference sample. The
projected displacement estimate with $K=l$ therefore covers
the projections of the bounded lifts of $j\omega$ by $(\log Q)^C$
balls of radius $e^{-(\log Q)^3}$. Here replacing the projection
of the short label by $\Pi_{x_*}$ costs $O(e^{-l^{\nu_0}/2})$
by \eqref{jet:tail}, absorbed by taking $B'$ large. The integer
vectors defining any two lifts have difference of norm at most
$Q^D$ since $Q^D\gg N^2$. In a single ball their projected
difference has norm at most $2e^{-(\log Q)^3}\le e^{-(\log Q)^2}$,
so the lifts are $Q^{-a}$-separated by \eqref{ws:short} at
$x_*$. Packing in a bounded set yields at most
$C Q^{da}(\log Q)^C=Q^{da+o(1)}$ cells in all.

Each mode has at least $9/10$ of its squared mass on this common
set of cells. Projection onto the disjoint spectral intervals
of radius $\lambda/3$ changes the modes in norm by at most
$3\lambda^3$. The normalized projections are orthonormal and
retain at least half their squared mass on the common set.
Integrating the point evaluation bound of
\S\ref{sec:partners} proves the claimed count.

\subsection{Comparison of adjusted labels and multiplicities}
In each of the latter intervals we claim the following stronger
comparison. With $\partial^\alpha$ denoting ordinary phase
derivatives, for all $i,j$ in the interval,
\begin{equation}\label{ws:adjustjets}
 \left|\partial^\alpha f_i(z_i+q_i)
          -\partial^\alpha f_j(z_j+q_j)\right|
                   \le e^{-Q^{C_1}/2}\qquad (|\alpha|\le Q^4).
\end{equation}
We apply a second slicing in $Y$ to attain this finer accuracy.
Use the $K$-label projection in place of each $\Pi_i$ in the
definition of $q_i$ and take all inverse branches
$Y\mapsto z_i(Y),z_*(Y)$ from the original transport, on bounded
lifts. For the resulting functions
\[
 Y\longmapsto f_i\big(z_i(Y)+
     \Pi_{f_K}(z_i(Y))(z_*(Y)-z_i(Y))\big)
\]
denote the inner argument by $\Phi_i(Y)$. We have
\[
 D\Phi_i=Dz_i+\Pi_{f_K}(z_i)(Dz_*-Dz_i)
      +D(\Pi_{f_K}\circ z_i)(\,\cdot\,)(z_*-z_i).
\]
The two inverse derivatives equal the identity up to
$e^{-Q^{C_3}/2}$ and the positive-order derivatives of the
projection are negligible by the transport estimates. Thus
$\|D\Phi_i-I\|\le e^{-Q^{C_3}/3}$ and all higher derivatives
through order $2Q^4$ are bounded by the same error. The argument
$\Phi_i(Y)$ at the observation also differs from $z_i+q_i$ by
at most this error. The derivative costs from \eqref{jet:ball}
and the chain rule through order $Q^4$ are bounded by
$\exp(O(Q^4\log Q))$ since $K_1$ is a fixed power of $Q$.
Consequently the composite derivatives agree with the desired
derivatives up to $o(\lambda^2)$.

Use the threshold $4\lambda$ on differences of these functions
and multipliers $R^C$ through order $Q^4$. Each expression uses
a bounded number of algebraic graphs of polynomial degrees in $Q$.
At every derivative order in use the same polynomial bound holds
after clearing denominators. For a fixed implicit system use
the product of its nonzero implicit Jacobians as common divisor
for first derivatives, then use the chain and quotient rules,
increasing the denominator power by a bounded amount at each
step. The degrees of the numerators increase by at most a fixed
polynomial in the original degrees at each step. The number of
indices, charts, lifts and triples including the reference is
polynomial in $R$. Hence the monotone slicing argument is
applicable with the same integrated exceptional bound as for
the first comparison. Since $\log R=Q\log 2$ and $C_1>20$,
\[
 4R^{CQ^4}\lambda=4\exp\big(O(Q^5)-Q^{C_1}\big)
       =o(\lambda^{2/3}).
\]
Together with the $o(\lambda^2)$ errors for the composite
derivatives, this proves \eqref{ws:adjustjets}. We impose
the exclusion before choosing any of the groups.

At the adjusted points the same matrix formulas recover $B_i$
and $\Pi_i$ to within $o(\lambda^2)$.
In fact the gradient rows remain independent by \eqref{ws:small}
and \eqref{jet:ball}. Projecting them on $W_i$ gives
$o(\lambda^2)$ by Taylor expansion at $x_i$ to order
$\lfloor K_1^{\nu_0/3}\rfloor$ and the coefficientwise
annihilation there. It follows from \eqref{ws:adjustjets} that
\[
             \|B_i-B_j\|+\|\Pi_i-\Pi_j\|\le \lambda^{1/3}.
\]

\paragraph{The projected integer vectors.}
For two observations in one adjusted group we claim
\begin{equation}\label{ws:difference}
                       |q_i-q_j|\le e^{-Q^{3/2}} .
\end{equation}
Taylor-expand $U(f_i),U(f_j)$ at their adjusted points, with the
same offset $-q_i$ through order $\lfloor Q^4/2\rfloor$.
Equation~\eqref{ws:adjustjets} controls all the coefficients used
here since the orders in $U$ are fixed. The remainders are
$O(e^{-Q^3})$ by \eqref{ws:small} and \eqref{jet:ball}. In
particular
\[
       |U(f_i)(z_i)-U(f_j)(z_j+q_j-q_i)|\le e^{-Q^3/2}.
\]
On the other hand the first comparison yields
$|U(f_i)(z_i)-U(f_j)(z_j)|\le e^{-Q^2/2}$.
Let $v=q_j-q_i$. Since $\Pi_i q_i=q_i$ and the projections
differ by at most $\lambda^{1/3}$, we have
$|(I-\Pi_j)v|\le C\lambda^{1/3}$. The derivative of $U(f_j)$
at $x_j$ is bounded below on $V_{x_j}$ and varies by $o(1)$
on the segment from $z_j$ to $z_j+v$. Comparing with this
linear map gives
\[
 c|v|\le e^{-Q^2/2}+e^{-Q^3/2}+C\lambda^{1/3}+o(1)|v|.
\]
Absorbing the last term proves \eqref{ws:difference}.

Choose one member $j$ of this group as reference for the following
integer differences. By \eqref{ws:lift} we can choose $l_{ij}\in\Z^d$
so that, writing $n_{ij}=(k_i-k_j,l_{ij})$ and $p_{ij}=P n_{ij}$,
\begin{equation}\label{ws:p}
\begin{aligned}
       p_{ij}&=z_i-z_j+B_j(u_i-u_j)+O(\lambda^{1/4})\\
       &=q_j-q_i+b_{ij}+B_j(u_i-u_j)+O(\lambda^{1/4}),\\
       b_{ij}&=(I-\Pi_j)(z_i-z_j)\in W_j,\qquad
                         |b_{ij}|\le C Q^{-2a}.
\end{aligned}
\end{equation}
Indeed $\Pi_j(z_i-z_j)=q_j-q_i+O(\lambda^{1/3})$ by the
common reference $z_*$ and $T\lambda^{1/3}=o(\lambda^{1/4})$.
Since $|k_i-k_j|\le R$ and $|p_{ij}|=O(1+T)$ in
\eqref{ws:p}, we have $|n_{ij}|\le R^2$. Moreover
\[
 |\Pi_j p_{ij}|\le |q_j-q_i|+O(\lambda^{1/4})
        \le e^{-Q^{3/2}}+O(e^{-Q^{C_1}/4})\le e^{-Q^{7/5}}.
\]
As the original sample $x_j$ fails \eqref{ws:approx}, the
vectors $n_{ij}$, with $j$ fixed, have rank at most $b-1$.
Their images under $P$ and the projections of those images
onto the $b$ free coordinates also have rank at most $b-1$.
On these coordinates $B_j$ is the identity. Therefore the integer
vectors $u_i$ lie within $C Q^{-2a}$ of one affine subspace of
dimension at most $b-1$ in $\R^b$. There are at most $C T^{b-1}$
possible $u_i$ in $[1,T]^b$, by packing disjoint balls of radius
$1/3$ in a fixed-width neighborhood of that subspace inside a
ball of radius $O(T)$.

\paragraph{The number of sites for a fixed parameter.}
Restrict the adjusted group to one value of $u_i$ and choose a
reference $j$ in this subset. Equation~\eqref{ws:p} still holds,
now with no term $B_j(u_i-u_j)$. If two different integers
$k_i,k_j$ have difference of size $\le 2S$, their $n_{ij}$
has size $\le Q^D$, while $|p_{ij}|\le C Q^{-2a}<Q^{-a}$ and
$|\Pi_j p_{ij}|\le e^{-Q^{7/5}}$. This contradicts
\eqref{ws:short} at the original sample $x_j$. Thus different
$k_i$ are separated by more than $2S$.

Let the transported peak for the reference $j$ have offset $m$
with $|m|\le R/5$. Its label $g$ is defined at
$Z=Y+(k_j+m)\omega$. We will produce, for each $i$ in the subset,
a unit vector supported within $S$ of $k_i+m$ for the same
Dirichlet problem on $[0,R]$ at $Y$, with residual at most
$\eta^2$ at the original energy $E_i$. All such supports are in
the interior by the restrictions on $k_i,m$.

We set $d_{ij}=q_j-q_i$ and $e'=g(Z+d_{ij})$. We have
\begin{equation}\label{ws:eclose}
                         |e'-E_i|\le\eta^3 .
\end{equation}
Indeed $|d_{ij}|\le e^{-Q^{3/2}}$ by \eqref{ws:difference}.
Compare $g(Z+d_{ij})$ with $f_j(z_j+d_{ij})$ by Taylor
expansion at $Z,z_j$ through order $\lfloor Q^4/2\rfloor$,
using \eqref{ws:near}. The remainder for $g$ is bounded by
$C(C\exp(Q^{2\theta})e^{-Q^{3/2}})^{\lfloor Q^4/2\rfloor}$
by \eqref{ws:gball} and the bound for $f_j$ is smaller.
We then compare $f_j(z_j+d_{ij})$ with $f_i(z_i)$ by applying
\eqref{ws:adjustjets} with common offset $-q_i$ as in the proof
of \eqref{ws:difference}. Since $|f_i(z_i)-E_i|\le Q^C r$,
the sum of the errors is bounded by
$C(e^{-Q^3/2}+\lambda^{1/2}+Q^Cr)=o(\eta^3)$.
This proves \eqref{ws:eclose}.

At energy $e'$ the transfer on $[-S,S]$ has a fixed normalized
deficit along an initial phase segment from $Z+d_{ij}$ in the
direction of $b_{ij}$ of length $h_0$. If $b_{ij}=0$ only the
initial point is needed. To check the assertion, use the center
$Z_0=Y_0+(k_j+m)\omega$ of the reference peak comparison, where
$Y_0$ belongs to the reference sample. The entire segment and
$Z+d_{ij}$ lie within $3h_0$ of $Z_0$, since $|Y-Y_0|\le r$.
The derivatives at $Z_0$ agree with the original jet at $x_j$ to
$e^{-Q^{C_2}}$ through order $Q^{C_2}$. Expand to order
$\lfloor Q^{C_1}\rfloor$ there. The polynomial of the limiting
jet is constant under translation by any element of $W_j$, so
its values on the segment agree. The coefficient errors cost
$O(e^{-Q^{C_2}})$ by the exponential series. By \eqref{ws:gball}
the Taylor remainders cost at most
\[
           C(C\exp(Q^{2\theta}) h_0)^{\lfloor Q^{C_1}\rfloor}
                            \le e^{-3S^2}.
\]
The selection persists as a test on the full segment. Replacing
its energy by $e'$ thus has negligible cost through distance $S$
by the ODE bound. Polynomial bounds for the endpoint data and
\eqref{jet:split} give the asserted deficit.

If $b_{ij}\ne0$, apply \eqref{rul:prop} with half-width
$Q^{-a}$ and seed length $h_0$ in the direction
$b_{ij}/|b_{ij}|$. Since $|b_{ij}|=O(Q^{-2a})$ and
$\log(4Q^{-a}/h_0)=Q^{3\theta}+O(\log Q)$, the gain at
$Z+d_{ij}+b_{ij}$ is at least $cQ^{-3\theta}$. Taking the
power defining $S$ sufficiently large also for
\eqref{rul:upper}, we have $S^{-c}+Q^{-a}=o(Q^{-3\theta})$.
Hence the deficit is at least $Q^{-4\theta}$. When $b_{ij}=0$
the initial deficit suffices in place of this argument.

By the choice of $S$ we obtain a unit vector with residual
at most $\eta^4$. Since the cutoff is supported away from the
endpoints, we can translate it to the interval centered at
$k_i+m$ in the long problem. By \eqref{ws:p} with $u_i=u_j$
the phase error has size $O(\lambda^{1/4})$. Using the bounded
phase derivative of the potential and \eqref{ws:eclose},
we bound the residual at energy $E_i$ by
$\eta^4+C\lambda^{1/4}+\eta^3\le\eta^2$.

For each bin $I$ of length $\eta$ let $3I$ be the closed
interval with the same center and three times the length.
Denote by $P_{3I}$ the spectral projection of the long problem
at $Y$ onto $3I$ and by $N_Y(3I)$ its rank. Choosing one
vector $\varphi_i$ for each distinct $k_i$ in a finite subfamily,
we obtain an orthonormal family by the support separation.
Since $\dist(E_i,\R\setminus3I)\ge\eta$, we have
$\|(1-P_{3I})\varphi_i\|\le\eta$. By Bessel's inequality,
\[
 (1-\eta^2)\#\{k_i\}\le\sum_i\|P_{3I}\varphi_i\|^2\le N_Y(3I).
\]
Thus at most $2N_Y(3I)$ distinct $k_i$ occur, independently of
the cardinality of the input fibers.

\paragraph{Repeated observations and the integral bound.}
For fixed $k,u$ within this adjusted group and fixed allowed $Y$,
all the $z_i$ agree within $O(T\lambda^{1/3})$. Indeed they are in
one small lifted phase box, the $B_i$ agree to $\lambda^{1/3}$
and \eqref{ws:lift} with the preceding derivative estimates gives
the assertion first modulo the lattice and then on this box.
Since $T\lambda^{1/3}=o(r)$, all original phases $x_i$ are in a
single ball of radius $5r$. By the bounded phase marginal their
total weight $r^{-d}\dd\nu(x,E)$ at this output is at most a
constant. This is why the output was averaged on a small ball.
It is not necessary to bound the number of overlapping inverse
charts by a constant.

At fixed $Y,I$ we used $O(Q^{2da+a})$ choices of an initial box
and short label, followed by at most $Q^{da+o(1)}$ choices of
an adjusted group. Within each, there are at most $C T^{b-1}$
different $u$ and for each $u$ at most $2N_Y(3I)$ different $k$.
Thus the total weight at an allowed $Y$ after summing the bins
is at most
\[
                  C Q^{(3d+1)a+o(1)} T^{b-1} R .
\]
Indeed only bins in the fixed bounded energy window are in use,
the $3I$ have bounded overlap and there are $O(R)$ eigenvalues
in the enlarged window. The pointwise weight estimate is valid
without making any choices of reference points measurably in
$Y$. It bounds the measure of the original measurable set at
each fixed $Y$ by a finite covering argument, using outer measure
if necessary for its pieces.

Integrating over $Y$ and adding the excluded output weight
$O(R^{-4}RT^b)$, we compare with the original lower bound
$cRT^b\nu(\mathcal A_Q)$. Dividing by $cRT^b$, we obtain
\[
            \nu(\mathcal A_Q)
              \le C Q^{(3d+1)a+o(1)}/T + C R^{-4}
              \le C Q^{-\delta/2}.
\]
Here we used $(5d+5)a<\delta/2$. The right hand side is
summable over $Q=2^i$. All phase restrictions, including the
comparisons at every possible reference sample, hold eventually
almost surely. By Borel--Cantelli, \eqref{ws:approx} therefore
holds at every sufficiently large admissible scale.

\paragraph{Stabilization on consecutive scales.}
Assume now that every sufficiently large dyadic $Q$ is
admissible. We claim that the two families of $b$ independent
vectors obtained in \eqref{ws:approx} at $Q$ and $2Q$ span
the same space. Otherwise
their union would contain $b+1\le d$ independent vectors. By
\eqref{ws:wedge} the norm of the wedge of their images under
$P$ is at least $\exp(-CQ)$. Expanding about the $b$-dimensional
space $W_x$ and using \eqref{ws:approx} bounds the same norm
by $C\exp(CQ-Q^{7/5})$, a contradiction.

Denote by $H$ the eventual common span. For fixed $v\in H$,
Cramer's rule on a nonzero integer minor expresses $v$ in
the basis at each such scale with coefficients bounded by
$C_v e^{CQ}$. Consequently
\[
 |\Pi_x Pv|\le b C_v\exp(CQ-Q^{7/5})\longrightarrow0.
\]
Thus $PH\subset W_x$ and equality follows from
$\dim H=b$ and the injectivity of $P$ on $H$ by
\eqref{ws:wedge}. Any further independent integer vector with
image in $W_x$ contradicts \eqref{ws:wedge} for $b+1$ vectors.
Hence $H=H_x$, proving \eqref{ws:rational}. For $b=0$ the kernel
of $P$ contains no nonzero integer vector by \eqref{fm:dc}.
This completes the proof of Theorem~\ref{ws:main}.

\section{Returns and encounters in active coordinates}\label{part:14}

In this section we adapt the near-return and transverse-crossing machinery of Sections~\ref{part:9} and~\ref{part:10} to $2\le q<d$ active coordinates with auxiliary flat coordinates. We establish active-coordinate return counts (Theorem~\ref{pc:main} and Proposition~\ref{pc:first}) together with the corresponding transverse-crossing and incidence theorems (Theorems~\ref{ph:hits} and~\ref{ph:incidence}).

\subsection{Counting returns in active phase coordinates}\label{pc:sec}

Let $2\le q<d$ and let $\pi$ retain the first $q$ coordinates.
Use the same notation for projection on the tori. We write $D_A,D_B$
for differentiation in the active and auxiliary coordinates respectively
and set
\[
 U_f=(f,\pi\nabla f),\qquad
 s_f^A=\min_{w\in\R^q,\ |w|=1}|D_AU_f\,w|.
\]
We first give the displacement bound used here and below.

\begin{lemma}\label{pc:chart}
In Lemma~\ref{cur:ret:chart} use $q$ selected components of the
value and gradient maps and the corresponding active square
matrices for the inverse bound. Require
\[
 \begin{gathered}
 |U_f(X)-U_g(Z)|+\|D_AU_f(X)-D_AU_g(Z)\|
       +\|D_BU_f(X)\|+\|D_BU_g(Z)\|\le\epsilon,\\
 \|(D_AU_g(Z))^{-1}\|\le K_0 ,
 \end{gathered}
\]
where $U$ in this display denotes the selected rows. Then
$\pi(Z-X)$ is covered by $CD^C$ balls of radius $CK_0D^C\epsilon$,
where $D$ is the complexity bound.
\end{lemma}
\begin{proof}
This is the projected estimate in the proof of
Lemma~\ref{cur:ret:chart}. The two terms with $D_B$ control the
variation in the remaining coordinates of both points.
\end{proof}

\paragraph{Scale hierarchy guide.}
We use the tests and the dyadic scales of
\S\ref{cur:cmp:section}, with $K$ in place of $L$.
For $Q=\log R$, $K=d_{B'}(R)$ and $\ell=d_{B''}(K)$, we have
\[
 1<\ell<Q<K<R<T,\qquad
 K\asymp Q^{B'},\quad \ell\asymp(\log K)^{B''},\quad
 T=\lceil\exp(R^{1/B})\rceil .
\]
Each length divided by its successor tends to zero. We compare
the tests of length $R$ up to time $T$ at accuracy
$\delta_R=e^{-R^b}$. The first count uses the length $K$,
the propagation along auxiliary segments uses $Q$ and the final
degree bound uses $\ell$. In
\eqref{cur:cmp:admissible} replace $s_f(x)\ge\kappa$ by
\begin{equation}\label{pc:admissible}
  s_f^A(x)\ge\kappa,\qquad
  |\partial^\alpha f(x)|\le e^{-R^b/2}
    \quad (|\alpha|\le R^{b/2},\ \alpha\text{ has an auxiliary index}).
\end{equation}
An auxiliary index means that at least one of the last
$d-q$ entries of $\alpha$ is positive. There is no condition on the
second witness besides its growth test and the energy comparison.

\begin{theorem}\label{pc:main}
For sufficiently small $b>0$, then sufficiently large $B$
and sufficiently large $B',B''$ in this order, Theorem~\ref{cur:cmp:main}
holds with this definition of admissibility. In particular the
deterministic list has size $R^{O(1)}$, the jet comparison
\eqref{cur:cmp:jet} holds in all coordinates while both degrees in
\eqref{cur:cmp:degree} are at most $\ell^C$. The comparisons
\eqref{cur:cmp:high} hold on the indicated polynomial list of
translates. For almost every input phase and each polynomially bounded
sample there satisfying the active rank bound with a strict margin
and having all auxiliary derivatives of the formal series zero,
the shifted tracking selections consequently
have every derivative involving an auxiliary index through order
$R^c$ bounded by $e^{-R^b/3}$, eventually for each $0<c<b$.
\end{theorem}

To apply the argument in \S\ref{cur:cmp:section} we need to
compare solutions at the same phase. By Lemma~\ref{pc:chart} we
can make the active coordinates coincide by a small change of phase.
The remaining coordinates may be far apart. We first estimate the
number of cells on which the solutions can concentrate. With this
estimate we can propagate along the auxiliary directions and count
the resulting energies at one phase. The estimate for the number
of preimages will then allow us to repeat the comparison at a
shorter length.

\subsubsection{Preparations for a first count}

Choose $0<\zeta<\min(1,1/C_0)$ as in Lemma~\ref{jet:thin}.
Fix $0<a<\min(\zeta,1)$ sufficiently small that the thin-fiber
bounds, the good-cut errors there and \eqref{jet:tail} hold with
exponent $a$ for all the fixed tests and enlargements used here.
We may decrease $a$ to absorb constants. Impose, in addition to
\eqref{cur:cmp:powers},
\begin{equation}\label{pc:powers}
       0<b<a^2\zeta/100,\qquad 1/B< b\zeta a/100 .
\end{equation}
Take $B',B''$ sufficiently large that $K^b\gg Q^2$ and
$\ell^b\gg(\log K)^2$, with ratios tending to infinity.
Require also $K^{-1}+K^{-\sigma}=o(Q^{-1})$, with $\sigma$ from
\eqref{goodstep} and the corresponding condition for $K,\ell$
in place of $R,K$. These requirements are independent of all powers
in the phase exclusions.

Here and below a usable witness at length $R$ means a point of a
fixed test with an open tracking branch, satisfying
\eqref{pc:admissible} with $\kappa/4$ and $e^{-R^b/3}$ as bounds.
Use the first comparison over $|j|\le T$ in
\S\ref{cur:cmp:section}. It gives \eqref{cur:cmp:jet} and,
in fact, an error of $O(T^8\delta_R)$ in the full jets through
order two. Thus at the second witness $s_g^A\ge\kappa/2$ and
$\|D_BU_g\|\le C e^{-R^b/2}$. Choose $q$ rows of $D_AU_f$ by
the orthonormal column argument of that section, giving inverse
norm $\le\sqrt{q+1}/\kappa$. Apply Lemma~\ref{pc:chart} to the
unshifted families with tolerance $e^{-R^b/3}$. The projected
displacements are in $R^{O(1)}$ balls of radius $e^{-R^b/4}$.
The first coordinate in \eqref{fm:dc} identifies at most one
integer $|j|\le T$ in each ball. Include negatives and zero in
the resulting list $\mathcal P_T$.

Fix an arbitrary phase loss $O(R^{-H})$, $H>0$. As before, test
all phases $u=x+i\omega$ with
$i\in\mathcal P_T+\mathcal P_T+\mathcal P_T$ from a single input
$x$. We write $S_K^+$ for a fixed enlarged test containing all
length-$R$ witnesses by \eqref{jet:rough}. Include also $(2,0)$
and the fixed weighted-cell bounds specified below within this
enlargement. Make the following exclusions at the tested phases,
using \eqref{cur:cmp:threshold} and \eqref{cur:cmp:ball} with
sufficiently large powers of $R$.

\begin{enumerate}
\item Require \eqref{cur:cmp:ball} and \eqref{cur:cmp:high} for
the $R$ selections. In particular both witnesses of each admissible
pair are usable, since $R^{b/2}\log R=o(R^b)$.
For the nonzero directions of the shortest lifts of
$\pi((i-j)\omega)$, $i,j\in\mathcal P_T$, require
\begin{equation}\label{pc:angle}
    |\pi\nabla f(u)\cdot w|\ge R^{-C_1}
                  \qquad (s_f^A(u)\ge\kappa/4),
\end{equation}
where $w$ denotes the unit direction. The proof of
\eqref{cur:cmp:dir} applies with active derivatives, since the
failure of the bound forces $|D_A^2 f(u)w|\ge\kappa/8$.
One may include any further prescribed polynomial list of directions.

\item For a pair of $R,K$ selections or two $K$ selections
at any tested phases, a value difference $\le5e^{-K^a}$
implies derivative differences $\le e^{-K^a/2}$ through order
$\lfloor K^{a/2}\rfloor$. This follows from
$K^{a/2}\log R=o(K^a)$. Thus every usable $R$ witness is
tracked at $K$ by a label with $s_g^A\ge\kappa/8$ and auxiliary
derivatives at most $2e^{-K^a/2}$ through that order.
Admissible pairs give $K$ labels with matching jets to this
accuracy. Lemma~\ref{pc:chart} gives a deterministic cover of
their projected displacements by $K^C$ balls of radius $e^{-K^a/4}$.
Include the reflected balls.

\item Compare $S_K^+$ labels at a tested $u$ and at $u+k\omega$,
$|k|\le 2R$, with threshold $5e^{-K^b}$. Require jet agreement
through order two to $e^{-K^b/2}$ whenever the values meet the
threshold. We use also the following variant. For a pair
$i,j\in\mathcal P_T$ take any shortest lift $p$ of
$\pm(i-j)\omega$, set $d_p=\pi^{\mathsf T}\pi p$ and if
$p-d_p\ne0$ let $v_p=(p-d_p)/|p-d_p|$. Compare at
\begin{equation}\label{pc:path}
               u,\qquad u+d_p+t v_p+k\omega,\qquad |k|\le2R.
\end{equation}
We claim that the comparison holds simultaneously for all the
choices in \eqref{pc:path}, including the open domain condition,
except on a subset of $[0,1+\sqrt d]$ of length at most $Q^{-3}$.
In fact, for each fixed $t$ the exceptional inputs form a set
of measure $O(R^{-H-2})$, since there are only polynomially many
translations. Denote by $B_x$ the set of times for which at least
one comparison fails. By the algebraic descriptions and Fubini's
theorem,
\[
 \mes\{x:|B_x|>Q^{-3}\}
 \le Q^3\int_{\T^d}|B_x|\dd x
 \le C Q^3 R^{-H-2}=o(R^{-H}).
\]
We discard these inputs.
\end{enumerate}

Denote the resulting set of inputs by $X_R^{(1)}$.
All losses total $O(R^{-H})$. There is a deterministic set
$\mathcal C_R\subset[-2R,2R]\cap\Z$ of size $K^C$ with the
following property. For every usable $R$ witness $(u,F)$ at a
tested phase, if
\begin{equation}\label{pc:cell}
     (u+k\omega,s)\in S_K^+,\quad |s-F|\le e^{-K^b},
                  \quad |k|\le2R ,
\end{equation}
then $k\in\mathcal C_R$. This holds also with $u+k\omega$
replaced by the second phase of \eqref{pc:path} at retained times
when $|d_p|\le 3e^{-K^{2b}}$. Indeed, by thinness of the two
energy fibers, the difference of the tracking $K$ selections is at
most $2e^{-K^a}+e^{-K^b}\le5e^{-K^b}$. Hence by items~2 and~3
both selections have the required rank and their auxiliary
derivatives through order two are $O(e^{-K^b/2})$.
Applying Lemma~\ref{pc:chart} to the untranslated $K$ families,
we cover the projected displacements by $K^C$ balls of radius
$e^{-K^b/3}$. Since $\pi v_p=0$ and $|d_p|\le 3e^{-K^{2b}}$,
enlarging the radii to $e^{-K^b/4}$ covers $\pi(k\omega)$ in
both cases. By \eqref{fm:dc}, two distinct $k$ in the range
$[-2R,2R]$ are separated in the first coordinate by at least
$c(4R)^{-A}>2e^{-K^b/4}$. Thus each ball accounts for at most one
integer. This proves that $\mathcal C_R$ can be chosen independently
of the phase, energy and retained time.

\subsubsection{Counting energies by the mass of cutoffs}

Here is the common counting argument. Suppose at phase $u$ we have
normalized vectors for a common Dirichlet problem on $[-2R,2R]$,
each obtained by cutting off a real solution of energy $s$ inside
two unit strips. Assume that the residual is $o(\Delta)$ uniformly
and the squared mass in all cells within $K+3$ of the two cuts is
$o(1)$. If all indices $k$ carrying a test
$(u+k\omega,s)\in S_K^+$ for any of these energies, $|k|\le 2R$,
belong to one list of size $D$, the number of $\Delta/4$-separated
energies is $O(D)$.

In fact, apply \eqref{cur:cmp:weighted} with $K$ in place of
$L$ and the same choice of enlarged growth bounds. The listed
cells carry squared mass at least $1-3/100-o(1)$ for each
cutoff. For $\Delta/4$-separated energies the windows of radius
$\Delta/12$ are disjoint and projection onto the corresponding
windows changes the cutoffs by $o(1)$ in norm. As in
Lemma~\ref{cur:cmp:energy}, the normalized projections are
orthonormal and point evaluation gives $\tfrac12\#\{s\}\le C_h^2D$.
A maximal separated subset therefore yields an energy cover
by $O(D)$ intervals of diameter $\Delta$.

Apply this first to all usable $R$ witnesses at a tested $u$.
Use the good cuts of Lemma~\ref{jet:thin} for the solution from
\eqref{jet:rough}, extending the cutoff by zero to the common
interval. The errors are $O(e^{-R^a})$ and propagation over $K+4$
costs only $e^{O(K)}$. Normalization costs a bounded factor by unit
observability. Condition \eqref{pc:cell} holds with $s=F$ for every
retained cell, so the energy cover at diameter $\delta_R$ has size
$K^C$.

We record also the cutoff consequence of a transfer deficit that
will be used twice. With $n$ large, a transfer on an integer
interval of length $2n$ satisfying
\[
   (2n)^{-1}\log\|M\|\le L(s)-c_0/\log n
\]
for any fixed $c_0>0$ has an interior peak of radius
$\lfloor n^\zeta\rfloor$ with data bounded by two.
One can shrink this radius to the largest dyadic number below it
for the finite tests, reducing $a$ slightly if needed.
In fact the initial path argument of Proposition~\ref{shadow:line}
in the absence of such a peak bounds the deficit by
$O(n^{-\zeta\sigma}+n^{-\zeta}+n^{\zeta-1})$ by
\eqref{goodstep} and Corollary~\ref{ret:sharp}.
The two good cuts of Lemma~\ref{jet:thin} inside the peak interval
give a normalized cutoff with residual and Cauchy norms at the
cuts bounded by $e^{-n^{\zeta a}/2}$, for $a$ as chosen above.
These estimates allow the weighted-cell argument whenever the
short test length is $o(n^{\zeta a})$.

\subsubsection{The final resolution in the active variables}

Consider lists \eqref{cur:cmp:list} with $j\in\mathcal P_T$,
$u_j=u+\varepsilon j\omega$, $\varepsilon=\pm1$, all phases
tested from a single $x_0\in X_R^{(1)}$. Assume both witnesses
are usable with rank at least $\kappa/2$. Take a group for which
the base energies $F_j$ lie in one interval of diameter
$\delta_R$. We write $f_j$ for the $R$ label at $u_j$ tracking $F'_j$.
Then $|f_i(u_i)-f_j(u_j)|\le5\delta_R$, so
\eqref{cur:cmp:high} applies. Restrict further to a sublist with
\begin{equation}\label{pc:small}
 \pi u_j\ \text{in one Euclidean ball of radius }r_K=e^{-K^{2b}},\qquad
 u_j\ \text{in one lifted cube of side }(\log Q)^{-2}.
\end{equation}
Choose a representative $u_*$ among these phases with witness
$F'_*$. We set
\[
  d_j=\pi^{\mathsf T}\pi(u_*-u_j),\qquad
  z_j=u_j+d_j,\qquad s_j=f_j(z_j).
\]
All differences use the common lift. These labels persist at the
adjusted points by \eqref{cur:cmp:ball} and
\begin{equation}\label{pc:fine}
    |s_j-F'_*|+|s_j-F'_j|\le e^{-K^b},\qquad
    |s_i-s_j|>\Delta_R:=e^{-R^{b\zeta a/16}}\quad(i\ne j).
\end{equation}
The first estimate uses $|d_j|\le2r_K$ and the derivative bounds.
For the second, Taylor-expand $f_i,f_j$ at their original phases
with common offset $d_j$ through degree
$\lceil R^b\rceil-1$. The polynomial difference costs
$5\delta_R\exp(\sqrt d R^M|d_j|)$ by \eqref{cur:cmp:high}
and each remainder is at most
$C(C R^C r_K)^{\lceil R^b\rceil}=o(\delta_R)$.
Now $d_i-d_j$ is the active lift of the difference $u_j-u_i$,
of length at least $c(2T)^{-A}$ by \eqref{fm:dc}. By
\eqref{pc:angle} and the Hessian bound the derivative of $f_i$
in this direction has constant sign and modulus at least
$R^{-C_1}/2$ between $u_i+d_j$ and $u_i+d_i$. Consequently
\[
 |s_i-s_j|\ge \tfrac12 R^{-C_1}|d_i-d_j|-C\delta_R
       \ge cR^{-C_1}(2T)^{-A}-C\delta_R>\Delta_R ,
\]
where we used $1/B<b\zeta a/16<b$ in the last inequality.
This proves \eqref{pc:fine}.

We next produce cutoffs at the \emph{same full phase} $u_*$ at
all the energies $s_j$, with residual $o(\Delta_R)$. Fix $j$.
If $z_j\ne u_*$ take the unit direction
$v=(u_*-z_j)/|u_*-z_j|$, purely auxiliary. It is one of the
directions of \eqref{pc:path} with $d_p=d_j$. Start with
$n=\lfloor R^{b/4}\rfloor$ and the transfer on $[-n,n]$ at energy
$s_j$ and phase $z_j+t v$. On $0\le t\le R^{-C_2}$, for
sufficiently large fixed $C_2$, this transfer has a fixed positive
normalized deficit relative to $L(s_j)$. Indeed expand $f_j$ at
$u_j$ through degree $\lfloor R^{b/2}\rfloor-1$ at both offsets
$d_j+t v,d_j$. All purely active terms cancel. The others cost
$O(e^{-R^b/3})$ by usability and both remainders are
$\le e^{-R^{b/2}}$ by \eqref{cur:cmp:ball} after increasing $C_2$.
Thus the growth bounds for the persistent selection still give
polynomial bounds at $\pm n$ after replacement of energy by $s_j$,
since the cost of that replacement is at most
$C e^{Cn-R^{b/2}}$. Use \eqref{jet:split} and \eqref{jet:upper}
on the two halves. When $z_j=u_*$ the initial estimate at zero
suffices directly.

For the other phases apply \eqref{rul:upper}--\eqref{rul:prop}
with center zero and half-width $h=c_2/Q$. The gain is at least
a fixed multiple of $1/Q$ since the seed length is $R^{-C_2}$.
For sufficiently small $c_2>0$ this gives deficit $\ge c_3/Q$
on $[0,h]$, with $c_3>0$. At every retained time in that interval
all $K$-peaks for $s_j$ within $[-2R,2R]$ belong to
$\mathcal C_R$ by \eqref{pc:path} and \eqref{pc:fine} at $u_j$.

We write $\#\mathcal C_R\le Q^{C_3}$ (increasing $C_3$ if needed)
and set $S=\lfloor nQ^{-C_3-5}\rfloor$. There must be a peak
of radius $S$ in $[-n,n]$ at each such time. To verify this,
start any unit data at zero and move until reaching the end
strips of width $S+1$. At a good site take a step of length $K$
with the gain in \eqref{goodstep}. At a bad site without a
$K$-peak take a step of length at most $K$ increasing the norm
by more than twofold. At any other site, absence of the asserted
peak allows the same increase in distance at most $S$.
Strict growth prevents repetitions. The two latter types of
steps have total length $O(n/K+S Q^{C_3})$ by
Corollary~\ref{ret:sharp} and the list. Propagation through the
end strip costs $e^{O(S+1)}$. The determinant argument of
Proposition~\ref{shadow:line} now bounds the normalized deficit
by $O(K^{-\sigma}+1/K+Q^{-5})=o(1/Q)$, a contradiction.

Since $S>K$, each such peak is in $\mathcal C_R$. Some fixed
center therefore works on a measurable subset of $[0,h]$ of
length at least $c Q^{-1-C_3}$, using the omitted length
$\le Q^{-3}$. Measurability follows also from compactness of
the unit initial data. On the interval of radius $S$ about this
center, splitting gives a fixed positive normalized deficit
at all these times. Apply \eqref{rul:upper}--\eqref{rul:prop}
again with center zero and half-width $h_1=c_4/\log Q$. For
$c_4$ sufficiently small the normalized deficit is at least
$c_5/\log Q$ on $[0,h_1]$. This includes the desired time
$|u_*-z_j|\le\sqrt d/(\log Q)^2$ by \eqref{pc:small}, irrespective
of the earlier time exclusion. Since $S\ge R^{b/5}$, the residual
of the cutoff constructed on this interval is at most
\[
 e^{-S^{\zeta a}/2}\le \exp(-R^{b\zeta a/5}/2)=o(\Delta_R).
\]
Also $K=o(S^{\zeta a})$, so the mass within $K+3$ of the cuts is
$o(1)$. Extending by zero, we obtain the required cutoffs on the
common interval $[-2R,2R]$ at $u_*$.

By \eqref{pc:fine} their weighted cells meet \eqref{pc:cell}
at $u_*$ with anchor $F'_*$. Thus the number of indices in
\eqref{pc:small} is $O(\#\mathcal C_R)\le K^C$.
More generally, the argument gives $O(D)$ whenever the static
indices in \eqref{pc:cell} at $u_*,F'_*$ have cardinality at
most $D$. The larger list still suffices for the time argument.

\begin{proposition}\label{pc:first}
On $X_R^{(1)}$ both degrees are at most $K^C$.
The prescribed exponent $H$ of the phase loss can be arbitrary.
\end{proposition}
\begin{proof}
By the cutoff estimate it suffices to consider $K^C$ groups of
base energies. For each group the projected balls in item~2 have
radius $e^{-K^a/4}<r_K$ and the number of full cubes in
\eqref{pc:small} is $O((\log Q)^{2d})$. Applying the estimate
following \eqref{pc:fine} on each sublist, we thus obtain the
bound $K^C$. Taking $u=x_0$ proves the first assertion.

To prove the estimate for the preimages, fix $y$ for which there
is an admissible preimage $x_0=y-j_0\omega\in X_R^{(1)}$.
For each admissible $x_j=y-j\omega\in X_R^{(1)}$, take its two
witnesses in reverse order. They are usable by the exclusions at
$x_j$. Moreover,
\[
 y=x_0+j_0\omega,\qquad x_j=x_0+(j_0-j)\omega,
       \qquad j_0,j\in\mathcal P_T .
\]
Thus all the phases are tested from $x_0$ and we can apply the
preceding count with $u=y$ and $u_j=x_j$. Here the energy at
$y$ is allowed to depend on $j$, as required.
\end{proof}

\subsubsection{The shorter comparison and the two degrees}

\begin{proof}[Proof of Theorem~\ref{pc:main}]
We first apply Proposition~\ref{pc:first} with $H=3$. Denote
the resulting bound on both degrees by $K^{C_4}$. In order to
improve this bound to $\ell^C$, we apply the proposition again
with lengths $K,\ell$, test $S_K^+$ and rank threshold $\kappa/8$.
At this step we take $H'>C_4+3$ so that the loss $O(K^{-H'})$
is summable even after multiplication by $K^{C_4}$.
In \eqref{pc:angle} at this length
include the unit directions of all nonzero short differences of
centers of the deterministic $K^C$ projected balls of radius
$e^{-K^a/4}$ in item 2. These directions are chosen before the
new exclusions. Denote the new exceptional set by $Z_R$ and let
\[
 X_R=\{x\in X_R^{(1)}\setminus Z_R:
       x+j\omega\notin Z_R\ \text{for every admissible }j\}.
\]
The ordered algebraic descriptions ensure measurability.
By the reverse degree estimate and the change of variables in
\eqref{cur:cmp:pull},
\[
 \mes(X_R^{(1)}\setminus X_R)\le(1+K^{C_4})\mes Z_R
   =O(K^{C_4-H'}).
\]
Since $K\asymp m^{B'}$ for $R=2^m$, the additional losses are
summable. We call the inputs in $X_R$ and all their admissible
outputs endpoints.

We next improve the static cell count. Let $(u,F)$ be a usable
$R$ witness at an endpoint. By item~2, the tracking $K$ label
satisfies \eqref{pc:admissible} with threshold $\kappa/8$.
Indeed $K^{b/2}\le K^{a/2}$ and $2e^{-K^a/2}\le e^{-K^b/2}$.
Moreover $K^{1/B}\ge(\log R)^{B'/B}>\log(2R)$ since $B'>B$.
Thus every $k$ in \eqref{pc:cell} is an admissible forward shift
at length $K$, with the first witness $(u,F)$ and second witness
$(u+k\omega,s)$. By Proposition~\ref{pc:first} at lengths
$K,\ell$, there are at most $\ell^C$ such shifts even when $F$
varies. Taking the representatives from the endpoints, we obtain
the improved bound $\ell^C$ for both the base energy cover at
diameter $\delta_R$ and the count in \eqref{pc:small}. Along the
moving segments we keep the original list.

Use the forward and reverse lists of Proposition~\ref{pc:first}
for these endpoints. Their projected displacements are covered
by $\ell^C$ balls of radius $e^{-\ell^a/4}$. Indeed the two
tracking $K$ labels in each pair agree through order two to
$e^{-K^a/2}$ by item 2. At each endpoint separately the $K,\ell$
comparison gives the same derivatives of the tracking $\ell$
label to $e^{-\ell^a/2}$. Apply Lemma~\ref{pc:chart} to the
unshifted $\ell$ families using the inherited active rank and
auxiliary bounds. This argument does not apply the shorter
comparison simultaneously over the original deterministic list.

Fix one base energy group, one such projected ball and one full
cube of side $(\log Q)^{-2}$. There are $\ell^{O(1)}$ cubes.
In the ball choose a maximal subset with projected
phases $r_K$-separated. Take a representative $u_*$ from this
subset when nonempty. For each member let $g_j$ be the $S_K^+$
label tracking $F'_j$ at $u_j$ and now use the adjusted energies
\[
      t_j=g_j(u_j+d_j),\qquad d_j=\pi^{\mathsf T}\pi(u_*-u_j).
\]
All $|d_j|\le 2e^{-\ell^a/4}$, so the $K$ ball estimates apply
and $|t_j-F'_*|\le e^{-\ell^b}$. We claim that
\begin{equation}\label{pc:middle}
      |t_i-t_j|>e^{-K^{3b}}\qquad(i\ne j).
\end{equation}
The derivatives of $g_i,g_j$ at their own phases agree to
$3e^{-K^a/2}$ through order $\lfloor K^{a/2}\rfloor$, by item 2
and \eqref{cur:cmp:high} for the $R$ labels in one base group.
Here $5\delta_R R^{M K^{a/2}}=o(e^{-K^a})$. Taylor expansion with
common offset $d_j$ thus gives
\[
 |g_i(u_i+d_j)-g_j(u_j+d_j)|
   \le C e^{-K^a/2}
     +C(C K^C e^{-\ell^a/4})^{\lfloor K^{a/2}\rfloor}
   =o(e^{-K^{3b}}).
\]
The direction of $d_i-d_j$ differs by $O(e^{-K^a/4}/r_K)$
from one of the additional directions imposed at $K$,
using the finer projected cover from item 2. The lengths of
these differences are at least $r_K$. The derivative of $g_i$
along the segment from $u_i+d_j$ to $u_i+d_i$ has constant
sign and modulus $\ge K^{-C}/2$ by \eqref{pc:angle} at $K$,
since the errors in direction and the changes of gradient are
smaller than every inverse power of $K$. Integration proves
\eqref{pc:middle}.

To realize these energies at $u_*$ use $n=\lfloor K^{a/4}\rfloor$
and the transfer on $[-n,n]$. On the auxiliary line from
$u_j+d_j$ toward $u_*$ the normalized deficit at $t_j$ is bounded
below by a fixed positive constant out to distance $K^{-C_5}$
for some sufficiently large $C_5$. Indeed use the Taylor argument
for \eqref{pc:fine} with the $K$ ball estimates and degree
$\lfloor K^{a/2}\rfloor-1$. The auxiliary derivatives of $g_j$
through this order are bounded by $2e^{-K^a/2}$ by item 2.
The remainders are $\le e^{-K^{a/2}}$, so the energy replacement
costs $o(1)$ through distance $n$. Splitting proves the initial
deficit. A single application of
\eqref{rul:upper}--\eqref{rul:prop} with half-width $c/\log K$
gives deficit at least $c'/\log K$ at $u_*$ for small enough $c$,
because $\sqrt d(\log Q)^{-2}=o(1/\log K)$. If the auxiliary
distance is zero the initial estimate suffices. The cutoff
consequence at length $2n$ gives residual $o(e^{-K^{3b}})$ by
\eqref{pc:powers}, with negligible mass within $\ell+3$ of
the cuts.

Apply the weighted-cell argument at $K,\ell$ on $[-2K,2K]$.
The original anchor $F'_*$ passes $S_K^+$ and is usable there.
Since $|t_j-F'_*|\le e^{-\ell^b}$, all retained cells belong
to the common static list $\mathcal C_K$ from \eqref{pc:cell}
at these shorter lengths, of cardinality $\ell^C$.
By \eqref{pc:middle} and the weighted-cell estimate the maximal
separated subset has cardinality at most $\ell^C$. By maximality
its $r_K$-balls cover the projected phases in the group. Each ball
contains at most $\ell^C$ members by the improved count in
\eqref{pc:small}. Since there are at most $\ell^C$ choices of the
base energy interval, the projected ball and the full cube, we
obtain both estimates in \eqref{cur:cmp:degree}.

To finish the proof, take the intersection of the eventual
full-measure sets over the countably many tests and thresholds
$\kappa=1/m$. If the formal series is independent of the auxiliary
coordinates and the limiting active singular value exceeds
$\kappa$, then \eqref{jet:tail} implies \eqref{pc:admissible}
for all large $R$. For any $0<c<b$ we use the same tail estimate
at the input through order $\lfloor R^c\rfloor$. By
\eqref{cur:cmp:high} the corresponding auxiliary derivatives at
each shifted witness are bounded by
\[
 e^{-R^a}+5\delta_R R^{M R^c}\le e^{-R^b/3},
\]
after decreasing $a$ as in the choice preceding \eqref{pc:powers}.
Here we used $R^c\log R=o(R^b)$. Finally, testing the invertible
active bordered Hessian on $(w,0)$ gives a positive lower bound
on the limiting active singular value and hence a suitable
threshold $\kappa$.
\end{proof}

\subsection{Transverse encounters on a common coordinate factor}
\label{ph:section}

Let $2\le q<d$, let $\pi:\R^d\to\R^q$ retain the first $q$ coordinates
and put $W=\ker\pi$, $\Omega=\pi\omega$. We use the same projection
between the tori. The Diophantine inequalities for $\Omega$ follow
from \eqref{fm:dc} by extending integer covectors by zero. All record
scales in this subsection are those of Lemma~\ref{cur:lem:riesz} for
$\Omega$, with the indicated geometric thinning. In particular consecutive
retained scales are bounded by fixed powers of each other. The phases,
the measures of exceptions and the shifts by integer multiples of
$\omega$ are still in dimension $d$.

\subsubsection{The second moment}

\begin{theorem}\label{ph:hits}
In Theorem~\ref{cur:thm:hits} take the record scales just specified and
assume $f(X)=f_0(\pi X)$, $g(Z)=g_0(\pi Z)$ on the lifted patches.
Impose its gradient and inverse bounds in dimension $q$ on $f_0,g_0$.
With the original cutoffs on the full patches, the same conclusion holds,
\[
 \int_{\T^d}\left|S^{-1}\sum_{j\in J}K(x,j\omega)-H(x)\right|^2\dd x
                         \le R^C S^{-c_*}
\]
for some $c_*>0$ and every interval $J$ of $S$ integers.
\end{theorem}

\begin{proof}
Take this $q$ in the proof of Theorem~\ref{cur:thm:hits}.
The integrable singularity there is in the $q$ variables
$\pi(z'-z)$, so \eqref{cur:record:4} is applied to $\Omega$.
The discrepancy bounds still use $\omega$ and the full cutoffs.
\end{proof}

\subsubsection{The incidence theorem}

We write $\nabla_A f=\pi\nabla f$ and $H_A f=\pi(D^2 f)\pi^{\mathsf T}$.
For a marked pair put
$\alpha=\nabla_A f$, $\beta=\nabla_A g$, $N=\beta-\alpha$ at their
respective points. The four matrices of \eqref{cur:inc:trans} in this
subsection are formed from $\alpha,\beta,N,H_A f,H_A g$ in dimension $q$.
The symbol $q$ used for a shift in \eqref{cur:inc:peak}--\eqref{cur:inc:staticy}
will here be denoted by $b_*\in\{0,n\}$.

\begin{theorem}\label{ph:incidence}
Use the scales, true short Dirichlet levels and hypotheses of
Theorem~\ref{cur:thm:incidence} with the following changes. Use the
record scales of $\Omega$, the active angle and four active inverse
bounds together with an active coordinate axis $u$ with
$|N\cdot\pi u|\ge c_0$. Assume at the marks
\begin{equation}\label{ph:flat}
 \|\nabla_W f(x)\|+\|\nabla_W g(y_m)\|\le e^{-R^b/4},
 \qquad \nabla_W=(I-\pi^{\mathsf T}\pi)\nabla .
\end{equation}
Then all conclusions of that theorem hold. In particular
\eqref{cur:inc:hit} holds for at least $S^\xi/R^C$ indices with the
true levels and full phase distance while every peak in
\eqref{cur:inc:peak} has one of the alternatives
\eqref{cur:inc:staticx}, \eqref{cur:inc:staticy}. The exceptional sets
are separate in $x,y$, with summable measures over dyadic $R$.
The deterministic list exponent is independent of $C_2,D$; the
upper bound on $\epsilon$ can be chosen independently of $\xi$.
\end{theorem}

\begin{proof}
We first count crossings by fixing the auxiliary coordinates in
the approximations to the two marked levels. To apply
Lemma~\ref{cur:lem:inc-rigidity} in dimension $q$, we have to
control the dependence of the implicit map on the other $d-q$
variables. Finally, we go back to the original approximations in
the transfer of the peak test, where the accuracy needed is much
higher.
\paragraph{Scale hierarchy guide.}
By \eqref{cur:inc:scales}, the length $R$ of the short tests,
the record scale $S$ for the crossings and the range $N_0$ for
the third level satisfy
\[
  R<S<N_0,\qquad R/S\le S^{1/D-1},\qquad S/N_0=S^{-\epsilon}.
\]
Both ratios tend to zero. For the comparison of levels the scales
are $\delta=e^{-R^{a_3}}$, $l=e^{-R^b/7}$ and
$\rho=S^{-1+\xi}$. Here $\delta=o(l)$ and $l=o(\rho)$, since
$\log S=O(R^{1/B})$ and $1/B<b<a_3$.
\paragraph{Approximating the marked levels.}
Use the ordered algebraic approximations in the proof of
Theorem~\ref{cur:thm:incidence} on fixed overlapping lifted boxes.
For a marked level let $p_*$ be its approximant, accurate through
order three to $e^{-R^3}$. At the mark each auxiliary first derivative
of $p_*$ has magnitude $\le e^{-R^b/5}$. Off a summable phase exception
the same holds with bound $R^{2M}e^{-R^b/5}$ for all derivatives
through order three involving an auxiliary coordinate. Indeed apply
the slicing estimate of Lemma~\ref{jet:small} twice with multiplier
$R^M$, taking $M$ large enough for all labels and prescribed translates.
Remove also inverse-power neighborhoods of boundaries of the
semialgebraic sets defined by these derivative inequalities on the
ordered charts. By the grid estimate preceding \eqref{fm:sliding}
this costs summable measure for a sufficiently large fixed power.
Consequently the latter bounds persist on a ball of radius $R^{-C}$
about the mark. These exclusions use $x$ and the prescribed translates
of $y$ separately.

Choose auxiliary coordinates from a fixed grid of mesh at most
$R^{-C}/(10d)$ nearest to those of each mark and hold them fixed
in $p_*$. On a smaller ball the resulting functions, denoted by
$f_0(\pi X),g_0(\pi Z)$, have polynomial $C^3$ bounds and differ from
the true levels in $C^2$ by at most $e^{-R^b/6}$. This follows by
integration of the derivative bounds along the auxiliary segments.
The whole family has polynomial cardinality and complexity with
exponents fixed before choosing $C_2,D$. One may shrink the balls
by a further fixed power to preserve all active margins.

\paragraph{Crossings and the third level.}
Use the fine grid of the counting step of
Theorem~\ref{cur:thm:incidence} on these smaller balls. Apply
Theorem~\ref{ph:hits} with the frozen functions on each patch pair.
The Haar mean at the initial phase has an inverse-power lower bound
because \eqref{cur:inc:init} and the approximation error put the
corresponding target level in the inner patch with an inverse-power
margin. One can solve in an active target coordinate, integrating
over all remaining coordinates. Thus outside measure $R^C S^{-c}$
there are at least $S^\xi/R^C$ initial hits, by the same second moment
argument. The bounds on the $u$ derivative imply both a frozen
crossing and a true crossing on the same line at distance $O(\rho)$
from $x$, differing from each other by $O(e^{-R^b/6})$. Here and below
$e^{-R^b/7}$ beats any fixed inverse power of $S$ by $1/B<b$.
Choose inner margins and $D$ as in Theorem~\ref{cur:thm:incidence}
to ensure the full distance assertion of \eqref{cur:inc:hit}.

Take the third ordered algebraic label $r$ of that proof with the
translation $b_*\omega$ absorbed. At the frozen crossing $X=s+\tau u$,
$s\in u^\perp$, $Z=X+p$, $p=j\omega$, $v=k\omega$ in bounded lifts,
every peak under consideration gives
\begin{equation}\label{ph:small}
 g_0(\pi Z)=f_0(\pi X),\qquad
 |r(X+v)-f_0(\pi X)|\le l,\qquad l=e^{-R^b/7}.
\end{equation}
This follows from \eqref{cur:inc:rsmall} at the true crossing, the
Lipschitz bound for the third true label and its algebraic approximation.
The replacement of the threshold by $l$ is confined to classifying
the offsets.

Use $\alpha=\nabla f_0(\pi X)$, $\beta=\nabla g_0(\pi Z)$ for the
$q$-vectors and $c=\nabla r(X+v)$ for a $d$-vector. We write $e=\pi u$.
Slicing \eqref{ph:small} in all $d-1$ coordinates $s$, with multiplier
$S^{16}$ and summed over $j,k$, gives for any prescribed fixed $K$
\begin{equation}\label{ph:tangent}
 c=\pi^{\mathsf T}(\alpha+\lambda N)+O(S^{-K}),\qquad
 \lambda=\frac{c\cdot u-\alpha\cdot e}{N\cdot e}.
\end{equation}
Here we have discarded a set of $s$ of measure $O(R^C S^{-10})$.
On interchanging the two marks as in \eqref{cur:inc:reverse},
$N$ changes sign and $\lambda$ is replaced by $1-\lambda$.
Since $\max(|\lambda|,|1-\lambda|)\ge1/2$, we may work in the
order for which $|\lambda|\ge1/2$. Moreover the active angle
bounds $|\pi c|$ from below, as is seen by taking the wedge of
\eqref{ph:tangent} with $\alpha$ in the active variables. The
gradient bounds give $|\lambda|\le C$ and the slope assumption
implies $|c\cdot u-\alpha\cdot e|\gtrsim1$. In the rest of the
classification $X,p,v,s,j,k$ denote the variables in this order.

\paragraph{Multiplicity and exceptional Hessians.}
For fixed $\alpha$ the map
\begin{equation}\label{ph:normalmap}
 z\longmapsto
 \left(g_0(z),\frac{(\nabla g_0(z)-\alpha)_{e^\perp}}
                         {(\nabla g_0(z)-\alpha)\cdot e}\right)
 \quad (z\in\R^q)
\end{equation}
has a uniformly bounded inverse derivative on the small patches,
by the fourth active matrix in \eqref{cur:inc:trans}, or the third
in the reversed order. It has the local inverse Lipschitz bound by
the same comparison with the derivative at the center as in
\eqref{cur:inc:normalmap}. The separation proof there applies to
$\pi Z$ using the active components of $D_s\tau_j$. Indeed if the
two crossing times differ by $\le S^{-C_3}$, their derivatives differ
by $O(S^{-C_3+16})$ outside $s$ measure $R^C S^{-10}$ summed over
pairs. The values of $g_0$ and the two source gradients differ by
$O(R^C S^{-C_3})$. Thus the active target points differ by
$O(R^C S^{-C_3+16})$, contradicting \eqref{fm:dc} on $(j-j')\Omega$
for large $C_3$ and then $D$. At fixed $s,v$ the number of possible
$j$ is now $R^{O(1)}$, since the small-value intervals in $\tau$
in \eqref{ph:small} with $|c\cdot u-\alpha\cdot e|\gtrsim1$ have
total length $O(R^C l)$ and polynomially many components.

The exclusion $\|D^2r\|>S$ with its $S^{-2}$ enlargement in
Theorem~\ref{cur:thm:incidence} applies in full dimension. In its
area estimate solve $f_0(\pi X)=r(z)$ in an active coordinate of
$X$ with derivative bounded below. The other $d-1$ coordinates and
$z\in\R^d$ still give a map into $(s,v)$ of bounded derivative
and thickening by $O(l)$ costs $O(R^C l)$ volume. Hence the integrated
bad volume is $O(R^C/S)$ as there. Throughout the proof a family of
bad $v$ sets of polynomial complexity at fixed $s$, of integrated
volume $O(R^C S^{-c'})$, costs at most
\begin{equation}\label{ph:discard}
 C R^C N_0\big(S^{-c'}+N_0^{-c_2}\big)
\end{equation}
in the count integrated in $s$, by \eqref{cur:inc:disc} and the
fixed-input multiplicity. This uses the full orbit for $v$.
The exceptional $s$ sets themselves cost $O(R^C S^{-9})$ in the
integrated number of crossing indices. In the reversed order the
change back is the translation of \eqref{cur:inc:reverse} separately
for each $j$.

\paragraph{The implicit map.}
As in the proof of \eqref{cur:inc:solve}, change $\tau$ by $O(l)$ at
fixed $s,v$ to solve $r(X+v)=f_0(\pi X)$. The Hessian exclusion gives
the needed derivative control on the $S^{-2}$ ball. For the new $X$
solve for $U\in\R^q$ by setting $z=\pi X+U$ in \eqref{ph:normalmap}
and prescribing the right side
\[
 \left(f_0(\pi X),
 \frac{(\pi c-\alpha)_{e^\perp}}{(\pi c-\alpha)\cdot e}\right).
\]
Here $c,\alpha$ are recomputed at the new point. By
\eqref{ph:tangent} the solution $U=F(s,v)$ is within $R^C S^{-K}$
of $\pi p$. The local analytic graphs have polynomial complexity
and multiplicities by the two nonzero implicit Jacobians, with the
same enlarged domains as in the original proof. We set
$z=\pi X+F(s,v)$, $\beta=\nabla g_0(z)$ and recompute $\lambda$
by \eqref{ph:tangent}. The active identity
\[
 \pi c=(1-\lambda)\alpha+\lambda\beta
\]
is now exact. The remaining components of $c$ are $O(S^{-K})$ at
observations. The two exact value equations imply
\[
 (c\cdot u-\alpha\cdot e)\tau_v+c^{\mathsf T}=0,\qquad
 (N\cdot e)\tau_v+\beta^{\mathsf T}F_v=0 .
\]
Consequently, writing $F_A=F_v\pi^{\mathsf T}$, we have on the local graphs
\begin{equation}\label{ph:identities}
 c=\lambda F_v^{\mathsf T}\beta,\qquad
 (I_q-F_A)^{\mathsf T}\beta=(1-\lambda^{-1})\alpha .
\end{equation}
Indeed $c^{\mathsf T}=\lambda\beta^{\mathsf T}F_v$ by eliminating
$\tau_v$. Projecting onto the active variables and substituting
$\pi c=(1-\lambda)\alpha+\lambda\beta$ proves the second identity.
We work on the open set where $|\lambda|$ and the two denominators
are bounded below, keeping fixed margins at the observations.

\paragraph{Choices for arithmetic and slicing.}
Apply Lemma~\ref{cur:lem:inc-rigidity} in dimension $q$ at scale
$N_0$ with frequency $\Omega$. Fix its cube exponent $a$, inverse
exponent $B_0$ and precision $T_*>10(B_0+A+2)$. We write $m_*,H_*,
\epsilon_*,\eta_*$ for its other parameters, increasing $H_*$ so
$H_*>\max(A+2,T_*)$. Choose
\[
 0<h_0<a,\qquad (d-q)h_0<\epsilon_*/4,\qquad
 0<\eta<\min(1,\eta_*).
\]
Choose a fixed integer $m_1\ge \max(3,m_*)$ so large that
$m_1 h_0>H_*+10$. Take
$K>100(m_1+H_*+T_*+100)$ in \eqref{ph:tangent}.
We use $0<\epsilon<1/2$ and decrease it below further fixed positive
bounds at the end. We may require $D$ large enough to absorb any
fixed powers $R^C$ in pointwise estimates below into a factor $S$.

\paragraph{Auxiliary derivatives at the observations.}
For each auxiliary coordinate vector $w$ the function
\[
 h_w=\beta^{\mathsf T} F_v w
\]
has size $O(S^{-K})$ there by the first identity of
\eqref{ph:identities}. Slice $h_w$ and $F-\pi p$ in $s$ at fixed
$v,p$ from every orbit pair, using the bound $S^{-K+2}$ and multiplier
$S^{16}$. Outside total $s$ measure $R^C S^{-10}$,
\begin{equation}\label{ph:sder}
 \|D_s h_w\|+\|F_s\|\le S^{-K+20}
\end{equation}
at all remaining observations. As in the slicing of the displacement
in Theorem~\ref{cur:thm:incidence}, the estimate applies to the local
implicit derivatives. The translates absorbed into $r$ come from
the fixed polynomial family. The variables $p,v$ supply only
$O(SN_0)$ pairs with boundedly many lifts.

Now fix $s$ and slice the entries of $F_s$ in $v$ with threshold
$S^{-K+20}$ and multiplier $S$. The bad sets have volume $O(R^C/S)$
at each $s$, so \eqref{ph:discard} applies. Here one uses the implicit
graphs with $v$ free. Their equations contain no $j,k$ or $p$.
At the retained observations $\|D_v F_s\|\le S^{-K+22}$.
Let $H=D^2g_0(z)$ and $b_w=F_v w$. Since
$z=\pi X+F(s,v)$, differentiating the definition of $h_w$ gives
\[
 D_s h_w=b_w^{\mathsf T}H(\pi X_s+F_s)
              +\beta^{\mathsf T}D_vF_s[w].
\]
By \eqref{ph:sder} and the bound on $D_vF_s$, we have
\begin{equation}\label{ph:auxlinear}
 |\beta^{\mathsf T}b_w|\le C S^{-K},\qquad
 \|b_w^{\mathsf T} H(\pi X_s+F_s)\|\le S^{-K+24}.
\end{equation}

To see why these bounds control $b_w$, take any unit $t\in\R^q$
perpendicular to $N$ and use
$\sigma=\pi^{\mathsf T}(t-(t\cdot e)e)\in u^\perp$.
The derivative of the exact target value equation in $s$ gives
\[
 N^{\mathsf T}\pi X_s\sigma=-\beta^{\mathsf T}F_s\sigma .
\]
Since $N\cdot t=0$ and $\pi X_s\sigma-t$ is parallel to $e$,
\[
 \pi X_s\sigma-t
   =-\frac{\beta^{\mathsf T}F_s\sigma}{N\cdot e}e .
\]
It follows from \eqref{ph:auxlinear}, on taking the supremum
over such $t$, that
\[
 \dist(Hb_w,\R N)\le C S^{-K+24}
                      +C R^C\|F_s\||b_w|.
\]
Choose $\lambda'$ so that $Hb_w+\lambda' N\perp N$. Applying
the fourth inverse in \eqref{cur:inc:trans} in the chosen order to
$(Hb_w+\lambda' N,\beta^{\mathsf T}b_w)$, we obtain
\[
 |b_w|\le C S^{-K+24}+C R^C S^{-K+20}|b_w|.
\]
The coefficient of $|b_w|$ on the right is less than $1/2$ for
large $R$. Hence
\begin{equation}\label{ph:aux}
                     |F_v w|\le S^{-K+26}.
\end{equation}
Here we differentiated $h_w$ on the implicit graph and used its
smallness only at the observations through \eqref{ph:sder}.

At fixed $s$ iterate the slicing estimate in $v$ on $F_v w$ through
$m_1+1$ further derivatives with multiplier $S$ each time, starting
from \eqref{ph:aux}. Each exceptional volume is $O(R^C/S)$ by
polynomial complexity, hence covered by \eqref{ph:discard}. We obtain
at every retained observation
\begin{equation}\label{ph:auxhigh}
 \|\partial_v^\mu F\|\le S^{-K/2}
 \quad (1\le|\mu|\le m_1+2,\ \mu\text{ involves a coordinate in }W).
\end{equation}

\paragraph{Reduction to the square arithmetic lemma.}
Use cylindrical decomposition with $s$ ordered first and then $v$
as in Theorem~\ref{cur:thm:incidence}. In bounded $v$ lifts use boxes
that are products of an active cube of side $N_0^{-a}$ and an
auxiliary cube of side $N_0^{-h_0}$. On each retained graph require
the $C^{m_1+2}$ norm of $F(s,\cdot)$ to be at most $N_0^\eta$ on a
neighborhood of the box. As there, slice successively from the fixed
bound on $F$ with multiplier $N_0^{\eta/(2m_1+4)}$ and discard an
$O(N_0^{-h_0})$ neighborhood of the bad sets and cell boundaries.
The bad volume at each $s$ is bounded by
\[
 R^C\big(N_0^{-\eta/(2m_1+4)}+N_0^{-h_0}\big).
\]
This uses neighborhoods of semialgebraic sets of polynomial complexity
before taking the grid, so \eqref{ph:discard} applies.

For such a box let $v_W^0\in W$ denote its auxiliary center and put
\[
                F^0(t)=F(s,\pi^{\mathsf T}t+v_W^0).
\]
This map on the active cube has the derivative bounds for the
arithmetic lemma. Taylor expansion from an observed input $v$ along
the auxiliary segment to $\pi^{\mathsf T}\pi v+v_W^0$ gives
\begin{equation}\label{ph:freeze}
 \max_{0\le i\le2}
 \left\|D^i F^0(\pi v)-D_A^i F(s,v)\right\|
 \le C_{m_1}\big(S^{-K/2}+N_0^{\eta-m_1 h_0}\big)
 \le N_0^{-H_*-2}.
\end{equation}
Here $D_A$ denotes differentiation in the active $v$ variables.
The positive-order Taylor coefficients are bounded by
\eqref{ph:auxhigh}. The segment has length $O(N_0^{-h_0})$,
so the remainder is $O(N_0^{\eta-m_1 h_0})$ by the derivative
bound on the box, even after two active differentiations.
Since $m_1 h_0>H_*+10$ and $\eta<1$, combining
\eqref{ph:freeze} with $|F(s,v)-\pi p|\le R^CS^{-K}$ gives
$|F^0(\pi v)-\pi p|\le N_0^{-H_*}$.

The integer inputs to Lemma~\ref{cur:lem:inc-rigidity} are $k$ with
the first $q$ integer lift coordinates and the outputs are $j$ with
the corresponding target lift coordinates. In the reversed order the
times are $k-j,-j$ in the initial notation. The active projection
determines at most one output at this precision by \eqref{fm:dc}.
Within a box the remaining input lift coordinates are unique for
a given integer time. Counting a crossing index only once for a
given pair and graph, boxes having fewer than
$N_0^{1-aq-\epsilon_*}$ distinct inputs thus contribute at most
\[
 R^C N_0^{aq+(d-q)h_0}N_0^{1-aq-\epsilon_*}
          \le R^C N_0^{1-3\epsilon_*/4}.
\]
In every remaining box the lemma and \eqref{ph:freeze} give a
$q$-by-$q$ matrix $M$ such that at the observations
\begin{equation}\label{ph:aff}
             \|F_A-M\|+\|D_A^2F\|\le 2N_0^{-T_*}.
\end{equation}
Each of $M,I_q-M$ is zero or invertible with inverse norm
$\le N_0^{B_0}$.

By \eqref{ph:identities}, $|\pi c|\gtrsim1$ excludes $M=0$.
Fix the auxiliary coordinates of $v$. The argument following
\eqref{cur:inc:normal} applies to $F_A$ with $\pi c$ in place
of $c$. In fact, for a unit $w\perp\pi c$ the derivative in
direction $\pi^{\mathsf T}w$ satisfies $D_w X=0$ by the first
value equation; hence $\beta^{\mathsf T} F_A w=0$,
$D_w\alpha=0$ and $D_w\beta=HF_Aw$. Differentiating
\eqref{ph:identities} and projecting onto $\alpha^\perp$
therefore gives
\[
 \dist((I_q-F_A)^{\mathsf T}H F_Aw,\R\alpha)\le C N_0^{-T_*}
\]
by \eqref{ph:aff}. If $M\ne I_q$, the two inverse bounds
and the bordered inverse for $g_0$ give, as before,
$\tfrac12N_0^{-B_0}\le |F_Aw|\le C N_0^{-T_*+B_0}$,
contrary to $T_*>2B_0$. Thus $M=I_q$.

\paragraph{Uniform lists and transfer.}
Combining \eqref{ph:sder}, \eqref{ph:aux} and \eqref{ph:aff} for
$M=I_q$ gives
\[
       \|D_{s,v}(F(s,v)-\pi v)\|\le C N_0^{-T_*}.
\]
Use the displacement-image argument of
Theorem~\ref{cur:thm:incidence} on the global implicit systems for
the frozen labels and $r$. Require nonzero Jacobians and this full
derivative inequality, with no orbit points, arithmetic boxes or
fine phase grids in the description. The only auxiliary grid in
the label family was fixed before $C_2,D$. To recall the estimate,
on a projected interval of any coordinate of $U-\pi v$ select
bounded semialgebraic witnesses and subdivide into smooth monotone
pieces of all coordinates. With that coordinate as parameter $t$,
the implicit equations give
$1\le C N_0^{-T_*}(|s'(t)|+|v'(t)|)$. Integration and the polynomial
complexity bound cover the image by $R^{O(1)}$ balls of radius
$R^C N_0^{-T_*}$. The error in replacing $U$ by $\pi p$ is smaller.
Modulo $\Z^q$ the resulting difference is $(j-k)\Omega$ in the
original order and $-k\Omega$ in the reversed order, now using
the initial integer indices. Each ball admits at most one integer
of size $O(N_0)$ by \eqref{fm:dc}. Taking the unions gives the
lists $\mathcal L_R,\mathcal K_R$ of the theorem.

For example take
\[
 0<\epsilon<\tfrac18\min\{1,c_2,h_0,\eta/(2m_1+4),\epsilon_*\}.
\]
Then \eqref{ph:discard} and the sparse box estimate cost in total
$O(R^C S^{1-c})$ indices integrated in $s$ for some $c>0$.
All exceptional choices of third labels or pairs are included.
For each $s,j$ the initial coordinate along $u$ ranges over length
$O(\rho)$ for a crossing on a fixed patch. Undoing each reversed
translation separately, the discarded count integrated in $x$
is therefore $O(R^C\rho S^{1-c})$. Since $\rho S=S^\xi$, Markov's
inequality retains the asserted lower bound on the number of
crossings outside $x$ measure $O(R^C S^{-c})$, after adjustment
of the powers of $R$.

Finally use \eqref{cur:inc:staticset} with the original algebraic
approximants $p_*$ to the true levels. Its witness at the moved
phase is the actual peak energy. For $\ell=k-j$ use $Z=x+tu+j\omega$
and for $\ell=k$ use $Z=x+tu$. The error from $p_*(Z)$ is
$O(\delta)+O(e^{-R^3})$ by the true crossing and the Lipschitz bounds.
Thus the same boundary exclusion and transfer as in
Theorem~\ref{cur:thm:incidence} give the stated alternatives at the
original phases with the original exponents $a_0,a_1,a_2,a_3$,
where $a_2=(a_0+a_1)/2$. Only the offset classification used the
coarser accuracy in \eqref{ph:small}. All estimates for the list
and static set complexities precede the fine grid choice. Choose
$C_2$ large enough for the boundary exclusions and $D$ last as in
that theorem. The upper bound on $\epsilon$ is independent of $\xi$.
\end{proof}

\subsubsection{Successive marked targets}

\begin{lemma}\label{ph:marks}
Suppose the two samples $(x,E),(y,E)$ of Theorem~\ref{jet:main}
have polynomially bounded solutions and formal series depending on
the first $q$ coordinates only. Assume the active angle and four
active inverse bounds at their limiting jets. Use
\eqref{cur:inc:powers} with $a_4$ below the exponents in
\eqref{jet:tail} and Lemmas~\ref{jet:thin}, \ref{lem:marks}.
On separate full-measure phase sets, for all large dyadic $R$,
the indices in \eqref{cur:inc:m} are in a deterministic list of
size $R^{O(1)}$. At $x,y$ and simultaneously at every such $y_m$
there are true short marks as in Lemma~\ref{lem:marks} with
the active bounds up to fixed margins and with \eqref{ph:flat}.
The iteration estimate \eqref{cur:inc:iterate} holds along chains starting at $w_0=E$ for the
target alternative of Theorem~\ref{ph:incidence}.
\end{lemma}

\begin{proof}
Fix the growth bounds and margins. For the input at $y$,
\eqref{jet:tail} and formal flatness give \eqref{pc:admissible}
by testing the limiting border on $(w,0)$. Thus the deterministic
list and the full jet comparison \eqref{cur:cmp:jet} follow
from the first comparison in Theorem~\ref{pc:main}, with
$(2,0)$ as the second test. This first comparison uses only
$1/B<b$ and the gap between $b$ and the thin-fiber exponent.
Include zero with the original test.
The same argument gives the list of $n$ at $x$.

Use Lemma~\ref{lem:marks} simultaneously on these polynomial
lists, increasing its phase loss exponent. At a shifted target the
test is $S_R^{2,0}$ at $w_m$, so $|g(y_m)-w_m|\le e^{-R^{a_4}}$.
The jet comparisons just proved, that lemma and \eqref{jet:tail}
give the active margins and \eqref{ph:flat} uniformly. In particular
a single active axis chosen with a strict slope margin at the limiting
pair works throughout. No formal jet at a shifted energy is needed.

Since \eqref{cur:inc:staticy} is unchanged, taking its
witness at $m'=m+b_*+k-j$ gives \eqref{cur:inc:iterate}.
The bounds following that estimate apply starting at $w_0=E$
and justify use of the original lists at every step. Finally
take the countable intersection over the growth bounds and
margins.
\end{proof}

\section{Localization for a common active space}\label{part:15}

In this section we complete the localization argument whenever the active space $V_x$ is constant at almost every energy. We first establish propagation and localization on a fixed active coordinate subspace (Propositions~\ref{pp:exclude} and~\ref{pp:sample} together with Corollary~\ref{pp:joint}) and then use integral changes of space-time coordinates to prove the general reduction (Theorem~\ref{dens:loc}).

\subsection{Propagation and localization on a fixed set of active coordinates}
\label{pp:sec}

Fix $2\le q<d$ and write $\pi X$ for the first $q$ coordinates
of $X$. We write $D_A,D_B$ for differentiation in the first $q$
and last $d-q$ coordinates, respectively. For a sample $(x,E)$ of
Theorem~\ref{jet:main} admitting a polynomially bounded solution, put
\[
    p_x=\pi v_x,\qquad H_x=\pi\mathcal H_x\pi^{\mathsf T},\qquad
    B_x^{[q]}=\begin{pmatrix}H_x&p_x\\p_x^{\mathsf T}&0\end{pmatrix}.
\]
Let $\mathcal A^{[q]}\subset\mathcal X\times U$ consist of these
samples with
\begin{equation}\label{pp:axes}
       D_B F_{x,E}=0\quad\text{as a formal series},\qquad
       \det B_x^{[q]}\ne0 .
\end{equation}
This is a Borel set. The rows of
$\left(\begin{smallmatrix}p_x^{\mathsf T}\\H_x\end{smallmatrix}\right)$
span $\R^q$, since a kernel vector extended by zero would be in
$\ker B_x^{[q]}$. Thus $V_x$ of \S\ref{pair:sec} is precisely
$\R^q\times\{0\}^{d-q}$ here. The converse with the same border
condition follows from the definition of $V_x$.

Define $a_x\in\R^q$ uniquely by
$p_x\cdot a_x=1$, $H_xa_x\in\R p_x$, using the bordered inverse.
For two samples in $\mathcal A^{[q]}$ at the same energy require
\begin{equation}\label{pp:transverse}
  p_x\wedge p_y\ne0,\qquad
  (p_y-p_x)\cdot a_x\ne0,\qquad (p_y-p_x)\cdot a_y\ne0 .
\end{equation}
Indeed $H_x$ sends $p_x^\perp$ isomorphically onto $a_x^\perp$
by symmetry and the border condition. Consequently the last two
inequalities are precisely the invertibility conditions for the
last two matrices of \eqref{cur:inc:trans} in the active coordinates
at the limiting jets, with $N=p_y-p_x$.

\subsubsection{Counting exceptional rows in the moving tube}

\begin{proposition}\label{pp:exclude}
In Proposition~\ref{cur:pr:exclude} set $U_f=(f,\nabla_A f)$,
where $\nabla_A f=\pi\nabla f$. Replace the two derivative conditions
at $x$ in item 2 by
\begin{equation}\label{pp:input}
 \|D_A U_f(x)\|\le C,\qquad
 \inf_{|w|=1,\ w\in\R^q}|D_A U_f(x)w|\ge 1/C,\qquad
 \|D_B U_f(x)\|\le e^{-R^b/2}.
\end{equation}
The conclusion is unchanged, with the same scale choices and the same
sufficient condition for item 4.
\end{proposition}

\begin{proof}
As in Proposition~\ref{cur:pr:exclude}, it suffices to prove
\eqref{cur:pr:bad} for the nodes in \eqref{pr:marked}. The
choice of cuts, the comparison of the real levels and
Lemma~\ref{cur:pr:remote} are unchanged. The source rank
is used only in counting these nodes.

Take $r_0=\lceil R^{P_2}\rceil$, $\tau=R^{b'}$, $1/B<b'<b$.
For each fractional mesh offset the test compares $f(x)$
with a short eigenvalue at
$Z=x+(an+k)\omega$, where $k=\lfloor i\rfloor$ for the
marked node $i$ and $|k|\le2N+2$. By \eqref{pr:markedjet},
the algebraic approximants $F,G$ of these two levels at
$X=x,Z$ agree through order two to $O(N^8e^{-\tau})$.
The losses are summable since $S\ge R^D$ and the prescribed
lists have polynomial size. The two untranslated charts have
complexity $R^{O(1)}$ and $\log N=O(R^{1/B})=o(\tau)$.

Choose $q$ rows of $D_A U_f(x)$ with inverse norm at most
$C\sqrt{q+1}$, by Cauchy--Binet on an orthonormal basis of the
column space as in \S\ref{cur:cmp:section}. Denote the same
rows of $U_F,U_G$ by $U,V$. In bounded phase lifts the pairs satisfy
the semialgebraic conditions
\begin{equation}\label{pp:row}
 \begin{split}
 |U(X)-V(Z)|+\|D_AU(X)-D_AV(Z)\|
       +\|D_BU(X)\|+\|D_BV(Z)\|&\le e^{-\tau/2},\\
 \|(D_AV(Z))^{-1}\|&\le 2C\sqrt{q+1}.
 \end{split}
\end{equation}
In fact, the errors in each of the first two orders are
$O(N^8e^{-\tau})=o(e^{-\tau/2})$. Together with \eqref{pp:input}
this bounds the mixed derivatives of $G$ as well, since
$\tau=o(R^b)$. The selected minor at $Z$ differs from the one at
$x$ by $o(1)$, proving the inverse bound in \eqref{pp:row}.

Now regard $X,Z$ as independent variables in \eqref{pp:row}.
By Lemma~\ref{pc:chart} with $K_0=2C\sqrt{q+1}$ and
$\epsilon=e^{-\tau/2}$, the displacements $\pi(Z-X)$ modulo
$\Z^q$ belong to $R^{O(1)}$ balls of radius at most
$R^C e^{-\tau/2}\le e^{-\tau/3}$. The cover depends only on the
two untranslated templates and the choice of the minor. For fixed
$a,n$, two marked rows with $k\ne k'$ would give first coordinates
separated by
\[
 \|(k-k')\omega_1\|_{\T}\ge c(5N)^{-A}>2e^{-\tau/3}
\]
by \eqref{fm:dc} and $\log N=o(\tau)$. Thus each ball accounts
for at most one $k$ and there are only $R^{O(1)}$ marked rows.

The exponent in this bound depends on the fixed templates
and lists and is independent of $D$. This proves
\eqref{cur:pr:bad}, so Lemma~\ref{pr:common} and the index
argument of Proposition~\ref{cur:pr:exclude} give the contradiction.
\end{proof}

\subsubsection{Exclusion of distant peaks}

\begin{proposition}\label{pp:sample}
There is a Borel full Haar measure set $\mathcal X_q\subset\mathcal X$
such that if $x,y\in\mathcal X_q$, $(x,E),(y,E)\in\mathcal A^{[q]}$
and \eqref{pp:transverse} holds, every nonzero polynomially bounded
solution at $(x,E)$ satisfies \eqref{cur:rate}.
\end{proposition}

\begin{proof}
We apply the argument of Proposition~\ref{cur:pair-sample}
with the record scales of $\pi\omega$. Fix a compact window
in $U$, common integer growth bounds $(P,p)$ with $P\ge2$
and $0<\eta<\min(1/2,1/C_0)$. Suppose there are arbitrarily
large $|n|$ for which the real solution at $x$ satisfies
\begin{equation}\label{pp:peak}
   \max_{k\in\Z,\ |k|\le |n|^\eta}\|Y(n+k)\|\le 2\|Y(n)\|.
\end{equation}
Take $R$ the first dyadic integer at least $(4\log |n|)^B$, so
$T=\lceil\exp(R^{1/B})\rceil\ge |n|^4$.

Use \eqref{cur:inc:powers} with $a_4$ below the exponents
in \eqref{jet:tail}, Lemmas~\ref{lem:marks} and \ref{jet:thin}
and the good-cut estimates. Take $b$ small, then $B,B',B''$
large in the order required by Theorems~\ref{pc:main}
and \ref{ph:incidence}. Fix the remaining parameters as in
Proposition~\ref{cur:pair-sample}, using the upper bounds for
$\alpha,\epsilon$ from Proposition~\ref{pp:exclude} and
Theorem~\ref{ph:incidence}, respectively.

Define $C_x,C_y$ as in Proposition~\ref{cur:pair-sample}.
For $z=x,y$ the input tracking selection satisfies
\eqref{pc:admissible}. Indeed, the active rank follows from
\eqref{pp:axes} while \eqref{jet:tail} bounds all derivatives
involving an auxiliary index through order $R^{b/2}$ by
$e^{-R^\nu/2}$ with $\nu>b$. Thus by Theorem~\ref{pc:main}
both sets have at most $L_*=\lceil(\log\log R)^C\rceil$
elements and are contained in deterministic lists of size
$R^C$. Also $n\in C_x$ by \eqref{pp:peak}. Use these lists
for $n,m$ in Theorem~\ref{ph:incidence}. As its list exponent
is independent of $C_2,D$, the same choice of $A_0$ relative
to the total multiplicity in Lemma~\ref{cur:pr:remote} makes
the losses summable. We choose $C_2>C_3+1$ sufficiently large
and $D$ last. The countable intersection of the separate
full-measure sets in the two phases, with $\mathcal X$,
defines $\mathcal X_q$.

By Lemma~\ref{cur:lem:riesz} for $\pi\omega$, the annulus
argument of \eqref{cur:end:annuli} gives a retained scale
$R^D\le S\le |n|^{\delta_0}$ such that
\begin{equation}\label{pp:annuli}
 |i-i'|\notin[S^\gamma,S^2]\qquad(i,i'\in C_z,\ z=x,y).
\end{equation}
Since $4N\le |n|^\eta$ and $|n|+S^2\le T$, this proves
item 1 of Proposition~\ref{pp:exclude} at both initial phases.

We check the inputs for successive targets. At $x$ the true
short label of Lemma~\ref{lem:marks} satisfies \eqref{pp:input}
by \eqref{pp:axes} and \eqref{jet:tail}, since the errors through
order two are $O(e^{-R^{a_*}}+e^{-R^\nu/2})$ with $a_*,\nu>b$.
At $y_m$ Lemma~\ref{ph:marks} gives \eqref{ph:flat} and the
four active inverse bounds by \eqref{pp:transverse}. Take an
active axis on which $p_y-p_x$ has a nonzero component. The
slope margin persists at the true crossings and the marked
ball contains $y'$ by the choice of $C_2,D$, giving also the
cutoff required in item 2. By \eqref{cur:inc:iterate} all the
marks through $L_*+1$ steps satisfy \eqref{cur:inc:init}.
Thus Theorem~\ref{ph:incidence} gives the same two alternatives
at each step.

Apply the successive target argument of
Proposition~\ref{cur:pair-sample} with \eqref{pp:annuli}.
Here the shift in \eqref{cur:inc:peak} is $0$ or $n$.
The increments $n+k-j$ have constant sign and modulus
$\ge |n|/2$, so some crossing has only the source alternative
for the shift $n$. At this crossing every peak has
$|k|<S^\gamma$ or, only for shift zero,
$|k-j|<S^\gamma$ with $k-j\in\mathcal L_R$. This proves
item 3 and gives item 4 by Lemma~\ref{cur:pr:remote}.
The contradiction excludes \eqref{pp:peak} for all large $|n|$.
The rate follows as in Proposition~\ref{cur:pair-sample}.
For complex solutions apply the result to the nonzero real
and imaginary parts and sum the squared norms.
\end{proof}

\subsubsection{Directions and partners within a stratum}

\begin{lemma}\label{pp:partner}
The image of $\nu|_{\mathcal A^{[q]}}$ under
$(x,E)\mapsto(E,p_x/|p_x|)$ is absolutely continuous with respect
to Lebesgue measure times surface measure on $\mathbb S^{q-1}$.
For $\rho$-almost every $E$ such that
$m_q(E)=\nu_E(\mathcal A^{[q]}_E)>0$, let
\[
 \mu=\frac{\nu_E|_{\mathcal A^{[q]}_E}}{m_q(E)},\qquad
 \sigma=(p_\cdot)_*\mu .
\]
Then the direction law under $\mu$ is absolutely continuous. If
$\sigma$ is not concentrated on any hyperplane
$P(a)=\{p\in\R^q:a\cdot p=1\}$, then for $\mu$-almost every $x$
a set of positive $\mu$-measure of $y$ satisfies \eqref{pp:transverse}.
\end{lemma}

\begin{proof}
Apply the projected assertion proved in
Proposition~\ref{cur:pr:partner} with $p=\pi v$ and $q$ active
variables. By \eqref{pp:axes} the required border is invertible.
We restrict to $\mathcal A^{[q]}$ only after passing to the
limit in total variation. In particular no formal flatness
condition is imposed on the finite-volume branches.

By Lemma~\ref{one:local} the energy marginal of this restriction
is $m_q(E)w(E)\dd E$. Dividing the joint density by $m_q(E)w(E)$
where it is positive and finite proves the assertion for $\mu$.
Under the last hypothesis the two cases in the proof of
Proposition~\ref{cur:pr:partner} apply to $(p_x,a_x)$ in $\R^q$,
since $p_x\in P(a_x)$ and $q\ge2$. They give a positive measure
of $y$ with $p_y\notin P(a_x)$ and $p_x\notin P(a_y)$ for
$\mu$-almost every $x$. Parallel directions have zero measure,
which proves \eqref{pp:transverse}.
\end{proof}

\begin{corollary}\label{pp:joint}
On $\mathcal B_q=\{E\in U:m_q(E)=1\}$ the spectral conclusion
of Theorem~\ref{cur:thm:fixed} holds, including the simultaneous
assertion for Borel subsets.
\end{corollary}

\begin{proof}
For $\rho$-almost every $E\in\mathcal B_q$ we have $\mu=\nu_E$.
By Proposition~\ref{pr:partner},
\[
 \int p\dd\sigma(p)=\pi\int v_x\dd\nu_E(x)=0.
\]
Thus $\sigma(P(a))=1$ is impossible, since taking the scalar
product with $a$ would give $0=1$. Moreover,
$\nu_E(\mathcal X_q)=1$ for $\rho$-almost every $E$ by the
phase marginal bound. It follows from Lemma~\ref{pp:partner}
that for almost every sample over $\mathcal B_q$ the set of
partners $y\in\mathcal X_q$ has positive conditional measure.
This condition is Borel by integration in $y$ against $\nu_E$.

Hence Proposition~\ref{pp:sample} gives \eqref{cur:rate} at
$\nu$-almost every sample over $\mathcal B_q$. The disintegration
in phase, local trace domination and Wronskian argument at the
end of the proof of Theorem~\ref{cur:thm:fixed} now apply with
$\mathcal B_q$ in place of $\mathcal B_*$. In particular the same
set of phases works for every Borel subset of $\mathcal B_q$.
\end{proof}

\subsection{Reduction to coordinate subspaces}\label{dens:sec}

Recall that $V_x$ is the span of the coefficients of the formal
gradient at $(x,E)$ and $W_x=V_x^\perp$. We first record how the
entire span transforms, including when it occurs on only part
of a conditional measure.

\begin{lemma}\label{dens:equiv}
Let $H$ be a rational $(d-q)$-plane in space-time, $1\le q\le d$.
Use the integral change of \S\ref{parallel:change} taking
$H$ to the last $d-q$ coordinate axes; denote its phase map
by $Q$. The two energy marginals are equivalent. For almost every
energy the conditional laws of
\[
  \big((Q^{-1})^{\mathsf T}v_x,(Q^{-1})^{\mathsf T}V_x\big)
  \quad\text{and}\quad
  \big(\widetilde v_z,\widetilde V_z^{\rm jet}\big)
\]
in the original and transformed systems are mutually absolutely
continuous. Here $\widetilde V_z^{\rm jet}$ is the span of the
transformed gradient coefficients. The event $V_x=(PH)^\perp$
corresponds to the first $q$ coordinate axes as the active space.
\end{lemma}
\begin{proof}
The lattice $H\cap\Z^{d+1}$ is primitive. Hence by the integer
basis theorem and the calculation of \S\ref{parallel:change},
we can choose the coordinate change so that
$QPH=\{0\}^q\times\R^{d-q}$. Let $\gamma_Q$ and
$\gamma_{Q^{-1}}$ be the maps obtained by applying the indicated
linear maps on the respective unit cubes and then reducing modulo
the receiving lattice. Each sends Lebesgue measure to a measure
with bounded density. Under the unitary change of time the trace
on the unit cell becomes the trace on an interval of positive
length, equivalent to the new unit-cell trace by
\S\ref{parallel:change}. Applying this in each direction
gives
\[
  (\gamma_Q,\mathrm{id})_*\nu\ll\widetilde\nu,\qquad
  (\gamma_{Q^{-1}},\mathrm{id})_*\widetilde\nu\ll\nu,\qquad
  \widetilde\rho\sim\rho.
\]
We claim that the whole formal series transforms by
$\widetilde F_z(X)=F_x(Q^{-1}X)$. In fact, for each fixed order
$m$ we iterate the slicing estimate in the proof of
\eqref{parallel:transform} on each lift chart. The initial error
$2e^{-R^\nu}$ is multiplied at most $m$ times by a fixed power
of $R$, hence still tends to zero. Taking the intersection over
$m$ and passing to the jet limits proves the claim almost surely
in each direction.

By the chain rule,
\[
 \nabla\widetilde F_z(X)=(Q^{-1})^{\mathsf T}
                         \nabla F_x(Q^{-1}X).
\]
Substitution by an invertible linear map preserves the span of
the coefficients, as one sees by making the inverse substitution.
Thus the direct and inverse lifts give the two absolute continuity
relations for the joint laws of energy, velocity and span. The
lifts themselves need not be inverses on the tori.

To see the conditional assertion explicitly, denote the two joint
laws by $\Lambda,\widetilde\Lambda$ and their conditional laws
by $\Lambda_E,\widetilde\Lambda_E$. Let
$h_*=\mathrm d\widetilde\Lambda/\mathrm d\Lambda$. Then
$0<h_*<\infty$ almost everywhere and, writing $\zeta$ for the
pair consisting of velocity and span, we have
\[
 \widetilde\Lambda_E(\dd\zeta)
    =\frac{h_*(E,\zeta)\Lambda_E(\dd\zeta)}
            {\int h_*(E,\zeta')\Lambda_E(\dd\zeta')}
\]
for almost every $E$. The denominator is the density of
$\widetilde\rho$ with respect to $\rho$, hence is positive and
finite almost everywhere. This proves equivalence. Finally,
$(Q^{-1})^{\mathsf T}(PH)^\perp
=(QPH)^\perp$ proves the last statement.
\end{proof}

\begin{theorem}\label{dens:loc}
Let $\mathcal B\subset\mathcal P_+$ be Borel. Suppose that for
$\rho$-almost every $E\in\mathcal B$ the space $V_x$ is constant
for $\nu_E$-almost every $x$. Then for almost every phase the
spectral type on $\mathcal B$ is pure point and every nonzero
eigenfunction there satisfies \eqref{intro:decay}.
\end{theorem}

\begin{proof}
We work on one of the compact energy windows with interior $U$
and first decompose $\mathcal B\cap U$ according to the dimension
of the common space. In fact, whenever $V_x=U_E$ for
$\nu_E$-almost every $x$, the orthogonal projections onto
these spaces satisfy $\Pi_{U_E}=\int\Pi_x\dd\nu_E(x)$, so $U_E$ and $q=\dim U_E$
may be chosen measurably. More precisely, denote the integral by
$P_E$. The Borel condition
\[
 \int\|\Pi_x-P_E\|^2\dd\nu_E(x)=0
\]
holds at $\rho$-almost every energy in $\mathcal B\cap U$.
On this set $P_E=\Pi_{U_E}$ and $q=\operatorname{tr}P_E$.
Since $0\ne v_x\in U_E$ almost surely, $q\ge1$ at almost every
such energy. By Proposition~\ref{pr:partner} and the definition of
$A_E$,
\[
 A_E(p)=\int_{\T^d}|p\cdot v_x|\dd\nu_E(x)
       \le \|\nabla_x V\|_\infty\,|\Pi_{U_E}p|
                       \qquad(p\in\R^d).
\]
If $q=1$, the velocities are parallel since $v_x\ne0$ almost
surely and $\ker A_E=U_E^\perp$. The rank-one conclusion of
\S\ref{sec:one-finish} applies. If $q=d\ge2$, then
$V_x=\R^d$ almost surely under $\nu_E$. By disintegration of
Theorem~\ref{rul:theorem}, \eqref{cur:hypothesis} holds on this
Borel piece. We conclude by Theorem~\ref{cur:thm:fixed}.

It remains to consider $2\le q<d$. We first verify that
\eqref{ws:long} and \eqref{ws:short} hold for every sufficiently
large dyadic $Q$. Otherwise, along a subsequence there are
$n=(j,l)\ne0$ with $Pn\to0$. Necessarily $|j|\to\infty$, since
for bounded $j$ there are only finitely many such $n$ with
$|Pn|\le1$ and none has $Pn=0$. By Theorem~\ref{loop:main}
with $b=0$, $D=1$, we obtain $A_E(Pn)\ge |j|^{-C}$. Hence a
failure of \eqref{ws:long} or \eqref{ws:short}, respectively,
would imply
\[
 2^{-2CQ}\le \|\nabla_x V\|_\infty e^{-Q^{C_0}},
 \qquad\text{or}\qquad
 Q^{-DC}\le \|\nabla_x V\|_\infty e^{-(\log Q)^2}.
\]
Both inequalities are impossible for large $Q$.
Thus Theorem~\ref{ws:main}, in particular \eqref{ws:rational},
implies $U_E^\perp=PH$ for a rational $(d-q)$-plane $H$ at almost
every such energy.

For each of the countably many rational planes $H$ of dimension
$d-q$ consider the Borel piece
\[
 \{E\in\mathcal B\cap U:\nu_E\{x:V_x=(PH)^\perp\}=1\}.
\]
By Lemma~\ref{dens:equiv}, for almost every energy on this piece
the transformed conditional law gives full mass to
$\widetilde V_z^{\rm jet}=\R^q\times\{0\}^{d-q}$. In fact, the
complement of this event is null for the image of the original
conditional law and hence for the transformed law. Every auxiliary
derivative of the transformed formal series thus vanishes.
Applying Theorem~\ref{rul:theorem} to the transformed system
gives \eqref{pp:axes} almost surely, so we can apply
Corollary~\ref{pp:joint}.
Under the direct lift of \S\ref{parallel:change} a phase
null set pulls back to a null set. Moreover $s=\alpha_0t+O(1)$
with $\alpha_0>0$ and $L(E)=\alpha_0\widetilde L(E)$.
The unitary equivalence therefore transfers both the pure point
conclusion and the two rates in \eqref{intro:decay}.

Finally, the union of the exceptional energy sets is $\rho$-null.
By \S\ref{sec:partners} its local trace and hence its spectral
projection vanish for almost every phase. Taking the intersection
over the countably many windows and coordinate changes completes
the proof.
\end{proof}

\section{Symmetric transfers and poles on a flat fiber}\label{part:16}

To apply Theorem~\ref{dens:loc}, it remains to show that the active spaces of two independent samples at the same energy agree almost surely. In this section we establish uniform smallness of symmetric transfers along a flat phase fiber and derive a half-interval pole obstruction (Proposition~\ref{pole:main}) that controls coincident resonances in higher rank.

\subsection{Small transfers on an entire flat phase fiber}
\label{reflect:sec}

With $1\le q<d$ active coordinates write
$x=(\sigma,\psi)$ in $\T^q\times\T^{d-q}$.
Suppose the sample has a polynomially bounded solution, the formal
series is independent of the last $d-q$ coordinates and
$\rank D_A(F,\nabla_A F)(0)=q$, where $D_A$ denotes the derivative
in the first $q$ coordinates. Call these the fiber hypotheses.
For $q=1$ the rank follows from the nonzero velocity. The first
count of Proposition~\ref{pc:first} also works for $q=1$.
The chart then uses one row, one active coordinate suffices for
the arithmetic separation and the angular bound
\eqref{pc:angle} follows from the same singular value estimate
in one dimension. Neither the record estimate for hits nor a
second direction on the active sphere is used through that proposition.

\begin{lemma}\label{reflect:main}
There is a full Haar measure set of phases in each system with the
following property for all samples satisfying the fiber hypotheses
at those phases with $L(E)>0$. For any fixed positive integer $D$,
at each sufficiently large dyadic $X$ one can choose an integer
$X\le S\le X^2$ such that
\begin{equation}\label{reflect:conclusion}
 \log\|M_{[-r,r]}((\sigma,\psi'),E)\|
 \le \frac{S}{(\log S)^{D+1}}
 \quad
 \left(\psi'\in\T^{d-q},\
       \frac{S}{(\log S)^D}\le r\le S\log S\right).
\end{equation}
The same $S$ can be chosen for any fixed finite number of these
samples, even in different systems. There are only separate
exclusions in each input phase.
\end{lemma}

\begin{proof}
We shall first show that a sufficiently long peak on a typical
fiber translate must be close to one of a small number of centers
at the original phase. We can then choose a common annulus free
of such peaks. The last step is to extend the transfer estimate
from typical translates to the whole fiber.

Fix a compact window, growth bounds and a strict rank margin.
At the end we take a countable exhaustion. Let
\[
 Z=\log X,\qquad l=\log Z,\qquad
 R\asymp Z^B,\qquad K\asymp\exp(l^4)
\]
with dyadic $R,K$.

\paragraph{Scale hierarchy guide.}
The lengths in this proof satisfy
\[
 1<R<\exp(l^3)<K<X,\qquad X\le S\le X^2 .
\]
In the strict chain each term is $o(1)$ times the next since
$\log R=Bl+O(1)$, $\log K=l^4+O(1)$ and $\log X=e^l$.
We count the possible centers at $R$ and transport a peak of
radius $K$ back over an interval of radius $\lfloor\exp(l^3)\rfloor$.
We then choose a common $S$ for the symmetric transfers.

Choose $B$ larger than the exponent defining
$T$ in Proposition~\ref{pc:first}, so $T\ge 20 X^3$ there.
Require $R^{-1}+R^{-\sigma_0}=o(1/Z)$ for the saving
$\sigma_0$ in \eqref{goodstep} and $R^a\gg Z^2$ for a common
positive exponent $a$ smaller than the available jet and
thin-fiber exponents, choosing $a<1/4$.
For the sample at $x$ put
\[
 \mathcal J_x=
 \{j\in\Z:|j|\le 10X^3,\ (x+j\omega,E)\in S_R^{2,0}\}.
\]
By \eqref{jet:tail} and the strict rank margin the input at $x$
is admissible for that count at all large $R$, hence
\begin{equation}\label{reflect:count}
                     \#\mathcal J_x\le C l^C .
\end{equation}
The estimate holds at all sufficiently large dyadic $R$.

\paragraph{A common list for moving phases.}
Take $v=(0,v_B)$ with $v_B\in[0,1]^{d-q}$. With arbitrarily
large fixed $H$, outside an input phase exception summable in
dyadic $X$, all but volume $X^{-H}$ of the vectors $v_B$ have
the following properties. Apart from a set of times of length
$\le Z^{-4}$ in $[0,1]$, all radius-$R$ peaks at $E$ at sites
$|j|\le 8X^3$ for phase $x+t v$ lie in a common list of cardinality
at most $Z^{C_1}$. This holds also at $t=0,1$ with no time exception.
Furthermore at $t=1$, each radius-$K$ peak in this range provides
a tracking selection $g_K$ at $x+v+j\omega$ which persists on
the ball of radius $X^{-C_2}$ with derivatives through order $K$
bounded by $C X^{C_2 m}$ at order $m$ and
\begin{equation}\label{reflect:jet}
 |\partial^\alpha g_K(x+v+j\omega)|
       \le e^{-K^a/2}
 \quad\big(1\le|\alpha|\le K^{a/2},\
                 \alpha\text{ has an auxiliary index}\big).
\end{equation}

Indeed for fixed $v,t$ compare the two radius-$R$ labels at
$x,x+t v+j\omega$ through order two as in \eqref{pc:path}.
At $t=1$ compare also the radius-$K$ labels through order
$\lfloor K^{a/2}\rfloor$. Use thresholds $4e^{-R^a}$ and
$4e^{-K^a}$ and multipliers $X^{C_3}$, so the total error
in the latter comparison is at most
$4e^{-K^a}X^{C_3 K^{a/2}}=o(e^{-K^a/2})$.
The number of sites, labels and derivative tests and their
complexities are polynomial in $X$, since $K=X^{o(1)}$. The
same argument as for \eqref{jet:ball} with multipliers and
inverse radii sufficiently large powers of $X$ gives persistence.
For each fixed $v,t$ the exceptional volume in $x$ can therefore
be made at most $X^{-3H-10}$. By Fubini, the measure of the
pairs $(x,v_B)$ for which either endpoint fails or the omitted
times have length greater than $Z^{-4}$ is at most
$(2+Z^4)X^{-3H-10}$. Discarding those $x$ for which more than
$X^{-H}$ of the vectors are exceptional costs at most
$(2+Z^4)X^{-2H-10}$, summable over dyadic $X$. Combining the
comparison at $t=1$ with \eqref{jet:tail} at the original sample
proves \eqref{reflect:jet}.
For the shorter comparison apply Lemma~\ref{pc:chart}, since
the second jet has the active rank margin and both have negligible
auxiliary derivatives. As $\pi v=0$, the projections of $j\omega$
lie in $R^C$ balls of radius at most $e^{-R^a/4}$ on the active
torus. Each allows at most one index by the first active coordinate
of \eqref{fm:dc}. The balls come from the unshifted charts, hence
the list works over all retained times. Phase-only statements
at the input such as \eqref{jet:tail} are imposed separately on
their original conull set.

\paragraph{Transport in both directions.}
We give the precise cost of moving a peak. Suppose at one endpoint
of $[0,1]$ a symmetric transfer on an integer interval of radius
$n\ge\exp(l^3)/2$, inside $[-8X^3,8X^3]$, has a fixed normalized
deficit on the inward time segment of length $X^{-C_4}$.
That is, its log norm divided by $2n$ is at most $L(E)-c_0$.
Then at the other endpoint there is a peak inside the interval
of radius at least $n\exp(-C_5 l^2)$, with its whole peak interval
inside the original interval.

In fact, orient time from the starting endpoint. Apply
\eqref{rul:prop} with $h=c/Z$ to get deficit $c'/Z$ on
$[0,h]$. At retained times use the amplification following that
formula, with good radius $R$ and shorter radius
$\lfloor n Z^{-C_6}\rfloor$, $C_6>C_1+4$. The error in normalized
growth without such a peak is bounded by
\[
             C(R^{-\sigma_0}+R^{-1}+Z^{C_1-C_6})=o(1/Z).
\]
This uses Corollary~\ref{ret:sharp} on the current interval, whose
length stays above $\exp(l^3/2)$, hence exceeds every fixed power
of $R$. A center in the list works on a set of length at least
$c Z^{-1-C_1}$. At this center \eqref{jet:split} gives a fixed
deficit on the shorter interval there. Now use \eqref{rul:prop}
with $h_1=c''/l$ to give deficit $c'''/l$ on $[0,2h_1]$.
We repeat the amplification on consecutive intervals of length
$h_1$ and extend the resulting deficit to the next interval by
\eqref{rul:prop}. Since $Z^{-4}=o(h_1)$, one of the $Z^{C_1}$
centers still occurs on a set of length at least $cZ^{-1-C_1}$
at each step. In the last application we reach time one, which
is retained. We amplify once more there. There are $O(l)$ steps and each
reduces the radius by at most a factor $2Z^{C_6}$. In particular
the logarithm of the radius remains at least
\[
 \log n-O(l)\log(2Z^{C_6})\ge \log n-C_5l^2\ge l^3/2 .
\]
This verifies the length condition at every step and proves the
transport assertion.

First transport in reverse, from a radius-$K$ peak at $x+v$ and
site $|j|\le 4X^3$. We set $n=\lfloor\exp(l^3)\rfloor$. On
$1-X^{-C_4}\le t\le1$ Taylor expansion of $g_K$ from
\eqref{reflect:jet} through order $\lfloor K^{a/2}\rfloor-1$
gives a value within $e^{-K^{a/3}}$ of $E$ for large $C_4$.
Indeed the remainder is bounded by
$C(C X^{C_2-C_4})^{\lfloor K^{a/2}\rfloor}$. The selection's
growth test and energy replacement at cost
$O(e^{Cn-K^{a/3}})$ give polynomial bounds at $j\pm n$ relative
to unit data at $j$. Thus \eqref{jet:split} gives the required
deficit. At $x$ we obtain a peak of radius exceeding $R$ and so
\begin{equation}\label{reflect:return}
             \dist(j,\mathcal J_x)\le \exp(l^3).
\end{equation}

For forward transport start at $x$ with any integer
$X\le n\le X^3$, center zero. As in the proof following
\eqref{rul:prop}, use the tracking selection of dyadic length
comparable to $X^{C_7}$ ($C_7 a>12$) and the formal flatness.
The same Taylor argument gives a deficit on $[0,X^{-C_4}]$ after
increasing $C_4$. Consequently at $x+v$ there is a peak inside
$[-n,n]$ of radius $\ge n\exp(-C_5 l^2)$.

\paragraph{A common annulus and the symmetric estimate.}
For each sample discard $S$ if some $j\in\mathcal J_x$ satisfies
\[
              S e^{-2l^3}\le |j|\le S e^{2l^3}.
\]
By \eqref{reflect:count} we remove $O(l^C)$ intervals of total
length $O(l^{C+3})=o(Z)$ in $[Z,2Z]$ on the logarithmic scale.
The same bounds hold for any fixed finite number of samples.
A remaining interval has length at least $cZ/l^C$, so we may
choose a common integer $S\in[X,X^2]$.

Apply forward transport with $n=\lfloor S e^{l^3}\rfloor$.
The resulting radius $n e^{-C_5l^2}$ exceeds $K$. Moreover,
by \eqref{reflect:return}, every radius-$K$ peak with
$|j|\le S e^{l^3}$ is within $e^{l^3}$ of a point of $\mathcal J_x$.
Such a point has modulus less than $S e^{-2l^3}$ by the choice
of $S$. Hence the transported peak has $|j|\le 2S e^{-2l^3}$
and there is no radius-$K$ peak in
\[
              2S e^{-2l^3}\le |j|\le S e^{l^3}.
\]
Here $\exp(l^3)=o(S e^{-2l^3})$. The resulting solution, normalized
to one at its peak, has norm bounded by two throughout the integer
sites in $[-10S Z,10S Z]$, since $n\exp(-C_5 l^2)\gg S Z$.

For integer $r$ in the desired range start at either $r$ or $-r$
and increase this solution's norm by good steps at radius $K$
and by steps of length at most $K$ with gain greater than two
where the site is bad. Stop upon entering the central region
$|j|\le 2S e^{-2l^3}$ or reaching $|j|\ge 8S Z$.
The path has no repetitions and remains within the interval
of bounded data. The bad steps cost total length at most
$C S Z/K$ by Corollary~\ref{ret:sharp}. Since the total distance
is at least $r-2S e^{-2l^3}$, the endpoint values at $\pm r$
of the original solution satisfy
\[
 \log\|Y(\pm r)\|\le -r L(E)
      + C S\big(e^{-2l^3}+ Z K^{-1}+Z K^{-\sigma_0}\big).
\]
Let $j$ denote the actual center of the transported peak. Since
$|j|\le 2S e^{-2l^3}$ and $\|Y(j)\|=1$, applying
\eqref{jet:split} there and using \eqref{jet:upper} on the
intervals of lengths $r\pm j$ cancels the term $-rL(E)$. The
remaining upper bound for the log norm is
\[
 C S(e^{-2l^3}+Z K^{-1}+Z K^{-\sigma_0})+C(S Z)^{1-\sigma}
       =o(S Z^{-D-1}),
\]
where $\sigma$ is as in \eqref{jet:upper}. The estimate is uniform
over the retained auxiliary phases. For real $r$ we can allow
unit margins in the argument and use the bounded transfers from
the neighboring integers.

Finally each entry as a function of $\psi'$ admits a trigonometric
polynomial approximation of degree $\lceil X^4\rceil$ in each
variable with error $\le e^{-X^3}$, by the fixed complex strip
and the bound $e^{C X^3}$ there. A trigonometric polynomial of
this degree remains at least half its maximum modulus on a ball
of radius $c_d X^{-4}$ about a maximizing point, by Bernstein's
inequality. The measure of the ball is at least $c X^{-4(d-q)}$,
which exceeds $X^{-H}$ for $H>5d+5$. It therefore contains a
retained phase. Taking the maximum of the four entrywise bounds
costs only $O(1)$ in the log norm, since the matrices have determinant
one. As $Z\le\log S\le 2Z$, this proves \eqref{reflect:conclusion}.
\end{proof}

\subsection{A pole obstruction on a flat phase fiber}\label{pole:sec}

Suppose the fiber hypotheses of \S\ref{reflect:sec} hold at
$(x,E)$ and let $u$ be a unit vector in the auxiliary space. In this
subsection $s$ denotes the spatial variable and $t$ the phase parameter.
We write
\[
 H(t)=H_{h,x+t u,\omega},\qquad
 W(t)(s)=u\cdot\nabla_x V(s,x+t u+s\omega).
\]
A quasimode below is a unit vector in the indicated operator domain
and its residual at $E$ is the norm of the operator minus $E$ applied
to the vector. In particular a compactly supported whole-line
quasimode belongs to $H^2(\R)$. We shall use two finite intervals
successively to pass from a short quasimode to a pole whose residue
can be detected at the origin.

\begin{proposition}\label{pole:main}
Fix a compact window in the positive-exponent region with the usual
interior margin, fixed growth bounds and constants
$0<\epsilon<1$, $\kappa>0$, $c_*>0$. Use exponents
\begin{equation}\label{pole:powers}
 0<a<\zeta<b<c_2<c_3<1,\qquad
 \zeta C_0<1,\qquad D_R=e^{-R^b},
\end{equation}
where $C_0$ is from Corollary~\ref{ret:sharp}. For sufficiently
small $\gamma>0$, then sufficiently large $D$, there is a fixed
set of full Haar measure such that for every fiber sample at a
phase in this set the following is impossible along any sequence
of dyadic $R\to\infty$ and integers $S$ with
\[
                R^D\le S,\qquad \log S=o(R^a).
\]
Use the given sample with the fixed bounds and allow the unit
auxiliary direction $u$ and $|t_0|\le S^{-\kappa}$ to vary.
\begin{enumerate}
\item At $t_0$ there is a whole-line quasimode $\psi$ supported in
$[S/2,3S]$ with residual at $E$ at most $e^{-R^{c_3}}$.
\item For every real $|t-t_0|\le 2D_R$ and integer $k$ with
$S^\gamma\le |k|\le S^{1+\epsilon}$, each whole-line quasimode $v$
supported in $[k-R,k+R]$ with residual at $E$ at most $e^{-R^a}$
satisfies
\begin{equation}\label{pole:sign}
                     \langle v,W(t)v\rangle\ge c_* .
\end{equation}
\end{enumerate}
The same conclusion holds with the support in item 1 reflected
across zero.
\end{proposition}

\paragraph{Proof of Proposition~\ref{pole:main}.}
We give the proof when $\psi$ is supported in $[S/2,3S]$.
We first show that the sign condition in \eqref{pole:sign} implies
a lower bound for the compression of $W(t)$ to two spectral windows.
Using $\psi$ in both windows we then find a pole of the right
half-interval problem with a lower bound for the Cauchy data at
zero. Finally we compare the boundary functions of the two halves.
The sign of the residue on each half will be important in this
comparison. For the reflected support we start with the left half
and interchange the roles of the two intervals.
\paragraph{Scale hierarchy guide.}
With the exponents chosen below, each term in the following
chain is $o(1)$ times its successor.
\[
 R<S^\gamma<S^\lambda<S^\xi<A<S<N,\qquad A=\lfloor S^p\rfloor .
\]
We use the tests at radius $R$ beyond distance $S^\gamma$ and
the window $w=e^{-S^\lambda}$ for the two half intervals.
The blocks of radius $\lfloor S^\xi\rfloor$ control the transfers
on the contour. We make the central cuts at distances comparable
to $A$ and the outer cuts at distances comparable to $N$, beyond
the support of $\psi$ at distance comparable to $S$.
\paragraph{A bound on off-diagonal matrix elements.}
At a real phase $x+tu$ let $b_j,\varphi_j$ be the ordered
Dirichlet levels and normalized real eigenfunctions on a finite
interval. In \eqref{pr:trace} take the direction $u$ and
$W_2=\partial_t W$. All terms on the left are nonnegative.
Keeping just the term with $j\le i<k$ gives
\begin{equation}\label{pole:off}
  2|\langle\varphi_k,W\varphi_j\rangle|^2
     \le (b_k-b_j)\,i\left(
       \|\partial_t W\|_\infty+\max_{l\le i}|\partial_u^2 b_l|\right).
\end{equation}
The estimate uses all the lower labels as well as those near $E$.

\subsubsection{The central interval and a gap for both halves}

In the proof write $A=\lfloor S^p\rfloor$, with $p>0$ sufficiently
small depending on $\kappa$ and the fixed window and growth bounds.
We first justify the phase exclusions used to take $p$ small.
Use a dyadic $M$ with $S^p\le M<2S^p$ and let $f_M$ track $E$
as in Theorem~\ref{jet:main}. For a sufficiently small fixed $\nu_0>0$
one has
\begin{equation}\label{pole:flat}
 |f_M(x+t u)-E|+|\partial_u f_M(x+t u)|
             \le e^{-M^{\nu_0}}\qquad (|t|\le 2S^{-\kappa}).
\end{equation}
Indeed all the positive-order directional derivatives in the
formal series along $u$ vanish. Use \eqref{jet:tail} through
order $\lfloor M^{\nu/2}\rfloor$ with its exponent $\nu$ and
Taylor's theorem for the value and the first derivative on
the ball of \eqref{jet:ball}. Let $m=\lfloor M^{\nu/2}\rfloor$.
By \eqref{jet:tail}, the sum of the coefficient errors is bounded
by $C_d^m e^{-M^\nu/2}$ and the remainders are bounded by
$M^C(C_d M^C S^{-\kappa})^{m-1}$ after increasing $C$. Taking
$pC<\kappa/2$ ensures $C_d M^C S^{-\kappa}\le S^{-\kappa/3}$
for large $S$. Both errors are then $o(e^{-M^{\nu_0}})$ for
$\nu_0<\nu/3$, uniformly in $u$.

Use all Dirichlet intervals with integer endpoints in $[-20M,20M]$
of length at least one. For each of their ordered eigenvalues $b_i$
in a compact enlargement of the window, off a phase exception
summable over dyadic $M$, we require
\begin{equation}\label{pole:relative}
 |\nabla (b_i-f_M)(X)|
       \le M^{C_1}\max\{|(b_i-f_M)(X)|,e^{-M}\}
                \qquad(|X-x|\le M^{-C_2}).
\end{equation}
Include all labels below the upper window edge with a fixed
additional margin (using the common spectral lower bound) and
require also
\begin{equation}\label{pole:mode}
                \|D^2 b_i(X)\|\le M^{C_3}
                   \qquad(|X-x|\le M^{-C_2}).
\end{equation}
All three powers can be fixed before $p$ is chosen.

There are $O(M)$ relevant labels per interval. Use the polynomial
approximation of Dirichlet data in \S\ref{sec:partners},
accurate through second order to $e^{-M^2}$. All simple branches
may be used in the exclusions. The regular approximant following
each true label is locally unique by the small root circles.
The numbers and complexities of the charts are polynomial
in $M$.

Apply Lemma~\ref{jet:small} to the differences with the tracking
selections at dyadic thresholds from $e^{-M}$ to a fixed upper
bound, with a sufficiently large power of $M$ as multiplier.
This gives \eqref{pole:relative} at the center, with room to
absorb the approximation errors. For \eqref{pole:mode} use
the same slicing estimate on each component of the gradient of
each approximant, restricting its absolute value to a fixed
bound larger than the min--max gradient bound. In both tests
remove also the $M^{-C_2}$ neighborhoods of all boundaries of
the semialgebraic failure sets and chart cells, including the
selection boundaries. This costs at most $M^{C-C_2}$ by the
grid bound preceding \eqref{fm:sliding}. First take the multipliers
large and then $C_2$ large. Thus the estimates hold on the
indicated ball, with a single phase exclusion for all the
auxiliary directions.

Choose $p<1/4$ sufficiently small for \eqref{pole:flat} and
$2S^{-\kappa}\le M^{-C_2}$. Labels meeting the window anywhere
on this segment stay in a fixed enlargement by the min--max
inequality.

\paragraph{Remaining exponents.}
Use the saving $\sigma$ of Corollary~\ref{ret:sharp}, decreasing
it if necessary so it also works in \eqref{jet:upper}. Choose
$C_7>C_0+2$ and $0<\xi<p/2$ so small that
\[
         2C_7\xi<1,\qquad (C_2'+2C_7)\xi<\kappa_1 ,
\]
where $C_2',\kappa_1$ are the discrepancy exponents called
$C_2,\kappa_1$ in that corollary. Choose
\begin{equation}\label{pole:longscale}
 \xi(1-\sigma)<\lambda<\xi,\qquad
 0<\gamma<\lambda,\qquad w=e^{-S^\lambda}.
\end{equation}
Take $D$ sufficiently large that $R=o(S^\gamma)$,
$A/R\gg S^\xi$ with ratio tending to infinity together with the additional
discrepancy bounds below hold. By \eqref{pole:powers} and
\eqref{pole:longscale}, $R^b=o(S^\lambda)$ and hence
$w/D_R=\exp(R^b-S^\lambda)=o(1)$.
The choices allow arbitrarily small $\gamma$ and arbitrarily
large $D$ thereafter.

\paragraph{An annulus without peaks.}
For $|t-t_0|\le2D_R$, $|E'-E|\le2D_R$, there is no solution at
$(x+t u,E')$ with norm one at an integer $k$ in
\begin{equation}\label{pole:annulus}
                     2S^\gamma\le |k|\le 10A
\end{equation}
and norm at most two at all integers within $R$ of $k$.
In fact let $l=\lfloor R^\zeta\rfloor$. Such a peak would give
a whole-line quasimode on $[k-R,k+R]$ with residual at $E$
at most $e^{-R^{b'}}$, for any fixed $a<b'<\zeta$.
Choose good centers of radius $l$ on both sides at distances
between $R/2$ and $3R/4$ by Corollary~\ref{ret:sharp}.
Use \eqref{goodstep} to cut the solution off on unit strips
there. Its norm before normalization is bounded below by unit
observability at $k$ and the change of energy costs at most $2D_R$.

Let $v$ denote this normalized quasimode and $\mathcal P$ the
spectral projection for the Dirichlet problem on $[k-R,k+R]$
onto $[E-e^{-R^a/2},E+e^{-R^a/2}]$. Then
$\|(1-\mathcal P)v\|\le e^{R^a/2-R^{b'}}=o(1)$.
Since $|k|+R\le20M$ and $|t|\le2S^{-\kappa}$, by
\eqref{pole:flat}, \eqref{pole:relative} and the eigenvalue
derivative formula, every diagonal entry of $\mathcal P W(t)\mathcal P$
in the eigenbasis is bounded in modulus by
\[
 e^{-M^{\nu_0}}+M^{C_1}(e^{-R^a/2}+e^{-M^{\nu_0}}+e^{-M})=o(1).
\]
For the off-diagonal entries we use \eqref{pole:off} and
\eqref{pole:mode}. There are $O(R)$ labels below the upper edge
of the window, so the norm of the off-diagonal part is at most
\[
 C R (R M^{C_3}e^{-R^a/2})^{1/2}=o(1),
\]
where we used $\log M=o(R^a)$. It follows that
$\langle v,W(t)v\rangle=o(1)$, contradicting \eqref{pole:sign}.

\paragraph{Cuts and inward propagation.}
Choose an integer $N$ with
$S^{1+\epsilon/3}\le N\le S^{1+2\epsilon/3}$ such that
\begin{equation}\label{pole:reflection}
       \log\|M_{[-r,r]}(x+t u,E)\|=o(N)
            \qquad(t\in\R,\ N\le r\le 2N).
\end{equation}
In the proof of Lemma~\ref{reflect:main} the logarithmic length
discarded from $[X,X^2]$ is $o(\log X)$ and the number of discarded
intervals is a power of $\log\log X$. Thus one can select the
scale in $[X,X^{1+\delta}]$ for any fixed $0<\delta<1$. Use the
first dyadic $X\ge S^{1+\epsilon/3}$, sufficiently small $\delta$
and \eqref{reflect:conclusion}. In particular $2N<S^{1+\epsilon}$.

Choose integers $a_+,a_-\in[3A,4A]$ and $r\in[N,2N]$. At
$a_+,-a_-$ and both $r,-r$ require good centers for $(x+t_0u,E)$
at radius $l$ and good centers of radius $l'=\lfloor R^{\zeta/2}\rfloor$
at every integer within $4R$. The fractions failing are $o(1)$
by Corollary~\ref{ret:sharp}, since
$R(e^{-c(l')^\sigma}+C l^{C_2'} A^{-\kappa_1})=o(1)$ for large
$D$. The same $r$ therefore works at both ends. All the gains
in \eqref{goodstep} persist with reduced constants for real
$|t-t_0|\le 2D_R$, $|E'-E|\le 2D_R$, by the derivative bound
$e^{O(l)}$ on these transfers and $b>\zeta$.

At each chosen end choose a real separated boundary line from
a fixed family of three pairwise transverse lines such that
its unit data grow by at least $e^{c l}$
inward over length $l$. Indeed the inward transfer norm has
this lower bound, with a larger $c$, by the full block lower
bound and the upper bound on the opposite half. At most one of
three transverse lines can fail the required estimate, using
the bounded inverse of each two-column basis. One may use
independent choices for the two intervals incident at a cut.
The choices are made at $(t_0,E)$ and the gains persist in the
same real window. At every integer within $2R$ of such an end
a nonzero solution satisfying that end condition has a step
inside the interval of length at most $4R$ with gain greater
than two. Within $2l'+2$ of the end use its inward gain compared
to $e^{O(l')}$ times the endpoint norm. Farther in use splitting
on the good block of radius $l'$.

Use the central intervals $[0,a_+]$, $[-a_-,0]$ and put
\[
                     J=[a_+,r],\qquad J_+=[0,r],\qquad J_-=[-r,0].
\]
In \eqref{pole:annulus} one can now follow strictly increasing
steps of length at most $4R$ with gain greater than two, by the
endpoint tests and absence of peaks. Each path ends outside
the annulus because it cannot repeat an integer. Consequently
any real normalized eigenfunction in the indicated real window on
$J_\pm$, with any separated condition at zero, has Cauchy norm $O(e^{-cA/R})$ throughout
$A\le |s|\le 6A$ on its side. The same holds on $J$ throughout
$[a_+,6A]$. Indeed the total distance to leave the annulus is at
least a fixed multiple of $A$ and the Cauchy norm is uniformly
bounded by unit observability. On either central interval take
any solution satisfying just the outer condition and normalize
its integer maximum to be one. Its maximum must be in
$|s|\le 2S^\gamma+O(R)$, so its Cauchy norm at zero is at
least $e^{-C S^\gamma}$ by bounded propagation.

\paragraph{One line at zero for a short segment.}
Fix temporarily a real $t_1$ with $|t_1-t_0|\le D_R/2$.
At $(t_1,E)$ use the latter two solutions to choose a single
real line at zero making an angle bounded below with both
Cauchy lines there. One of the three transverse choices suffices.
Impose this same line in physical Cauchy coordinates on the
central intervals and on $J_\pm$. We claim that at $t_1$ the
distance from $E$ to either central spectrum is at least
$e^{-C'S^\gamma}$. In fact, let $E'$ be an eigenvalue in the
real window. Normalize the solution at $E$ and the eigenfunction
at $E'$ to have integer maximum one. The determinant of their
Cauchy vectors vanishes at the outer endpoint, whereas at zero
its modulus is at least $c e^{-2C S^\gamma}$ by the choice of the
line. Integrating the Wronskian identity, we thus obtain
\[
 c e^{-2C S^\gamma}\le C_h A |E'-E|.
\]
This proves the claim since $\log A=o(S^\gamma)$. For eigenvalues
outside the window we use $R^b=o(S^\gamma)$. Now
$5w\|W\|_\infty=o(e^{-C'S^\gamma})$ since $\lambda>\gamma$,
so by the min--max principle, increasing $C'$ if necessary,
\begin{equation}\label{pole:gap}
      \dist(E,\sigma(H_I(t)))\ge e^{-C'S^\gamma}
            \qquad(|t-t_1|\le 5w)
\end{equation}
on both central intervals $I$. Here and below $H_I$ denotes
the finite problem with the chosen separated conditions.
The choice of the line at zero may depend on $t_1$ but is fixed
on this segment. Crucially, the boundary conditions on the remote
interval $J$ have already been chosen independently of $t_1$.

\subsubsection{Two spectral windows}

With the indicated separated conditions we claim that for
some fixed $c_0>0$ one has
\begin{equation}\label{pole:compression}
 \mathbf 1_{[E-\Delta,E+\Delta]}(H_I(t))\,W(t)\,
       \mathbf 1_{[E-\Delta,E+\Delta]}(H_I(t))
       \ \ge\ c_0\mathbf 1_{[E-\Delta,E+\Delta]}(H_I(t)),
\end{equation}
in both of the following ranges,
\[
 \begin{aligned}
       &I=J,   &&\Delta=D_R, && |t-t_0|\le 2D_R,\\
       &I=J_\pm,&&\Delta=w,  && |t-t_1|\le 5w .
 \end{aligned}
\]
The second assertion holds for any of the indicated choices of
$t_1$, using the corresponding line at zero. Here
$|t-t_1|\le 5w$ implies $|t-t_0|\le 2D_R$.

For $I=J_\pm$ any normalized eigenfunction of energy within $w$ of $E$
has negligible norm in the central part. Indeed cut it off at $\pm2A$ in
the broad annular strip, turning it into a central half-interval trial
with the same condition at zero and zero in a neighborhood of $\pm
a_\pm$. Its residual at the eigenvalue is $O(e^{-c A/R})$, so its norm is
$O(e^{-c A/R+C S^\gamma})$ by the central gap and $\lambda>\gamma$. For
the remote interval cut off the end at $a_+$ using the annular decay at
$5A$. At both outer ends $\pm r$ the chosen inward gain bounds the Cauchy
data by $O(e^{-c l})$ on the boundary unit strips. The same $O(e^{-c l})$
bound holds on strips of width 3 at any chosen interior good center of
radius $l$, by the splitting estimate. Choose such centers at spacing
between $R/5$ and $R/2$ on the remaining part by discrepancy on every
interval of length $R/20$, leaving distances $\le R/2$ to the chosen cuts
at the ends. The locations can be fixed at $t_0,E$ and work throughout
the real window. All strip bounds and central cutoff bounds hold for a
unit vector in the whole spectral subspace of \eqref{pole:compression}
with an additional factor $O(\sqrt N)$ by Cauchy--Schwarz, since there
are $O(N)$ labels in a fixed window by Dirichlet comparison and finite
codimension of the separated boundary restrictions.

Let $v$ be a unit vector in the spectral subspace in
\eqref{pole:compression}. We cut $v$ smoothly into disjoint
pieces $v_i$ by dropping strips of width at most three at the
chosen cuts and omitting the negligible end regions. The number
of pieces is $O(N)$. By the preceding bounds,
$\|v-\sum_i v_i\|=o(1)$, since
$\log N=o(R^a)$ and $A/R\gg l\asymp R^\zeta$. After zero
extension each $v_i$ belongs to $H^2(\R)$ and the commutator
with the cutoff has norm at most $C\sqrt N e^{-c l}$ on $v$.
The pieces with $\|v_i\|<N^{-2}$ contribute $O(N^{-3})$ to
the squared norm. For each remaining piece,
\[
 \frac{\|(H(t)-E)v_i\|}{\|v_i\|}
    \le N^2(\Delta+C\sqrt N e^{-c l})\le e^{-R^a},
\]
since $\Delta\le D_R$, $b>\zeta>a$ and $\log N=o(R^a)$.
Each such piece is supported in $[k-R,k+R]$ for some integer $k$
in the range of item~2. As $W(t)$ is a bounded multiplication
operator, disjointness and \eqref{pole:sign} imply
\[
 \langle v,W(t)v\rangle\ge
    c_*\sum_{\|v_i\|\ge N^{-2}}\|v_i\|^2-o(1)\ge c_*/2 .
\]
This proves \eqref{pole:compression} with $c_0=c_*/2$.

\subsubsection{A crossing detected by a local probe}

We use the following fact twice, with the same probe $\psi$ of item 1, on
$J$ and $J_+$, both containing its support. Suppose
\eqref{pole:compression} holds on a real segment about $t_c$ with width
parameter $\Delta$. Let
\[
 R_I(z)=(H_I(z)-E)^{-1},\qquad
       m_\psi(z)=\langle\psi,R_I(z)\psi\rangle
\]
with inner product linear in the second argument. There is a constant
$0<c_4<1/4$ uniform in the sizes of the intervals such that for these
real $t$ and $0<|y|\le c_4 \Delta$,
\begin{equation}\label{pole:complex}
 \|R_I(t+i y)\|\le C/|y|.
\end{equation}
Indeed, suppose $\|v\|=1$ and $\|(H_I(t+iy)-E)v\|\le c_5|y|$.
Denote by $P$ the projection in \eqref{pole:compression}. Since
$H_I(t+iy)-H_I(t)=iy W(t)+O(y^2)$ in operator norm, the spectral
theorem implies
\[
 \|(1-P)v\|\le\Delta^{-1}\|(H_I(t)-E)v\|\le C|y|/\Delta.
\]
By \eqref{pole:compression}, $\langle v,W(t)v\rangle\ge c_0/2$
for $c_4$ small. On the other hand,
\[
 c_5|y|\ge |\operatorname{Im}\langle v,(H_I(t+iy)-E)v\rangle|
               \ge c_0|y|/2-C y^2 ,
\]
a contradiction for $c_5<c_0/4$ and $c_4$ small enough.
Applying the lower bound also to the adjoint at $t-iy$ proves
\eqref{pole:complex}. By the separated boundary value formula
the resolvent is meromorphic in this neighborhood. Every real pole in the
segment is simple and has nonnegative scalar residue
\begin{equation}\label{pole:res}
 \frac{|\langle\psi,\varphi_j(t_j)\rangle|^2}
                           {\lambda'_j(t_j)},\qquad
           \lambda_j(t_j)=E,\quad \lambda'_j(t_j)\ge c_0,
\end{equation}
by the local analytic spectral projection of the simple eigenvalue and
the eigenvalue derivative formula. The residue can be zero if the scalar
pole is removable. A fixed label crosses at most once, since its
derivative is positive every time it is within $\Delta$ of $E$. There are
$O(N)$ labels.

Suppose $[t_c-c_4\Delta,t_c+c_4\Delta]$ is available. Let $v$ be a unit trial with
real residual at $t_c$ at most $\eta$ and $|\langle\psi,v\rangle|\ge
a_0$, with $a_0\ge N^{-C_6}$ and $\eta/\Delta$ smaller than every inverse
power of $N$. Let $z_*=t_c+i\eta$ and $q_*=R_I(z_*)\psi$.
Since $(H_I(z_*)-E)q_*=\psi$, we have
\[
 a_0\le |\langle(H_I(\overline z_*)-E)v,q_*\rangle|
      \le C\eta\|q_*\|.
\]
For the projection $P$ at $t_c$ the real spectral theorem now
implies
\[
 \frac{\|(1-P)q_*\|}{\|q_*\|}
  \le\frac{\|q_*\|^{-1}+C\eta}{\Delta}
  \le\frac{C\eta}{a_0\Delta}=o(1).
\]
Using \eqref{pole:compression} and taking imaginary parts in
$m_\psi(z_*)=\langle(H_I(z_*)-E)q_*,q_*\rangle$, we obtain
\begin{equation}\label{pole:probe}
 -\operatorname{Im} m_\psi(z_*)
                      \ge c\eta\|q_*\|^2\ge c' a_0^2/\eta.
\end{equation}
Choose vertical lines on either side at real distances between $c_4\Delta/3$
and $c_4\Delta/2$ from $t_c$ with real spectral distance at least $c
\Delta/N^2$. Indeed for each label the set of real points where
$|\lambda_j-E|\le c \Delta/N^2$ has length $O(\Delta/N^2)$ by the
velocity lower bound. Such a set is an interval because crossings of its
two boundary values have positive derivative. Use all $O(N)$ labels.
Close the rectangle at imaginary heights $\pm c_4 \Delta/2$. The boundary
resolvent norm is $O(N^2/\Delta)$ by a Neumann series for imaginary parts
below $c' \Delta/N^2$ at the vertical sides while \eqref{pole:complex}
elsewhere. Applying the residue theorem to $m_\psi(z)/(z-z_*)$ gives
\[
 |m_\psi(z_*)|\le C N^2/\Delta
                  +\eta^{-1}\sum_{t_j\text{ inside}}\operatorname{Res}_{t_j}m_\psi.
\]
Combining this inequality with \eqref{pole:probe} and using
$N^2\eta/\Delta=o(a_0^2)$, we obtain
\[
 \sum_{t_j\text{ inside}}\operatorname{Res}_{t_j}m_\psi
                  \ge c'a_0^2-CN^2\eta/\Delta\ge c a_0^2 .
\]
By \eqref{pole:res} and $\lambda_j'(t_j)\ge c_0$, at least one
of the $O(N)$ crossings satisfies
\begin{equation}\label{pole:overlap}
 |t_j-t_c|\le c_4\Delta/2,\qquad |\langle\psi,\varphi_j(t_j)\rangle|\ge c a_0/\sqrt N.
\end{equation}
Apply first on $J$ with $t_c=t_0$, $v=\psi$, $\Delta=D_R$,
$\eta=e^{-R^{c_2}}$. The resulting remote pole at $t_1$ has a normalized
eigenfunction $\phi$ with overlap at least $c N^{-1/2}$.
Since $|t_1-t_0|\le c_4 D_R/2$, choose the common line at zero
using this $t_1$ in \eqref{pole:gap}. Cut $\phi$ off
at $5A$ as above and extend by zero to an element of the domain on $J_+$.
Its residual at $E$ is at most $C e^{-c A/R}$, its norm is $1-o(1)$ and
the unnormalized overlap with $\psi$ is unchanged. Apply next on $J_+$
with $t_c=t_1$, this normalized trial, $\Delta=w$, $\eta=w^2$. The real
segment used is within $|t-t_1|\le 5w$ and the residual
suffices since $A/R\gg S^\xi$. Thus at a real $t_2$ with
$|t_2-t_1|\le c_4 w/2$ a normalized half-interval eigenfunction $\varphi$
has
\begin{equation}\label{pole:visible}
 |\langle\psi,\varphi\rangle|\ge c N^{-1},\qquad
                      \|Y_\varphi(0)\|\ge e^{-C S}.
\end{equation}
In fact, $\psi$ has unit norm and is supported in $[S/2,3S]$.
Thus
\[
 cN^{-1}\le|\langle\psi,\varphi\rangle|
      \le \|\varphi\|_{L^2([S/2,3S])}
      \le C\sqrt S\, e^{CS}\|Y_\varphi(0)\|.
\]
Since $\log N=O(\log S)$, we obtain the second estimate in
\eqref{pole:visible}. The same probe $\psi$ was used at both
crossings.

\subsubsection{The two boundary functions}

Use the same physical Cauchy basis $(d,e)$ at zero on both sides with $d$
the unit vector of the central line and $\det(d,e)=1$, $e$ perpendicular
to $d$. For $I=J_\pm$ let $b_\pm$ be a unit real linear form at the outer
end vanishing on its boundary line and put
\[
 A_\pm(z)=b_\pm M_{[0,\pm r]}(x+zu,E)d,\qquad
  B_\pm(z)=b_\pm M_{[0,\pm r]}(x+zu,E)e .
\]
Here the negative endpoint uses propagation backwards. A zero of $A_\pm$
is precisely a half-interval pole. With $r_\pm=B_\pm/A_\pm$, one has
\begin{equation}\label{pole:identity}
 |r_+(z)-r_-(z)|
             \le \frac{\|M_{[-r,r]}(x+zu,E)\|}{|A_+(z)A_-(z)|}.
\end{equation}
In fact, the absolute value of the numerator is
\[
 \left|\det\begin{pmatrix}A_+&B_+\\A_-&B_-\end{pmatrix}\right|
 =\left|\det\begin{pmatrix}b_+M_{[-r,r]}\\ b_-\end{pmatrix}\right|
 \le \|M_{[-r,r]}\| ,
\]
where we changed the input data from the basis $(d,e)$ at zero
to the standard basis at $-r$, a change of determinant one.

At a real pole let $Y$ be the vector of the solution $y$ with initial
datum $d$ at zero. We write $M=M_{[0,\pm r]}$ and choose the real nonzero
$b$ with $b_\pm V=b\det(Md,V)$ at that point. Then $B_\pm=b$ and
\[
 A_\pm'=b\det(Y,\partial_tY)(\pm r)
           =\frac b h\int_0^{\pm r} W(t)y^2\dd s.
\]
Here $s$ is the spatial variable and
$\partial_s\det(Y,\partial_tY)=W(t)y^2/h$.
Since $y$ has unit initial data, it coincides up to sign with
$\varphi/\|Y_\varphi(0)\|$ for the real normalized eigenfunction
$\varphi$ on this half. The oriented integral thus equals
$\pm\lambda_j'(t)/\|Y_\varphi(0)\|^2$. Consequently
\begin{equation}\label{pole:oriented}
 \operatorname{Res} r_\pm
                = \pm h\frac{\|Y_\varphi(0)\|^2}{\lambda_j'(t)}.
\end{equation}
Thus all residues of $r_+-r_-$ are strictly positive, with no
cancellation at coincident poles. By \eqref{pole:visible} and the upper
bound on velocities at least one is $\ge e^{-C S}$.

Choose a rectangle about $t_1$ containing $t_2$ with vertical sides at
real distances between $c_4 w$ and $2c_4 w$ on either side and imaginary
heights $\pm c_4 w/2$. Choose the sides to work simultaneously for both
half problems by the argument following \eqref{pole:probe}. The real
segment lies in $|t-t_1|\le 5w$, hence in the range of
\eqref{pole:compression}. All poles are real
by \eqref{pole:complex} and on the boundary the resolvent norms of the
two half problems are at most $C N^2/w\le e^{2S^\lambda}$. On and inside
the rectangle \eqref{pole:reflection} gives
\[
 \log\|M_{[-r,r]}(x+zu,E)\|=o(N)
\]
by the maximum principle on each side of the real axis in a fixed complex
strip in $z$, as in \eqref{rul:upper}. The log norm is at most $O(N)$
throughout that strip and the imaginary distance within the rectangle is
$O(w)$. The opposite inequality $\ge0$ is automatic.

\paragraph{Lower bounds on the contour.} We claim uniformly on the boundary
\begin{equation}\label{pole:lower}
 \log|A_\pm(z)|\ge r L(E)-o(N).
\end{equation}
We write $\ell=\lfloor S^\xi\rfloor$ as chosen
above. Every good real block of radius $\ell$ at phase
$x+(\operatorname{Re}z)u$ and energy $E$ retains a log norm $\ge 2\ell
L(E)-o(\ell)$ at the complex phase and every half has the upper bound
$\ell L(E)+o(\ell)$. Indeed in iterated variation of constants each of
the $j+1$ real subtransfers costs its leading exponential and a factor
$e^{C\ell^{1-\sigma}}$ by \eqref{jet:upper}. The relative change after
factoring the leading exponential is bounded by
\[
 e^{C\ell^{1-\sigma}}
       \left(\exp(C\ell |\operatorname{Im} z| e^{C\ell^{1-\sigma}})-1\right).
\]
This is negligible against the good-block margin because
$\lambda>\xi(1-\sigma)$. The determinant splitting estimate applies to
complex Cauchy vectors, hence at a good site one of the steps of length
$\ell$ gains $e^{\ell L(E)-o(\ell)}$.

Choose a fixed power $K=\lceil\ell^{C_7}\rceil$ so that each integer
interval of length $K/10$ has a good site by discrepancy. At most $N
K^{-2}$ sites of either half are bad by the same discrepancy, taking
$\xi$ sufficiently small. These bounds hold simultaneously at every real
test phase. In fact
$e^{-c\ell^\sigma}+C\ell^{C_2'}N^{-\kappa_1}=o(K^{-2})$ for this choice.
Also $K^2=o(N)$.

Start the solution $Y$ with datum $d$ at zero and use the coordinate
directed toward the outer boundary. At any integer at least $2K$ from the
outer boundary there is a step within distance $K$ with gain greater than
two, even at a bad site. Otherwise the Cauchy norms throughout the $K$
neighborhood inside the interval are bounded by twice the norm at the
chosen point. Cut off at a good center between distances $K/3$ and $2K/3$
on the outer side and another on the inner side if the point is at
distance at least $K$ from zero. If closer to zero retain the inner
condition unchanged. The good-site splitting and bounded unit propagation
give a vector in the half-interval domain with residual $O(e^{-c\ell})$
times the norm at the chosen point. Its $L^2$ norm is at least a constant
times that norm by unit observability, also for the small complex
perturbations by compactness. This contradicts the boundary resolvent
bound $e^{2S^\lambda}$ since $\xi>\lambda$.

Follow strictly increasing steps, preferring the good steps of length
$\ell$ whenever both endpoints are available, until within $2K$ of the
outer endpoint. The path terminates by strict increase. The steps of the
second kind cost total length at most $K(N K^{-2}+\ell+1)=o(N)$,
including the inner edge. The good steps have total length at least
$r-o(N)$, so the norm reached is at least $e^{r L(E)-o(N)}$. On the other
hand any solution satisfying the inner condition has $L^2$ norm at most
$C(1+e^{2S^\lambda})$ times its outer boundary mismatch. Indeed subtract
a fixed smooth lift of that mismatch supported in the outer unit
interval, then apply the half-interval resolvent. Use unit observability
at the point reached. The mismatch of this solution has magnitude
$|A_\pm|$, proving \eqref{pole:lower}.

Let $\Gamma$ denote the boundary of the rectangle. Combining
\eqref{pole:identity}, \eqref{pole:lower} and the complex version
of \eqref{pole:reflection}, we have
\[
 \sup_{z\in\Gamma}|r_+(z)-r_-(z)|\le e^{-2rL(E)+o(N)}.
\]
Since all residues have the same sign by \eqref{pole:oriented}
and $t_2$ lies inside $\Gamma$, the residue theorem and
\eqref{pole:visible} imply
\[
 e^{-CS}\le
 \left|\frac{1}{2\pi i}\int_\Gamma (r_+(z)-r_-(z))\dd z\right|
 \le Cw e^{-2rL(E)+o(N)} .
\]
This is impossible since $r\ge N$, $N/S\to\infty$ and $L(E)>0$.
This completes the proof of Proposition~\ref{pole:main}.\hfill$\square$

\section{Interpolation and rational matrices for two frequencies}\label{part:17}

In this section we develop the arithmetic and interpolation estimates needed to compare two quotient rotations derived from the same base flow. We prove two-rotation interpolation bounds in the general and scalar cases (Corollary~\ref{axes:chain}) and establish rational-matrix rigidity between two frequency lines (Corollary~\ref{rect:scale}).

\subsection{Interpolation for two rotations}\label{dis:sec}

The two rotations obtained by taking quotients of the same flow
need not have the same dimension. We shall use the time coordinates
of the returns in addition to their projections. We first give the
estimate for fixed frequencies, keeping track of the dependence
on the Diophantine constants.

Let $a\in\R^m,b\in\R^n$ be Diophantine, $m,n\ge1$.
Use $\nu_a=(1,a)$, $P_a(k,l)=ka-l$, $\iota_a u=(0,-u)$
and similarly for $b$, treating vectors as columns. Fix $c\ne0$,
$C_0>1$. Use $Q=\log S$.

For $A_0>0$ let $\mathcal F$ be a family of semialgebraic maps from subsets of
$[-C_0,C_0]^m$ to $\R^n$, with total complexity at most $Q^{A_0}$
and values of norm at most $C_0$. Suppose there are at least
$S Q^{-A_0}$ distinct integer inputs $r=(k,m')\in\Z^{m+1}$,
each with an output $s=(l,p)\in\Z^{n+1}$ and an $F\in\mathcal F$
such that
\begin{equation}\label{axes:ar}
 \begin{gathered}
 |k|+|l|\le C_0 S,\qquad |P_a r|\le C_0,\qquad
 |l-ck|\le C_0 S Q^{-D},\\
 P_a r\in\operatorname{Dom}F,\qquad |P_b s-F(P_a r)|\le S^{-H}.
 \end{gathered}
\end{equation}

\begin{lemma}\label{dis:arith}
Fix $B_0$ sufficiently large in terms of the dimensions and
Diophantine bounds. For $T$ sufficiently large in terms of these
data and $B_0$ and for any $A_0>0$, there exist $H,C_1>0$
independent of $D$ such that the following assertions hold for
$D>C_1+1$ and all sufficiently large $S$, uniformly in the family.
\begin{enumerate}
\item If $m<n$ the incidence hypothesis is impossible for all large $S$.
\item For any $m,n$ it is impossible if at every counted input the map
is smooth on an open cell and its derivative has norm $\le S^{-T}$.
\item If $m=n$, there is an invertible rational matrix $L$ of
order $m+1$ such that
\[
 |P_b L\nu_a|\le S^{-T},\quad
 |(L\nu_a)_0-c|\le Q^{C_1-D},\qquad
 \|P_bL\iota_a\|\le Q^{C_1}.
\]
Both $L$ and $L^{-1}$ have entries bounded by $S^{B_0}$ and
common denominators at most $Q^{C_1}$. If for every sufficiently
large dyadic $X$ the hypotheses hold at some $S\in[X,X^2]$ in
either order, with ratio $1/c$ in the reverse order and common
choices of exponents, then a fixed rational invertible matrix
satisfies $L\nu_a=c\nu_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
We shall derive the required matrix bounds from a single derivative
of the interpolating polynomial. In particular, it suffices here
to bound the degree of this polynomial.

We first reduce to smooth open cells with $\|DF\|\le Q^{C_2}$.
In fact, there are boundedly many lifts for each integer time.
By \eqref{fm:sliding} and the grid argument of
\eqref{cur:inc:disc} in dimension $m$, the normalized discrepancy
on the cells is $O(Q^C S^{-c_1})$ for some $c_1>0$. Thus we
may discard the lower dimensional cells. By coordinate slicing,
the volume on which $\|DF\|>Q^{C_2}$ is bounded by $Q^{C-C_2}$.
The resulting loss in the number of inputs is at most
\[
 C S Q^{C-C_2}+C Q^C S^{1-c_1}<\tfrac12 S Q^{-A_0}
\]
for $C_2$ sufficiently large and then $S$ large. The derivative
test on the full domains precedes all further subdivisions. Each
fixed order of differentiation still costs only a power of $Q$
in complexity.

We give the modifications of the interpolation leading to
\eqref{cur:inc:ar5} in the proof of Lemma~\ref{cur:lem:inc-rigidity}.
Take a common Diophantine exponent $A$. Use dimension $m$ in
the lattice construction of \eqref{cur:inc:ar3}, with a small
cube exponent $\alpha>0$ and a basis of successive minima
in the sense of that formula, denoted $V_*$. In particular
$|\det V_*|\le C$ and the largest minimum is at most
$S^{-b_0}$ with $b_0>0$. Fix $q_0$ with
$(\alpha+b_0)(q_0+1)>A+4$ and $B_1=10(q_0+1)$.
Take $B_0$ greater than $10(m+n+2)(B_1+q_0+2)$, then choose
$T$ large relative to these exponents and $A$.

Choose $T_1$ sufficiently large in terms of $T$ and then
$m_0,m_*,H$ as in \eqref{cur:inc:ar4}, using $m_*$ for the
larger order and taking $H$ sufficiently large in terms of
$T_1,m_0,m_*$. Impose the
derivative bounds $S^\eta$ through order $m_*$ with $\eta>0$
sufficiently small, discarding also the $C S^{-\alpha}$ neighborhoods
of the boundaries of all good cells. The successive derivative
tests with multiplier $S^{\eta/(2m_*)}$, the boundary estimate
and discrepancy give loss $O(Q^C S^{1-c_2})$ in the number of
inputs for some $c_2>0$. Thus one cube of side $S^{-\alpha}$ in
a single smooth branch of one map $F$ carries at least
$S^{1-m\alpha}Q^{-A_1}$ inputs with some fixed $A_1$.
The whole cube has the derivative bounds, with the first
derivative bounded by $Q^{C_2}$.

Use $\epsilon=A_1\log Q/\log S$, increasing $A_1$ by two to
absorb constants and $\gamma=2\epsilon$. The short box in
the lattice coordinates contains at least
$c S^{(m+1)\gamma-\epsilon}$ observations, so the determining
subset exists since $S^{\gamma-\epsilon}\to\infty$.
Interpolate the $n+1$ output coordinates, using their common
integer evaluation matrix. The rational coefficients in lattice
coordinates have common denominator $\le S^{C_{m_*}\gamma}$ and
sizes $\le S^{1+C_{m_*}\gamma}$. The Taylor comparison in
\eqref{cur:inc:ar4} uses $P_b$ on the output and $P_a V_*$
on the input. At degrees $j>q_0$ the Taylor coefficients are
$O(S^{\eta-(\alpha+b_0)j})$, whereas a nonzero output coefficient
has projection of size $\ge S^{-A-o(1)}$ by the Diophantine
condition for $b$ after clearing denominators. Hence these
degrees vanish. Transforming back using the bounded determinant
gives a polynomial $P_*$ of degree $\le q_0$, denominator
$\le Q^C$ and coefficient sizes $\le S^{B_1}$.
Exactly the Taylor expansion to order $m_0$ in
\eqref{cur:inc:ar5} yields, for the observations in this cube,
\[
    s=P_*(r),\qquad
    \|P_b DP_*(r)-DF(P_a r)P_a\|\le S^{-2T_1}.
\]
Here exact equality uses the lower bound for $P_b$ on rational
differences of the indicated heights. These interpolation steps
did not use equal input and output dimensions.

Define $A_a(t\nu_a+\iota_a u)=St\nu_a+S^{-\alpha}\iota_a u$.
For a cube center $u_0$ and $r=\iota_a u_0+A_a w$, consider
\[
                     \frac{(P_*(r))_0-c r_0}{S}.
\]
This polynomial in $w$ has degree $\le q_0$ and is bounded by
$C_0 Q^{-D}$ at the normalized observations by \eqref{axes:ar}.
The disjoint cells from one coset spanned by columns of
$A_a^{-1}V_*$ have diameter $O(S^{-b_0})$ and total volume at
least $c' Q^{-A_1}$. The norm estimate and absorption in
\eqref{cur:inc:ar6} therefore bound all its coefficients by
$Q^{C-D}$. At one observed integer input set $L=DP_*(r)$.
Differentiating the last polynomial in direction $\nu_a$ and
using the projected derivative estimate gives
\begin{equation}\label{dis:matrix}
\begin{split}
 |(L\nu_a)_0-c|&\le Q^{C-D},\qquad |P_bL\nu_a|\le S^{-2T},\\
 \|P_b L\iota_a-DF(P_a r)\|&\le S^{-2T}.
\end{split}
\end{equation}
The matrix has entries of size at most $S^{B_1+q_0+1}$ and
common denominator $Q^{O(1)}$. All logarithmic powers are
independent of $D$.

We now prove the three assertions. Suppose first that $L$ does
not have full row rank. Taking minors after clearing denominators,
we find a nonzero integer vector $w$ with $w^{\mathsf T}L=0$
and $|w|\le S^{C_3}$, where $C_3$ is independent of $T$.
By \eqref{dis:matrix},
\[
 \tfrac12|c|\,|w\cdot\nu_b|
   \le |(L\nu_a)_0|\,|w\cdot\nu_b|
   \le |w|S^{-2T}.
\]
This contradicts $|w\cdot\nu_b|\ge c'|w|^{-A}$ for $T$ large.
In particular $m<n$ is impossible, proving item~1.

In item~2, $\|DF(P_a r)\|\le S^{-T}$ and \eqref{dis:matrix}
imply $\|P_bL\|\le C S^{-T}$, since $(\nu_a,\iota_a)$ is a
fixed basis. Clearing denominators and applying the Diophantine
bound for $b$ to each column now gives $L=0$, a contradiction.

Finally, for $m=n$ we have already proved that $L$ is invertible.
In the adapted bases $(\nu_a,\iota_a)$ and $(\nu_b,\iota_b)$ the
matrix has blocks
\[
 \begin{pmatrix}
 c+O(Q^{C-D}) & O(S^{B_1+q_0+1})\\
 O(S^{-2T})   & O(Q^C)
 \end{pmatrix}.
\]
Expanding along the first column bounds the determinant by
$Q^C$ in modulus and rationality bounds it below by $Q^{-C}$.
The inverse has rational entries in the original bases with
denominator $\le Q^{C'}$ and size $\le S^{B_0}$. The lower left
block of the inverse is $O(S^{-T})$ by minors, the lower right
one is $O(Q^{C'})$ and its first diagonal entry is
$1/c+O(Q^{C'-D})$ by multiplication. Thus we may reverse the
order and take one matrix in the same bases for each dyadic $X$.
For consecutive dyadic $X,2X$
the two scales belong to $[X,4X^2]$. Hence the determinant of
the difference of the resulting matrices is
$O((\log X)^{C''-D}+X^{C_m B_0-T})$ by expansion along the first
column. Take $T$ sufficiently large and then $D$ sufficiently
large, increasing $C_1$ beforehand to dominate all logarithmic
powers. The common denominator of the difference is at most
$(\log X)^{C'}$ with $C'$ independent of $D$. A nonzero
determinant has modulus at least $(\log X)^{-(m+1)C'}$, a
contradiction.
An integral left kernel vector now implies that the first
coordinate of the difference applied to $\nu_a$ is
$O(X^{-T+C_{m,A}B_0})$ by the bound for $b$. The bound for $a$
applied to the rows after clearing denominators forces the
difference itself to vanish. Hence one fixed rational matrix
satisfies $L\nu_a=c\nu_b$ in the limit. This proves item 3.
\end{proof}

\subsection{The scalar case}\label{axes:section}
When $m=n=1$ the derivative estimate in \eqref{dis:matrix}
gives the following more precise bound.
For a Diophantine number $a$ put $\nu_a=(1,a)^{\mathsf T}$,
$P_a(k,m)=ka-m$ and $\iota u=(0,-u)^{\mathsf T}$. Use the
same notation for $b$. We write $Q=\log S$. The height estimates
below distinguish the size of the entries from the common
denominator.

\begin{lemma}\label{axes:arith}
Fix $a,b$ as above, $c\ne0$ and $C_0>1$. There exists $B_0>1$
depending only on the two Diophantine bounds such that the
following holds. Fix $T$ sufficiently large in terms of these
bounds and $B_0$; fix any $A_0>0$. There are $H,C_1>0$
independent of $D$ with the following property for every fixed
$D>C_1+1$ and all sufficiently large $S$.

Suppose at least $S Q^{-A_0}$ distinct integer inputs admit
outputs satisfying \eqref{axes:ar} for $m=n=1$ with a family
of scalar semialgebraic graphs on bounded intervals, of total
complexity at most $Q^{A_0}$, with $|F|\le C_0$ and
$|F'|\le Q^{A_0}$.
Then there is a rational invertible two-by-two matrix $L$ with
entries bounded by $S^{B_0}$ and common denominator at most $Q^{C_1}$
such that
\begin{equation}\label{axes:matrix}
 |P_b L\nu_a|\le S^{-T},\quad
 |(L\nu_a)_0-c|\le Q^{C_1-D},\quad |P_b L\iota|\le 2Q^{A_0} .
\end{equation}
The inverse has entries bounded by $S^{B_0}$ and common denominator
at most $Q^{C_1}$, increasing the stated exponents in advance.
\end{lemma}
\begin{proof}
Restrict the graphs to $[-C_0,C_0]$ by \eqref{axes:ar}
and apply Lemma~\ref{dis:arith} with $m=n=1$, increasing
the complexity exponent to account for this restriction. The proof gives
$|P_b L\iota-F'(P_ar)|\le S^{-2T}$ at a regular observation
by \eqref{dis:matrix}. Since $|F'(P_ar)|\le Q^{A_0}$, we obtain
the last bound of \eqref{axes:matrix}. The other estimates
are those of item~3 of the lemma.
\end{proof}

\begin{corollary}\label{axes:chain}
Fix the same rotations, ratio $c$ and complexity and size bounds.
Choose the exponents of Lemma~\ref{axes:arith} for both orders,
using ratio $1/c$ in the reversed order. For $T$ and then $D$
sufficiently large, suppose that for every sufficiently large
dyadic $X$ there is $S\in[X,X^2]$ with the incidence hypothesis
in at least one order. Then
\[
                        L\nu_a=c\nu_b
\]
for a fixed rational invertible matrix $L$.
\end{corollary}
\begin{proof}
The last assertion of Lemma~\ref{dis:arith} applies to the
two orders with the same choice of $T,H,D$.
\end{proof}

\subsection{Rational matrices between two frequency lines}
\label{rect:sec}

We use homogeneous coordinates in this subsection. We write
$D\in\{m,m+1\}$ with $m\ge2$ and fix columns $a=(1,a')\in\R^D$
and $b=(1,b')\in\R^m$. For $c=a,b$ of length $n$ suppose
\begin{equation}\label{rect:dc}
 |v c|\ge c_0 |v|^{-A}
 \qquad (0\ne v\in\Z^{1\times n})
\end{equation}
with $c_0>0$ and $A>0$. We set $P_c(t,x)=tc'-x$.
The height of a rational array $Y$ is the least $h$ such that
$Y=Z/q$ for an integral array $Z$ with entries of absolute value
at most $h$ and an integer $1\le q\le h$.

\begin{lemma}\label{rect:main}
There are $C,J>0$ depending only on $D,m,A$ such that for all
sufficiently large $H$ the following holds. Let $\mathcal U$ be the
real span of any family of rational $m\times D$ matrices $M$ with
\[
             \operatorname{ht}(M)\le H,\qquad |P_b M a|\le H^{-J}.
\]
Then every $L\in\mathcal U$ satisfies
\begin{equation}\label{rect:bound}
               \|L\|\le H^C\bigl(|La|+\|P_b L\|\bigr).
\end{equation}
The threshold on $H$ may depend on the fixed columns and $c_0$.
\end{lemma}

\begin{proof}
The assertion is clear if $\mathcal U=\{0\}$. Let
$M_1,\ldots,M_k$ be a basis of $\mathcal U$ chosen from the
given family. We first bound $k$ by $D$. We then show that a
counterexample to \eqref{rect:bound} would give a square matrix
$X$ for which $\|X^2\|$ is too small compared with $\|X\|^2$.
The construction of $X$ depends on $k$.

In this proof the exponents in $H^{O(1)}$ depend only on $D,m,A$.
We absorb fixed factors by increasing the threshold on $H$.
Starting with the basis and coordinate vectors, a bounded number
of rational arithmetic operations in bounded
dimensions gives heights $H^{O(1)}$. This includes solving
consistent linear systems by minors, taking bases of kernels and
selecting one-sided inverses when they exist. A rational matrix
of such height has all nonzero singular values at least
$H^{-O(1)}$, by a maximal nonzero minor and the upper bound on its
norm. By clearing denominators in \eqref{rect:dc}, every nonzero
rational row $v$ of such height has $|vc|\ge H^{-O(1)}$.
All uses of these facts below involve a number of operations
bounded in terms of dimensions alone. Thus all losses in the
exponents are independent of $J,C$, which we take sufficiently
large to absorb them.

For a rational combination $M$ of the basis with coefficients
of the indicated heights, write $\lambda_M=(Ma)_0$. Then
\begin{equation}\label{rect:line}
            Ma=\lambda_M b+O(H^{-J+O(1)}).
\end{equation}
We claim that every nonzero $M$ of this form has full row rank.
Otherwise take a nonzero rational row $v$ of height $H^{O(1)}$
with $vM=0$. By \eqref{rect:line},
\[
 |\lambda_M|\,|vb|\le H^{-J+O(1)}.
\]
As $|vb|\ge H^{-O(1)}$, we obtain $|Ma|\le H^{-J+O(1)}$.
Applying \eqref{rect:dc} to the rows of $M$ after clearing
denominators, we have $M=0$. This proves the claim. In particular
the first row of each nonzero $M$ is nonzero, so
$|\lambda_M|\ge H^{-O(1)}$. A dependence among the first rows of
$M_1,\ldots,M_k$ would give one with rational coefficients of
controlled height and hence a nonzero singular combination.
Thus $k\le D$.

\paragraph{A square matrix estimate.}
For $c=a$ or $b$, consider a list of at most $D$ rational square
matrices $Y_j$ of the corresponding size $n$ and heights
$H^{O(1)}$ satisfying
\[
      Y_j c=\mu_j c+O(H^{-J+O(1)}),\qquad |\mu_j|\le H^{O(1)}.
\]
The same property holds for products of bounded length and their
rational combinations of bounded height. As above, any singular
matrix so obtained vanishes. The commutators $Y_i Y_j-Y_j Y_i$
kill $c$ to error $O(H^{-J+O(1)})$ and hence vanish by the row
bound. Let $\mathcal A$ be the real unital algebra they generate.
The spans of words of length at most $s$, including the identity,
stabilize by $s=n^2$, since equality at one step implies stability
under multiplication by each generator. Choose a basis of words
$W_1,\ldots,W_p$ of these lengths.

The matrix $G=(\operatorname{tr}(W_iW_j))_{i,j}$ is invertible.
Indeed, a nonzero vector in its kernel could be chosen rational
of height $H^{O(1)}$, giving a nonzero rational combination $Z$
of the words with $\operatorname{tr}(ZY)=0$ for all $Y\in\mathcal A$.
The singular matrix assertion forces $Z$ to be invertible.
By Cayley--Hamilton, $Z^{-1}\in\mathcal A$, whereas
$\operatorname{tr}(ZZ^{-1})=n$.
Now $\|G^{-1}\|\le H^{O(1)}$. For any $X\in\mathcal A$,
commutativity gives
\[
 |\operatorname{tr}(X W_j)|
 \le n\|(XW_j)^2\|^{1/2}
 \le n\|W_j\|\|X^2\|^{1/2},
\]
where we used the bound on the eigenvalues of $(XW_j)^2$ in
the first inequality and commutativity in the second. Writing
$X=\sum_i t_i W_i$, we have
$Gt=(\operatorname{tr}(XW_j))_{j=1}^p$. The bounds for $G^{-1}$
and the $W_i$ therefore imply
\begin{equation}\label{rect:square}
             \|X\|\le H^{O(1)}\|X^2\|^{1/2}.
\end{equation}
This estimate permits arbitrary real coefficients.

\paragraph{Reduction by dimension.}
Suppose that \eqref{rect:bound} fails. By homogeneity we can
choose $L\in\mathcal U$ with $\|L\|=1$ and
$|La|+\|P_bL\|\le e:=H^{-C}$. Denote by $u$ its first row.
Since $P_b(t,x)=tb'-x$ and $b=(1,b')$, we have
\begin{equation}\label{rect:near}
           L=bu+O(e),\qquad |ua|\le e,\qquad |u|\gtrsim 1 .
\end{equation}
For any subspace $\mathcal U_1$ of dimension less than $m$
with a rational basis of the controlled heights, we cannot have
$\dist(L,\mathcal U_1)\le eH^{O(1)}$. In fact, for each coordinate
column $x$ in $\R^D$, the space of $Mx$ for $M\in\mathcal U_1$
has a nonzero integral left annihilator $v$ of norm $H^{O(1)}$.
The asserted proximity would give $|(vb)(ux)|\le eH^{O(1)}$
by \eqref{rect:near}, hence $|ux|\le eH^{O(1)}$ for each $x$,
a contradiction. Taking $\mathcal U_1=\mathcal U$ if $k<m$
leaves $k=m$ or $k=m+1=D$.

\paragraph{The case $k=m$.}
When $D=m+1$, choose a nonzero rational column $z$ of height
$H^{O(1)}$ killed by all the first rows. By \eqref{rect:near},
$|Lz|\le eH^{O(1)}$. If $M\mapsto Mz$ were nonzero on
$\mathcal U$, its kernel there would have dimension less than
$m$ and $L$ would be within $eH^{O(1)}$ of it. Indeed the matrix
with columns $M_j z$ has its positive singular values bounded
below as above, so we can correct the coefficients of $L$ by
$O(eH^{O(1)})$ to enter that kernel. This contradicts the
dimension reduction. Thus every $M\in\mathcal U$ kills $z$.

In both dimensions take $M_*=M_1$ and a rational right inverse
$R$ of height $H^{O(1)}$. Every $M\in\mathcal U$ kills
$\ker M_*$, which is zero in the square case and $\R z$ otherwise.
Consequently $M=MRM_*$. With $Y_j=M_jR$, \eqref{rect:line}
gives
\[
       Y_j b=(\lambda_{M_j}/\lambda_{M_*}) b+O(H^{-J+O(1)}),
\]
using $|\lambda_{M_*}|\ge H^{-O(1)}$. Apply the square estimate
with $c=b$ to $X=LR$. Since $X M_*=L$ and $\|X\|\le H^{O(1)}$,
\[
       |Xb|\le(e+H^{-J})H^{O(1)},\qquad
       \|P_b X\|\le eH^{O(1)} .
\]
Let $v$ be the first row of $X$. Then $X=bv+O(eH^{O(1)})$,
so on multiplying by $X$ on the left we obtain
\[
 \|X^2\|\le |Xb|\,|v|+eH^{O(1)}
          \le(e+H^{-J})H^{O(1)}.
\]
By \eqref{rect:square},
$1=\|XM_*\|\le (e+H^{-J})^{1/2}H^{O(1)}$, a contradiction
for $C,J$ sufficiently large.

\paragraph{The case $k=D=m+1$.}
The first row identifies $\mathcal U$ with the entire row space
of length $D$. The matrix corresponding to a row $v$ has rows
$vA_i$, $0\le i<m$, where $A_0=I$ and the $A_i$ are rational
of height $H^{O(1)}$. Indeed the inverse identification is given
by inverting the matrix of first rows. Applying \eqref{rect:line}
for the coordinate rows gives
\[
                    A_i a=b_i a+O(H^{-J+O(1)}).
\]
Thus the $A_i$ generate a commutative algebra satisfying
\eqref{rect:square} with $c=a$.

Let $w$ be the first coordinate row. The $wA_i$ are independent
by the full rank assertion for the matrix with first row $w$.
Some $wA_s A_t$ extends them to a basis. Otherwise their span
is invariant under right multiplication by all the $A_i$ and
its one-dimensional annihilator is invariant under each $A_i$.
Choosing a rational generator $z$ of this annihilator of height
$H^{O(1)}$ gives $A_1 z=h z$ for a rational $h$ of the same
height bound. The singular matrix $A_1-hI$ must vanish by the
square matrix argument. Then $|b_1-h|\le H^{-J+O(1)}$, contrary
to \eqref{rect:dc} for $b$ after clearing denominators.
Here $m\ge2$ ensures the presence of $A_1$.

List the $A_i$ and this extra product as $B_l$, with corresponding
scalars $\beta_l=b_i$ and $b_s b_t$. We write $u=wX$ with
$X=\sum_l t_l B_l$. The row basis $(w B_l)_l$ has inverse norm
at most $H^{O(1)}$, so $|t_l|\le H^{O(1)}$. Since $wa=1$,
\eqref{rect:near} yields
\[
 \left|\sum_l t_l\beta_l\right|\le (e+H^{-J})H^{O(1)},\qquad
                    |u(A_i-b_i I)|=O(e).
\]
For each basis row, commutativity gives
\[
              w B_l X(A_i-b_i I)=u(A_i-b_i I)B_l .
\]
Since the matrix with rows $wB_l$ has inverse norm at most
$H^{O(1)}$, it follows that $\|X(A_i-b_iI)\|\le eH^{O(1)}$.
Using
\[
 X(A_s A_t-b_s b_t I)
       =X(A_s-b_s I)A_t+b_s X(A_t-b_t I),
\]
we obtain the same estimate for the extra product. Consequently
\[
    X^2=\left(\sum_l t_l\beta_l\right)X
          +\sum_l t_l X(B_l-\beta_l I)
       =O\bigl((e+H^{-J})H^{O(1)}\bigr).
\]
On the other hand, by \eqref{rect:square},
$\|X^2\|\ge H^{-O(1)}\|X\|^2\ge H^{-O(1)}|u|^2$
since $u=wX$. This contradicts \eqref{rect:near} and completes
the proof.
\end{proof}

\subsubsection{Selecting scales}

\begin{corollary}\label{rect:scale}
Fix $B,\delta>0$. Take $\ell>mD+1$, $M'\ge M>1$ with
$M\delta>B+1$ and $T>J\delta(M')^\ell+1$.
For every list of sufficiently large scales
\[
               S_1<\cdots<S_\ell,\qquad
               S_i^M\le S_{i+1}\le S_i^{M'},
\]
there is a scale $S$ in the list such that all rational
$m\times D$ matrices $L$ satisfying
\begin{equation}\label{rect:test}
             \operatorname{ht}(L)\le S^B,\qquad |P_b L a|\le S^{-T}
\end{equation}
lie in a single real subspace with a basis of rational matrices,
each of height at most $S^\delta$. Throughout that subspace,
\begin{equation}\label{rect:selected}
               \|L\|\le S^{C\delta}\bigl(|La|+\|P_b L\|\bigr).
\end{equation}
For finitely many fixed pairs of columns, one may select the same
scale by taking $\ell>1+\sum mD$ over the pairs and using the
largest $J$ in the choice of $T$.
\end{corollary}

\begin{proof}
To make the spans increasing, we keep the precision fixed and
vary only the height. For each pair of columns let
\[
  \mathcal U_i=\operatorname{span}_{\R}
  \{L\in\mathbb Q^{m\times D}:
        \operatorname{ht}(L)\le S_i^B,\ |P_b L a|\le S_1^{-T}\}.
\]
For each pair $\mathcal U_i\subset\mathcal U_{i+1}$. The sum of
their dimensions is bounded by $\sum mD<\ell-1$. Hence for some
$i<\ell$ we have $\mathcal U_i=\mathcal U_{i+1}$ simultaneously
for all the pairs. Take $S=S_{i+1}$. Since $S^{-T}\le S_1^{-T}$,
every matrix satisfying \eqref{rect:test} belongs to $\mathcal U_i$.
A basis chosen from the generators at $S_i$ satisfies
\[
 \operatorname{ht}(L)\le S_i^B\le S^{B/M}\le S^\delta,\qquad
 |P_bLa|\le S_1^{-T}\le S^{-J\delta},
\]
where we used $S\le S_1^{(M')^\ell}$ and the assumptions on
$M,T$. Taking $H=S^\delta$ in Lemma~\ref{rect:main} proves
\eqref{rect:selected}.
\end{proof}

The selection uses only the fixed columns, exponents and candidate
scales, so it is uniform in phases and marked labels. At a selected
scale, impose also $|La|+\|P_bL\|\le K S^\kappa$ and a common
denominator at most $K S^\gamma$, for fixed $K\ge1$ and
$\kappa,\gamma\ge0$. The number of matrices in \eqref{rect:test}
with these extra bounds is
\begin{equation}\label{rect:count}
              O_{K,m,D}\bigl(S^{\gamma+mD(C\delta+\kappa+\gamma)}\bigr).
\end{equation}
In fact, by \eqref{rect:selected} we have
$\|L\|\le K S^{C\delta+\kappa}$. For each of at most
$K S^\gamma$ denominators the $mD$ numerators therefore have
absolute value at most $K^2 S^{C\delta+\kappa+\gamma}$.
Counting them separately proves \eqref{rect:count}.
For any prescribed positive exponent we may first choose $\delta$
small, fix the scales and the precision and then take
$\kappa,\gamma$ sufficiently small.

\section{Projected shifts at a transverse crossing}\label{rev:sec}

We first explain how to recover a projected shift from three
levels. At a crossing of the third level with the second mark
the difference of their slopes may have either sign.
We then interpolate the integer shifts in all the input variables.
Only the derivative of the interpolating polynomial at an observed
point will be needed.

\paragraph{Scale hierarchy guide.}
For integer inputs of size $O(N_0)$ the precisions in the
interpolation below satisfy
\[
 N_0^{-H_*}\ll N_0^{-2T_1}\ll N_0^{-a_{\rm c}}\ll 1 .
\]
The first quantity bounds the error in the values, the second
controls the projected derivative and the third is the side of
the interpolation cube. Each ratio tends to zero even after
multiplication by any fixed power of $\Lambda=N_0^{o(1)}$,
where $\Lambda\ge2$ bounds the changes of coordinates.

\subsection{The two marks}
In bounded lifts let $P(j,l)=j\omega-l$, $\iota z=(0,-z)$ and
$\nu_*=(1,\omega)^{\mathsf T}$. Given a unit vector $u$ and a
$q\times d$ matrix $\pi$ with orthonormal rows and $\pi u=0$,
$1\le q<d$, consider
\begin{align*}
 &f(Y)=g(Y+p),\qquad g=g_0\circ\pi,\qquad
 Y=s+\tau u,\quad s\perp u,\\
 &Y=x+j\omega+t_*u\pmod{\Z^d},\qquad p=P(-j,l'),\qquad v=P(k-j,l).
\end{align*}
Here $j,k\in\Z$ and $l,l'\in\Z^d$ account for the lifts.
The point $Y+p$ is the first mark and $Y+v$ is the point
where we test the third level.
One can obtain $g_0$ from a tracking label by fixing the
$\ker\pi$ coordinate on a grid. In fact, on a ball of radius
$h_0$ centered at $X$, choose a grid point $w\in\ker\pi$ within
$h_0/4$ of the kernel coordinate of $X$. For $|Z-X|<h_0/2$ the
point $\pi^{\mathsf T}\pi Z+w$ belongs to the ball. If the
label is within $\varepsilon_0$ in $C^2$ of a polynomial
constant along the kernel, freezing changes it by at most
$2\varepsilon_0$ in $C^2$. Indeed this substitution leaves the
polynomial unchanged and its linear part has norm one.
For an inverse-power radius only
polynomially many grid points in a bounded lift are needed.

Assume $\partial_u f\ge8c_*>0$ and bounded first derivatives on
the patches. If $\varrho>0$ and $|f(y)-g(x)|\le c_*\varrho$,
then each hit
\begin{equation}\label{rev:hit}
               \dist(x+j\omega,y)\le c'\varrho
\end{equation}
gives a unique crossing with $|t_*|\le\varrho$, provided the
segments lie in the patches and $c'$ is sufficiently small.
In fact, at $t_*=0$ the error is at most $2c_*\varrho$ by
\eqref{rev:hit}, while $g$ is constant along $u$.

Denote by $\alpha=\nabla f(Y)$ and
$\beta=\pi^{\mathsf T}\nabla g_0(\pi(Y+p))$ the two gradients.
For the normal $N=\beta-\alpha$ we have $N\cdot u=-\alpha\cdot u$.
Implicit differentiation in $s$ gives
$\tau_s=-N_{u^\perp}^{\mathsf T}/(N\cdot u)$, where the subscript
denotes orthogonal projection. Thus the crossing time and its
derivatives determine $\mathcal N_\alpha(\pi(Y+p))$, where
\[
 \mathcal N_\alpha(z)=\left(g_0(z),
   \frac{(\pi^{\mathsf T}\nabla g_0(z)-\alpha)_{u^\perp}}
        {-\alpha\cdot u}\right).
\]
In the next lemma suppose the marks $f,g_0$ and third level $r_3$ are regular
$C^3$ semialgebraic functions on open patches, with uniformly
bounded gradients. For $g_0$ suppose also that the Hessian and
the inverse of the bordered Hessian are uniformly bounded. Let
$M\ge1$ bound $\|D^3g_0\|$.

\begin{lemma}\label{rev:chart}
At each point some $q$ rows of $D\mathcal N_\alpha$ including the
value row form a minor with uniformly bounded inverse. On balls
of radius $c_0/M$ in the patch the corresponding map is
bi-Lipschitz for $c_0>0$ sufficiently small.

Suppose now $r_3(Y+v)=f(Y)$, where we allow an error in the
other equality. Let $z_b=\pi(Y+p)$, $\beta_b=\pi^{\mathsf T}
\nabla g_0(z_b)$, $c=\nabla r_3(Y+v)$ and
$\lambda=(c-\alpha)\cdot u/(-\alpha\cdot u)$. Assume
\[
 |(c-\alpha)\cdot u|\ge\Delta>0,\qquad
 |f(Y)-g_0(z_b)|+|c-\alpha-\lambda(\beta_b-\alpha)|
        \le\varepsilon .
\]
If $\varepsilon/\Delta$ is sufficiently small compared with
$\min(M^{-1},\dist(z_b,\partial\operatorname{dom}g_0))$, there
are regular implicit functions $\tau,F$ of $(s,v)$ satisfying
\[
 r_3(Y+v)=f(Y)=g_0(\pi Y+F),\qquad Y=s+\tau u .
\]
Their defining equations are independent of $p$. At the given
point $|F-\pi p|\le C\varepsilon/\Delta$ and with
$\beta_0=\nabla g_0(\pi Y+F)$ we have
\begin{equation}\label{rev:normal}
 \begin{aligned}
 c&=\lambda F_v^{\mathsf T}\beta_0,\\
 (\pi-F_v)^{\mathsf T}\beta_0
     &=(1-\lambda^{-1})\alpha+O(\varepsilon/\Delta),\qquad
 \beta_0^{\mathsf T}F_s=O(\varepsilon/\Delta).
 \end{aligned}
\end{equation}
The number and complexity of the regular branches are bounded by
a fixed power of the complexity of the levels and patches.
\end{lemma}

\begin{proof}
Since $\pi u=0$, the derivative on $w$ determines both
$\nabla g_0\cdot w$ and $D^2g_0\,w$ with uniform bounds.
Applying the bordered inverse to these two quantities bounds
$|w|$. The value row has norm bounded below by applying the
same inverse to the last column of the border. Restricting the
other rows to the kernel of the value row and taking minors
proves the assertion, also for $q=1$ when only the value is
needed. On a ball of radius $c_0/M$ the derivative varies by
$O(c_0)$, which gives the bi-Lipschitz bound by integration.

First solve $r_3(Y+v)=f(Y)$ for $\tau$ using the slope difference.
Let $J$ select the preceding $q$ rows. We solve
\[
 J\mathcal N_\alpha(z)=
    J\left(f(Y),\frac{(c-\alpha)_{u^\perp}}{(c-\alpha)\cdot u}\right)
\]
with $z=\pi Y+F$. At $z_b$ the error in these rows is
$O(\varepsilon/\Delta)$ by the definition of $\lambda$.
The inverse function theorem on the preceding ball, reduced
to stay inside the patch, gives the claimed bound for $F-\pi p$.
Indeed after applying the inverse derivative at the center the
derivative differs from the identity by at most $1/2$, so the
image contains the concentric ball of half the radius in the
normalized coordinates. The value row gives the exact equality
with $g_0$. The equations have nonsingular Jacobian in $(\tau,z)$.
Semialgebraic decomposition of the regular solutions, over the
finitely many choices of rows, gives the stated complexity bounds.

Differentiating the two value equations we obtain
\begin{align*}
 ((c-\alpha)\cdot u)\tau_v+c^{\mathsf T}&=0,
 & -(\alpha\cdot u)\tau_v+\beta_0^{\mathsf T}F_v&=0,\\
 (c-\alpha)^{\mathsf T}Y_s&=0,
 &(\pi^{\mathsf T}\beta_0-\alpha)^{\mathsf T}Y_s+
                   \beta_0^{\mathsf T}F_s&=0 .
\end{align*}
The first line gives the exact identity in \eqref{rev:normal}.
Since $|\lambda|\gtrsim\Delta$,
$(c-\alpha)/\lambda=\pi^{\mathsf T}\beta_0-\alpha+
O(\varepsilon/\Delta)$. This gives the second identity and
bounds $\tau_s$ by the first equation of the second line,
since $Y_s=I_{u^\perp}+u\tau_s$ with $I_{u^\perp}$ the inclusion.
The last equation gives the remaining estimate.
\end{proof}

\subsection{Interpolation in the full input}
Let $C_g$ be an integral $(q+1)\times(d+1)$ matrix and
$P_g(t,z)=t\omega_g-z$ with $\omega_g\in\R^q$. Suppose
\[
 P_g C_g=T_g\pi P,\qquad
 \|C_g\|+|\omega_g|+\|T_g\|+\|T_g^{-1}\|\le\Lambda .
\]
Assume \eqref{rect:dc} for $\nu_g=(1,\omega_g)^{\mathsf T}$
with constant $\ge\Lambda^{-1}$, using a common exponent $A$
for both frequencies. The next lemma is applied with $s$ fixed.

\begin{lemma}\label{rev:interp}
Fix $0<a_{\rm c}<1/(4(A+d+1))$ and take $q_0$ as in the proof
of Lemma~\ref{cur:lem:inc-rigidity} with $a=a_{\rm c}$. There
is $B_2$ depending only on $d,A,a_{\rm c},q_0$ such that for
each sufficiently large $T_1$ one can choose $m_0,m_*,H_*$,
then sufficiently small fixed $\eta,\epsilon_*>0$, as follows.
Suppose $F$ maps a neighborhood of a cube of side
$N_0^{-a_{\rm c}}$ in a fixed bounded region of $\R^d$ to
$\R^q$, with $C^{m_*}$ norm $\le\Lambda N_0^\eta$.
Assume that at least $N_0^{1-da_{\rm c}-\epsilon_*}$ distinct
inputs $z_0\in\Z^{d+1}$ with $Pz_0=v$ in the cube have
outputs $w\in\Z^{q+1}$ satisfying
\[
 |(z_0)_0|\le N_0,\qquad |w_0|\le\Lambda N_0,\qquad
 |P_gw-T_gF(v)|\le N_0^{-H_*}.
\]
Then for all large $N_0$ one rational polynomial $Q_*$ of degree
$\le q_0$ gives $w=Q_*(z_0)$ at every observation. At each such
point let $B=C_g-DQ_*(z_0)$ and $B'=T_g^{-1}P_gB\iota$. Then
\begin{equation}\label{rev:lin}
 \begin{aligned}
 |P_g B\nu_*|+\|B'-(\pi-F_v)\|&\le\Lambda^C N_0^{-2T_1},\\
 |B\nu_*|+\|P_g B\|&\le\Lambda^C N_0^{\eta+q_0\epsilon_*}.
 \end{aligned}
\end{equation}
The height of $B$ is at most $N_0^{B_2}$ and its common
denominator is at most $N_0^{C_{m_*}\epsilon_*}$.
\end{lemma}

\begin{proof}
We use the proof through \eqref{cur:inc:ar6}, giving the
changes for the output. The lattice in \eqref{cur:inc:ar3}
uses only $\omega$. Thus the same $b_0$ and the same short
box exponent $2\epsilon_*$ work. Take the orders $m_0,m_*$
and the precision $H_*$ as in \eqref{cur:inc:ar4} with
intermediate precision $2T_1$. Interpolate the $q+1$ integer
coordinates of $w$ on the determining subset in the short box.
The common denominator in lattice coordinates is bounded by
$N_0^{C_{m_*}\epsilon_*}$ and the coefficients by
$\Lambda^C N_0^{1+C_{m_*}\epsilon_*}$, by the same determinant
bound and the hypotheses on $w$.

Apply \eqref{cur:inc:ar4} with output projection $P_g$ and
Taylor polynomial of $T_gF$. For degree $i>q_0$ the projected
coefficient is bounded by
\[
 C_{m_*}\Lambda^C\big(N_0^{\eta-(a_{\rm c}+b_0)i}
                         +N_0^{-8T_1-5m_0}\big).
\]
A nonzero coefficient has projection of size at least
$\Lambda^{-C}N_0^{-A-C_{m_*,A}\epsilon_*}$ by clearing its
denominator and applying \eqref{rect:dc} to one coordinate
of the projection. Since $(a_{\rm c}+b_0)(q_0+1)>A+4$, the
higher coefficients vanish. Returning to the original variables
by \eqref{cur:inc:ar3} gives $Q_*$ with coefficients of size
$\le N_0^{10(q_0+1)}$, increasing $C_{m_*}$ in the denominator
bound. This also gives the height bound for $B$ independently
of $T_1$, since $z_0$ is integral of size $O(N_0)$.

The Taylor expansion through order $m_0$ in
\eqref{cur:inc:ar5} now bounds the value and first derivative
of $P_g Q_*-T_g F\circ P$ by $N_0^{-3T_1}$ on the whole
input box. All additional factors $\Lambda^C$ are absorbed
by the choice of intermediate precision. Hence $w=Q_*(z_0)$,
since otherwise clearing denominators in the difference gives
a nonzero integer vector of size $N_0^{O_{d,A,q_0}(1)}$
whose projection contradicts \eqref{rect:dc}. Evaluating the
derivative on $\nu_*$ and $\iota$ gives the first line of
\eqref{rev:lin} by $P_gC_g=T_g\pi P$.

Finally rescale time by $N_0$ and phase by $N_0^{-a_{\rm c}}$
in the bases $(\nu_*,\iota)$ and $(\nu_g,\iota)$, centering the
output phase at $T_gF(v_c)$ for the cube center $v_c$.
At the normalized observations the polynomial in these bases
is bounded by $C\Lambda^2 N_0^\eta$. The cells used in
\eqref{cur:inc:ar6} lie in the input space, with total volume
$\gtrsim N_0^{-\epsilon_*}$ and diameter $O(N_0^{-b_0})$.
Thus the normalized polynomial and its first derivative are
bounded by $C\Lambda^2 N_0^{\eta+q_0\epsilon_*}$, taking
$q_0\epsilon_*<b_0/2$. For $L=DQ_*(z_0)$ the time-time and
phase-phase blocks bound $|(L\nu_*)_0|$ and $\|P_gL\iota\|$,
respectively. Since $P_g L\nu_*=O(N_0^{-3T_1})$ and
$h=h_0\nu_*+\iota Ph$, we obtain the second line of
\eqref{rev:lin}.
\end{proof}

\begin{lemma}\label{rev:rank}
Under the preceding coordinate and Diophantine assumptions
there is $B_3$ depending only on $B_2,d,A$ such that for all
sufficiently large $T_1$ the following holds. If $B\ne0$ is
rational of height at most $N_0^{B_2}$ with
$|P_g B\nu_*|\le\Lambda^C N_0^{-2T_1}$ for a fixed $C$, then
$B$ has full row rank and $B'=T_g^{-1}P_g B\iota$ has a
right inverse of norm at most $N_0^{B_3}$.
\end{lemma}

\begin{proof}
In this proof the powers in $N_0^{O(1)}$ depend only on
$B_2,d,A$. If the row rank were deficient, taking
minors would give a nonzero integer left kernel vector $h$
of size $N_0^{O(1)}$. Since $h^{\mathsf T}B\nu_*=0$,
\[
 |(B\nu_*)_0|\,|h\cdot\nu_g|
           \le |h|\,|P_g B\nu_*|.
\]
By \eqref{rect:dc} this yields $|B\nu_*|\le N_0^{-2T_1+O(1)}$.
Clearing denominators and applying \eqref{fm:dc} to the rows
of $B$ then gives $B=0$.

Some maximal minor of $B$ therefore has modulus at least
$N_0^{-O(1)}$ by rationality. The same is true in the time
and phase bases since the changes and their inverses cost
$\Lambda^{O(1)}$. The lower block in these bases is
$(P_g B\nu_*,P_g B\iota)$. Expanding along the first row,
all terms involving $P_g B\nu_*$ are $O(N_0^{-2T_1+O(1)})$.
Consequently some $q$-minor of $P_g B\iota$ has modulus at
least $N_0^{-O(1)}$. Invert this minor and compose the resulting
right inverse with $T_g$ to obtain the assertion.
\end{proof}

\begin{lemma}\label{rev:image}
Consider a semialgebraic family of regular implicit branches
$F(s,v)$ on bounded lifts as above, with total complexity
$\le\Lambda$. At points satisfying
$\|F_s\|+\|F_v-\pi\|\le\delta_0$ the values of $F-\pi v$
are covered by $\Lambda^C$ balls of radius $\Lambda^C\delta_0$.
The cover depends only on the implicit systems, $\pi$ and
$\delta_0$.
\end{lemma}

\begin{proof}
Keep just the regularity and derivative tests on the implicit
systems. Each coordinate projection of the image is a union of
$\Lambda^{O(1)}$ points and intervals. On any such interval use
the image coordinate as parameter $t$ and choose semialgebraic
witnesses. Subdivide into $\Lambda^{O(1)}$ smooth pieces on
which every coordinate of $s,v$ is monotone. On each piece
implicit differentiation gives
\[
                 1\le\delta_0(|s'(t)|+|v'(t)|).
\]
Integration bounds the length by $C\delta_0$ since the lifts
are bounded. Taking products of the coordinate covers proves
the lemma. In particular one need not impose the lattice tests
or the choice of the interpolating polynomial in the cover.
\end{proof}

\subsection{A peak from a short quasimode}
We record the estimate which allows us to test the resulting
list of sites at a smaller radius.

\begin{lemma}\label{rev:peak}
At a phase $X$ suppose there is a whole-line quasimode at $E$
in the fixed compact window, supported in $[k-R,k+R]$ with
residual $\le e^{-R^a}$, $a>0$. If $R_0$ is dyadic, $R_0\to\infty$
and $\sqrt R\,e^{C R_0-R^a}=o(1)$ for a sufficiently large
fixed $C$, then for large $R$ there exists $k'\in\Z$ with
$|k'-k|\le R+1$ such that $(X+k'\omega,E)$ is an $R_0$-peak.
In particular $(X+k'\omega,E)\in S_{R_0}^{2,0}$.
\end{lemma}

\begin{proof}
Take the larger real or imaginary part in $L^2$ and normalize,
increasing the residual by at most $\sqrt2$. Let $M_*$ be the
maximum of the Cauchy norms at integers, attained at $k'$.
Unit propagation with the $L^2$ forcing bounds the mass on
each unit interval by $C(M_*+e^{-R^a})^2$. Summing over the
$O(R)$ intervals meeting the support gives $M_*\gtrsim R^{-1/2}$.
In particular $|k'-k|\le R+1$. Let $Y$ be the Cauchy vector
of the homogeneous solution with the same data at $k'$. By
variation of constants,
\[
 \max_{|i|\le R_0,\ i\in\Z}\frac{\|Y(k'+i)\|}{M_*}
               \le 1+C\sqrt R\,e^{C R_0-R^a}<2 .
\]
The comparison holds across both endpoints of the support
since the quasimode belongs to the whole-line domain.
Translation by $k'$ and division by $M_*$ give the required test.
\end{proof}

\section{Curvature for varying spaces of flat directions}\label{ic:sec}

In this section we extend the curvature theorem of Section~\ref{rul:sec} to general samples whose flat spaces $W_x$ may vary with the phase. We prove Theorem~\ref{ic:main}, which identifies the kernel of the full bordered Hessian precisely with $W_x\times\{0\}$ almost surely.

\begin{theorem}\label{ic:main}
At $\nu$-almost every $(x,E)$ with $L(E)>0$, the kernel of
the bordered Hessian is exactly
\[
 \ker\begin{pmatrix}\mathcal H_x&v_x\\ v_x^{\mathsf T}&0\end{pmatrix}
                  =W_x\times\{0\}.
\]
In particular, if the columns of $A$ are a basis of any complement
of $W_x$, then
\[
 \det\begin{pmatrix}A^{\mathsf T}\mathcal H_x A&A^{\mathsf T}v_x\\
                     v_x^{\mathsf T} A&0\end{pmatrix}\ne0 .
\]
\end{theorem}

\begin{proof}
By the definition of $W_x$, $\mathcal H_x w=0$ and
$v_x^{\mathsf T}w=0$ for each $w\in W_x$. Completing the columns of
$A$ by a basis of $W_x$ and performing the corresponding congruence,
we obtain the direct sum of the displayed smaller bordered matrix
and a zero block of size $\dim W_x$. This proves the equivalence
of the two assertions. If $W_x=0$, we apply
Theorem~\ref{rul:theorem}. If $\dim V_x=1$, the smaller
determinant is $-(v_x^{\mathsf T}A)^2\ne0$ by \eqref{jet:velocity}.

We consider the remaining case $2\le\dim V_x<d$. Assuming that
the active bordered matrix is singular, we combine the affine
motion of Section~\ref{rul:sec} with the translations along $W_x$
of Section~\ref{ws:sec}. The former introduces an additional
integer time $t$. The main point is to show that the observations
in each group determine $t$, so that the upper estimate for their
total weight saves a factor of order $T$.

\paragraph{The phase coordinates.}
Suppose there is a positive-measure set of failures. Work on a
positive-measure block as in Section~\ref{ws:sec}, fixing the
growth bounds, interior energy window, $b=\dim W_x>0$, $q=d-b\ge2$,
the list $U$ of derivatives and the invertible minor of $DU$.
Permute coordinates so that the minor uses the first $q$ columns.
We write the phase variables as $(\xi,y)\in\R^q\times\R^b$ and
$B_x=(C_x^{\mathsf T},I_b)^{\mathsf T}$, so $B_xy=(C_xy,y)$.
The projection onto $V_x$ is $\Pi_x$. With the base point
understood, the full formal series in increments is
\[
                  F(\xi,y)=F(\xi-C_xy,0).
\]
In particular the active gradient rows span $\R^q$. The active
bordered Hessian, using just the $\xi$ coordinates, is singular
on our block.

Apply the partial Legendre construction of Section~\ref{rul:sec}
in these $q$ ordinary coordinates, keeping $y$ fixed. The
polynomial closure at the start of that section applies to the
minors in these coordinates. Fix the bordered rank $p+2$, the
graph coordinate, the invertible $p$-block of the level Hessian
and the chosen coordinate in the remaining nonempty $c$ block.
Use the same rational field $u$, with zero $y$ components and
chosen $c$ component one. In the variables $(\xi-C_xy,y)$ its
active entries depend only on the first argument. In particular
$Du$ annihilates $W_x$ formally. The formal level parametrization
at fixed level $s$ and selected slopes $w$ is affine in $(c,y)$.
Indeed for the reduced phase take the affine parametrization
of Section~\ref{rul:sec}, replace $c$ there by $c-(C_xy)_c$
and add $(C_xy,y)$ to its embedding with last coordinates zero.
Here one can use coordinates relative to the base point. All
columns in $(c,y)$ are tangent to the level at the base point.

\paragraph{Scale hierarchy guide.}
We use the scales of Section~\ref{ws:sec} with $Q=2^i$,
$R=2^Q$ and $T=\lfloor Q^{1/4}\rfloor$. In particular,
\[
 T\ll Q\ll S\ll N\ll K_1\ll K\ll R,
 \qquad \lambda=e^{-Q^{C_1}}\ll r=\lambda^{1/4}\ll\eta=e^{-Q^2}.
\]
Here the successive ratios tend to zero as $i\to\infty$. We use $S$ for
the cutoffs at distinct sites, $N$ for the count at a common
phase and $K_1,K$ for the shorter and longer selections. The
averaging radius $r$ lies between the precision $\lambda$ of
the adjusted energies and the width $\eta$ of the energy intervals.
We take the power defining $K$ sufficiently large for the transport
estimates before fixing the angle threshold and the
short grouping scale. At each scale use all integer choices
\[
       T\le t\le2T,\qquad h\in[1,T]^b,\qquad
       \Phi_\tau(X)=X+\tau u(X)+(\tau/t) B_X h,\quad 0\le\tau\le t.
\]
Here $h$ denotes a translation index, locally replacing the
notation for the fixed operator parameter. For a formal series
the matrix field $B_X$ is constant.
For a selection $f$ use the rational expressions $u_f,B_f$ in
its derivatives and denote the map by $\Phi_{\tau,f}$.
In particular we will write $\Phi_f=\Phi_{t,f}$, with $t,h$
understood.

\paragraph{Jet transport and the Jacobian.}
In the reduced coordinates just introduced the formal map is
the active transport of Section~\ref{rul:sec} and the translation
$y\mapsto y+(\tau/t)h$. Its Jacobian determinant is
$D(\tau)=\det(I+\tau Du(x))$, independent of $h/t$.
Let $F^\tau$ be the full series composed with the local formal
inverse at the image point. Its reduced series is precisely the
active inverse transport, independent of $y$. Thus its gradient
is parallel to $v_x$, its derivatives are invariant along $W_x$
and $u_{F^\tau}$ recovers $u$ under transport. At fixed output
phase the partial $\tau$ derivative of every jet entry is zero
formally. These assertions follow from \eqref{rul:formal} and
the rational continuation there, including the assertion at
regular real $\tau$. For example, the fixed-output derivative
of the value is
\[
       -DF\,(I+\tau Du)^{-1}(u+B_xh/t)=0
\]
as a series at the input.

Impose the fixed margins and bounds on the block used for
\eqref{rul:regular}, including the degrees and leading coefficients
of its nonzero denominator polynomials. We can also bound the
finitely many fixed jet entries used in these formulas. All
restrictions are by countable choices. Outside intervals of
total length $O(Q^{-10})$ the absolute values of the normalized
polynomials in \eqref{rul:regular} are at least $Q^{-C}$ and on
$[T,2T]$ they are bounded below by a positive constant for large
$Q$. The same
Jacobian bounds, with a factor two loss, hold at the sample for
$\Phi_{\tau,f}$ with $f=f_K$, by \eqref{jet:tail}. Its inverse
matrix has norm $\le Q^C$. On inverse-power balls at these points
we have regular inverse branches with all fixed-order derivative
bounds polynomial in $Q$, by \eqref{jet:ball}.

Let $m$ bound the orders in $U$. For the transported series there
are $q$ rows from $D U_{m+2}(F^\tau)$ whose active minor has
inverse norm $\le Q^C$, where $U_{m+2}$ includes all derivatives
through that order. Indeed on the active slice recover the reduced
series through order $m$ by transport with $-\tau$ and differentiate
this recovery in the original active variables as after
\eqref{rul:regular}. The active derivative rows through order $m$
already have full rank with a fixed margin, since the original
mixed derivatives are linear combinations of active ones of the
same order with bounded coefficients. All matrices in the
differentiated recovery have polynomial bounds. The transported
rows span $V_x$ and the projection computed from any such minor
is formally constant. In particular it has zero phase derivatives
and zero fixed-output time derivative.

We use the growing-order estimates of Section~\ref{ws:sec}
also for these inverse charts. More explicitly, at the sample
through order $2Q^{C_2}$ the derivatives of $f^\tau=f\circ
\Phi_{\tau,f}^{-1}$ at $\Phi_{\tau,f}(x)$ agree with those of
$F^\tau$ at its center to $e^{-2Q^{C_2}}$, taking $K$ large
enough. For fixed orders this applies also to the stated
$\tau$ derivatives. Indeed the new denominators are those of
the fixed rational field and the determinant of the linear
part, with inverse bounds $Q^C$. The input coefficients through
order $n+O(1)$ are bounded in degree $j$ by $K^{C(j+1)}$ by
\eqref{jet:ball} and \eqref{jet:tail}. Products, rational formulas
and inverse series through degree $n$ amplify coefficient errors
by at most $\exp(C(n+1)^3\log K)$ as in Section~\ref{ws:sec}.
This follows also by truncating the input at the needed degree
and applying the inverse function theorem on complex balls of
inverse-power radii. The truncated maps have polynomial first
and second derivative bounds there, uniformly in the truncation,
by the geometric bound on their coefficients. On smaller such
balls the inverse is obtained by contraction, with a polynomial
Lipschitz bound for changes of the map and Cauchy estimates
give the coefficient bound. This reasoning applies to derivatives
at a point by truncation and uses no analytic extension of the
limiting series. The cost is absorbed by $K^{\nu_0}$.

\paragraph{Peaks and projected displacements.}
For every sufficiently large admissible $Q$ at almost every
sample of the block; for every $t,h$ above, there is a
$K$-peak of energy $E$ at phase $x+t u(x)+B_xh$ with offset
$|m_0|\le R/5$. Its label $g$ at $Z_0=\Phi_f(x)+m_0\omega$
persists with \eqref{ws:gball} on the ball of radius $10h_0$,
$h_0=e^{-Q^{3\theta}}$ and satisfies
\begin{equation}\label{ic:peak}
 \big|\partial^\alpha g(Z_0)
       -\partial^\alpha f^t(\Phi_f(x))\big|
       \le e^{-Q^{C_2}},\qquad |\alpha|\le Q^{C_2}.
\end{equation}
To prove \eqref{ic:peak}, we first compare the labels wherever
a peak occurs. We then obtain a list of possible offsets independent
of the sample. This allows us to apply the persistence estimate
at the endpoints and to propagate the initial transfer deficit.

For each fixed regular time compare the inverse source label
$f^\tau$ at $X=\Phi_{\tau,f}(x)$ with all peak labels at
$X+j\omega$, $|j|\le 2R$. Use the determinant margin $Q^{-C}$
and the original denominator margins on these charts. The
multiplicity of the regular charts, the number of bounded lift
boxes needed and the cost of pulling back a phase exception
are $Q^C$ as in the proof of \eqref{rul:persist}. The
$R^{-C}$ neighborhood exclusions and the successive slicing
of Section~\ref{ws:sec} give the comparison in \eqref{ic:peak}
at every such peak, with $\tau$ in place of $t$. Indeed
a peak on the true line belongs to a test within
$O(T e^{-K^{\nu_0}/2})$ of the tested phase. Persistence and
thin fibers give the value comparison at threshold
$e^{-K^{\nu_0}/4}$, decreasing $\nu_0$ if necessary. The cost
$R^{O(Q^{C_2})}$ for differentiated comparisons is absorbed
by increasing the power defining $K$. All expressions use a
fixed number of implicit variables and degrees polynomial in
$Q$ even after differentiation, by the common denominator
argument for \eqref{ws:adjustjets}. The exceptional measures
can be taken $O(R^{-5})$ after summing over the integer choices.
Test the endpoints separately and integrate over $\tau$ and
use Chebyshev's inequality for the paths. Together with the
excluded regularity intervals this omits length $O(Q^{-8})$
per path, eventually almost surely.

To list the offsets, allow $X,Z$ to vary independently in lifts
of size $O(1+T)$ for the two labels $f^\tau,g$. Use the projected
displacement estimate of Section~\ref{ws:sec} on
\[
                         \Pi_{f^\tau}(X)(Z-X),
\]
with the rows chosen above and with $\tau$ as an extra variable.
Require the row and inverse bounds $Q^C$, the value and full
derivative comparisons of the chosen entries and smallness of
the projection derivatives and of the fixed-output $\tau$
derivatives of the entries and projection. The error threshold
$e^{-Q^{C_2}/2}$ suffices by the preceding estimates. Polynomial
bounds in place of constant margins cost only polynomial factors
in the witness variation estimate. This gives $Q^C$ balls of
radius $\le e^{-3Q^{C_0}}$. The use of the transported point
$X$ is important here. At an observation $Z-X=j\omega-l$ with
an integer lift $l$, so the affine motion has already canceled
before projection. Thus $\Pi_x P(j,l)$ is in the enlarged balls
of radius $e^{-2Q^{C_0}}$, with $|P(j,l)|\le C(1+T)$.
The balls are independent of the orbit index.

Partition the source as in the persistence proof preceding
\eqref{ws:gball}, by $K^{-C}$ boxes and $K$-labels. The original
$\Pi_x$ in each piece agree to $e^{-Q^{C_2}/2}$ by the Taylor
comparison there. A representative admissible sample in each
piece therefore suffices for packing the lifts by
\eqref{ws:long}, applied to differences. The resulting list
over all pieces and parameters has size at most $\exp(CQ^\theta)$.
This is a deterministic list, obtained before imposing the
improved persistence conditions. Those conditions now follow
at endpoints by the exclusions for \eqref{ws:gball}, since the
pullback costs only $Q^C$ per map.

Finally the true phase line has bounded direction
$u(x)+B_xh/t$ and all positive derivatives of $F$ along this
line vanish by \eqref{rul:formal}. Thus the long tracking test
at scale $R^{C}$ in Section~\ref{rul:sec} gives the initial fixed
deficit on a time interval of inverse-power length in $R$.
Use \eqref{rul:prop} and the amplification of
Section~\ref{ws:sec}, with shortening factor
$\exp(-C'Q^\theta)$ for sufficiently large $C'$. The first step
reaches a time interval of length $c/Q$, larger than the omitted
length. Pigeonholing on the list gives a single center on length
at least $\exp(-C''Q^\theta)$, so subsequent time steps have
length $c'Q^{-\theta}$. The total logarithmic length loss
$O(TQ^{2\theta})$ is $o(Q)$. The endpoint is retained, which
proves the peak assertion including \eqref{ic:peak}.

\paragraph{Output comparison.}
Let $\mathcal A_Q$ consist of the samples of the block admissible
at $Q$ and satisfying the input estimates used here, including
the further input exclusions below. Use fixed ordered choices of
tracking labels and peaks. For each $t,h$ and integer
$2R/5\le k\le3R/5$ average on $|Y-Y_0|\le r$ on the torus, with
\begin{equation}\label{ic:weight}
 Y_0=\Phi_f(x)-k\omega,\qquad
 r^{-d}|\det D\Phi_f(x)|\,\dd Y\,\dd\nu(x,E).
\end{equation}
There are $\asymp RT^{b+1}$ choices of $(k,t,h)$. Since the
Jacobian at the endpoint is bounded below, integrating first in
$Y$ gives total weight at least $cRT^{b+1}\nu(\mathcal A_Q)$.
For each choice the density in $Y$ is bounded by $Q^C$ by the
change of variables in \eqref{rul:weight}. Thus discarding a set
of output phases of measure $O(R^{-5})$ costs at most
$CQ^C R^{-5}RT^{b+1}\le C R^{-4}RT^{b+1}$ in total weight.

For an observation indexed by $i$ write $f_{K,i}$ for its source
label, $\Phi_i$ for its endpoint map and $z_i=z_i(Y)$ for the
inverse point near $x_i$, so on suitable lifts
\[
  X_i=\Phi_i(z_i)=Y+k_i\omega-l_i,\qquad
    |z_i-x_i|\le Q^C r,\qquad l_i\in\Z^d .
\]
We write $B_i,\Pi_i,W_i,V_i,v_i$ for the original sample data and put
$u_i=u_{f_{K,i}}(z_i)$ and $\widehat v_i=v_i/|v_i|$. In particular
\begin{equation}\label{ic:lift}
                 X_i=z_i+t_i u_i+B_i h_i+O(e^{-Q^{C_3}/2}).
\end{equation}
Indeed at $z_i$ the projection and kernel formulas on $f_{K,i}$
agree with $\Pi_i,B_i$ to this accuracy and their positive
derivatives through $2Q^4$ have this bound. Use the expansion
preceding \eqref{ws:near} with displacement $Q^C r$ instead of
$2r$. The derivatives of the rows on $W_i$ at $x_i$ have errors
$O(e^{-K^{\nu_0}/2})$ through order $2Q^{C_2}$ and expansion
through order $\lfloor Q^{5C_3}\rfloor$ absorbs the polynomial
factor in the displacement and the matrix differentiation costs.

At fixed $Y$ bin the original energies in half-open intervals
$I$ of length $\eta$. The values $f_{K,i}(z_i)$ lie within
$Q^C r$ of $E_i$. Slice the differences of the inverse transported
labels in $Y$ at threshold $3\eta$ with multipliers $R^C$ through
any needed fixed order, say $m+12$. As in the first output
exclusion in Section~\ref{ws:sec} this gives agreement of the
transported derivatives at $X_i,X_j$ to $e^{-Q^2/2}$ for inputs
in one bin. There are at most polynomially many choices in $R$
including all lifts and charts, so the exceptional volume is
$O(R^{-5})$. At the original transported centers the same
agreement holds with a polynomial loss, since the displacement
is $\le r$. By formal recovery, at these centers the transported
series determine the original projection, the field $u$ and
the normal line, with polynomial condition bounds. In particular,
putting $\varepsilon=e^{-Q^{8/5}}$, we obtain
\begin{equation}\label{ic:first}
 \|\Pi_i-\Pi_j\|+\|B_i-B_j\|+|u_i-u_j|
       +\min_{\pm}|\widehat v_i\pm\widehat v_j|\le\varepsilon .
\end{equation}
Here one may use a successful transported minor for the first
observation also for the second by the derivative comparison.
For the normal use the gradient of the transported series, whose
norm is bounded below by $Q^{-C}$ since the forward differential
has norm $\le Q^C$. The changes from the original $u$ to the
values at $z_i$ cost $O(Q^C r)$.

\paragraph{Determining the integer time.}
There is a deterministic cover by $Q^C$ balls of radius
$\varepsilon$ for all
\[
    \Pi_j p_{ij},\qquad p_{ij}=X_i-X_j
                    =(k_i-k_j)\omega-(l_i-l_j)
\]
from comparisons within a bin. To see this use the projected
displacement estimate again, this time on two inverse transported
labels at independently varying output arguments of size
$O(1+T)$ with both parameter pairs $t,h$ fixed among the
polynomially many choices. No $k$ or lattice lift is specified
in the charts. The transported derivative comparisons and the
small projection derivatives hold at the observed arguments
with threshold $e^{-Q^2/3}$, by their validity at the centers
and the $O(Q^Cr)$ variation for fixed orders. The cover follows
including replacement of the projection by $\Pi_j$.

For each nonzero ball center let $e$ be its unit direction.
Outside a summable input phase exception impose
\begin{equation}\label{ic:angle}
       |\Pi_x e|\ge 1/2\quad\Longrightarrow\quad
                     |v_x\cdot e|\ge Q^{-C_4}.
\end{equation}
Indeed slice $e\cdot\nabla f_K$ as in \eqref{rul:angle} through
order $m$ with a polynomial multiplier, choosing $C_4$ after
the multiplier. Failure would give $|DU(F)e|=o(1)$ by
\eqref{jet:tail}, whereas $DU(F)$ is bounded below on $V_x$
and kills $W_x$. This test does not require any lower
Diophantine bound on a nonzero projection.

Group the original sample phases in boxes of side $Q^{-2a}$
and by a common tracking label at dyadic length $L_0\asymp
Q^\gamma$. Take $\gamma>0$ small enough that the number of
labels is $\le Q^a$ and the boxes persist on the short charts
with a margin. In each group in a bin,
\begin{equation}\label{ic:tangent}
               |v_j\cdot(x_i-x_j)|\le Q^{-M_0},
                    \qquad M_0>C_4+4 .
\end{equation}
In fact use the inverse level and slope coordinates $(s,w,c,y)$
of the short label as in \eqref{rul:tangent}. The two $s,w$
values agree to $e^{-L_0^{c'}}$ for some $c'>0$, by
\eqref{ic:first}, the energy comparison and \eqref{jet:tail},
since the slopes are ratios of normal components. Fix an order
$n$ with $2an>2M_0+10$. On balls of inverse-power radii in
$L_0$ the forward and inverse charts have derivatives through
order $n+1$ bounded by $L_0^{C_n}$ by the fixed margins and
\eqref{jet:ball}. Choose $\gamma$ sufficiently small that both
samples lie on the same charts and $L_0^{2C_n}\le Q^{a/2}$.
The pure positive-order derivatives in $(c,y)$ of the inverse
parametrization at $x_j$, paired with $v_j$, are exponentially
small in a power of $L_0$ through order $n$, by the affine
parametrization proved above and \eqref{jet:tail}. Changing
$s,w$ separately and using Taylor's theorem in $(c,y)$ proves
\eqref{ic:tangent}.

We now prove that $t_i=t_j$ in each group. Combining
\eqref{ic:tangent}, \eqref{ic:lift} and \eqref{ic:first} with
$v_j\perp W_j$ and $v_j\cdot u(x_j)=0$, we obtain
\[
 |v_j\cdot p_{ij}|\le Q^{-M_0}+O(Q^C\varepsilon).
\]
If $|\Pi_j p_{ij}|>\sqrt\varepsilon$, the unit direction of the
corresponding center differs from $\Pi_jp_{ij}/|\Pi_jp_{ij}|$
by $O(\sqrt\varepsilon)$. Thus \eqref{ic:angle} applies. Since
$v_j\in V_j$, we have
\[
 \tfrac12 Q^{-C_4}|\Pi_j p_{ij}|\le |v_j\cdot p_{ij}|,
 \qquad
 |\Pi_jp_{ij}|\le 2Q^{C_4}\big(Q^{-M_0}+O(Q^C\varepsilon)\big)=o(1).
\]
The same $o(1)$ bound holds when $|\Pi_jp_{ij}|\le\sqrt\varepsilon$.
On the other hand, by \eqref{ic:lift} and \eqref{ic:first},
\[
 \Pi_jp_{ij}=(t_i-t_j)\Pi_j u(x_j)
                       +O(Q^{-2a}+Q^C\varepsilon).
\]
The norm of $\Pi_j u(x_j)$ is bounded below. Indeed
$(\xi,y)\mapsto \xi-C_{x_j}y$ has bounded norm, kills $W_j$ and
maps this field to a vector with one entry equal to one.
It follows that $|t_i-t_j|=o(1)$ and hence $t_i=t_j$ since
both times are integers. We can now invert the active transport
at this common time. The remaining derivatives are recovered from
$B_i,B_j$ by the reduced-coordinate formula. Since the loss for
each fixed order is polynomial in $Q$, denoting by $f_i$ the
shorter tracking label at $K_1$, we obtain
\begin{equation}\label{ic:orig}
                |U(f_i)(z_i)-U(f_j)(z_j)|\le e^{-Q^{31/20}} .
\end{equation}
This uses also \eqref{jet:tail} at $K_1$ and the $O(Q^Cr)$
variation. The same comparison holds for the original limiting
entries.

\paragraph{Adjustment to a common phase.}
Fix an arbitrary reference in such a group with inverse point
$z_*$ and set
\[
       q_i=\Pi_i(z_*-z_i),\qquad w_i=z_i+q_i,\qquad s_i=f_i(w_i).
\]
The reference itself is included. By \eqref{ic:orig} the proof
of \eqref{ws:small} gives $|q_i|\le e^{-Q^{c'}}$ for some
$c'>0$. Indeed expand $U$ of the common short label about $x_i$
at $z_*$ and $w_i$. The projections of the increments agree
and the limiting coefficients annihilate $W_i$ in each
differentiated slot. The remainder at order
$\lfloor L_0^{\nu_0/4}\rfloor$ is exponentially small in a power
of $Q$ for sufficiently small $\gamma$. The change from $z_i$
to $w_i$ has norm at least $c|q_i|$ for this $U$ by the rank
bound and the small variation of its derivative. The bound
$Q^Cr$ instead of $2r$ for inverse displacements is harmless.

We recall precisely the shorter-scale count of
Section~\ref{ws:sec} used twice below. At a reference phase
within $Q^Cr$ of an original reference sample, suppose a family
of energies differs from that sample energy by at most
$e^{-Q^{c'}}$ for some fixed $c'>0$ and each gives a fixed
normalized deficit on $[-N,N]$ there. They can be covered by
$Q^{da+o(1)}$ intervals of radius $\lambda$. In fact the cutoff
modes at a maximal separated subset have residual $\le\lambda^4$
and the weighted-cell argument after \eqref{ws:adjust} puts
$9/10$ of their mass on sites with a common growth test at
length $l\asymp(\log Q)^{B'}$. Comparison to the original
reference label still costs only $Q^Cr$ in addition to the
energy and thin-fiber errors, with $B'$ sufficiently large.
The projected displacement cover at $l$ and \eqref{ws:short}
give one common set of $Q^{da+o(1)}$ cells. Orthogonal spectral
projections and point evaluation give the stated bound. Impose
the exclusions of that argument at every possible original
reference, with the fixed growth bounds enlarged as needed.
Their losses are summable over dyadic $Q$.

The count applies to $s_i$ at $z_*$. They are within
$e^{-Q^{c''}}$ of the reference energy for some $c''>0$.
The segment from $w_i$ to $z_*$ lies along $W_i$ and has length
$O(Q^{-2a})$. The initial deficit on a segment of length
$K_1^{-C}$ follows by Taylor expansion at $x_i$ using the
$K_1$ test, as after \eqref{ws:adjust}. The logarithmic
potential estimate there with outer radius $Q^{-a/2}$ and
inner radius $C Q^{-a}$ gives the fixed deficit at $z_*$.
Thus we may subdivide into at most $Q^{da+o(1)}$ groups by
intervals of radius $\lambda$.

\paragraph{Derivatives of the adjusted labels.}
Within each such interval we have
\begin{equation}\label{ic:jets}
        |\partial^\alpha f_i(w_i)-\partial^\alpha f_j(w_j)|
             \le e^{-Q^{C_1}/2}\qquad (|\alpha|\le Q^4).
\end{equation}
To verify the change of variables here use the functions
\[
 \begin{split}
 A_i(Y)&=z_i(Y)+\Pi_{f_{K,i}}(z_i(Y))(z_*(Y)-z_i(Y)),\\
 G_i(Y)&=f_i(A_i(Y)).
 \end{split}
\]
Use all regular inverse charts for the indices $i,j,*$.
By \eqref{ic:lift} and its projection estimates the values
$G_i(Y)$ differ from $s_i$ by $o(\lambda^2)$. As for
\eqref{ws:adjustjets}, slice $G_i-G_j$ at threshold $4\lambda$
with multipliers $R^C$ through order $Q^4$ before grouping.
The exceptional output volume is $O(R^{-5})$ and the derivatives
of the differences are bounded by $\lambda^{3/4}$ since
$Q^5=o(Q^{C_1})$.

To recover ordinary derivatives, write $\Delta z_i=z_i(Y+H)-z_i(Y)$
as a Taylor polynomial in $H$ through order $\lfloor Q^4\rfloor$.
Through this order the expansion of $A_i(Y+H)$ is
\[
 w_i+\Delta z_*+(I-\Pi_i)(\Delta z_i-\Delta z_*)
\]
up to errors $o(\lambda^4)$ in all derivatives, by the projection
estimates and inverse series bounds. At $w_i$ all derivatives of
$f_i$ through order $Q^4$ with a unit $W_i$ argument are
$O(\lambda^4)$. Indeed expand at $x_i$ through a further
$\lfloor K_1^{\nu_0/3}\rfloor$ orders. The coefficient errors
follow from \eqref{jet:tail} and the remainder is bounded by
\[
 K_1^{C(Q^4+1)}
       (C K_1^C |w_i-x_i|)^{\lfloor K_1^{\nu_0/3}\rfloor}
          =o(\lambda^4)
\]
by the choice of $K_1$. Thus the expansion of $G_i$ agrees
through this order with that of $f_i(w_i+\Delta z_*)$ to
$o(\lambda^2)$. Every term containing the last summand in the
displayed argument has a $W_i$ slot. The common substitution
$H\mapsto\Delta z_*$ is invertible, with inverse given by the
increment of $\Phi_*$ at $z_*$. For these compositions and the
inverse substitution the cost is at most
$\exp(CQ^{12}\log K)$ by the earlier coefficient estimate,
absorbed since $C_1>20$. This proves \eqref{ic:jets} without a
near-identity assumption on the inverse differentials.

The gradient rows at $w_i$ defining $B_i,\Pi_i$ retain their
margin and have the preceding small errors on $W_i$. Thus
\eqref{ic:jets} gives
\[
              \|B_i-B_j\|+\|\Pi_i-\Pi_j\|\le\lambda^{1/3}.
\]
We set $d_{ij}=q_j-q_i$. Taylor expansion at $w_i,w_j$ with the
same offset $-q_i$ through order $\lfloor Q^4/2\rfloor$ gives
\begin{equation}\label{ic:shift}
 |\partial^\alpha f_i(z_i)-\partial^\alpha f_j(z_j+d_{ij})|
      \le e^{-2Q^3}\qquad (|\alpha|\le m+3).
\end{equation}
The remainders are bounded by
$Q^C(Q^C e^{-Q^{c'}})^{\lfloor Q^4/2\rfloor}$.
We give the details of the deduction of the displacement bound.
By \eqref{ic:orig} and \eqref{ic:shift},
\[
 |U(f_j)(z_j+d_{ij})-U(f_j)(z_j)|
 \le e^{-Q^{31/20}}+Ce^{-2Q^3}.
\]
On the other hand, $DU(f_j)(z_j)$ is bounded below on $V_j$ and
its variation along the segment is $o(1)$. Since $q_j\in V_j$,
$q_i\in V_i$ and $\|\Pi_i-\Pi_j\|\le\lambda^{1/3}$, we have
$|(I-\Pi_j)d_{ij}|\le C\lambda^{1/3}$. Integrating the differential
along the segment therefore bounds the left hand side from below
by $(c-o(1))|d_{ij}|-C\lambda^{1/3}$. Thus
\begin{equation}\label{ic:d}
                           |d_{ij}|\le e^{-Q^{3/2}} .
\end{equation}
This is the comparison of \eqref{ws:difference}. In
\eqref{ic:shift} we can replace $f_i,f_j$ by $f_{K,i},f_{K,j}$
at a cost $o(e^{-2Q^3})$. Expand at $x_i,x_j$ through
$\lfloor Q^4\rfloor$ orders using \eqref{jet:tail} at both
lengths, \eqref{ic:d} and \eqref{jet:ball}. In particular,
\begin{equation}\label{ic:u}
             |u_{f_{K,j}}(z_j+d_{ij})-u_i|\le e^{-Q^3}.
\end{equation}

\paragraph{Sites at fixed $h$.}
Retain all $T^b$ possibilities for $h$, now working at a common
$h$ in an adjusted group. With the common $t$ put
\[
 a_{ij}=d_{ij}+t(u_i-u_j),\qquad
 b_{ij}=(I-\Pi_j)(z_i-z_j)\in W_j .
\]
By \eqref{ic:lift}, the improved projection and kernel agreement
and the common reference $z_*$,
\begin{equation}\label{ic:p}
 \begin{split}
 p_{ij}&=a_{ij}+b_{ij}+O(\lambda^{1/4}),\\
 |a_{ij}|&\le 2 e^{-Q^{3/2}},\qquad |b_{ij}|\le C Q^{-2a}.
 \end{split}
\end{equation}
Here $\Pi_j(z_i-z_j)=d_{ij}+O(\lambda^{1/3})$.
Distinct $k_i,k_j$ are therefore separated by more than $2S$,
since otherwise $(k_i-k_j,l_i-l_j)$ has size at most $Q^D$
and violates \eqref{ws:short} at $x_j$.

Fix one observation $j$ and its peak of offset $m_0$. We set
$Z=X_j+m_0\omega$. We claim that
\begin{equation}\label{ic:energy}
                  |g(Z+a_{ij})-E_i|\le\eta^3 .
\end{equation}
In fact, on putting $w=z_j+d_{ij}$ we have
\[
     \Phi_j(w)-\Phi_j(z_j)=a_{ij}+O(Q^C e^{-Q^3})
\]
by \eqref{ic:u} and the kernel formula at these two points.
For the latter, Taylor expansion at $x_j$ as in \eqref{ic:lift}
uses now \eqref{ic:d}. Positive derivatives of the kernel
formula at $x_j$ through order $Q^4$ are negligible by
\eqref{jet:tail} and the required remainder
is $o(e^{-Q^3})$ already at order $\lfloor Q^4\rfloor$.
Here and in this argument maps with index $j$ use $f_{K,j}$.

Compare $g(\Phi_j(w)+m_0\omega)$ to $f_{K,j}(w)$ by Taylor
expansion about $x_j$ of the composite and the source through
order $\lfloor Q^4/2\rfloor$. The derivatives agree there to
$e^{-Q^{C_2}/2}$ by \eqref{ic:peak} and composition. The
segment maps into the ball of \eqref{ws:gball} because
$|w-x_j|\le 2e^{-Q^{3/2}}$ and the first derivative of the map
is polynomially bounded. Derivatives of degree $n$ on this
segment of $\Phi_j$ are bounded by $Q^{C(n+1)}$ through order
$Q^4$, by \eqref{jet:ball} and the fixed rational denominators
with margins. For the composite a bound is
$Q^{C(n+1)}\exp(nQ^{2\theta})$ by the chain rule, absorbing
$n^{O(n)}$ in the polynomial power. Thus both Taylor remainders
are $o(e^{-Q^3})$. The change from this argument of $g$ to
$Z+a_{ij}$ costs at most $O(Q^C e^{Q^{2\theta}-Q^3})$.
Finally \eqref{ic:shift} at length $K$ compares the source value
to $f_{K,i}(z_i)$, which is within $Q^Cr$ of $E_i$. This proves
\eqref{ic:energy}.

From $Z+a_{ij}$ use the initial segment of length $h_0$ parallel
to $b_{ij}$, omitting propagation for $b_{ij}=0$. At its starting
energy $g(Z+a_{ij})$ we have a fixed transfer deficit on
$[-S,S]$ all along this segment. Indeed Taylor-expand $g$ at
$Z_0=\Phi_j(x_j)+m_0\omega$ to order $\lfloor Q^{C_1}\rfloor$.
By \eqref{ic:peak} its coefficients match the transported
formal series to $O(e^{-Q^{C_2}})$ and this series is invariant
in $W_j$. The segment is within $3h_0$ of $Z_0$. The remainder
is bounded by $C(Ce^{Q^{2\theta}}h_0)^{\lfloor Q^{C_1}\rfloor}
\le e^{-3S^2}$ by \eqref{ws:gball}. Hence the persistent test,
energy replacement and splitting give the deficit. Exactly as
after \eqref{ws:eclose}, \eqref{rul:prop} with width $Q^{-a}$
gives deficit at least $Q^{-4\theta}$ at $Z+a_{ij}+b_{ij}$,
since the gain is at least $cQ^{-3\theta}$ and the upper error
is $O(S^{-c}+Q^{-a})$.

Consequently the cutoff at this phase has residual at most
$\eta^4$ by the choice of $S$. By \eqref{ic:p} and the bounded
phase derivatives of the potential, translation to the site
$k_i+m_0$ in $[0,R]$ at $Y$ costs $O(\lambda^{1/4})$ in the
residual. By \eqref{ic:energy} we have a unit vector there with
residual $\le\eta^2$ at $E_i$ supported within $S$ of that
site. Choose one such unit vector $\varphi_i$ for each distinct
$k_i$. They have disjoint supports in the interior. Let $P_{3I}$
be the spectral projection for the concentric triple of $I$.
As $E_i\in I$, $\|(1-P_{3I})\varphi_i\|\le\eta^2/\eta=\eta$.
Hence by Bessel's inequality
\[
 (1-\eta^2)\#\{k_i\}\le\sum_i\|P_{3I}\varphi_i\|^2
 \le N_Y(3I).
\]
This bounds the number of distinct sites by $2N_Y(3I)$ for the
fixed $h$.

\paragraph{Repeated observations at one site.}
There remains a precision issue because the field $u$ varies.
In the preceding group fix also $k$. By \eqref{ic:first} and
\eqref{ic:lift}, all $X_i$ are within $o(1)$ of one another,
so their lifts agree since $k$ is fixed. Thus
\[
          |x_i-x_j|\le Q^C(\varepsilon+r)\le e^{-Q^{3/2}}.
\]
For the weight estimate we need agreement of the maps at the
much smaller scale $r$. We use one further grouping for this $k$.

Choose one of the original phases $x_0$ in the subset. All the
$K$-labels persist there. The values $\widetilde s_i=f_{K,i}(x_0)$
are within $e^{-Q^{7/5}}$ of the reference energy by the
preceding estimate and have a fixed normalized deficit on
$[-N,N]$ there directly by their growth tests and splitting.
The shorter-scale count above applies at $x_0$, giving at most
$Q^{da+o(1)}$ intervals of radius $\lambda$.

On all original phases impose the slicing of differences of
two $K$-labels at the same argument, through order
$n_0=\lfloor Q^{C_1-5/4}\rfloor$, with initial threshold
$3\lambda$ and multipliers $Q^C$. The exceptional measures are
summable by Lemma~\ref{jet:small}, since $n_0\ll K$ and the
degrees and counts are polynomial in $Q$. Thus for two labels
in one new interval all derivatives through this order at
$x_0$ agree to $\lambda^{3/4}$, since
$n_0\log Q=o(Q^{C_1})$. Taylor expansion to order
$\lfloor n_0/2\rfloor$ gives agreement through every needed
fixed order at each $x_i$ to $\lambda^{2/3}$. In fact the
remainder is bounded by
$Q^C(Q^C e^{-Q^{3/2}})^{\lfloor n_0/2\rfloor}=o(\lambda)$.
All maps use the same $t,h$ and the fixed denominator margins
persist on the common small ball. In particular for any one
map $\Phi_{j}$ from this new interval
\[
   |\Phi_j(x_i)-\Phi_i(x_i)|
       +\|D\Phi_j(x_i)-D\Phi_i(x_i)\|\le\lambda^{1/2}.
\]
All the points $\Phi_i(x_i)$ are within $r$ of the same lift
$X_i$. We set $A_0=D\Phi_j(x_j)$. Its inverse and the second
derivatives of $\Phi_j$ on the ball have polynomial bounds.
It follows first that $|x_i-x_j|\le Q^C r$, by comparing
$\Phi_j$ with its differential on the exponentially small ball.
Then Taylor's theorem gives
\[
     x_i\in x_j+A_0^{-1}B(0,3r),\qquad
                |\det D\Phi_i(x_i)|\le 2|\det A_0|.
\]
Using the bounded phase marginal, we obtain from \eqref{ic:weight}
the following upper bound for the weight of this entire interval
at fixed $Y$,
\[
 C r^{-d}|\det A_0|\,
       \mes\big(x_j+A_0^{-1}B(0,3r)\big)\le C'.
\]
In particular the estimate is independent of the number of labels
which occur at the same site.

\paragraph{Conclusion.}
We sum first at a fixed allowed $Y$. For each bin $I$ there are
$O(Q^{2da+a})$ choices of the initial box and the short label.
Each choice determines the time and gives at most $Q^{da+o(1)}$
intervals of adjusted energies. For each interval there are $T^b$
possible $h$ and at most $2N_Y(3I)$ sites for each $h$. By the
last estimate the weight at one site is at most $Q^{da+o(1)}$.
Since the intervals $3I$ have bounded overlap, the total weight
at $Y$ is bounded by
\[
 C Q^{(4d+1)a+o(1)} T^b\sum_I N_Y(3I)
 \le C' Q^{(4d+1)a+o(1)} T^b R .
\]
As in Section~\ref{ws:sec} these are pointwise finite covers
and require no measurable choices of group representatives.
All exclusions are imposed before grouping. Comparing with
\eqref{ic:weight} gives
\[
       \nu(\mathcal A_Q)\le C Q^{(4d+1)a+o(1)}/T+C R^{-4}.
\]
Recall that $(5d+5)a<1/8$ and $T=\lfloor Q^{1/4}\rfloor$.
Consequently $\sum_{i}\nu(\mathcal A_{2^i})<\infty$. On the
other hand, almost every sample in the block satisfies the input
restrictions eventually and has infinitely many admissible scales
by Section~\ref{ws:sec}. Thus almost every such sample belongs to
$\limsup_i\mathcal A_{2^i}$, a contradiction to Borel--Cantelli.
\end{proof}

\section{Returns and the comparison of moving quotient spaces}\label{part:20}

In this section we combine the curvature theorem of Section~\ref{ic:sec} with the approximation and interpolation tools of Sections~\ref{ws:sec} and~\ref{part:17}--
ef{rev:sec}. We establish distant-return counts for approximately rational flat spaces (Proposition~\ref{is:count}), prove symmetric transfer bounds near a codimension-one flat space (Corollary~\ref{ir:selection}) and settle the case of two moving lines (Proposition~\ref{ia:main}).

\subsection{Counting distant returns for an approximately rational flat space}
\label{is:sec}

We use bounded lifts throughout. For an integer $j$ choose
$l_j\in\Z^d$ so that
\[
        u_j=x+P n_j\in[0,1)^d,\qquad n_j=(j,l_j),
        \qquad x\in[0,1)^d .
\]
There are boundedly many possible $l_j$ per integer, independently
of the sample. We count the images of $n_j$ modulo a rational space
which may change at each scale.

\begin{proposition}\label{is:count}
Use the sample sets of Theorem~\ref{ws:main}, including the choice
of the fixed derivative rows $U$ and their rank margins.
Fix $C_H,C_T>0$, fixed growth tests at the input and at returns
and a compact interior energy window. Fix any $0<\chi<1$.
Take $a>0$ sufficiently small, then $\theta>0$ sufficiently small
and $D,C_0$ sufficiently large in the order of
Section~\ref{ws:sec}. In \eqref{ws:long} use the enlarged height
$e^{C_\sharp Q}$ for a sufficiently large fixed $C_\sharp$
depending on $C_H,d,A$. At dyadic $Q$ suppose both this test
and \eqref{ws:short} hold while there is a rational $b$-plane $H$
spanned by integer vectors of norms at most $e^{C_H Q}$ with
\begin{equation}\label{is:approx}
     \|\Pi_x-P_{(PH)^\perp}\|\le e^{-Q^{4/3}} .
\end{equation}
Here $b=\dim W_x$ and $P_{(PH)^\perp}$ is orthogonal projection.
For $b=0$ take $H=\{0\}$ and omit the two tests.

Let $R_0$ be dyadic with $R_0\asymp Q^{B_0}$ and set
$T_0=\lceil\exp(C_T Q^{1.24})\rceil$. For a sufficiently small
fixed $b_0>0$, then all sufficiently large fixed $B_0$, use
\begin{equation}\label{is:tests}
 \mathcal J=\{j\in\Z: |j|\le T_0,\quad
      (u_j,w)\in S_{R_0}^{P',p'}\text{ for some }
                    |w-E|\le e^{-R_0^{b_0}}\}.
\end{equation}
At almost every sample on the indicated sets, eventually at every
such scale,
\begin{equation}\label{is:bound}
               \#\{n_j+H:j\in\mathcal J\}\le Q^\chi .
\end{equation}
Moreover all the integers in \eqref{is:tests} belong to one
deterministic list of size $\exp(O(Q^\theta))$ for that scale
and the fixed bounds. Two indices in one class differ by at
most $e^{C_\sharp Q}$.
\end{proposition}

The enlarged long test has the same selection proof as
\eqref{ws:long}. In the independence argument the previous
singular value has a lower bound $e^{-C Q}$ with a larger fixed
$C$ and the first precision still dominates the last height
in the wedge argument. To deduce \eqref{is:approx} from
\eqref{ws:approx}, let $H$ be the span of the $b$ integer
vectors there. By \eqref{ws:wedge}, every unit vector in $PH$
is a combination of their projections with coefficients at most
$e^{CQ}$. Its distance to $W_x$ is at most
$C e^{CQ-Q^{7/5}}$. As $PH$ and $W_x$ have equal dimension,
the maximum of this distance equals the norm of the difference
of their orthogonal projections, giving \eqref{is:approx}.

\begin{proof}
We first obtain a list of returns which is independent of the
sample. To count the classes modulo $H$, we keep one representative
of each class and adjust the corresponding energies. We will show
that the adjusted energies are separated and that the associated
cutoffs can be taken at the same phase.

\paragraph{Scale hierarchy guide.}
We use $1\ll K\ll n\ll R_0\ll T_0$, with each ratio tending to
zero as $Q\to\infty$. The long labels at $R_0$ determine the list
of times up to $T_0$. The short test at $K$ locates the cells
carrying the mass of the cutoffs constructed at length $n$.
Use a common $0<\nu_0<1$ for the thin fibers, good cuts and
\eqref{jet:tail} of all fixed tests and enlargements below.
Let $\zeta,c>0$ be sufficiently small for the deficit argument
in \S\ref{pc:sec} and for \eqref{rul:upper}. Thus absence
of an interior peak of radius $\lfloor n^\zeta\rfloor$ on
$[-n,n]$ gives normalized deficit at most $C n^{-c}$ by the path
argument. A peak of that radius gives a normalized cutoff in
$[-n,n]$ with residual and Cauchy norms at its cuts bounded by
$e^{-n^{\zeta\nu_0}/2}$, decreasing $\nu_0$ if necessary.

Let $C_*$ bound the exponent of the number $K^{C_*}$ of balls
in the projected displacement estimate of Section~\ref{ws:sec}
at length $K$ with the chosen fixed rows. Increase it to absorb
fixed factors and the finitely many tests. Choose
\[
 da<\chi/8,\qquad 0<\kappa<1,\quad 2\kappa C_*<\chi/4,
 \qquad 20\theta<\kappa\nu_0,\qquad 5d\theta<\chi/4 .
\]
We set $\tau=\kappa\nu_0/2$. Use dyadic $K\asymp Q^\kappa$ and
$n\asymp Q^v$ with $vc>2$, $v\zeta\nu_0>6$, $v>2$.
Take $D>2v+2$, increasing it as needed in
Theorem~\ref{ws:main}, then choose $C_0$. Finally take
$L>10(C_0+v+1)$, $0<b_0<\nu_0/4$ and $B_0 b_0>10L$.
In particular the short test will be used only on heights
$O(n)$ even though the long labels have length $R_0$.

\paragraph{Separation and the first list.}
For $|m|\le C T_0$, $m\in\Z^{d+1}\setminus H$, we have
\begin{equation}\label{is:sep}
                 |\Pi_x Pm|\ge e^{-C'Q^{1.24}} .
\end{equation}
Indeed, let $n_1,\ldots,n_b$ be the given basis of $H$. By
\eqref{ws:wedge} we have
\[
 \dist(Pm,PH)
 =\frac{|Pn_1\wedge\cdots\wedge Pn_b\wedge Pm|}
        {|Pn_1\wedge\cdots\wedge Pn_b|}
 \ge e^{-C Q^{1.24}},
\]
with the denominator interpreted as one for $b=0$. The error in
replacing $P_{(PH)^\perp}$ by $\Pi_x$ is at most
$C T_0e^{-Q^{4/3}}=o(e^{-C Q^{1.24}})$, proving \eqref{is:sep}
with a possibly larger $C'$. If $m\in H$ and $|Pm|\le10\sqrt d$,
the singular value bound following \eqref{ws:wedge} implies
$|m|\le e^{C_\sharp Q}$ for $C_\sharp>2+d(A+1)C_H$.
Applying this to the difference of two lifts in the same class
proves the diameter assertion.

We set $J_0=\lfloor Q^{2v}\rfloor$. At the input let $f$ track
$E$ at $R_0$ and at $u_j$ let $f_j$ track a witness in
\eqref{is:tests}. Then, at the samples under consideration,
\begin{equation}\label{is:jet}
  |\partial^\alpha f_j(u_j)-\partial^\alpha F_{x,E}(0)|
                \le e^{-Q^{3L}}\qquad (|\alpha|\le J_0).
\end{equation}
Indeed apply Lemma~\ref{jet:small} to all pairs
$f(x),f_j(x+j\omega)$ at value threshold $3e^{-R_0^{b_0}}$
and multiplier $T_0^5$ through the indicated orders. The
initial threshold holds by thinness, the logarithmic loss
$O(J_0\log T_0)$ is negligible and the phase exclusions cost
$Q^{O(1)}T_0^{-4}$. Use \eqref{jet:tail} at the input.
Here and below all fixed chart boundaries can be removed as
null sets. All summable phase exclusions apply to the samples
by the bounded phase marginal.

We can use a deterministic family of $Q^{O(1)}$ orthogonal
projections $\bar\Pi$ with
\begin{equation}\label{is:freeze}
                   \|\bar\Pi-\Pi_x\|\le e^{-Q^{2L}}
\end{equation}
for the samples retained at $Q$. Partition by a phase grid of
side $R_0^{-C}$ and the tracking input label, as in the
persistence argument of Section~\ref{ws:sec}. Take one sample
satisfying the scale conditions, the input ball estimate and
the tail estimate in each nonempty piece and use its projection.
In fact, at that sample all derivatives of the gradient rows
projected onto its kernel are $O(e^{-R_0^{\nu_0}/2})$
through order $\lfloor R_0^{\nu_0/3}\rfloor$ by formal flatness.
Taylor expansion on the grid box with \eqref{jet:ball} gives
\eqref{is:freeze} by the rank margin at the other sample,
for $C$ sufficiently large. For $b=0$ use the identity.
These choices precede all exclusions involving the resulting list.

The unshifted $R_0$ families in the projected displacement
estimate of Section~\ref{ws:sec} now put $\bar\Pi P n_j$
in $Q^{O(1)}$ balls of radius $e^{-Q^L}$. Use
\eqref{is:jet}, \eqref{jet:tail}, the small first derivative of
$\Pi_f$ at $x$ from formal flatness and \eqref{is:freeze}.
For each representative use its own $H$ and
\eqref{is:sep}. Two candidates in one ball have difference
$m\in H$, hence $|m|\le e^{C_\sharp Q}$. Also
$|\bar\Pi Pm|\le 2e^{-Q^L}$, so the enlarged long test at
the representative gives $|Pm|>e^{-Q^\theta}$ if $m\ne0$.
For $b=0$ the difference is zero. Packing the bounded lifts
and summing over representatives gives the deterministic list
$\mathcal P$ of size $\exp(O(Q^\theta))$. It is important here
that the ball radius comes from the long labels. The approximation
\eqref{is:approx} alone would give insufficient precision for
the long test.

\paragraph{A second cover and a short list at each target.}
At the phases $x,u_j,u_j+k\omega$ for $j\in\mathcal P$ and
$|k|\le 2n$ use a fixed enlarged $K$ test containing the
$R_0$ tests by \eqref{jet:rough} and containing the
weighted-cell tests of \S\ref{pc:sec}. Compare pairs of
labels at lengths $R_0,K$ and $K,K$ on this list of phases
at threshold $10e^{-Q^\tau}$ through the fixed orders in
$U,DU,D^2U$. With multiplier $e^{Q^{2\theta}}$ the conclusion
is agreement within $e^{-Q^\tau/2}$. Also impose persistence
of the $R_0$ labels at all $u_j$ on balls of radius
$10h_0$, $h_0=e^{-Q^{3\theta}}$, with
\begin{equation}\label{is:ball}
       |\partial^\alpha f_j|\le C e^{Q^{2\theta}|\alpha|}
                  \qquad (|\alpha|\le J_0)
\end{equation}
there, by the proof of \eqref{jet:ball}. All costs are summable,
since they are bounded by
$Q^{O(1)}e^{O(Q^\theta)}(h_0+e^{-Q^{2\theta}})$.

At $x$ and each $u_j$ in \eqref{is:tests} the $K$ labels
tracking $E$ and the witness respectively meet these comparisons
with their long labels by thinness. Thus their indicated
derivatives agree with the original jet within $2e^{-Q^\tau/2}$.
In particular the projection from the rows of each such $K$
label agrees with $\bar\Pi$ and its first derivatives agree with
zero to $O(e^{-Q^\tau/2})$. This follows from the fixed minor
formulas, since all the limiting gradient rows and their
derivatives belong to $V_x$. We work on a countable exhaustion
with upper bounds on these fixed jet entries. The projected
displacement estimate at $K$ covers
\begin{equation}\label{is:coarse}
      \{\bar\Pi Pn_j:j\in\mathcal J\}
      \quad\text{by at most } K^{C_*}
                \text{ balls of radius } e^{-Q^\tau/3}.
\end{equation}

For each fixed $j_*\in\mathcal J$ put $u_*=u_{j_*}$.
All cells $|k|\le 2n$ passing the enlarged $K$ test at
$u_*+k\omega$ at any energy within $e^{-Q^\tau/5}$ of $E$
belong to a set of cardinality at most
\begin{equation}\label{is:cells}
                         C K^{C_*} Q^{da}.
\end{equation}
Here we include in the preceding $K,K$ comparisons a second
threshold $10e^{-Q^\tau/5}$, with the same multiplier and costs.
The two $K$ labels at $u_*,u_*+k\omega$ then agree through the
required orders to $e^{-Q^\tau/6}$. The projected displacement
estimate covers $\Pi_x$ applied to these bounded lifts of
$k\omega$ by $K^{C_*}$ balls of radius $e^{-Q^\tau/8}$,
using the inherited projection bound at $u_*$. In a ball
the differences of the lifted vectors are $Q^{-a}$-separated
by \eqref{ws:short} on heights $O(n)$. For $b=0$ use
\eqref{ws:wedge} directly. This proves \eqref{is:cells}
by packing.

\paragraph{Separating adjusted energies.}
Take one member of $\mathcal J$ per class and group them by a
ball of \eqref{is:coarse} and a full phase cube of side
$Q^{-5\theta}$. Within a group fix a representative $j_*$ and
set
\[
             d_j=\bar\Pi(u_*-u_j),\qquad
             z_j=u_j+d_j,\qquad s_j=f_j(z_j).
\]
Since $|d_j|\le 2e^{-Q^\tau/3}$, \eqref{is:ball} gives
$|s_j-E|\le e^{-Q^\tau/5}$. We claim
\begin{equation}\label{is:adjust}
                 |s_i-s_j|>\Delta:=e^{-Q^3}\qquad(i\ne j).
\end{equation}
For every triple of listed shifts, lift choices and frozen
projection the two offsets are constant translations in $x$.
Thus at value difference $\le\Delta$, slicing the two translated
$R_0$ labels through the fixed orders in $U$ with multiplier
$e^{Q^{2\theta}}$ gives
$|U(f_i)(z_i)-U(f_j)(z_j)|\le e^{-Q^3/2}$.
This is another summable exclusion on the original input phase,
made before choosing any groups.

Taylor expansion of $U(f_i),U(f_j)$ at $u_i,u_j$ with common
offset $d_j$ through degree $\lfloor J_0/2\rfloor$ gives
\[
           |U(f_i)(u_i+d_j)-U(f_j)(z_j)|\le e^{-Q^4}.
\]
Indeed use \eqref{is:jet} for the coefficients and
\eqref{is:ball} for the remainders, whose bound is
$C e^{C Q^{2\theta}}
(C e^{Q^{2\theta}}|d_j|)^{\lfloor J_0/2\rfloor}$.
Let $D_*=DU(F_{x,E})(0)$. By \eqref{is:ball} and \eqref{is:jet}
we have $DU(f_i)=D_*+o(1)$ on the segment from $u_i+d_j$ to $z_i$.
Since $d_i-d_j\in\operatorname{im}\bar\Pi$, the rank margin and
\eqref{is:freeze} imply
\begin{align*}
 (c-o(1))|d_i-d_j|
 &\le |U(f_i)(z_i)-U(f_i)(u_i+d_j)|\\
 &\le e^{-Q^3/2}+e^{-Q^4}
\end{align*}
if $|s_i-s_j|\le\Delta$. But
$d_i-d_j=\bar\Pi P(n_j-n_i)$ and $n_j-n_i\notin H$.
The last inequality contradicts \eqref{is:sep} and
\eqref{is:freeze}. This proves \eqref{is:adjust}.

\paragraph{Realizing the adjusted energies at one phase.}
The displacement from $z_j$ to $u_*$ lies in $\ker\bar\Pi$.
If nonzero use its unit direction $w$ and consider the transfer
on $[-n,n]$ at phase $z_j+t w$, energy $s_j$. For
$0\le t\le h_0$ we have
\[
                   |f_j(z_j+t w)-s_j|\le e^{-3n^2}.
\]
To see this, Taylor-expand at $u_j$ to degree $J_0-1$.
In the two Taylor polynomials replace the coefficients by the
formal jet using \eqref{is:jet}. For this polynomial replace
$w$ by $(I-\Pi_x)w$, at cost
$O(e^{-Q^{2L}}\exp(C J_0 Q^{2\theta}))$ by
\eqref{is:freeze}, \eqref{is:ball} and \eqref{is:jet}.
The polynomials then agree by formal flatness. Both remainders
are bounded by $C(C e^{Q^{2\theta}} h_0)^{J_0}$.
This proves the claim. Throughout the segment the selection
passes its growth test. Replacing its energy by $s_j$ costs
$O(e^{Cn-3n^2})$ through distance $n$, hence \eqref{jet:split}
and \eqref{jet:upper} give a fixed positive normalized deficit
there. At zero displacement the initial deficit at $t=0$
suffices.

Apply \eqref{rul:upper}--\eqref{rul:prop} with half-width
$Q^{-4\theta}$ and seed length $h_0$. The gain is at least
$c' Q^{-3\theta}$ and the upper error
$O(n^{-c}+Q^{-4\theta})$ is smaller. The interval reached
contains $u_*$ since $|u_*-z_j|\le\sqrt d Q^{-5\theta}$.
Consequently at $u_*$ the transfer has deficit at least
$Q^{-4\theta}$, forcing a peak of radius
$\lfloor n^\zeta\rfloor$ by the choice of $v$. Its cutoff has
residual $o(\Delta)$ in the common Dirichlet problem on
$[-2n,2n]$ and negligible squared mass within $K+3$ of the cuts,
by bounded unit propagation and $K=o(n^{\zeta\nu_0})$.

We can now apply the weighted-cell argument of
\S\ref{pc:sec} with $R=n$ and $u=u_*$. By \eqref{is:cells}
a common list of at most $CK^{C_*}Q^{da}$ cells carries more than
nine tenths of the mass of each cutoff. By \eqref{is:adjust} the
windows of radius $\Delta/12$ are disjoint. The residual bound
shows that projection onto the corresponding window changes each
cutoff by $o(1)$ in norm. Summing the cell masses of the normalized
projections and using the uniform cell trace bound, we obtain at
most $CK^{C_*}Q^{da}$ representatives in this group.
There are at most $CK^{C_*}Q^{5d\theta}$ groups by \eqref{is:coarse}
and the subdivision into phase cubes. Thus
\[
 \#\{n_j+H:j\in\mathcal J\}
 \le C K^{2C_*}Q^{da+5d\theta}
 \le C'Q^{2\kappa C_*+da+5d\theta}\le Q^\chi
\]
for all sufficiently large $Q$ by our choice of parameters.
All the exceptional sets were taken in the original input phase.
\end{proof}

\subsection{Comparing two moving quotient spaces}\label{iq:sec}

Consider the law of a pair at the same energy,
\[
            \rho(\dd E)\nu_E(\dd x)\nu_E(\dd y)
                       \quad\text{on }E\in\mathcal P_+ ,
\]
on compact interior windows. Use the countable exhaustions already
introduced, with fixed growth tests, margins on nonzero minors,
bounded fixed jet entries and specified ranks. Single-sample
almost sure assertions apply to both samples. Null sets in the
coordinates $(E,x_{\widehat i},y_{\widehat j})$ in
the proof of Lemma~\ref{pair:lemma} can be discarded where the corresponding
velocity components are nonzero. Single-phase null sets can
always be discarded by the marginal bound.

Take $\chi=1/100$ in Proposition~\ref{is:count}, with the return
test $(2,0)$. We first check that the two samples admit arbitrarily
large common dyadic scales $Q$. Choose $a,\theta,D$ in the order
of Section~\ref{ws:sec} and \S\ref{is:sec}, satisfying the conditions
for both samples. In the proof of \eqref{ws:long}--\eqref{ws:short}
use the enlarged height and the $4d+1$ scales
$Q,Q^M,\ldots,Q^{M^{4d}}$, with $C_0>2M^{4d}$. If no scale works,
one of the two tests for one of the two spaces fails at least
$d+1$ times. For that space of flat dimension $b<d$, take the first $b+1$
failures of the same test. By the successive least singular
value estimates in Section~\ref{ws:sec} the corresponding
integer vectors are independent. Since $b+1\le d$, their
projected exterior product contradicts \eqref{ws:wedge}
as in the proof of \eqref{ws:long}--\eqref{ws:short}. At any sufficiently
large common scale, Theorem~\ref{ws:main} gives \eqref{is:approx}
for both samples with $C_H=2$, since $2^{2Q}\le e^{2Q}$. For a
sample of full rank we simply use $H=\{0\}$.

We emphasize that the same scales are available when $W_x=PH$
for a fixed rational $b$-plane $H$. Indeed take an integral basis
$h_1,\ldots,h_b$ of its lattice. If $n\notin H$, then $b+1\le d$
and \eqref{ws:wedge} gives
\[
 |\Pi_x Pn|
 =\frac{|Ph_1\wedge\cdots\wedge Ph_b\wedge Pn|}
         {|Ph_1\wedge\cdots\wedge Ph_b|}
 \ge c_H(1+|n|)^{-dA}.
\]
Here an empty exterior product has norm one. Thus the hypotheses
on $|\Pi_x Pn|$ in \eqref{ws:long} and \eqref{ws:short} both fail
in their respective ranges, even with the enlarged height.
If $0\ne n\in H\cap\Z^{d+1}$, then $|Pn|\ge c_H$ since $P|_H$
is injective by \eqref{ws:wedge}. Hence both tests hold at every
sufficiently large scale and the error in \eqref{is:approx} may
be taken to be zero. This also applies to the second sample.

\paragraph{Coordinate bounds.}
In either space let $m=\dim V_x$ (or $\dim V_y$), let $H_0$ be
the rational $(d-m)$-plane in \eqref{is:approx} and let
$\pi:\R^d\to\R^m$ have orthonormal rows spanning $(PH_0)^\perp$.
Choose a single such frame for each $H_0$. Throughout the rest
of the proof $\exp(O(Q))$ denotes a bound $e^{CQ}$ with a fixed
constant which may increase at each of a bounded number of steps.
All choices of $H_0$ together have this cardinality. Take an
integral $(m+1)\times(d+1)$ matrix $C$ of full row rank with
kernel $H_0$, entries $\exp(O(Q))$, by minors. With
$\beta=(1,\omega)^{\mathsf T}$ choose the first row sign so that
\[
 C\beta=\lambda\nu,\qquad \nu=(1,a)^{\mathsf T},\quad
 \lambda>0,\qquad
 |\lambda|+\lambda^{-1}+|a|\le e^{O(Q)} .
\]
Here $P_a(t,z)=ta-z$, $\iota z=(0,-z)$ in the corresponding
dimensions. By \eqref{fm:dc} applied to the integral rows $v C$,
the homogeneous bound \eqref{rect:dc} for $\nu$ holds with
constant $e^{-O(Q)}$. We have an invertible $m$-square $T$
satisfying
\begin{equation}\label{iq:co}
             P_a C=T\pi P,\quad T\pi=P_a C\iota,\qquad
                   \|T\|+\|T^{-1}\|\le e^{O(Q)} .
\end{equation}
In fact, $P_a C$ has rank $m$ and vanishes on $H_0+\R\beta$,
which is the kernel of $\pi P$. This proves the factorization
through an invertible $T$. Since $P\iota=I$, the second identity
follows. To estimate the inverse, take a right inverse $C^+$ of
$C$ of norm $e^{O(Q)}$ by using a nonzero integral minor. Then
\[
 T(\pi P C^+\iota)=P_a C C^+\iota=I_m,
\]
where the last $\iota$ is in the output space. This proves the
bound on $T^{-1}$, while $T=P_a C\iota\pi^{\mathsf T}$ gives the
one on $T$.

For $Q^{1.16}\le\log S\le Q^{1.24}$ these factors are
$S^{o(1)}$. For integer $n$ with $|n|\le S^2$ and $|Pn|\le C'$
fixed, a ball of radius $S^{-C_2}$ for $\pi Pn$ determines
$Cn$ uniquely if $C_2$ is sufficiently large depending on $A,d$.
This follows by \eqref{iq:co} and the homogeneous bound on
the output. Once $Cn$ is fixed there are only $e^{O(Q)}$
possibilities for $n$, by the least singular value estimate
following \eqref{ws:wedge} on $H_0$ applied to differences.

\paragraph{Uniformity of the arithmetic estimates.}
In Lemma~\ref{rect:main} the constants in the power bounds can
also be chosen uniformly for columns of norms $\le H$ and
Diophantine constants $\ge H^{-1}$. In \eqref{rect:near}
use $|u|\gtrsim H^{-1}$ instead of $|u|\gtrsim1$ and likewise
in the two contradictions at the ends of the cases. Every
additional loss in the proof is then a bounded power of $H$
independent of $J,C$. Thus Corollary~\ref{rect:scale} applies
to any pair of the present columns fixed for the list of
scales at a given $Q$, since $H=S^\delta$ dominates
$\exp(O(Q))$ for any fixed $\delta>0$.

Here are details on the two uses of short interpolation with
these same varying columns. In Lemma~\ref{dis:arith} replace
the polylogarithmic complexity, range, lift, norm and denominator
bounds by $e^{O(Q)}$ and allow both the number of observations
and the separation constant in a Diophantine inequality to lose
a factor $e^{O(Q)}$. More precisely, for the scalar case suppose
there are $S e^{-O(Q)}$ distinct inputs, integer times bounded by
$S e^{O(Q)}$, projected coordinates and graph values bounded
by $e^{O(Q)}$, error in the graph condition smaller than
any fixed negative power of $S$ and
\[
          |s_0-cr_0|\le S e^{O(Q)-H},\qquad
          |c|+|c|^{-1}\le e^{O(Q)},\qquad
                            Q=o(H),\quad H=o(\log S)
\]
for the input $r$ and output $s$. With $a,b$ the respective
frequencies, for any sufficiently large fixed $T_1$ we obtain
a rational invertible matrix $L$ with
\begin{equation}\label{iq:time}
 [L]_{(\nu_a,\iota)\to(\nu_b,\iota)}
 =\begin{pmatrix}
         c+O(e^{O(Q)-H}) & O(S^{B_1})\\
         O(S^{-T_1}) & O(e^{O(Q)})
   \end{pmatrix}.
\end{equation}
Both $L$ and $L^{-1}$ have entries $\le S^{B_1}$ in absolute value
in original coordinates, with common denominators $\le e^{O(Q)}$.
The exponent $B_1$ is independent of $T_1$. Interchanging the two
orders and then inverting gives the same conclusion with the
ratio restored.

To check these changes, one may first restrict both times to
size $S'=S e^{CQ}$ for a fixed sufficiently large $C$ and
use this as the interpolation scale. All estimates with fixed
strict power gaps are unchanged by factors $e^{O(Q)}$.
The discrepancy bound \eqref{fm:box} still saves a fixed power
by its Fourier proof and bounded lifts can be replaced by
$e^{O(Q)}$ unit boxes. To retain first derivatives bounded
by $e^{C'Q}$ take $C'$ sufficiently large in the first variation
test in Lemma~\ref{dis:arith}. Higher derivative exclusions
have a fixed power saving. In \eqref{cur:inc:ar3} the polar
minimum bound loses $e^{O(Q)}$ and still gives a fixed $b_0>0$.
The determinant bound is unchanged, since the adapted frame
has determinant of absolute value one. In the normalized box
use time and projected coordinates, so this frame costs
$e^{O(Q)}$ at most in conversions to standard coordinates.
One regular cube carries at least $(S')^{1-\alpha}e^{-C''Q}$
inputs. Take $\epsilon=(C''+2)Q/\log S'$, $\gamma=2\epsilon$
in the short box argument. Thus the common denominator is
$e^{O(Q)}$ and the same degree cutoff works since the output
lower bound at the coefficient comparison is
$(S')^{-A-o(1)}$. The proof through \eqref{cur:inc:ar5} gives
exact interpolation on the observed inputs in that cube and
arbitrary fixed power accuracy for the projected derivative.
For the polynomial $((P_*(r))_0-cr_0)/S'$ in the normalized
coordinates, the cells of the observations have total area
$\ge e^{-O(Q)}$ and diameter $(S')^{-b_0+o(1)}$. Thus
\eqref{cur:inc:ar6} and absorption give the coefficient bound
$e^{O(Q)-H}$. Differentiation at an observed input gives
\eqref{iq:time}, starting with precision $3T_1$.
The left kernel contradiction and determinant proof after
\eqref{dis:matrix} apply since $|c|\ge e^{-O(Q)}$.
In particular the determinant has modulus between
$e^{-O(Q)}$ and $e^{O(Q)}$. This proves also the stated inverse
bounds by the two-by-two inverse formula.

For the interpolation in all $d$ input variables we shall instead
apply Lemma~\ref{rev:interp} with $\Lambda=e^{C Q}$,
$\log N_0\asymp Q^{6/5}$ and the matrix $T$ of \eqref{iq:co}.
In particular $\Lambda=N_0^{o(1)}$. No hypothesis on the ratio
of the two times is needed in that lemma.

\subsection{Symmetric transfers near a flat space of codimension one}
\label{ir:sec}

For this subsection take $\dim V_x=1$ and use the input bounds and
scale hypotheses of Proposition~\ref{is:count} with $\chi=1/100$,
$C_T=1$ and return test $(P',p')=(2,0)$. We can use $U(F)=F$
by nonvanishing of the velocity, fixing a component bounded away
from zero. Retain $R_0\asymp Q^{B_0}$, $b_0$ and $T_0$ from
that proposition, increasing $B_0$ if needed. In this subsection $H$
denotes a real number and we write $H_{\rm rat}$ for the rational
space in \eqref{is:approx}.

\begin{lemma}\label{ir:main}
At almost every such sample, eventually for each dyadic $Q$
meeting the hypotheses above and every integer $S$ satisfying
\begin{equation}\label{ir:hole}
 Q^{1.17}\le\log S\le Q^{1.22},\qquad
 H=(\log S)^{0.98},\qquad
 |j|\notin[S e^{-10H},S e^{10H}]\quad(j\in\mathcal J),
\end{equation}
with $\mathcal J$ from \eqref{is:tests}, one has
\begin{equation}\label{ir:conclusion}
 \log\|M_{[-r,r]}(x+v,E)\|\le S e^{-3H}
 \quad
 \big(S e^{-2H}\le r\le 10S,\quad
                  v\in W_x,\ |v|\le e^{-Q^{0.8}}\big).
\end{equation}
The exclusions concern the original input phase only.
\end{lemma}

\begin{proof}
We first prove \eqref{ir:conclusion} for most displacements,
with an exceptional set independent of the radius. A polynomial
approximation in the displacement variable will then give the
estimate for every $v$.

We use $\nu_0,L$ and the family of projections in \eqref{is:freeze}
from the proof of Proposition~\ref{is:count}. Let
$h_Q=e^{-Q^{0.8}}$. For each $w\in[-1,1]^d$ consider
\[
             v=h_Q(I-\Pi_x)w,\qquad
             v_0=h_Q(I-\bar\Pi)w
\]
with $\bar\Pi$ chosen as in \eqref{is:freeze}. Then
$|v-v_0|\le\sqrt d h_Q e^{-Q^{2L}}$. For a fixed $w$ there are
only $Q^{O(1)}$ possible translations $v_0$, so we can make the
phase exclusions for all these translations before choosing the
projection associated with $x$.

\paragraph{Listing the displaced peaks.}
Except for a summable input phase loss, all but volume
$e^{-Q^{1.27}}$ of $w$ have the following property. Every
radius-$R_0$ peak at energy $E$ for phase $x+v$ at a site
$|j|\le T_0$ belongs to a deterministic list $\mathcal P_1$
of cardinality at most $\exp(CQ^\theta)$. Here a peak gives
a real solution normalized at its center with Cauchy norms
at most two throughout the indicated integer neighborhood.

To prove this assertion fix $w$ first. For each input
tracking branch $f$ at length $R_0$, each frozen projection
and $|j|\le T_0$ use the phase set of $X$ in its open domain with
\begin{equation}\label{ir:moved}
  \exists s:\quad (X+v_0+j\omega,s)\in S_{R_0}^{2,0},
       \qquad |s-f(X)|\le \epsilon_Q:=e^{-Q^{3L/2}} .
\end{equation}
Use all the bounded lifts needed at the faces. Remove the
$e^{-Q^{1.29}}$ neighborhoods of the boundaries and chart faces.
Compare also $f(X)$ with the labels at $X+v_0+j\omega$ at
threshold $3\epsilon_Q$ through order two using
Lemma~\ref{jet:small} with multiplier $e^{Q^{1.29}}$.
The sets in \eqref{ir:moved} have complexity $Q^{O(1)}$
uniformly in these translations. By the grid estimate preceding
\eqref{fm:sliding}, the total volume lost at fixed $w$ is
at most
\[
            Q^{O(1)} T_0 e^{-Q^{1.29}}\le e^{-Q^{1.28}}.
\]
All tests are measurable also in $w$, by the semialgebraic
descriptions. Fubini and Markov's inequality now give the
claimed exceptional volumes, since
$e^{Q^{1.27}-Q^{1.28}}$ is summable. Conditions on the
input such as \eqref{jet:tail} and \eqref{jet:ball} are
imposed separately.

Let $f$ track the given sample at $x$ and let a peak occur as
above. At $X=x+v-v_0$ the test \eqref{ir:moved} holds with
$s=E$. Indeed $|f(X)-E|\le e^{-R_0^{\nu_0}}+
C R_0^C |v-v_0|$ by thinness and the input ball bounds.
The boundary exclusion transfers the test to $X=x$.
The corresponding return label there is within $3\epsilon_Q$
of $f(x)$ by thinness. Thus the derivatives through order two
agree to $e^{-Q^{3L/2}/2}$. Apply the projected displacement
estimate of Section~\ref{ws:sec} to the two unshifted label
families, using the rank margin and $D\Pi_f(x)$ exponentially
small by \eqref{jet:tail} and formal flatness. The displacement
in bounded lifts has the form $v_0+Pm$ for $m=(j,l)$ with
$|Pm|\le 2\sqrt d$. By \eqref{is:freeze} and
$\bar\Pi v_0=0$, the vectors $\bar\Pi Pm$ lie in $Q^{O(1)}$
deterministic balls of radius $e^{-Q^L}$. These balls are
independent of $w$ because the chart estimate uses independent
phase variables. Exactly as after \eqref{is:freeze}, at each
representative the differences within a ball lie in its
$H_{\rm rat}$ by \eqref{is:sep}, have height at most
$e^{C_\sharp Q}$ and are separated in phase by the enlarged
long test. This gives the stated list $\mathcal P_1$.

\paragraph{Returning to the original phase.}
In fact at every retained $w$ all these sites belong to
$\mathcal J$. For each $j\in\mathcal P_1$ use the sets of
$X$ in the input branch domain satisfying
\[
     \exists s:\quad (X+j\omega,s)\in S_{R_0}^{2,0},\qquad
           |s-f(X)|\le \tfrac12 e^{-R_0^{b_0}} .
\]
At $x$ exclude the $e^{-Q^{1/2}}$ neighborhoods of their
boundaries and chart faces. This costs at most
$Q^{O(1)}\exp(CQ^\theta-Q^{1/2})$, summable in $Q$.
For all the displacements $v$ under consideration,
\[
                |f(x+v)-E|\le e^{-R_0^{\nu_0/3}} .
\]
Indeed the Taylor expansion through degree
$\lfloor R_0^{\nu_0/2}\rfloor-1$ has only a constant term
for the formal series along $v$. The coefficient errors are
bounded by \eqref{jet:tail} and the remainder is at most
$C(C R_0^C\sqrt d h_Q)^{\lfloor R_0^{\nu_0/2}\rfloor}$
by \eqref{jet:ball}. The peak at phase $x+v$ therefore gives
membership at $X=x+v$ with $s=E$, using $b_0<\nu_0/4$.
Since $|v|\le\sqrt d h_Q=o(e^{-Q^{1/2}})$, the same existential
condition holds at $x$, possibly with a different witness $s$.
For this witness
\[
 |s-E|\le |s-f(x)|+|f(x)-E|
 \le \tfrac12e^{-R_0^{b_0}}+e^{-R_0^{\nu_0}}
 \le e^{-R_0^{b_0}} .
\]
Thus $j\in\mathcal J$ by \eqref{is:tests}. It follows from
\eqref{ir:hole} that there are no displaced peaks in the indicated
annulus. The exclusions so far are independent of $S$.

\paragraph{Scale hierarchy guide.}
Fix $S$ as in \eqref{ir:hole}. We use the lengths
\[
 R_0\ll K=\lceil e^{5H/\sigma}\rceil\ll S e^{-10H}
 \ll S\ll m=\lfloor S e^{6H}\rfloor
 \ll n=\lfloor S e^{8H}\rfloor\ll T_0 .
\]
Here $\sigma\in(0,1)$ is a common exponent in \eqref{goodstep}
and \eqref{jet:upper}. Each ratio tends to zero by \eqref{ir:hole}.
We use $R_0$ for the list of returns, $K$ for growth at the
endpoints and $n$ to find a peak of radius $m$.

We claim that for every unit vector $u\in W_x$ the transfer on
$[-n,n]$ at phase $x+t u$ and energy $E$ has normalized deficit
at least $c/\log n$ for $|t|\le\sqrt d h_Q$.
In fact, take a dyadic input selection length $M\asymp n^{C_1}$
with $C_1\nu_0/3>2$. On $0\le t\le n^{-C_2}$, for sufficiently
large $C_2$, the same Taylor estimate gives an energy error
$\le e^{-M^{\nu_0/3}}$, since $C_2$ can dominate the ball
and derivative powers. Using \eqref{jet:rough} and replacing
that energy by $E$ costs $O(e^{Cn-M^{\nu_0/3}})$ through
distance $n$. The polynomial endpoint bounds and
\eqref{jet:split} and \eqref{jet:upper} on the two halves give
a fixed positive normalized deficit. Apply
\eqref{rul:upper}--\eqref{rul:prop} with half-width
$c'/\log n$ centered at zero. The gain is bounded below by
a fixed multiple of $1/\log n$ and taking $c'$ small absorbs
the upper error. This reaches $\sqrt d h_Q$, uniformly in
$S,u$. For $v=0$ the initial deficit suffices directly.

At a retained $w$ there must now be a peak of radius
$m=\lfloor S e^{6H}\rfloor$ with its whole interval inside
$[-n,n]$ at phase $x+v$. To verify this, in the amplification
following \eqref{rul:prop} take good steps at radius $R_0$
and at other sites without a radius-$R_0$ peak take increasing
steps of length at most $R_0$ with gain greater than two.
At a remaining site take the same gain within distance $m$
if the claimed peak is absent. Stop in the end strips of
width $m+1$. By Corollary~\ref{ret:sharp}, strict increase
and the list, the latter two kinds of steps have total length
$O(n/R_0+m\exp(CQ^\theta))$. Propagation through the end
strip costs $e^{O(m+1)}$. As in that amplification, applying
the path bound to every unit vector at zero and taking
determinants bounds the normalized deficit by
\[
 C\big(R_0^{-\sigma}+R_0^{-1}
             +(m/n)\exp(CQ^\theta)\big)=o(1/\log n).
\]
In fact, $B_0\sigma>2$ suffices for the first two errors and
$m/n=O(e^{-2H})$ for the last. This contradicts the lower bound
on the deficit.

Let $j_0$ be the center of the resulting peak. Since $m>R_0$ and
$|j_0|\le n<S e^{10H}$, the absence of returns in \eqref{ir:hole}
implies $|j_0|<S e^{-10H}$. As $m>51S$ for large $Q$, the solution
normalized at $j_0$ is bounded by two at all integers in
$[-50S,50S]$. For $W_x=\{0\}$ we use only the initial estimate
at $v=0$.

\paragraph{Endpoint growth and uniformity.}
Since $H=o(\log S)$, we have $K^C=o(S)$ for every fixed $C$.
Start an increasing path for this solution at each of $r$ and
$-r$ for integer $r$ in the stated range, allowing unit margins.
Stop upon reaching $|j|\le S e^{-10H}$ or $|j|\ge 40S$.
At a good site take the step of radius $K$ in \eqref{goodstep}.
Elsewhere the absence of a radius-$R_0$ peak gives a step
of length at most $R_0$ with gain greater than two.
The path stays in the region of bounded data and never
repeats a site. Corollary~\ref{ret:sharp} bounds the total
bad length by $C S R_0/K^2\le C S/K$.
Since the distance to the stopping region is at least
$r-S e^{-10H}$, we obtain
\[
 \log\|Y(\pm r)\|\le -rL(E)
       +C S(e^{-10H}+K^{-1}+K^{-\sigma}).
\]
Apply \eqref{jet:split} at $j_0$ between these endpoints
with the two lengths $r+O(S e^{-10H})$ and use
\eqref{jet:upper} on each part. This gives
\[
        \log\|M_{[-r,r]}(x+v,E)\|
                  \le C(S e^{-5H}+S^{1-\sigma}+1)
                  =o(S e^{-3H}) .
\]
Rounding real $r$ costs $O(1)$ by the unit transfer bound.

For the extension to every $w$, fix $r$ and consider each
matrix entry at phase $x+h_Q(I-\Pi_x)w$ as a function of
$w\in[-1,1]^d$. It is holomorphic in the complex polydisk
of radius $2$ about zero with bound $e^{CS}$, by the fixed
complex phase strip. Its Taylor polynomial of degree
$D=\lceil S^2\rceil$ in each variable has error at most
$e^{-cS^2}$ on the real cube by Cauchy's estimates.
Let $P_D$ denote this polynomial. By Markov's inequality on each
coordinate line, $\|\partial_j P_D\|_\infty\le D^2\|P_D\|_\infty$.
Thus $|P_D|$ is at least half its maximum on a cube of side
$(2dD^2)^{-1}$ adjacent to a maximizing point and contained in
$[-1,1]^d$. Since the volume of this cube is
$\gtrsim S^{-4d}>e^{-Q^{1.27}}$, it contains a retained $w$.
Consequently the bound on the log norm increases by at most
$O(1)$, using $\det M_{[-r,r]}=1$. For any $v$ in
\eqref{ir:conclusion} we may take $w=v/h_Q$. This proves the lemma.
\end{proof}

\begin{corollary}\label{ir:selection}
For $Q^{1.17}\le Z\le Q^{1.22}/2$ the hole in
\eqref{ir:hole} can be chosen with $Z\le\log S\le2Z$,
simultaneously for a fixed finite number of samples satisfying
the scale hypotheses at $Q$.
\end{corollary}
\begin{proof}
Choose integers $S$ with logarithms in $[Z,2Z]$ separated by
$100Z^{0.98}+o(1)$. We can take at least $c Z^{0.02}$ of them.
Since $H\le(2Z)^{0.98}$, the corresponding annuli are separated
by more than $e^{C_\sharp Q}$ for large $Q$. By the diameter
assertion in Proposition~\ref{is:count}, one class can meet at
most one annulus. Thus $m_*$ fixed samples exclude at most
$m_*Q^{1/100}$ choices of $S$. As
$Z^{0.02}\ge Q^{1.17\cdot0.02}\gg Q^{1/100}$, at least one
choice remains.
\end{proof}

\subsection{Two moving lines at a common energy}\label{ia:sec}
\begin{proposition}\label{ia:main}
For almost every pair in \S\ref{iq:sec} with
$\dim V_x=\dim V_y=1$, one has $V_x=V_y$.
\end{proposition}
\begin{proof}
Assume that the two lines are distinct on a set of positive
measure. Then $d\ge2$. We work at the simultaneous scales of
\S\ref{iq:sec} and show that at a single sufficiently large
such scale the two rational approximations must have the same
kernel.

\paragraph{Scale hierarchy guide.}
For $Q^{1.17}\le\log S\le Q^{1.22}$ write $H=(\log S)^{0.98}$.
With $R\asymp Q^B$ and $K=\lfloor S e^{-H}\rfloor$ we have
$Q=o(H)$, $H=o(\log S)$ and $R^C=o(K)$ for every fixed $C$.
The transfer on an interval of radius $K$ about $2j$ gives a
peak at radius $R$ and the error $O(K)$ in its position will
determine the ratio of the two integer times.

Use the subscripts $A,B$ for the data in \eqref{iq:co} and let
$a,b$ be the corresponding scalar frequencies. Choose unit rows
$n_A,n_B$ on the actual lines with signs agreeing with
$\pi_A,\pi_B$. By restricting to a set of positive measure we can
fix a nonzero two-row minor with a uniform lower bound in modulus.
Complete $(n_A,n_B)$ and $(\pi_A,\pi_B)$ by the same $d-2$
coordinate rows $\zeta$ to matrices $\mathcal L_0,\mathcal L$.
By \eqref{is:approx} their inverses are uniformly bounded and
$\|\mathcal L-\mathcal L_0\|\le Ce^{-Q^{4/3}}$.

\paragraph{The intersection.}
For every common choice in \eqref{ir:hole} take all $j\in[S,2S]\cap\Z$ with
$|x+j\omega-l-y|\le e^{-Q^{0.81}}$ for some $l\in\Z^d$.
There are $\ge S e^{-O(Q^{0.81})}$ by \eqref{fm:box}.
For $|\xi-\zeta x|\le e^{-Q^{0.82}}$ set
\[
 Y=\mathcal L_0^{-1}(n_A x,n_B(y-j\omega+l),\xi).
\]
In dimension two the empty parameter has mass one.
The displacements $Y-x,Y+j\omega-l-y$ belong to the respective
actual kernels and have norm $\le e^{-Q^{0.8}}$.
To obtain a peak near $2j$, we use the factorization
\[
 M_{[2j-K,2j+K]}
 =M_{[-K,2j+K]} M_{[K,-K]} M_{[2j-K,K]}
\]
at $(Y,E)$. The three intervals are centered at $j,0,j$ with
radii $j+K,K,j-K$, respectively. All three radii are in the range
of \eqref{ir:conclusion}. Since a transfer and its inverse have
the same norm, Lemma~\ref{ir:main} bounds the log norm of the
product by $3S e^{-3H}=o(K)$. Take $R$ dyadic with $R\asymp Q^B$ for a sufficiently
large fixed $B$. Since $R^C=o(K)$ for each fixed $C$, the bad
fraction at radius $R$ is $O(R^{-2})$ by Corollary~\ref{ret:sharp}.
In the absence of an $R$-peak, the increasing paths in the proof
of Proposition~\ref{shadow:line}, with interval length $2K$ and
step $R$, would give log norm at least $2K(L(E)-o(1))$.
Thus there is an $R$-peak at some $k=2j+O(K)$. We write
$Z=Y+k\omega-N$ in the phase cube. By the cutoff in
\eqref{shadow:root}, now with radius $R$, a Dirichlet level on
$[-R,R]$ at $Z$ is within $e^{-R^\delta}$ of $E$ for some fixed
$\delta>0$. Use the algebraic approximations in the proof of
Theorem~\ref{cur:thm:incidence}, with overlapping boxes and
error $\le e^{-R^2}$ through order two. Thus one of the regular
branches $g$ satisfies $|g(Z)-E|\le e^{-Q^2}$ by taking $B$
large enough.
We set
\[
 r=C_A(k,N),\quad s=C_B(k-j,N-l),\quad z=\zeta Z .
\]
The quantities $P(k,N)$ and $P(k-j,N-l)$ are bounded. Consequently
\[
 \begin{aligned}
  \mathcal L Z &=
  \big(\pi_A x+T_A^{-1}P_a r,\ \pi_B y+T_B^{-1}P_b s,\ z\big)
        +O(e^{-Q^{4/3}}),\\
  r_0&=\lambda_A k+O(e^{O(Q)}),\qquad
  s_0=\lambda_B(k-j)+O(e^{O(Q)}).
 \end{aligned}
\]
For fixed $j,k$ the lifts $l,N$ have boundedly many choices.
For fixed $r,s$, each of $k,k-j$ has at most $e^{O(Q)}$
choices by the two time formulas. In particular
$|s_0-cr_0|\le S e^{O(Q)-H}$ with $c=\lambda_B/(2\lambda_A)$.

\paragraph{Keeping the parameters independent.}
Replace $x,y$ on the right by the two regular full inverse
charts $X_R(E,x_{\widehat i}),Y_R(E,y_{\widehat j})$ in
the proof of Lemma~\ref{pair:lemma}, with errors $\le e^{-Q^2}$ and bounded
energy derivatives at the observations. Use the function
\[
  G(u,v,z)=g\big(\mathcal L^{-1}
  (\pi_A X_R+T_A^{-1}u,\ \pi_B Y_R+T_B^{-1}v,\ z)\big).
\]
With $\delta=e^{-Q^{1.30}}$ we have
$|G(P_a r,P_b s,z)-E|\le\delta$, since the two changes of phase
cost at most $C(e^{-Q^2}+e^{-Q^{4/3}})$. Indeed, by min--max the
true level stays inside the enlarged energy window throughout
the change. The approximating simple root on the larger box
continues to represent this level and its gradient stays bounded.
On these same graphs differentiate this small-value test
in $E$ holding $u=P_a r,v=P_b s,z$ and both free phase
coordinates fixed. For precision, use all regular graphs and
all the integral choices with $|j|,|k|,|l|,|N|\le e^{Q^{1.24}}$
and all the predetermined projections. There are
$\le e^{O(Q^{1.24})}$ tests of polynomial complexity in $Q$.
The slicing proof of Lemma~\ref{jet:small} applies to the
three regular roots jointly. Indeed the number of extra
variables is fixed and subdivision of the implicit graphs
and their first derivatives on each line gives polynomially
many monotonicity pieces. On each piece the variation inside
$[-\delta,\delta]$ is at most $2\delta$.
With multiplier $e^{Q^{1.27}}$,
the exceptional volume in $(E,x_{\widehat i},y_{\widehat j},z)$
is $\le e^{-Q^{1.26}}$ in product Lebesgue measure. By Fubini
and Markov's inequality the set of base points where the lost
$z$-volume exceeds $e^{-Q^{1.25}}$ has Lebesgue measure at most
$\exp(-Q^{1.26}+Q^{1.25})$. The limsup is Lebesgue-null by
summation. On the regular coordinate patches the absolute
continuity in the proof of Lemma~\ref{pair:lemma} transfers this
null set to the pair law.
Outside the exceptional set,
$|\partial_E G-1|\le e^{Q^{1.27}}\delta=o(1)$. On the other hand,
differentiating in $E$ with the indicated variables fixed gives
\[
 \partial_E G=G_u T_A\pi_A\partial_E X_R
                  +G_v T_B\pi_B\partial_E Y_R .
\]
By \eqref{iq:co} and the bounds on the inverse charts, at least
one of $|G_u|,|G_v|$ is bounded below by $e^{-O(Q)}$. The
projections in this calculation are fixed throughout the
differentiation.

The total measure of $(j,\xi)$, using counting measure for $j$,
is $\ge S e^{-O(Q)}$. Select the first witness in a fixed
ordering. For each integer tuple the map $\xi\mapsto z$ is
a translation, so summing the exceptional losses over these
tuples costs $o(1)$. Integration over the bounded $z$ cube
therefore gives one $z$ with at least $S e^{-O(Q)}$ distinct
tuples with the same choice of derivative. If this is $G_v$,
use the semialgebraic conditions $|G-E|\le\delta$,
$|G_v|\ge e^{-C Q}$ on the box of size $e^{C Q}$. Decompose each regular chart into cells over $u$.
On each vertical interval $G_v$ has constant sign, so its
length is at most $2e^{C Q}\delta$. Taking the midpoint
of each interval and retaining each singleton gives graphs
from $P_a r$ to $P_b s$ to this accuracy and of total
semialgebraic complexity $e^{O(Q)}$. Each input and graph gives at most one
integer output by the Diophantine bound. Each $(r,s)$ has
at most $e^{O(Q)}$ lifts by the two time formulas above.
Thus at least
$S e^{-O(Q)}$ distinct integer inputs occur. If instead $|G_u|\ge e^{-CQ}$, interchange the orders,
using $1/c$ and increasing the constant in the time tolerance
by a factor at most $e^{O(Q)}$. \S\ref{iq:sec}
gives \eqref{iq:time} in the indicated common order.

\paragraph{Exact equality at one simultaneous scale.}
Apply Corollary~\ref{ir:selection} on successive blocks
$[Z,2Z]$ of logarithms starting with $Z=Q^{1.17}$ and doubling
until the last permissible block. Thus the last $\log S$ is
$\gtrsim Q^{1.22}$. Compare consecutive matrices in the same
frames, using $S$ for the smaller scale, so the next is at
most $S^4$. Let $D$ be a common denominator of their difference
and let $M$ be $D$ times this difference. By \eqref{iq:time},
\[
 |\det M|\le D^2\big(e^{O(Q)-H}+O(S^{4B_1-T_1})\big)=o(1),
\]
since the adapted frames have determinants of modulus one,
$D\le e^{O(Q)}$ and $Q=o(H)$. We take
$T_1>10(B_1+1)(2A+2)$. Thus $\det M=0$.

If $M\ne0$, let $U=\|M\|$ and take a nonzero column $w$ of $M$.
Applying the Diophantine bound to a nonzero row gives
$|M\nu_a|\ge e^{-O(Q)}U^{-A}$. Since $M\nu_a$ is parallel to $w$,
\[
 |P_b M\nu_a|=|M\nu_a|\frac{|P_b w|}{|w|}
 \ge e^{-O(Q)} U^{-2A-1}.
\]
This contradicts $|P_b M\nu_a|\le C D S^{-T_1}$ by \eqref{iq:time},
as $U\le e^{O(Q)}S^{4B_1}$. Hence the two consecutive matrices
coincide.

Thus $L$ is constant throughout this list at fixed $Q$. Its
height is $\le\exp(O(Q^{1.17}))$ by the first block. In the
last block \eqref{iq:time} gives
\[
   |(LC_A-C_B/2)\beta|\le
             \exp\big(O(Q)-c' Q^{1.22\cdot0.98}\big).
\]
Since $1.22\cdot0.98>1.17$, \eqref{fm:dc} after clearing
denominators forces $LC_A=C_B/2$. The kernels coincide,
contradicting the fixed separation of the two actual lines
and \eqref{is:approx}. This proves the proposition.
\end{proof}

\section{Equality of the active spaces and proof of the main theorem}\label{part:21}

In this final section we resolve the comparison of active spaces in arbitrary rank and deduce Theorem~\ref{thm:main}. We first establish a pole obstruction on shorter annuli (Proposition~\ref{irrpole:main}), rule out distinct active spaces at a common energy (Theorem~\ref{ix:main}) and apply Theorem~\ref{dens:loc} to conclude Anderson localization and~\eqref{intro:decay} at every fixed Diophantine frequency.

\subsection{A pole obstruction on shorter annuli}\label{irrpole:sec}

Here the phase direction can belong to any $W_x$ of
\S\ref{pair:sec}. We use the notation $H(t),W(t)$ and the
convention on quasimodes from \S\ref{pole:sec}. We will
only test the short quasimodes at one real phase. The size of the
list in the next statement replaces the power separation of the
radii in Proposition~\ref{pole:main}.

\begin{proposition}\label{irrpole:main}
Work at a sample $(x,E)$ of Theorem~\ref{jet:main} with a
polynomially bounded solution and $L(E)>0$. Use an interior
window and fixed growth bounds; take
\[
  0<a<\zeta<b<c_2<c_3<1,\qquad \zeta C_0<1,\qquad c_*>0 ,
\]
with $C_0$ from Corollary~\ref{ret:sharp}. The following is
impossible along a sequence of integers $R,S\to\infty$ and
positive numbers $P,H\to\infty$ with
\begin{equation}\label{irrpole:scales}
 \log R=o(P),\qquad P=o(H),\qquad H=o(\log S),\qquad
                         \log S=o(R^a).
\end{equation}
Allow the unit vector $u\in W_x$ and $|t_0|\le e^{-P}$ to vary.
\begin{enumerate}
\item At $t_0$ there is a whole-line quasimode $\psi$ supported
in $[S/2,3S]$ or its reflection, of residual $\le e^{-R^{c_3}}$
at energy $E$.
\item At $t_0$ every whole-line quasimode $v$ of residual
$\le e^{-R^a}$ at $E$ supported in $[k-R,k+R]$, $k\in\Z$,
$|k|\le S e^H$, has $k$ in a common list $\mathcal L$ of
cardinality $\exp(o(H))$. For each such $k,v$ one has either
\[
       |k|\le S e^{-H},\qquad\text{or}\qquad
       |k|\ge S e^{-H/3},\quad
                     \langle v,W(t_0)v\rangle\ge c_* .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We argue by contradiction. We give the proof when $\psi$ is
supported in $[S/2,3S]$. For the reflected interval we interchange
the two half-intervals. As in Proposition~\ref{pole:main} we shall
detect a pole on one half-interval and estimate the difference of
the two boundary functions on a contour enclosing this pole.
Here the error in the logarithmic lower bound for each boundary
mismatch has to be $o(N/\log N)$. We use the bound on
$\#\mathcal L$ in proving this estimate.

\paragraph{Scale hierarchy guide.}
We denote the relevant lengths and widths by
\[
\begin{aligned}
 U&= S e^{-H},& B&= S e^{-4H/5},&
 A&=\lfloor S e^{-H/2}\rfloor,& N&=\lceil S e^{H/2}\rceil,\\
 D_R&=e^{-R^b},& w&=e^{-B},&
 l&=\lfloor R^\zeta\rfloor,& l'&=\lfloor R^{\zeta/2}\rfloor .
\end{aligned}
\]
By \eqref{irrpole:scales} we have
\[
 l'\ll l\ll R\ll U\ll B\ll A\ll S\ll N,\qquad
 w\ll D_R\ll e^{-P},
\]
where successive ratios tend to zero. We use $l,l'$ for the
good centers, $U$ for the possible central sites, $A$ for the
inner cuts and $N$ for the outer cuts. The widths $D_R$ and
$w=e^{-B}$ correspond to the two successive pole estimates.
Indeed $\log R+\log(1+\#\mathcal L)+\log\log S=o(H)$, so each
successive ratio from $U$ up to $N$ dominates every fixed power
of $R$, $1+\#\mathcal L$ and $\log S$. Also $U$ exceeds every
fixed power of $R$. In particular $2N+10R<S e^H$ and
$10A<S e^{-H/3}$ for all sufficiently large scales.

\paragraph{Upper bound on a complex disk.}
At every integer $r\in[N,2N]$ we have
\begin{equation}\label{irrpole:upper}
 \log\|M_{[-r,r]}(x+zu,E)\|
     \le 2rL(E)-c N/\log N\qquad (|z|\le 2e^{-P}).
\end{equation}
Here and below constants may depend on the fixed sample bounds.
To prove this take a dyadic length $M\asymp N^{C_1}$ and the
corresponding tracking selection $f_M$ at $x$. Use
\eqref{jet:tail} with exponent $\nu$ and the ball estimates
\eqref{jet:ball}. Since $u\in W_x$, all positive order derivatives
of the formal series in this direction vanish. Taylor expansion
to order $\lfloor M^{\nu/2}\rfloor-1$ gives
\[
     |f_M(x+tu)-E|\le e^{-M^{\nu/3}}
                   \qquad (|t|\le N^{-C_2},\ t\in\R)
\]
for $C_2$ sufficiently large after $C_1$. In fact conversion to
directional derivatives costs at most $C_d^m$ at order $m$
and the Taylor remainder is bounded by
$C(C_d M^C N^{-C_2})^{\lfloor M^{\nu/2}\rfloor}$.
Take $C_1\nu/3>2$. The persistent growth test and
\eqref{jet:rough} give polynomial bounds for a solution at
$\pm r$ with unit data at zero, at the selection's energy.
Replacing the energy by $E$ changes the endpoint data by at most
$C e^{C N-M^{\nu/3}}$. By \eqref{jet:split} and
\eqref{jet:upper} on the two halves the subharmonic function
\[
       G(z)=(2r)^{-1}\log\|M_{[-r,r]}(x+zu,E)\|-L(E)
\]
is $\le-c_1$ on this real segment for some fixed $c_1>0$.

To extend this estimate to the complex disk, note first that
$G\le C$ on a fixed strip by complex propagation and
$G\le CN^{-c_2'}$ on the real axis by \eqref{jet:upper}. As in
\eqref{rul:upper}, the maximum principle on the two half-strips
implies $G\le C(N^{-c_2'}+|\operatorname{Im}z|)$ on a smaller
strip. Let $h_0=c_3'/\log N$ with $c_3'>0$ small. In the disk
of radius $8h_0$ the logarithmic potential
\[
      N^{C_2}\int_0^{N^{-C_2}}
                \log\frac{6h_0}{|z-s|}\dd s
\]
is continuous, harmonic off the segment, nonpositive on the
outer circle, at least $\log 2$ on $|z|\le 2h_0$ and bounded
above by $C'\log N$ everywhere by direct integration.
Add $c_1/(2C'\log N)$ times the potential to $G$ and apply
the maximum principle off the segment. With $c_3'$ sufficiently
small this gives $G\le-c_4'/\log N$ on $|z|\le 2h_0$.
Since $e^{-P}\log N=o(1)$ by \eqref{irrpole:scales}, this proves
\eqref{irrpole:upper} uniformly in the directions and radii.

\paragraph{The short test at nearby parameters.}
For $|z-t_0|\le 2D_R$ (real or complex) and $|E'-E|\le 2D_R$,
suppose a solution at $(x+zu,E')$ has Cauchy norm one at an
integer $k$ with $|k|\le 2N$ and norm at most two throughout
the integer sites of $[k-R,k+R]$. Then
\begin{equation}\label{irrpole:list}
      k\in\mathcal L,\qquad
                |k|\le U\quad\text{or}\quad |k|\ge S e^{-H/3}.
\end{equation}
In fact, $l^{C_0}=o(R)$, so Corollary~\ref{ret:sharp} provides
a good center of radius $l$ at a distance between $R/2$ and
$3R/4$ on either side of $k$ for the real parameters $t_0,E$.
Since $b>\zeta$, the perturbation of each transfer on these
blocks is $O(D_R e^{Cl})=o(1)$. Applying \eqref{jet:split}
to the perturbed transfers, we obtain a bound $Ce^{-cl}$ for
the Cauchy norms at both centers and throughout the adjacent
unit strips. Cut off smoothly on these strips. The norm of the
cutoff is bounded below by unit observability at $k$. If $v$
denotes the normalized cutoff, the commutator estimate and the
change of phase and energy give
\[
 \|(H(t_0)-E)v\|_2\le C(e^{-cl}+D_R)\le e^{-R^a},
\]
since $a<\zeta<b$. Its support is contained in $[k-R,k+R]$.
Thus item 2 at the single real parameter $t_0$ proves
\eqref{irrpole:list}.
In particular at any integer violating its conclusion and with
the full $R$ neighborhood available, each nonzero solution has
a step of length at most $R$ increasing its norm by more than
a factor of two.

\paragraph{Boundary lines and the central gap.}
Choose integers $a_+,a_-\in[3A,4A]$ and $r\in[N,2N]$.
At each of $a_+,-a_-,r,-r$ require a good center of radius
$l$ and good centers of radius $l'$ at every integer within
$4R$, all at $t_0,E$. As in \S\ref{pole:sec} the fraction
failing is $o(1)$ by Corollary~\ref{ret:sharp}, since
$R(e^{-c(l')^\sigma}+C l^{C'} A^{-\kappa_1})=o(1)$
for its fixed positive exponents. Hence the same $r$ works
at both ends. At each such cut use real separated boundary
lines giving inward gain $\ge e^{cl}$ through distance $l$,
allowing independent choices on opposite sides of a cut.
They can be chosen at $t_0,E$ from three fixed transverse lines,
by the lower bound on the inward transfer norm from the full
block and the opposite half upper bound. At most one line can
have gain below the required threshold for $c$ small enough.
Keep these lines fixed. The shorter gains and the inward gains
persist in the real parameter windows $|t-t_0|,|E'-E|\le 2D_R$.
Every solution satisfying the end condition then has an
increasing step of length at most $4R$ with gain greater than
two at each site within $2R$ of that end. Indeed within
$2l'+2$ of the end compare the inward gain with $e^{O(l')}$
and farther in use the radius-$l'$ splitting estimate.

Use the intervals
\[
 I_+=[0,a_+],\quad I_-=[-a_-,0],\quad
 J=[a_+,r],\quad J_+=[0,r],\quad J_-=[-r,0].
\]
For a normalized eigenfunction in the real windows on $J_\pm$
with any real separated condition at zero, the Cauchy norms
throughout $A\le |s|\le 6A$ on that side are $O(e^{-c A/R})$.
On $J$ the same holds on $[a_+,6A]$. Indeed
\eqref{irrpole:list} excludes every site in $2U\le |k|\le10A$.
Follow increasing steps there, using also the end gains just
proved. There are no repetitions and the distance to leave the
strip from the indicated starting points is at least $c A$.
Use the uniform upper bound on Cauchy norms from unit
observability and normalization. Likewise on either $I_\pm$
a solution satisfying its outer condition and normalized to
integer maximum one must attain this maximum at $|k|\le 2U+O(R)$.
Its norm at zero is at least $e^{-C U}$ by bounded propagation.

Given any $|t_1-t_0|\le D_R/2$, use these last two solutions at
$t_1,E$ to choose a common real line $d$ at zero making an
angle bounded below with both lines of Cauchy data. Take one
of three fixed pairwise transverse lines. Use $d$ on
$I_\pm,J_\pm$. Comparing either solution with an eigenfunction
on its $I_\pm$ of energy in the real window, both with integer
maximum one, the Wronskian vanishes at the outer end and has
modulus $\ge c e^{-C U}$ at zero. Its change is at most $C A$
times the energy difference by integration. Thus at $t_1$ the
distance from $E$ to either spectrum is at least
$\min\{2D_R,c A^{-1}e^{-CU}\}$. Since $\log A+R^b=o(U)$ and
$B/U\to\infty$, the change $O(w)$ of the potential for
$|t-t_1|\le5w$ is negligible compared with this lower bound.
By the min-max principle,
\begin{equation}\label{irrpole:gap}
 \dist(E,\sigma(H_{I_\pm}(t)))\ge e^{-C' U}
                         \qquad (|t-t_1|\le5w).
\end{equation}
Only the line at zero depends on $t_1$. The problem on $J$
was chosen before fixing this parameter.

\paragraph{Positive crossings.}
We claim \eqref{pole:compression} with $c_0=c_*/2$ on
\[
\begin{aligned}
 I&=J,      &\Delta&=D_R,& |t-t_0|&\le 2D_R,\\
 I&=J_\pm, &\Delta&=w,  & |t-t_1|&\le 5w.
\end{aligned}
\]
Thus the compression of $W(t)$ to energies within $\Delta$ of
$E$ is at least $c_0$ times the spectral projection, in each
case for real $t$. To check this on $J_\pm$, cut a normalized
eigenfunction off at $\pm 2A$, retaining the part toward zero.
The result belongs to the domain on $I_\pm$, with residual
$O(e^{-c A/R})$ at the eigenvalue by annular decay.
By \eqref{irrpole:gap} its norm is $O(e^{-c A/R+C'U})$.
Discard this central part. On $J$ discard the part up to $5A$
using the same annular decay. At the outer ends $\pm r$ the
inward gains give bounds $O(e^{-cl})$ in the boundary strips.
At good centers of radius $l$ away from the ends the same
bounds hold by splitting. Take such centers with spacing between
$R/5$ and $R/2$ on the remaining parts, leaving at most $R/2$
to the cuts at the ends. This is possible by the good-site
estimate on every interval of length $R/20$. They can be fixed
at $t_0,E$ since the gains persist. These bounds extend to any
unit vector in the spectral subspace at a cost $O(\sqrt N)$ by
Cauchy--Schwarz. There are $O(N)$ labels in a fixed bounded
window by Dirichlet comparison and the finite codimension of the
separated boundary restrictions.

Use smooth cutoffs with disjoint supports on the resulting
pieces, dropping strips of bounded width at the cuts. Their
squared norms sum to $1-o(1)$ and the discarded part has
norm $o(1)$. Each piece extended by zero belongs to the
whole-line domain and its absolute residual at $t_0,E$
is at most $C(D_R+\sqrt N e^{-cl})$ by the commutator formula,
the spectral theorem and bounded perturbation from $t$ to $t_0$.
There are $O(N)$ pieces, so those of norm below $N^{-2}$ have
total squared norm $O(N^{-3})$. For any remaining piece the
residual after normalization is at most
\[
 C N^2(D_R+\sqrt N e^{-cl})\le e^{-R^a},
\]
since $\log N=o(R^a)$ and $a<\zeta<b$. Each piece is supported
in some $[k-R,k+R]$ with $U<|k|\le S e^H$. Hence item 2 gives a
lower bound $c_*$ for the expectation of $W(t_0)$ on its
normalization. The supports are disjoint and $W(t_0)$ is a
multiplication operator. Summing with weights equal to the
squared norms and using $\|W(t)-W(t_0)\|=o(1)$, we obtain
$c_*(1-o(1))-o(1)\ge c_0$, as desired.

We can now use the local probe estimate
\eqref{pole:complex}--\eqref{pole:overlap}. Its proof applies to the same separated boundary conditions.
It uses \eqref{pole:compression} on $|t-t_c|\le c_4\Delta$,
the $O(N)$ bound on the number of levels and the analyticity
of the potential with uniform bounds on a fixed strip.
In particular, for $R_I(z)=(H_I(z)-E)^{-1}$ we have
$\|R_I(t+iy)\|\le C/|y|$ for $0<|y|\le c_4\Delta$.
A unit trial at $t_c$ with residual $\le\eta$ and overlap
$a_0\ge N^{-C}$ with $\psi$ gives a crossing within
$c_4\Delta/2$ of $t_c$ with overlap $\ge c a_0/\sqrt N$,
provided $\eta/\Delta$ decays faster than every power of $N^{-1}$.
For $J$ take $\Delta=D_R$ and for $J_+$ take $\Delta=w$.
The two error ratios are
\[
 e^{-R^{c_2}}/D_R=e^{-R^{c_2}+R^b},\qquad w^2/w=e^{-B}.
\]
Both meet this requirement since $\log N=o(R^a)$,
$a<b<c_2$ and $\log N=o(B)$.

Apply this first to $J$ at $t_c=t_0$ with $v=\psi$,
$\eta=e^{-R^{c_2}}$. The resulting pole $t_1$ has a normalized
eigenfunction with overlap $\ge c N^{-1/2}$. Now choose the
common line at zero using this $t_1$. Cut the eigenfunction
off at $5A$ (dropping the inner part) and extend by zero to
$J_+$. Its norm is $1-o(1)$ and the overlap is unchanged
before normalization. Its residual is $O(e^{-c A/R})$,
which is $o(w^2)$. Use this normalized trial on $J_+$ at
$t_c=t_1$ with $\eta=w^2$. We obtain a pole $t_2$ with
$|t_2-t_1|\le c_4 w/2$ and a normalized eigenfunction
$\varphi$ satisfying
\begin{equation}\label{irrpole:visible}
 |\langle\psi,\varphi\rangle|\ge c N^{-1},\qquad
                   \|Y_\varphi(0)\|\ge e^{-C S}.
\end{equation}
In fact, propagation from zero to $[S/2,3S]$ and Cauchy--Schwarz
give $cN^{-1}\le|\langle\psi,\varphi\rangle|
\le C\sqrt S e^{CS}\|Y_\varphi(0)\|$. The second inequality
in \eqref{irrpole:visible} follows since $\log N=o(S)$.

\paragraph{Growth on the final contour.}
Use a rectangle about $t_1$ of imaginary heights
$\pm c_4 w/2$, choosing both vertical sides at real distances
between $c_4 w$ and $2c_4 w$ on either side. For $\Delta=w$,
the real spectral exclusion used in the local probe argument costs
$O(N\cdot w/N^2)=o(w)$ for the two halves together. Thus we can
choose the sides simultaneously for both half problems so that
\begin{equation}\label{irrpole:resolvent}
      \|R_{J_\pm}(z)\|\le C N^2/w\le e^{2B}
                  \qquad\text{on the boundary}.
\end{equation}
All poles in the rectangle are real. We need a transfer lower
bound with error $o(N/\log N)$ even though $B$ can exceed each
fixed sublinear power of $N$.

Work in either half with the coordinate directed toward its outer
endpoint and start with unit datum on the line $d$ at zero.
We set $L_0=1+\#\mathcal L$ and
\[
                      D=\lceil 100 B R^2 L_0\rceil .
\]
Notice that
\[
 \frac{D(L_0+R+1)\log N}{N}
 \le C e^{-13H/10} R^2 L_0(L_0+R+1)\log N=o(1).
\]
We claim that at every integer at distance at least $2D$ from
the outer end there is a step of length at most $D$ increasing
the norm of this solution by a factor greater than two.
Otherwise all available integer data within distance $D$ of
the chosen site have norm at most twice the norm there.
On the outer side between distances $D/4$ and $3D/4$ there is
an interval of length at least $10 B R^2$ free of listed sites,
by cutting at the at most $L_0-1$ such sites. Use the same
construction on the inner side if the site is at distance
at least $D$ from zero. On each free interval the short test
\eqref{irrpole:list} applies at the complex parameter $z$ of
the boundary. Starting at an integer near its midpoint, use
strictly increasing steps of length at most $R$ until leaving
the interval. The full $R$ neighborhoods stay within the
region of the assumed bound during this procedure. There
are at least $c B R$ steps. Hence the Cauchy norm on the
unit strip at the midpoint is at most $C e^{-c B R}$ times
the norm at the chosen site.

Cut the solution off at the indicated midpoints, retaining the
condition at zero unchanged if the inner side was omitted.
The result belongs to the half-interval domain and its norm
is at least a constant times the norm at the chosen site by unit
observability, valid also for these small complex perturbations
by compactness. Its residual at $z,E$ is at most $C e^{-c B R}$
times that same norm by the commutator formula, contradicting
\eqref{irrpole:resolvent}. This proves the increasing step claim.

Choose a large fixed integer $m$ and put $\ell=\lceil R^m\rceil$
with $\ell^{-\sigma}+\ell^{-1}=o(1/\log N)$, decreasing
$\sigma>0$ to a common saving in \eqref{goodstep} and
Corollary~\ref{ret:sharp}. By that corollary the number of
bad centers at radius $\ell$ in each half is $O(N/\ell^2)$,
since $N$ exceeds every fixed power of $R$. Good centers for
the real phase $x+(\operatorname{Re}z)u$ still give an increasing
step of length $\ell$ with gain at least
$\exp(\ell(L(E)-C\ell^{-\sigma}))$ at $z$. The transfer
change is $O(e^{C\ell} w)=o(1)$ by $B\gg\ell$.
Follow increasing steps until within $2D$ of the outer end.
Prefer these good steps where both endpoints are available.
Otherwise, off the list, use the short steps from
\eqref{irrpole:list} where the full $R$ neighborhood is
available. On the list or within $R$ of zero use the steps
of length at most $D$. No site repeats. Thus the total length
spent outside the good steps is at most
\[
 C R(N/\ell^2+\ell+1)+D(L_0+R+1)=o(N/\log N),
\]
taking $m$ large enough. Here the possible $\ell$ sites
near zero were included in the first term when a short step
was used. Therefore the Cauchy norm reached is at least
$\exp(r L(E)-o(N/\log N))$.

Let $A_\pm(z), B_\pm(z)$ be the boundary mismatches for unit
datum $d$ and the oriented perpendicular datum at zero as in
\eqref{pole:identity}. Subtract from the solution a smooth
lift of its outer boundary mismatch supported on the boundary
unit interval, with $H^2$ norm bounded by $C|A_\pm(z)|$.
Such a lift is obtained by prescribing endpoint Cauchy data
normal to the outer line. The remainder satisfies both boundary
conditions, so \eqref{irrpole:resolvent} bounds the full solution
in $L^2$ by $C(1+e^{2B})|A_\pm(z)|$. By unit observability at
the point reached and $B=o(N/\log N)$ this yields
\[
                \log|A_\pm(z)|\ge r L(E)-o(N/\log N).
\]

Let $\Gamma$ be the positively oriented boundary of the final
rectangle and let $r_\pm=B_\pm/A_\pm$. Since $|z|\le2e^{-P}$
on $\Gamma$, by \eqref{pole:identity}, \eqref{irrpole:upper}
and the last two lower bounds we have
\[
 \sup_\Gamma|r_+-r_-|
 \le \exp\big(-cN/\log N+o(N/\log N)\big).
\]
On the other hand, by \eqref{pole:oriented} the residues of
$r_+$ and $-r_-$ are positive, so coincident poles contribute
with the same sign. By \eqref{irrpole:visible} and the uniform
upper bound on the velocities, the pole at $t_2$ contributes at
least $e^{-CS}$. Applying the residue theorem, we obtain
\[
 e^{-CS}\le \left|\frac{1}{2\pi i}\int_\Gamma
 (r_+(z)-r_-(z))\dd z\right|\le Cw e^{-c'N/\log N}.
\]
This is impossible since $N/(S\log N)\to\infty$.
\end{proof}

\subsection{Third levels tangent to the second mark}\label{irrtangent:sec}

We give a classification at a frozen crossing which also counts
all short quasimodes with positive velocity. We use the two marks
of Section~\ref{rev:sec}, allowing
the directions and projected patches to change with the scale.
In particular
\begin{equation}\label{irrtangent:variables}
\begin{gathered}
 Y=x+j\omega+t_*u=s+\tau u,\qquad s\perp u,\quad
 p=-j\omega,\qquad v=(k-j)\omega,\qquad Z=Y+v,\\
 f(Y)=g(Y+p),\qquad
 f=f_0\circ\pi_f,\quad g=g_0\circ\pi_g,\quad
 |u|=1,\quad \pi_g u=0,\quad \partial_u f\ge8c_*>0 .
\end{gathered}
\end{equation}
All phases and displacements have bounded local lifts.
The quantities $t_*,u$ here refer to the frozen crossing.
Let $S\le j\le 2S$, $|k|\le S e^H$, where
\[
     Q^{1.16}\le\log S\le Q^{1.24},\qquad H=Q^{1.10},
     \qquad R\asymp Q^B .
\]
It suffices that $H=o(\log S)$ for this subsection. Let $a$ be the
exponent in the short test, with $R^a/Q^{1.34}\to\infty$.
Allow $e^{O(Q)}$ predetermined patch and direction choices,
with regular semialgebraic labels of complexity $e^{O(Q)}$.
Use the hypotheses below on patches with margin $e^{-O(Q)}$.
Both labels have $C^2$ bounds $e^{O(Q)}$. The surjection
$\pi_f$ has norm and a right inverse norm $\le e^{O(Q)}$.
The differential of $(f,\nabla f)$ restricted to
$(\ker\pi_f)^\perp$ has least singular value $\ge e^{-O(Q)}$,
as follows in particular from the active border bound.
For each $j$ and patch the crossing graph $\tau=\tau_j(s)$
is regular by the slope assumption. We assume the following
time separation estimate for each patch. Off $s$ measure
$\le e^{O(Q)}S^{-10}$, each interval of length $S^{-C_1}$
contains at most $e^{O(Q)}$ of these crossing times, counted
with multiplicity, for a fixed $C_1\ge1$.

Use the true Dirichlet problem on $[-R,R]$ at phase $Z$
and its regular algebraic level approximations $b$ with error
through order two $\le e^{-R^2}$ as in the proof of
Theorem~\ref{cur:thm:incidence}.
Include the levels from the common lower spectral bound through
a fixed upper edge beyond the energy window with margin.
The number and complexity of the approximations are polynomial
in $R$. At a crossing we use the convention
\begin{equation}\label{irrtangent:near}
 \delta=e^{-Q^{1.30}},\qquad
 \text{a nearby label satisfies}\qquad
                  |b(Z)-f(Y)|\le\delta .
\end{equation}

\begin{lemma}\label{irrtangent:main}
Fix any sufficiently large $K>0$ and set
$K_1=K+C_1+100$. There is a fixed $c>0$ such that outside
a set of $x$ of measure $\le S^{-c}$ we can remove at most
$S^{1-c}$ indices $j$. For every remaining crossing and every
$k$ as above with at least one nearby label, use the following
cases in order.
\begin{enumerate}
\item Some nearby label satisfies
\begin{equation}\label{irrtangent:trans}
             |\partial_u b(Z)-\partial_u f(Y)|\ge S^{-K_1}.
\end{equation}
\item If no nearby label satisfies \eqref{irrtangent:trans},
then every nearby label satisfies
\begin{equation}\label{irrtangent:match}
 |\nabla b(Z)-\nabla f(Y)|+
             \|D^2 b(Z)-D^2 f(Y)\|\le S^{-K}.
\end{equation}
In this second alternative $\pi_f v$ belongs to a predetermined
union of $e^{O(Q)}$ balls of radius $e^{O(Q)} S^{-K}$ for
the given projection. Moreover every unit Dirichlet trial on
$[-R,R]$ at $Z$ with residual $\le\delta^2$ at $f(Y)$ has
expectation of $\partial_u V$ at least $4c_*$.
\end{enumerate}
The removals work simultaneously for the indicated families.
\end{lemma}

\begin{proof}
We need only consider the case in which
\eqref{irrtangent:trans} fails for every nearby label. Let
$h(s,\tau,v)=b(Y+v)-f(Y)$. We have $|h|\le\delta$ and
$|h_\tau|<S^{-K_1}$ at a crossing, where the partial derivative
is taken before substituting $\tau=\tau_j(s)$. Differentiation
on the crossing graph will give the tangential estimates. To
recover the remaining second derivative and to control the
off-diagonal matrix elements, we first estimate the number of
crossings at which one of the following inequalities holds.
\begin{align}
  |h_{\tau\tau}|&>S^{-K-8}, \label{irrtangent:second}\\
  |\partial_u^2\widetilde b(Z)|&> S^{C_1+5}
           \quad\text{for some algebraic level in the full
           bounded range}.\label{irrtangent:other}
\end{align}
Here $\widetilde b$ need not be a nearby label. In
\eqref{irrtangent:other} we restrict the first derivative of
$\widetilde b$ to a fixed bounded range containing the true
gradient bound from min--max with a margin of one. This
includes all approximants following the indicated true levels.

\paragraph{Counting the two events.}
For either event the multiplicity in $j$ at fixed $(s,v)$
is $e^{O(Q)}$ after the time exclusion. For
\eqref{irrtangent:second}, slice $h_\tau$ along the $\tau$
line. Its small-value range $[-S^{-K_1},S^{-K_1}]$ where
the derivative has magnitude $>S^{-K-8}$ occupies at most
$e^{O(Q)}$ intervals and points of total length
$\le e^{O(Q)} S^{-K_1+K+8}$. This follows by subdividing into
intervals of monotonicity and integrating on them. For
\eqref{irrtangent:other} apply the same argument to the bounded
range of $\partial_u\widetilde b$ with derivative threshold
$S^{C_1+5}$, obtaining total length $\le e^{O(Q)}S^{-C_1-5}$.
These bounds are smaller than the separation length.
The restrictions to lines use local regular implicit roots
on overlapping boxes, so a line lying in a decomposition face
also satisfies the bounds. The time hypothesis gives the asserted
multiplicity even with all label choices.

For fixed $s$ the possible $v$'s in either count lie in a
semialgebraic set of complexity $e^{O(Q)}$ and volume
$\le e^{O(Q)} S^{-K_1}$. To see this keep $z=Y+v$ fixed and
solve
\[
                     f(s+\tau' u)=b(z)
\]
by a change $|\tau'-\tau|\le C\delta$, moving only in the
source patch. The slope bound and the patch margin allow this
change. At the new point
$|\partial_u f(s+\tau'u)-\partial_u b(z)|\le2S^{-K_1}$.
The map
\[
               z\longmapsto v'=z-s-\tau'(s,z)u
\]
has Jacobian determinant
\[
             1-\frac{\partial_u b(z)}{\partial_u f(s+\tau' u)} .
\]
Its absolute value is $O(S^{-K_1})$ on the indicated set.
Take the image of this set on all regular branches in bounded
lifts. By the area bound its volume is at most
$e^{O(Q)} S^{-K_1}$, since the number of branches and their
complexity are $e^{O(Q)}$. The same estimate holds after
thickening by $C\delta$ to cover $v$, by the semialgebraic
boundary bound preceding \eqref{fm:sliding}. Neither $p$ nor
the index $j$ is imposed in defining this envelope.

The grid argument giving \eqref{cur:inc:disc} applies with
$e^{O(Q)}$ in place of $R^C$. Indeed the number of boundary
cubes depends polynomially on the complexity and $Q=o(\log S)$.
The same dependence holds for slicing the regular implicit
graphs, as explained after Theorem~\ref{rul:theorem}.
Use \eqref{cur:inc:disc} for $v=(k-j)\omega$ at scale
$N_0=\lceil 4 S e^H\rceil$, with the multiplicity just proved.
The cost integrated in $s$ is at most
\[
       e^{O(Q)} N_0\big(S^{-K_1}+N_0^{-c'}\big)
\]
for a fixed $c'>0$, as in \eqref{ph:discard}. For the exceptional
$s$ of the time separation count just the $O(S)$ possible
crossing indices. In converting to a count integrated in $x$
for each $j$, the $s$ variables are the translated transverse
coordinates of $x$ and the coordinate along $u$ has bounded
range. Summing over patches and directions preserves a fixed
power saving over $S$ because $H+Q=o(\log S)$.

\paragraph{Tangential derivatives.}
Restrict first $h$ to $\tau=\tau_j(s)$ for each pair $j,k$.
By Lemma~\ref{jet:small} with multiplier $S^{16}$ the derivative
in $s$ has norm $\le C S^{16}\delta$ at the observations
under consideration, off $s$ measure $\le e^{O(Q)}S^{-10}$
after summing over the pairs. Use orthonormal coordinates in
$u^\perp$ for this slicing. The graph derivative satisfies
$\|D_s\tau_j\|\le e^{O(Q)}$ by the slope margin in
\eqref{irrtangent:variables}. Consequently
\[
 |\nabla b(Z)-\nabla f(Y)|\le S^{-K_1+2},
\]
using $|h_\tau|< S^{-K_1}$ to recover the missing component.
Apply the same slicing to each component of this gradient
difference on the original crossing at threshold $S^{-K_1+2}$.
We write $T=I_{u^\perp}+u D_s\tau_j$ with $I_{u^\perp}$ the inclusion
and set $D_2=D^2 b(Z)-D^2 f(Y)$. After the same type of exclusion,
\[
                 \|D_2 T\|\le C S^{-K_1+18}.
\]
For any unit vector $w$ we can write $w=T w_{u^\perp}+tu$ with
$|t|\le e^{O(Q)}$. Applying this decomposition to both arguments
of the symmetric bilinear form $D_2$ and using the exclusion of
\eqref{irrtangent:second}, we obtain
\[
 \|D_2\|\le e^{O(Q)}\big(\|D_2T\|+|u^{\mathsf T}D_2u|\big)
 \le e^{O(Q)}(S^{-K_1+18}+S^{-K-8}).
\]
As $Q=o(\log S)$ and $K_1=K+C_1+100$, this proves
\eqref{irrtangent:match} together with the gradient estimate.
The integrated number of indices discarded in the preceding
estimates is at most $S^{1-2c}$ for some $c>0$. By Markov's
inequality, outside a set of $x$ of measure at most $S^{-c}$
we have discarded at most $S^{1-c}$ indices.

\paragraph{Displacements and the sign.}
For completeness allow independent variables $X,Z$ for $f,b$
in \eqref{irrtangent:near} and \eqref{irrtangent:match}.
With $U_f=(f,\nabla f)$ and $U_b=(b,\nabla b)$ we have
$|U_f(X)-U_b(Z)|+\|DU_f(X)-DU_b(Z)\|\le C S^{-K}$.
Select bounded semialgebraic witnesses over a coordinate of
$\pi_f(Z-X)$ as in Lemma~\ref{pc:chart}. Along a smooth
piece parametrized by this coordinate, writing $w=U_f(X)-U_b(Z)$,
\[
 1\le |\pi_f(Z'-X')|
     \le e^{O(Q)}\big(|w'|+ S^{-K}|Z'|\big).
\]
Indeed $DU_f$ vanishes on $\ker\pi_f$ and is bounded below
on its orthogonal complement. Integration on the $e^{O(Q)}$
monotonicity pieces and multiplication of the coordinate covers
give the asserted balls. This test uses no integer translations.

It remains to verify the sign for a general unit trial $\varphi$.
Let $P_{\rm band}$ be the spectral projection onto the interval
of radius $\delta/2$ about $f(Y)$. By the residual assumption,
$\|(1-P_{\rm band})\varphi\|\le2\delta$. Every eigenvalue in the
band has a nearby approximant. Thus by \eqref{irrtangent:match}
and the Feynman--Hellmann formula the diagonal entries of
$\partial_u V$ in the eigenbasis of the band are at least
$8c_*-o(1)$. To bound the other entries, we use the exclusion
of \eqref{irrtangent:other} for \emph{all} the lower levels.
Their second directional derivatives are bounded in modulus
by $2S^{C_1+5}$ by the approximation through order two. Since
the gap between two levels in the band is at most $\delta$,
\eqref{pole:off} bounds each squared off-diagonal entry by
$C\delta R S^{C_1+5}$. Hence the norm of the off-diagonal part
is at most
\[
 CR(\delta R S^{C_1+5})^{1/2}=o(1),
\]
where we used $\log S\le Q^{1.24}$ and $\delta=e^{-Q^{1.30}}$.
The contribution from the discarded component is $O(\delta)$ by
boundedness of $\partial_u V$. This proves
$\langle\varphi,(\partial_u V)\varphi\rangle\ge4c_*$ for all
sufficiently large $Q$.
\end{proof}

\paragraph{Use at an actual crossing.}
Suppose a whole-line trial supported in $[k-R,k+R]$ has
residual $\le e^{-R^a}$ at an energy within $e^{-Q^{1.32}}$
of $f(Y)$, with phase after translation to its center within
$e^{-Q^{1.32}}$ of $Z$. Allow also a unit direction differing
from $u$ by at most $e^{-Q^{1.32}}$. On translation to
$[-R,R]$ the same trial belongs to the Dirichlet domain and
has residual at most $e^{-R^a}+C e^{-Q^{1.32}}\le\delta^2$
at $Z,f(Y)$ by boundedness of the phase derivatives of the
potential. Its derivative expectation changes by $o(1)$ in
the two directions and phases. There is a nearby algebraic
label by the spectral theorem. Thus Lemma~\ref{irrtangent:main}
applies at the frozen crossing and the second alternative gives
expectation $\ge c_*$ at the actual one. This argument allows
a transverse displacement of the phase and uses no bound on
the variation of individual eigenvalue derivatives between
the two phases.

\subsection{Excluding distinct active spaces at a common energy}
\label{ix:sec}

\begin{theorem}\label{ix:main}
Almost every pair of \S\ref{iq:sec} satisfies $V_x=V_y$.
\end{theorem}

\begin{proof}
Suppose that $V_x\ne V_y$ on a set of pairs of positive measure.
We use the common scales of \S\ref{iq:sec} for all these
pairs, including those for which one or both projected spaces
are exact. Interchanging the
two samples if necessary, we may assume that
$q=\dim V_x\le r=\dim V_y$. By Proposition~\ref{ia:main} we have
$r\ge2$. Since the spaces are distinct, $q<d$ and
$V_y\not\subset V_x$. It follows from Lemma~\ref{pair:lemma}
that $v_y\notin V_x$ almost surely on this set.

We shall produce a sequence of crossings satisfying both
conditions of Proposition~\ref{irrpole:main}. The direction of
the crossing must belong to the actual space $W_x$. Since
$v_y$ has a nonzero projection onto $W_x$, we can project a
signed coordinate vector onto $W_x$ and normalize to obtain a
unit vector $u'$ with $v_y\cdot u'>10c_*>0$. By countable
exhaustion we fix positive lower bounds on the projection length
and on the active bordered determinants in Theorem~\ref{ic:main}
in orthonormal coordinates, together with the fixed jet bounds.

\paragraph{Scale hierarchy guide.}
At the common scales of \S\ref{iq:sec}, take
$R_0\asymp Q^{B_0}$ as in Proposition~\ref{is:count} and dyadic
$R\asymp Q^B$ with $B>B_0$ sufficiently large. We use $R_0$
to test returns at the original phase and $R$ to test the
quasimodes at the crossing. Choose the exponents of
Proposition~\ref{irrpole:main} with $c_3$ smaller than the
residual exponent for the good cuts of Lemma~\ref{jet:thin}. Here $a$ is
the short-test exponent of Proposition~\ref{irrpole:main},
independent of the packing parameter in the proof of Proposition~\ref{is:count}.
Keep $b_0,B_0$ fixed as in \eqref{is:tests}. Take $B$
large enough that $R^a\gg R_0^2+Q^{10}$ and
$R^{\nu/2}\gg Q^{10}$ for a common tracking exponent $\nu$.
Require also $B\nu/3>B_0 b_0+1$ for the return test at the
original phase, where $b_0$ is from \eqref{is:tests}.
We set
\[
 H=Q^{1.10},\qquad P_0=Q^{1.04},\qquad
 \log S\asymp Q^{6/5},\qquad N_0=\lceil 4S e^H\rceil .
\]
Thus
\[
 \log R\ll P_0\ll H\ll\log S\ll R^a ,
\]
with each ratio tending to zero. The parameter $P_0$ controls
the displacement, $H$ the width of the annulus in logarithmic
coordinates and $S$ the location of the second mark. In
\eqref{irrpole:scales} we take $P=P_0$, reserving $P$ here for
the space-time projection. We give the finite list of choices of
$S$ below.

\paragraph{Approximation on the two patches.}
Use data $C_g,\lambda_g,\nu_g,\pi_g,T_g$ of \eqref{iq:co}
at $x$ and the corresponding data with subscript $f$ at $y$,
writing $P_g,P_f$ for the two output projections.
We write $\pi=\pi_g$. Project the same signed vector on
$\ker\pi$ and normalize to get $u$, so
$|u-u'|\le C e^{-Q^{4/3}}$. On patches of inverse-power size
in $R$ around $y,x$, respectively, replace the actual tracking
labels $f_R,g_R$ at length $R$ by
\[
         f=f_0\circ\pi_f,\qquad g=g_0\circ\pi .
\]
These are predetermined families of size and complexity
$e^{O(Q)}$, with error in $C^2$ at most $e^{-Q^{1.33}}$.
To estimate the projection error, proceed as follows.
For the Taylor polynomial through order
$J=\lfloor R^{\nu/2}\rfloor$ at either mark, use \eqref{jet:tail}
to replace the derivatives by the formal ones. Its error through
two derivatives on a ball of radius $R^{-C}$ is at most
$e^{-R^\nu/3}$ and by \eqref{jet:ball} the remainder is at most
$R^{-J/2}$ for large $C$. The formal polynomial is constant in
the true kernel. Its derivatives through order three have
bounds $R^{C'}$ on twice the ball by the same coefficient
bounds and a geometric sum. Hence shifting the argument along
the approximating kernel inside this ball changes it through
order two by at most $R^{C'} e^{-Q^{4/3}}$. Freeze the kernel
coordinate on an inverse-power grid in an orthonormal splitting,
as in Section~\ref{rev:sec}. The same estimates hold if either
projection error vanishes. We use overlapping smaller patches
with margins. The gradient and border bounds
persist there including $\partial_u f\ge8c_*$, by the third
derivative bounds and the approximations.

For every hit
\begin{equation}\label{ix:hit}
      S\le j\le 2S,\qquad
        \dist(x+j\omega,y)\le c' e^{-P_0}
\end{equation}
with sufficiently small fixed $c'>0$, solve the two equations
\[
      f_R(x+j\omega+t_0 u')=E,\qquad
      f(x+j\omega+t_* u)=g(x)
\]
as follows. At $t=0$ the errors in these two equations are bounded
by $C c'e^{-P_0}+O(e^{-Q^{1.33}})$ by the tracking estimates.
The derivatives in $t$ are at least $7c_*$ on $|t|\le e^{-P_0}$
for large $Q$. Thus for $c'$ sufficiently small both equations
have a solution there. The differences of the two sides of the
first and second equations agree up to $O(e^{-Q^{1.33}})$ on
this interval, so $|t_*-t_0|\le C e^{-Q^{1.33}}$.

At $t_0$ the growth test for $f_R$ and the cutoff of
Lemma~\ref{jet:thin} give a quasimode of residual at most
$e^{-R^{c_3}}$ supported in $[j-R,j+R]\subset[S/2,3S]$.
This verifies item 1 of Proposition~\ref{irrpole:main}. At $t_*$
we have the crossing in \eqref{irrtangent:variables}. Its phase at
any test site $k$, its energy and its direction differ from the
actual ones by at most $e^{-Q^{1.32}}$. Hence the last paragraph
of \S\ref{irrtangent:sec} applies to every short quasimode
at $t_0$. We use this comparison to verify item 2.

\paragraph{Counting at the frozen crossing.}
We write $p=P(-j,l')$, $v=P(k-j,l)$ in bounded lifts.
Use $\alpha,\beta_0,\beta,N$ as in Section~\ref{rev:sec}. Thus
$\alpha=\nabla f(Y)$, $\beta_0=\nabla g_0(\pi(Y+p))$,
$\beta=\pi^{\mathsf T}\beta_0$, $N=\beta-\alpha$ and $\nu_*=(1,\omega)^{\mathsf T}$. For fixed $s$ in
\eqref{irrtangent:variables} the times $\tau_j(s)$ satisfy
the time separation hypothesis there. Indeed the fixed jet and border bounds give a uniform
bound on the Hessian of $g_0$ and on the inverse of its border
on smaller patches. By Lemma~\ref{rev:chart} the normal map
$\mathcal N_\alpha$ has a minor containing the value row with
uniformly bounded inverse. Since $\|D^3g_0\|\le R^C$, the
corresponding map is bi-Lipschitz on inverse-power balls.
We subdivide the patches accordingly.
If two times differ by $\le S^{-C_1}$, their $s$ derivatives
differ by $\le S^{16-C_1}$ outside $s$ measure
$e^{O(Q)} S^{-10}$ after summing over all pairs, by
Lemma~\ref{jet:small}. The value row and the remaining rows of
the normal map then determine the projected shifts $\pi p$ up to
$S^{17-C_1}$, absorbing the factors $e^{O(Q)}$. Take
$C_1>C_2+20$, where $C_2$ is the exponent in
\S\ref{iq:sec}. By \eqref{iq:co} and the uniqueness
estimate following it, an interval of length $S^{-C_1}$ determines
the integer output $C_g(-j,l')$. There are at most $e^{O(Q)}$
possible lifts for that output. This proves the time separation
estimate.

We apply Lemma~\ref{irrtangent:main} with $K>C_2+10$ sufficiently
large, using the approximants to the true ordered levels on the
boxes with margin. In the exclusions we may use all regular
branches satisfying the indicated bounds. If every nearby label
fails \eqref{irrtangent:trans}, the lemma gives the required sign.
Moreover, each ball for $\pi_f v$ in the second alternative
determines one integer output by \S\ref{iq:sec}. Thus $k-j$
belongs to a predetermined list of size $e^{O(Q)}$.

It remains to treat the case in which at least one nearby label
satisfies \eqref{irrtangent:trans}. We prove that, at suitably
chosen scales, $k$ itself belongs to a predetermined list of
size $e^{O(Q)}$ after removing at most $S^{1-c}$ indices $j$
outside a set of $x$ of measure at most $S^{-c}$. Here $c>0$
may decrease a fixed number of times. We keep track of the slope difference since it can
have either sign and can tend to zero.

\paragraph{A transverse third label.}
For every observation \eqref{irrtangent:trans} write $r_3=b$
for a witnessing algebraic label. At fixed $(s,v)$ the times
where $|r_3(Y+v)-f(Y)|\le\delta$ and the absolute time derivative
of this difference is at least $S^{-K_1}$ lie in $e^{O(Q)}$
intervals and points of total length $\le e^{O(Q)} S^{K_1}\delta$
by monotone subdivision.
Thus the multiplicity in $j$ is $e^{O(Q)}$ off the exceptional
$s$ above. Remove $Z=Y+v$ within $S^{-2M_1}$ of any point
where an algebraic level with bounded gradient has Hessian
norm greater than $S^{M_1}$, taking $M_1>K_1+10$.
Use a gradient bound with unit slack above the min--max bound.
Applying Lemma~\ref{jet:small} to each bounded first derivative
of the label with multiplier $cS^{M_1}$, we obtain the volume
bound $e^{O(Q)}S^{-M_1}$ before enlargement. By the grid estimate
preceding \eqref{fm:sliding}, the enlargement adds at most
$e^{O(Q)}S^{-2M_1}$. For each $s$ the image in $v$
has the same bound up to $e^{O(Q)}$, since at fixed $Z$ we can
solve $f(s+\tau' u)=r_3(Z)$ by a change $O(\delta)$ and the
map to $Z-s-\tau' u$ has bounded Jacobian, as in
\S\ref{irrtangent:sec}. Thickening by $O(\delta)$ is
harmless. Thus by \eqref{cur:inc:disc} the integrated loss is
$\le e^{O(Q)} N_0(S^{-M_1}+N_0^{-c'})$ with a fixed $c'>0$.
All counts in $s$ give upper bounds up to fixed factors on
counts integrated in $x$, by translating for each $j$ and
allowing the full bounded coordinate along $u$.

On the rest, the slope difference persists with half the margin
on moving $\tau$ by $\le C S^{K_1}\delta$, by the Hessian bound
and the continuation of the true ordered root approximation
with margin. Hence we can solve $r_3(Y+v)=f(Y)$ by such a move.
At the initial crossing slice the value difference in $s$ at
threshold $\delta$, with multiplier $S^{16}$, for all $j,k$.
The exceptional $s$ measure is $\le e^{O(Q)} S^{-10}$.
With $c_3'=\nabla r_3(Y+v)$ this gives
\[
 c_3'=(1-\lambda)\alpha+\lambda\beta+O(S^{-D_0}),\quad
 \lambda=\frac{(c_3'-\alpha)\cdot u}{-\alpha\cdot u},\qquad
 C^{-1}S^{-K_1}\le|\lambda|\le C
\]
for every fixed $D_0$, also at the moved point with gradients
recomputed, since $\delta$ beats every power. Indeed slicing
bounds the component of $c_3'-\alpha$ along the tangent plane
$N^\perp$ and $|N\cdot u|\ge8c_*$. In this comparison keep
$\beta$ from the original low mark, unchanged by motion along
$u$.

At the moved point apply Lemma~\ref{rev:chart} with
$\Delta=S^{-K_1}/2$ and $\varepsilon=S^{-D}$ for an arbitrarily
large fixed $D$. Indeed $|\widetilde f-g_0(\pi(Y+p))|$ is at
most $C S^{K_1}\delta$ for the moved value $\widetilde f$; moreover,
the preceding estimate of the gradients applies there with
larger initial precision. The quantity $\varepsilon/\Delta$
is smaller than the chart margins and the reciprocal third
derivative bound. Hence the regular functions $F(s,v)$ given
by the lemma satisfy $|F-\pi p|\le S^{-D_0}$ for any prescribed
$D_0$. They come from $e^{O(Q)}$ charts of complexity $e^{O(Q)}$
whose defining equations do not involve $p$. We claim that
\begin{equation}\label{ix:n}
 (\pi-F_v)^{\mathsf T}\beta_0
       =(1-\lambda^{-1})\alpha+O(S^{-D_0}),
        \qquad \|F_s\|\le S^{-D_0}.
\end{equation}
In the first identity use \eqref{rev:normal} at the moved
point. On returning to the original point the changes in
$c_3'$ and $\alpha$ are $O((S^{M_1}+R^C)S^{K_1}\delta)$.
The change in $\beta_0$ is at most $R^C|F-\pi p|$ since
$\pi u=0$. The implicit derivatives with respect to $v$ cost
at most a fixed power of $S$ by the bounds on the slope, the
Hessian and the minor. These losses and division by $\lambda$
are absorbed on taking $D$ sufficiently large.
For the second use the small-value test on $F-\pi p$ at each
fixed $j,k$ with multiplier $S^{16}$ as before, increasing the
input precision by $20$ and allowing another $e^{O(Q)}S^{-10}$
exception. The estimate on $F_s$ only concerns these observations.

\paragraph{Rational interpolation.}
Use the full input $z_0=(k-j,l)$ with $Pz_0=v$, the output
$C_g(-j,l')$ and the graph $T_g F(s,v)$.
Its error in projected coordinates is $\le e^{O(Q)}S^{-D_0}$
by \eqref{iq:co}. Choose $a_{\rm c},q_0,T_1,m_0,m_*,H_*,
\eta,\epsilon_*$ as in Lemma~\ref{rev:interp} with $\Lambda=e^{C Q}$,
choosing the precision and small exponents as specified below. Take $D_0$
larger than $10(H_*+T_1+K_1+100)$.
After removing bad derivatives of the graph through order $m_*$,
boundary cubes and cubes with too few inputs, the integrated
cost in crossing indices is bounded by
\[
 e^{O(Q)} N_0\big(
 N_0^{-\eta/(2m_*)}+N_0^{-a_{\rm c}}+
 N_0^{-c'}+N_0^{-\epsilon_*}\big).
\]
Indeed the derivative and boundary tests are semialgebraic
in $v$ at fixed $s$, with the indicated two volume bounds
up to $e^{O(Q)}$ by successive variation from bounded $F$.
Apply discrepancy and the fixed $(s,v)$ multiplicity.
There are $O(N_0^{da_{\rm c}})$ cubes per chart, with cutoff
$N_0^{1-da_{\rm c}-\epsilon_*}$ as before. All these costs
save a fixed power over $S$.

On each remaining cube the $C^{m_*}$ norm of $F$ is at most
$\Lambda N_0^\eta$ and $|(z_0)_0|\le N_0$. The output time is
bounded by $\Lambda N_0$ by \eqref{iq:co} and the bounds on
$C_g$. Since $N_0=S^{1+o(1)}$, the projected error is at most
$N_0^{-H_*}$. Apply Lemma~\ref{rev:interp} and let $L$ be the
derivative of its polynomial at the observed input. We write
\[
             B=C_g-L,\qquad B'=T_g^{-1}P_g B\iota ,
\]
using $B$ locally for a matrix. By \S\ref{iq:sec} and
\eqref{rev:lin} we have
\begin{align}
 |P_g B\nu_*|+\|B'-(\pi-F_v)\|
                  &\le e^{O(Q)} N_0^{-2T_1},\label{ix:lin}\\
 |B\nu_*|+\|P_gB\|&\le e^{O(Q)} N_0^{\eta+q_0\epsilon_*}.
 \notag
\end{align}
The height is at most $N_0^{B_2}$ with $B_2$ fixed independently
of $T_1$ and the denominator is at most
$e^{O(Q)}N_0^{C_{m_*}\epsilon_*}$.

\paragraph{Counting the nonzero matrices.}
Suppose $B\ne0$. Since $\Lambda=N_0^{o(1)}$, Lemma~\ref{rev:rank}
gives full row rank for $B$ and a right inverse of $B'$ of norm
$\le N_0^{B_3}$, where $B_3$ is fixed before $T_1$.
At the original crossing \eqref{ix:n} and
\eqref{ix:lin} give
\[
             |\alpha\wedge B'^{\mathsf T}\beta_0|\le N_0^{-T_1}.
\]
In this estimate $\alpha=\nabla f(Y)$ and
$\beta_0=\nabla g_0(\pi(Y+p))$ are both evaluated at the
original crossing. Slice the wedge in $s$ for each \emph{fixed}
rational matrix $B$ of height at most $N_0^{B_2}$ and each $j$,
then take the union over these matrices and shifts. Their
number is bounded by a power of $N_0$ fixed before $T_1$. This does not
differentiate the choice of interpolant. A multiplier
$N_0^{C}$ with $C$ fixed before $T_1$ ensures the derivative
bound $N_0^{-T_1/2}$ off $s$ volume $\le S^{-10}$.
For clarity, put $B'^{\mathsf T}\beta_0=t\alpha+O(N_0^{-T_1})$
by orthogonal projection. Since $|\beta_0|$ has a fixed lower
bound, $|t|\ge c N_0^{-B_3}$. The differentiated wedge gives
for $h\perp N$, $|h|=1$,
\[
 \dist\big(B'^{\mathsf T}D^2g_0\,\pi h-tD^2 f\,h,\R\alpha\big)
                         \le C N_0^{-T_1/2}.
\]
For any $w\in\R^q$, the vector
\[
 h_w=\pi^{\mathsf T}w-
        \frac{N\cdot\pi^{\mathsf T}w}{N\cdot u}\,u
\]
lies in $N^\perp$ and satisfies $\pi h_w=w$ and $|h_w|\le C|w|$,
since $\pi u=0$ and $|N\cdot u|\ge8c_*$. By the lower bound on
the bordered determinant for $g_0$, the vector $\beta_0$ and
the columns of $D^2g_0$ span $\R^q$ with uniform bounds.
Hence the unit vectors of $\operatorname{im}B'^{\mathsf T}$
lie within $O(N_0^{-T_1/3})$ of $\operatorname{im}\pi_f^{\mathsf T}$
by the right inverse bound. Conversely $\alpha$ and the
$D^2f\,h$ lie within this distance of the former image, by
division by $t$. They include $r-1$ independent directions
with uniform bounds, since restricting the Hessian inputs to
$N^\perp$ loses at most one singular value. Thus $r\le q+1$.

For each of the spanning integer vectors $h_0$ of $\ker C_f$,
$P h_0\in\ker\pi_f$. Therefore
\[
    P_g B h_0=T_g B' P h_0+(h_0)_0 P_g B\nu_*
                          =O(N_0^{-T_1/4}),
\]
since $\|B'\|\le e^{O(Q)} N_0^{B_2}$ and $|h_0|\le e^{O(Q)}$.
After clearing the common denominator, a nonzero $Bh_0$ would
have projected norm bounded below by a fixed negative power of
$N_0$ by the output Diophantine bound. Taking $T_1$ sufficiently
large gives $Bh_0=0$. Hence $B$ vanishes on $\ker C_f$. If
$C_f^+$ is a rational right inverse of height $e^{O(Q)}$, then
$I-C_f^+C_f$ has image in $\ker C_f$. Thus $B=B_*C_f$ with
$B_*=BC_f^+$ and
\[
 \begin{aligned}
 |P_g B_*\nu_f|&\le e^{O(Q)} N_0^{-2T_1},\\
 |B_*\nu_f|+\|P_g B_*\|&\le e^{O(Q)}
                   N_0^{\eta+q_0\epsilon_*}.
 \end{aligned}
\]
Indeed $C_f\nu_*=\lambda_f\nu_f$ and
$|\lambda_f|^{-1}\le e^{O(Q)}$. The height is at most
$N_0^{B_2+1}$ and the denominator increases by at most
$e^{O(Q)}$.

Use Corollary~\ref{rect:scale} for the pair $\nu_f,\nu_g$
in dimensions $r+1,q+1$, with the uniformity in
\S\ref{iq:sec}. Select the scale as described below.
At this scale the number of possible nonzero $B$ is
$\le N_0^{\chi'}$ by \eqref{rect:count}, where $\chi'>0$
can be prescribed arbitrarily small.
For each fixed such matrix the volume of crossings in $(s,p)$
satisfying the wedge bound is $\le e^{O(Q)}N_0^{-T_1/2}$.
Indeed use independent $Y,Z'=Y+p$ subject to $f(Y)=g(Z')$
and use the slope bound in the $u$ direction. At fixed $Z'$ the unit direction
of $\alpha$ is within $O(N_0^{B_3-T_1})$ of one of two prescribed
directions. In the active coordinates of $Y$ the value and
unit direction have a bounded inverse derivative by the active
border, with the remaining coordinates free. Since $r-1\ge1$,
each cap has surface measure $O(N_0^{B_3-T_1})$. Returning to
$(s,p)$ costs bounded Jacobians by the slope margins and
$e^{O(Q)}$ multiplicity. Discrepancy in $p$ at fixed $s$ and
integration thus cost at most
\[
      e^{O(Q)} S N_0^{\chi'}
                  \big(N_0^{-T_1/2}+S^{-c'}\big)
\]
crossing indices, counting an index just once for each matrix.
Take $\chi'<c'/8$ with $c'$ decreased to cover all uses of
discrepancy.

For $B=0$, equations \eqref{ix:n} and \eqref{ix:lin} give
$\|F_s\|+\|F_v-\pi\|\le N_0^{-T_1}$. By Lemma~\ref{rev:image} with
$\delta_0=N_0^{-T_1}$ the image of $F-\pi v$ on this set is
covered by $e^{O(Q)}$ balls of radius $e^{O(Q)}N_0^{-T_1}$,
independently of the integer tests and interpolants.
The observations approximate $\pi(p-v)$ to this accuracy,
with $p-v=P(-k,l'-l)$. \S\ref{iq:sec} now gives a
predetermined list of at most $e^{O(Q)}$ possible $k$.

\paragraph{Choosing scales without conditioning on the hit.}
The constants $B_2,B_3,c'$ are available before the choice of
the matrix precision. Take $\chi'$ as above, then the small
basis height exponent and fixed list parameters of
Corollary~\ref{rect:scale} with height exponent $B_2+1$.
Take $T_1$ large enough for that corollary and all previous
height comparisons, then the orders and precision of
interpolation, then $\eta,\epsilon_*$ small enough for both
interpolation and the desired count, allowing slack for all
$e^{O(Q)}$ factors. In particular their exponents as powers of
$N_0$ tend to zero. When $r>q+1$ omit the selection and use
a single block.

For the fixed list length $\ell$ take $\ell$ blocks of candidate
integers $S$ with
\[
       d_i Q^{6/5}\le\log S\le 1.1 d_i Q^{6/5},
             \qquad d_1=1,\qquad d_{i+1}=2(M+1)d_i ,
\]
where $M$ is the lower scale power in Corollary~\ref{rect:scale}
and we may take $M'=4(M+1)$ there. Within each block space
the logarithms by $50H+o(1)$, rounding to integers in $S$.
At every sufficiently large common $Q$ each block contains a
choice with
\begin{equation}\label{ix:hole}
        |j'|\notin [S e^{-10H}, S e^{10H}]
                   \quad(j'\in\mathcal J\text{ at }x).
\end{equation}
Indeed the candidate count is $\gtrsim Q^{1/10}$. By
\eqref{is:bound} with $\chi=1/100$ at most $Q^{1/100}$ can
be lost, since two of these annuli are
separated by more than $e^{C_\sharp Q}$ and all lie inside
the range of \eqref{is:tests}. The resulting $N_0$'s obey the
two scale power bounds. For the two specified projections
choose one of them by Corollary~\ref{rect:scale}, when needed.

All lists and exclusions above can be made for every fixed
choice in advance, taking the union over the polynomially many
candidate lists of scales and the $e^{O(Q)}$ possible projection,
patch and direction choices. One uses the matrix count only for
the selected index of each such list, which is determined by
the columns and scales. Decreasing $c>0$ if necessary, the
integrated count of discarded indices for a given scale, after
these unions, is at most $e^{O(Q)}S^{1-2c}$. Markov's inequality
at $S^{1-c}$ costs at most $e^{O(Q)}S^{-c}$ in phase measure.
This and the earlier exceptional phase bounds are summable
because $\log S\asymp Q^{6/5}$. The phase marginal bound gives
the assertion at almost every $x$ simultaneously for the selected
indices, without conditioning on the choice of $u'$ or $y$.

\paragraph{The sign test at one displacement.}
By \eqref{fm:box} there are at least $c S e^{-dP_0}$ hits in
\eqref{ix:hit}, since $P_0=o(\log S)$. For each allowed difference
$k-j$ in the second alternative remove the $j$ for which
$|k|<S e^{-H/3}$. For a fixed difference there are at most
$1+2S e^{-H/3}$ such integers. Including the previous removals,
the number discarded is at most
\[
 S^{1-c}+e^{O(Q)}(1+S e^{-H/3})=o(S e^{-dP_0}),
\]
since $Q=o(P_0)$, $P_0=o(H)$ and $H=o(\log S)$. Fix a remaining
hit $j$. Every tested center belongs either to the first list
of $k$ or to the translate by $j$ of the second list of $k-j$.
Their union has cardinality $e^{O(Q)}=\exp(o(H))$. In the second
case both the distance and the sign in item 2 of
Proposition~\ref{irrpole:main} have been verified. We show that
in the first case $|k|\le S e^{-H}$.

For such a trial, Lemma~\ref{rev:peak} gives a radius-$R_0$ peak at the actual
phase $x+t_0 u'$ at some $|k'-k|\le R+1$. Indeed the normalized
inhomogeneous error is $O(\sqrt R e^{C R_0-R^a})=o(1)$.
Before selecting a hit, take the union of the first lists over
all candidate scales, admissible projections, patches, directions
and graph branches. Enlarge the resulting list by all integer
offsets of size at most $R+1$. For each $k'$ on this fixed list
and every unfrozen tracking branch $g_R$ on an open chart,
form the semialgebraic set of $X$ on this chart satisfying
\[
 \exists w:\quad (X+k'\omega,w)\in S_{R_0}^{2,0},\qquad
                 |w-g_R(X)|\le \tfrac12 e^{-R_0^{b_0}} .
\]
Remove the $e^{-P_0/2}$ neighborhoods of all boundaries and
chart faces. Their total phase measure is
$\le e^{O(Q)-P_0/2}$, summable even after inclusion of all
the above choices, because $k'$ comes from a predetermined
list enlarged by $O(R)$, independently of the hit. At
$X=x+t_0u'$ the test holds with $w=E$. In fact the Taylor
argument for the actual kernel gives
$|g_R(X)-E|\le e^{-R_0^{b_0}}/4$ with the original $b_0$.
Indeed $B\nu/3>B_0 b_0+1$ makes both the tracking error and
the Taylor remainder negligible on this scale and the formal
polynomial is constant along $u'$. Since $|t_0|\le e^{-P_0}$,
the boundary exclusion implies that the same test holds at $x$
with some witness $w$. Consequently
\[
 |w-E|\le \tfrac12 e^{-R_0^{b_0}}+|g_R(x)-E|
           \le e^{-R_0^{b_0}} .
\]
We have $|k'|\le S e^H+R+1<S e^{10H}<T_0$, so $k'\in\mathcal J$.
By \eqref{ix:hole} we must have $|k'|<S e^{-10H}$ and hence
\[
 |k|\le S e^{-10H}+R+1\le S e^{-H}.
\]
This proves item 2 at the same displacement $t_0$ as in item 1.

For the fixed sample $(x,E)$ the common scales $Q$ tend to infinity
along a subsequence. At each such scale we have verified both
hypotheses with $u'$ and $t_0$ (which are allowed to vary) together with
$\log R=o(P_0)$, $P_0=o(H)$, $H=o(\log S)$ and $\log S=o(R^a)$.
This contradicts Proposition~\ref{irrpole:main} and completes the
proof of Theorem~\ref{ix:main}.
\end{proof}

\subsection{Rational active spaces}

We record the consequences for spaces of the form $(PH)^\perp$,
where $H$ is a rational subspace of space-time of dimension
less than $d$.

\begin{corollary}\label{rev:thm}
For $\rho$-almost every $E\in\mathcal P_+$ there is at most one
such space $U$ with $\nu_E\{x:V_x=U\}>0$.
\end{corollary}
\begin{proof}
For $\rho$-almost every $E\in\mathcal P_+$, Theorem~\ref{ix:main}
and disintegration give, for any two distinct spaces $U_1,U_2$,
\[
 \nu_E\{x:V_x=U_1\}\nu_E\{y:V_y=U_2\}
 \le(\nu_E\otimes\nu_E)\{(x,y):V_x\ne V_y\}=0 .
\]
\end{proof}

\begin{corollary}\label{dis:main}
For $\rho$-almost every $E\in\mathcal P_+$ any two spaces
$U_i=(PH_i)^\perp$ as above with $\nu_E\{x:V_x=U_i\}>0$
intersect nontrivially. If one is a line, it is contained
in the other.
\end{corollary}
\begin{proof}
The two spaces coincide by Corollary~\ref{rev:thm} and
have positive dimension since $\dim H_i<d$.
\end{proof}

\begin{corollary}\label{axes:theorem}
For $\rho$-almost every $E\in\mathcal P_+$ there is at most one
line $U_*=(PH)^\perp$, with $H$ a rational $(d-1)$-plane,
such that $\nu_E\{x:V_x=U_*\}>0$. The same holds with
$v_x\in U_*$ in place of $V_x=U_*$.
\end{corollary}
\begin{proof}
Only the assertion about $v_x$ remains. By Lemma~\ref{dens:equiv}
we may take the given line to the first coordinate axis. At a
sample with velocity on this axis the remaining first derivatives
vanish at the origin. By the polynomial identity following
Theorem~\ref{rul:theorem} each vanishes as a formal series for
almost every such sample. Since the velocity is nonzero almost
surely, the span of the gradient coefficients is precisely
the first axis. Applying Lemma~\ref{dens:equiv} in the original
coordinates and disintegrating, we obtain the assertion from
Corollary~\ref{rev:thm}, since there are only countably many
such lines.
\end{proof}

\subsection{Conclusion at every fixed frequency}\label{ix:end}
\begin{proof}[Proof of the main theorem]
Fix $d,h,V,\omega$ as in Theorem~\ref{thm:main}. By
Theorem~\ref{ix:main}, for $\rho$-almost every
$E\in\mathcal P_+$ we have
\[
 \int_{\T^d}\nu_E\{x:V_x=V_y\}\dd\nu_E(y)=1 .
\]
Since $\nu_E$ is a probability measure, the integrand equals one
for $\nu_E$-almost every $y$. Fixing one such $y$ at this energy,
we see that $V_x$ is constant for $\nu_E$-almost every $x$.

By Proposition~\ref{ldt}, $\mathcal P_+$ is open. We can therefore
apply Theorem~\ref{dens:loc} with $\mathcal B=\mathcal P_+$.
It follows that on a single set of phases of full Haar measure
the range of $\mathbf1_{\mathcal P_+}(H_{h,x,\omega})$ has an
orthonormal basis of eigenfunctions and the Cauchy data of every
nonzero eigenfunction in this region satisfy \eqref{intro:decay}
on both half-lines. This completes the proof.
\end{proof}

\end{document}